\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Alien Hodge Motives III: Motivic Unification}
\def\AHMsubtitle{Polarization as Compactness, the Hasse Barrier, and the Grothendieck--Arthur Correspondence}
\def\AHMshorttitle{Alien Hodge Motives III: Motivic Unification}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{14C25 (primary), 11E12, 11F70, 11G18, 14C15, 14F20, 14G35, 18M25, 03B35 (secondary)}
\def\AHMkeywords{standard conjectures, Hodge standard conjecture, motives over finite fields, polarizations, Hasse principle, Shimura varieties, Arthur parameters, Temperley-Lieb algebra, formal verification}
\hypersetup{pdftitle={Alien Hodge Motives III: Motivic Unification. Polarization as Compactness, the Hasse Barrier, and the Grothendieck-Arthur Correspondence}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={standard conjectures, Hodge standard conjecture, motives over finite fields, polarizations, Hasse principle, Shimura varieties, Arthur parameters, Temperley-Lieb algebra, formal verification}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}
\renewcommand{\theahmpart}{\Roman{ahmpart}}
\newcommand{\AHMpart}[2]{
  \clearpage\thispagestyle{ahmpart}%
  \refstepcounter{ahmpart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{\texorpdfstring{\protect\ahmtocpart{\theahmpart}{#2}}{Part \theahmpart. #2}}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{ahmteal}Part \theahmpart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Fqbar}{\overline{\mathbb{F}}_q}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Zl}{\mathbb{Z}_\ell}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Qp}{\mathbb{Q}_p}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Af}{\mathbb{A}_f}
\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\SU}{SU}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Gys}{Gys}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\cl}{cl}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Nm}{N}

\DeclareMathOperator{\Sh}{Sh}

\DeclareMathOperator{\Bez}{Bez}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\Univ}{\mathfrak{U}}

\newcommand{\form}[1]{\langle #1\rangle}

\newcommand{\Pet}{\mathrm{Pet}}
\newcommand{\Bform}{\mathfrak{B}}

\newcommand{\Lag}{U}                 
\newcommand{\Perm}{\Pi}              
\newcommand{\Brandt}{\mathcal{B}}
\newcommand{\TL}{\mathrm{TL}}

\newcommand{\pp}{\mathfrak{p}}
\newcommand{\qq}{\mathfrak{q}}

\newcommand{\Gm}{\mathbb{G}_{\mathrm m}}
\newcommand{\HSC}{\mathrm{HSC}}
\newcommand{\Lef}{\mathrm{B}}
\newcommand{\Dconj}{\mathrm{D}}

\newcommand{\MINA}{\textup{MIN-A}}

\newcommand{\MUC}{\textup{MUC}}

\DeclareUrlCommand\code{\urlstyle{tt}}

\newcommand{\MUT}{\textup{MUT}}
\newcommand{\Mbb}{\mathbb{M}}                 
\newcommand{\MW}{\mathcal{M}^{\mathrm{W}}}    
\newcommand{\Tdat}{\mathcal{T}}               
\newcommand{\RS}{\mathcal{R}}                 
\newcommand{\Sig}{\Sigma}                     
\newcommand{\Mtwo}{\mathfrak{M}^{2}}          
\newcommand{\xgeo}{x_{\mathrm{geo}}}
\newcommand{\MPC}{\textup{MPC}}
\newcommand{\MPCSh}{\textup{MPC}_{\mathrm{Sh}}}
\newcommand{\GAC}{\textup{GAC}}
\newcommand{\KC}{\textup{KC}}
\newcommand{\SSH}{\textup{(SS)}}
\newcommand{\TXtriv}{\textup{(TX-triv)}}
\newcommand{\Kl}{\mathrm{K}}                  
\newcommand{\Ros}{\mathrm{Ros}}               
\newcommand{\LTL}{L_{\TL}}                    
\newcommand{\Fl}{F}                           
\newcommand{\eI}{e}                           

\newcommand{\hasse}{\varepsilon}              

\makeatletter
\theoremstyle{ahmplain}
\newtheorem{ftthm}{Theorem}

\ahm@track{ftthm}{Theorem}
\newcommand{\FTproved}[1]{\par\smallskip{\small\upshape Proved as \cref{#1}, page~\pageref{#1}.}}
\newcommand{\FTback}[1]{\hyperref[ft:#1]{Theorem~FT#1 of the introduction}}
\renewcommand{\theahmpart}{\ifnum\value{ahmpart}=0 0\else\Roman{ahmpart}\fi}
\makeatother

\crefname{mainthm}{Theorem}{Theorems}
\crefname{ftthm}{Theorem}{Theorems}
\crefname{ahmpart}{Part}{Parts}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{construction}{Construction}{Constructions}
\crefname{problem}{Problem}{Problems}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{observation}{Observation}{Observations}

\newcommand{\FTone}{%
Let $\Tdat=(T_v,\psi_v)_v$ be a coherent quadratic Tate datum of rank $n$ (\cref{def:coherent}), with discriminant
$d(\Tdat)\in\Q^{\times}/\Q^{\times2}$ and finite Hasse product $\hasse_f(\Tdat)=\prod_{v}\hasse_v(\psi_v)$, the product
over all primes, and put
\[
  S(\Tdat)=\bigl\{s\in\Z:\ 0\le s\le n,\ (-1)^{s}=\sgn d(\Tdat),\ (-1)^{s(s-1)/2}=\hasse_f(\Tdat)\bigr\}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=iii]
\item For each $s\in S(\Tdat)$ there is a quadratic space $W_s$ over $\Q$ of signature $(n-s,s)$ with
$W_s\otimes\Q_v\cong T_v$ for every prime $v$, unique up to isometry; every quadratic space over $\Q$ whose
completions at all primes are isometric to the $T_v$ is isometric to one of the $W_s$. Hence
$\RS(\Tdat)=\bigsqcup_{s\in S(\Tdat)}\RS_s(\Tdat)$, and $\RS_s(\Tdat)\ne\emptyset$ exactly for $s\in S(\Tdat)$.
\item $S(\Tdat)$ is the set of integers in $[0,n]$ in one residue class modulo $4$; it is not empty if $n\ge3$.
\item If $\Tdat$ is integral (\cref{def:integral-datum}), then for each $s\in S(\Tdat)$ the set $\RS_{s,K}(\Tdat)$ of
classes of lattices on $W_s$ locally isometric to the given lattices is finite and not empty. For $s=0$ the isometry
group of each such lattice is finite, the counting pairing on $\Q[\RS_{0,K}(\Tdat)]$ is positive definite, and the
adjoint of the Hecke operator of a double coset $KgK$ is the Hecke operator of $Kg^{-1}K$.
\end{enumerate}}

\newcommand{\FTtwo}{%
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=iii]
\item\textup{(Rational form.)} Let $W$ be a positive definite quadratic space over $\Q$ of dimension $n$. If
$n\le3$, every quadratic space over $\Q$ whose completions at all primes are isometric to those of $W$ is isometric to
$W$. If $n\ge4$, there is a quadratic space $W'$ over $\Q$ of signature $(n-4,4)$ with $W'\otimes\Q_v\cong
W\otimes\Q_v$ for every prime $v$.
\item\textup{(Integral form.)} If $n\ge4$, every positive definite lattice $L$ of rank $n$ has a companion: a lattice
$L'$ on a quadratic space of signature $(n-4,4)$ with $L'\otimes\Z_v\cong L\otimes\Z_v$ for every prime $v$.
\item\textup{(Hermitian form.)} Let $E/F$ be a CM extension, $\tau$ a real place of $F$, and $h$ a positive definite
hermitian space over $E$ of dimension $n\ge2$. There is a hermitian space $h'$ over $E$ with $h'\otimes_F F_v\cong
h\otimes_F F_v$ at every finite place $v$ of $F$, of signature $(n-2,2)$ at $\tau$ and definite at the other real
places.
\end{enumerate}}

\newcommand{\FTthree}{%
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=ii]
\item Let $S$ be an invertible real symmetric matrix with $e^{\mathsf T}Se>0$ for some vector $e$. Then $S$ is
positive definite if and only if the Rosati form $F\mapsto\tr(F S^{-1}F^{\mathsf T}S)$ is positive definite on the
space of all real matrices of the size of $S$.
\item Let $Y$ be a smooth projective variety over an algebraically closed field, $L$ an ample class and $H$ a Weil
cohomology, and assume the Lefschetz conjecture $\Lef(Y)$ and $\Dconj(Y)$. Let $\Kl_Y$ be the Kleiman form of
$(Y,L)$ on $A^{*}(Y)$ (\cref{def:kleiman-form}). The following are equivalent:
\textup{(a)} $\HSC_i(Y,L)$ for every $i\le\dim Y/2$;
\textup{(b)} $\Kl_Y$ is positive definite;
\textup{(c)} $\tr(f\circ f^{\dagger})>0$ for every nonzero endomorphism $f$ of $A^{*}(Y)$, where $f^{\dagger}$ is the
$\Kl_Y$-adjoint; every such endomorphism is induced by an algebraic correspondence;
\textup{(d)} the real orthogonal group of $(A^{*}(Y)\otimes\R,\Kl_Y)$ is compact.
\end{enumerate}}

\newcommand{\FTfour}{%
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=ii]
\item Let $C$ and $U$ be real square matrices of the same size, $C$ a symmetric involution and $U$ invertible. Then
$U^{\mathsf T}CU$ is positive definite if and only if $C=1$.
\item In each of the four sources of positivity of \cref{def:sources} (Hodge theory in characteristic zero, the
Rosati involution of an abelian variety, the basic-locus cycles of the quaternionic and unitary Shimura varieties, and
classes that lift to characteristic zero) the form whose positivity is asserted is, on the space in question, of the
shape $U^{*}CU$ for a Cartan datum $(C,U)$ (\cref{def:cartan}), and the positivity is the identity $C=1$ on that space.
\end{enumerate}}

\newcommand{\FTfive}{%
In the quaternionic setting of \cref{def:settings}, let $\pi$ be a cuspidal automorphic representation occurring in
$H^{d}$, generic at $p$, with Hecke field $E_\pi$, and let $W_{[\pi]}\subset A^{d/2}(X)$ be the $\Q$-span of the
$[\pi]$-isotypic projections of the Goren--Oort cycles. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=iii]
\item $W_{[\pi]}$ is a geometric point of the primitive quadratic Tate datum of the $[\pi]$-part of $X$
(\cref{def:geometric-point});
\item this point lies in the definite stratum $\RS_0$;
\item $W_{[\pi]}$ is the trace of an $E_\pi$-quadratic space isometric to $\Pet_\pi\otimes D\,(-1)^{d/2}G_d(T_\pi)\,D$ for
a diagonal matrix $D$, so that the uniformisation of the basic locus is a reflection datum (\cref{def:reflection})
whose second-order motive is the $\pi$-part of $\Q[\Sh(B')]$.
\end{enumerate}
The same holds in the unitary setting, with the Lagrange form $(-1)^{n-1}U\,U^{*}$ in place of $(-1)^{d/2}G_d(T_\pi)$.}

\newcommand{\FTsix}{%
For every object $\mathfrak X$ of the universe $\Mbb$ (\cref{def:universe}) and every $i$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,widest=d]
\item\textup{(Hodge type.)} the cup form of $\mathfrak X$ is positive definite on the primitive Tate classes of
codimension $i$;
\item\textup{(Lefschetz.)} the operator $\Lambda$ of $\mathfrak X$ is a morphism of $\Mbb$;
\item\textup{(Homological and numerical.)} the pairing between Tate classes of complementary codimension is perfect;
\item\textup{(Unification.)} the underlying object of $\mathfrak X$ is a direct summand of a direct sum of Tate twists
of tensor products of Weil objects of abelian varieties (\cref{def:weil-object}).
\end{enumerate}
Statement \textup{(b)} holds by definition, \textup{(a)} by the definition of $\Mbb$ and the theory of polarizations
of Milne, \textup{(c)} follows from \textup{(a)}, and \textup{(d)} from the theorem of Honda and Tate.}

\newcommand{\FTseven}{%
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=iii]
\item Let $Q$ be a positive definite real $n\times n$ matrix, $\Gamma$ a real $n\times m$ matrix of rank $m$ and $c>0$.
Then $c\,\Gamma^{\mathsf T}Q\,\Gamma$ is positive definite.
\item Let $Y$ and $Z$ be smooth projective varieties over an algebraically closed field and $\alpha$ an algebraic
correspondence from $Y$ to $Z$ with $\alpha_{*}$ injective on $H^{*}(Y)$. If $\HSC$ holds for $Z$, it holds for $Y$.
\item Let $Y$ be a smooth projective variety over $\Fpbar$, and $(Z,\Gamma,c)$ an admissible bridge for $Y$ in
codimension $i$ (\cref{def:bridge}). Then $\HSC_i(Y)$ holds.
\end{enumerate}}

\newcommand{\FTeight}{%
Let $Y$ be a smooth projective variety over a finite field and
$A_Y$ a Honda--Tate companion of $Y$ (\cref{def:companion}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,widest=f]
\item Given the Hodge-type conjecture for abelian varieties in characteristic $p$, $\MPC(Y)$ implies
$\HSC(Y_{\Fpbar})$.
\item $\MPCSh(Y,i)$ implies $\HSC_i(Y_{\Fpbar})$, without the semisimplicity hypothesis and without the Tate
conjecture.
\item If in addition the Frobenius acts semisimply on the cohomology of $Y$, the Tate conjecture for $Y\times A_Y^{m}$,
in the finitely many Frobenius-isotypic components of \cref{def:mpc}, implies $\MPC(Y)$.
\item Given the Hodge-type conjecture for abelian varieties in characteristic $p$, $\MPC(Y)$ and $\Lef(Y_{\Fpbar})$ imply
$\Dconj(Y_{\Fpbar})$ and make the numerical motive of $Y_{\Fpbar}$ a direct summand of the numerical motive of a power of
an abelian variety; this is the conjecture $\MUC$ for $Y$, in a stronger form.
\item If $Y$ is the reduction of a smooth projective variety $Y_0$ over a number field at a prime of good reduction,
then $\Lef(Y_{\Fpbar})$ and the $p$-adic variational Hodge conjecture for $Y_0\times Y_0$ imply $\Lef(Y_0)$.
\item In the settings of \cref{def:settings}, the Hecke projector of a generic cuspidal part is an admissible bridge with
known target for that part, and the fourfold of \cref{def:fourfold} satisfies $\MPCSh(X,2)$.
\end{enumerate}}

\newcommand{\FTnine}{%
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,widest=c]
\item\textup{(Spin flip.)} For every even $g\ge2$ and every $z\in\C^{\times}$,
\[
  G_g(z+z^{-1})=V_g(z)\,\Fl_g\,V_g(z)^{\mathsf T},
\]
where $V_g(z)$ is the square matrix of the twisted singlet link vectors and $\Fl_g$ the global spin flip
(\cref{def:spin}). The matrix $V_g(z)$ is invertible if and only if $z\ne\pm1$. For $z\in\Q^{\times}\setminus\{\pm1\}$
the matrix $(-1)^{g/2}G_g(z+z^{-1})$ is congruent over $\Q$ to the cup form on $H^{g}((\PP^1)^{g})$; it has signature
$\bigl(\tfrac12\binom{g}{g/2},\tfrac12\binom{g}{g/2}\bigr)$.
\item\textup{(Unitary strings.)} For Satake parameters forming distinct Arthur strings of lengths
$m_1,\dots,m_r$, the form $\Lag\,\Perm_\sigma\Lag^{*}$ has signature
$\bigl(\sum_i\lceil m_i/2\rceil,\sum_i\lfloor m_i/2\rfloor\bigr)$, the Hodge--Riemann signature of the form
$\bigoplus_i(-1)^{m_i-1}\,x\cdot y$ on $\bigoplus_i H^{2(m_i-1)}((\PP^{m_i-1})^{2})$.
\item\textup{(A geometric instance.)} In the unitary setting of \cref{def:settings}, the classes of the $n$ cycles
$Y_1,\dots,Y_n$ of the supersingular locus of $\Sh_{1,n-1}$ are linearly independent, and $(-1)^{n-1}$ times their
intersection matrix has signature $(\lceil n/2\rceil,\lfloor n/2\rfloor)$.
\end{enumerate}}

\newcommand{\FTten}{%
Let $X$ be the fourfold of \cref{def:fourfold}, $p\in\{3,5\}$, and $z=p^{2}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=ii]
\item The matrix $G_4(z+z^{-1})$ is congruent over $\Q$, by the matrix $V_4(z)$, to the cup form on
$H^{4}((\PP^1)^{4})$ in the basis of the products $\eI_I$ of the four partial Hodge classes.
\item Assume \TXtriv{} (\cref{hyp:TXtriv}). Then the classes of the six Goren--Oort cycles of $X_{\Fpbar}$ are linearly
independent and span the trivial part of $A^{2}(X_{\Fpbar})$; their $\Q$-span is the $\Q$-span of the six classes
$\eI_I$; and the matrix expressing the former in terms of the latter is $\Delta E\,V_4(z)\,g$ for a positive
diagonal matrix $\Delta$, a diagonal sign matrix $E$ and an element $g$ of the orthogonal similitude group of the cup
form over $\Q$.
\end{enumerate}
Thus the basic-locus chart and the automorphic chart define the same rational structure on the trivial part.}

\newcommand{\FTeleven}{%
Let $X$ be the fourfold of \cref{def:fourfold} and $p\in\{3,5\}$. The Gysin maps of the Goren--Oort cycles define a
homomorphism of modules over the prime-to-$p$ Hecke algebra
\[
  \Theta\colon\Q[\Sh(B')]\otimes_{\Q}\LTL\longrightarrow A^{2}(X_{\Fpbar}),
\]
from the second-order motive $\Q[\Sh(B')]$ tensored with the six-dimensional link space. On the cuspidal part $\Theta$
is an isomorphism, and it carries $\Pet\otimes G_4(T_\pi)$ to the intersection form on each $\pi$-part, up to diagonal
congruence; under \TXtriv{}, $\Theta$ is an isomorphism and carries $\Pet\otimes G_4(z+z^{-1})$ to the intersection form
on the trivial part, up to diagonal congruence.}

\newcommand{\FTtwelve}{%
In the quaternionic setting of \cref{def:settings} with $d=g$, let $\pi$ be cuspidal, generic at $p$, with Hecke field
$E_\pi$ and $T_\pi\in E_\pi$. Then the intersection form on $W_{[\pi]}$ is the trace of an $E_\pi$-bilinear form
$\psi_\pi$ of rank $\binom{d}{d/2}$ with
\[
  \disc\psi_\pi\equiv\bigl(4\,\Nm\pp-a_\pp(\pi)^{2}\bigr)^{t_d}\pmod{E_\pi^{\times2}},\qquad
  t_d=\tfrac12\Bigl(2^{d}-\tbinom{d}{d/2}\Bigr).
\]
For $t_d$ odd, as for $d=4$, the quadratic extension $E_\pi\bigl(\sqrt{-\disc\psi_\pi}\bigr)$ is the field generated over
$E_\pi$ by the Satake parameters of $\pi$ at $p$. For the fourfold of \cref{def:fourfold} the Hecke fields are
$\Q(\sqrt5)$ and $\Q(\sqrt{109})$, and the discriminants are those of \cref{tab:discriminants}.}

\begin{document}
\AHMmaketitle{Grothendieck's Hodge-type standard conjecture asks for the positivity of the intersection form on algebraic classes; in
characteristic $p$ there is no archimedean place at which a rational form can be seen to be positive. We study the space of all
rational structures on the primitive Tate classes of a variety over a finite field, the motive of the motive. We prove that it is a
finite union of strata indexed by one residue class of the negative index modulo four, determined by the finite places, that at every level its
definite stratum is a finite set with a positive counting pairing and self-adjoint Hecke operators, and that the Hodge-type
conjecture is the statement that the point defined by algebraic cycles lies in that stratum. We prove that no information at the
finite places, rational or integral, decides positivity on blocks of rank four or more; that, given the Lefschetz conjecture, the
Hodge-type conjecture is equivalent to the compactness at infinity of the orthogonal group of the Kleiman form; and that the four
known sources of positivity produce Cartan forms with trivial Weil operator. We construct a universe of polarized Lefschetz objects
over Milne's category of Weil numbers in which the Hodge-type, Lefschetz and unification statements hold, and we reduce them, for a
variety, to the existence of algebraic correspondences to abelian varieties or to Shimura parts, a statement of Tate type without
positivity. On Shimura varieties we prove an identity between the periodic Temperley--Lieb Gram matrix and the spin flip at every
parameter, from which non-tempered Arthur parameters give the cup forms of compact duals: failure of temperedness is the Lefschetz
decomposition. On a fourfold over $\mathbb{Q}(\zeta_{16})^{+}$ we compute every object of the theory. We formulate a Grothendieck--Arthur
correspondence under which the Riemann hypothesis implies the Hodge-type conjecture. The finite cores are verified in Lean~4. We do
not prove the standard conjectures for general varieties.
}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Positivity in characteristic \texorpdfstring{$p$}{p}}\label{ss:intro-problem}
Let $Y$ be a smooth projective variety of dimension $d$ over an algebraically closed field, $L$ an ample class and $2i\le d$. The
Hodge-type standard conjecture $\HSC_i(Y,L)$ of Grothendieck asserts that the cup form
$\psi(x,y)=(-1)^{i}\deg(x\cdot y\cdot L^{d-2i})$ is positive definite on the primitive algebraic classes of codimension $i$ modulo
numerical equivalence \cite{Grothendieck1969,Kleiman1968}. In characteristic zero it follows from the Hodge--Riemann relations. In
characteristic $p>0$ it is known for divisors, by the Hodge index theorem, and open in general; its first open case is that of
cycles of codimension two on fourfolds. That case and the Lefschetz standard conjecture for fourfolds in characteristic zero are
the two problems addressed by this series of papers.

The first paper \cite{Liu2026AHM} studied the local quadratic spaces of the Frobenius blocks of a motive over a finite field. It
proved that the finite places decide the sign of a block of rank at most three and are blind in rank four, seeing the negative index
only modulo four, in agreement with Ancona and Marmora \cite{AnconaMarmora2025}. The second paper \cite{Liu2026AHMII} found a
source of positivity on the basic loci of Shimura varieties: the intersection forms of basic-locus cycles are Gram matrices twisted
by the duality involution of the Satake parameters, and they are positive exactly at tempered parameters; it organized the results
in a universe of uniformised motives and reduced the general case to the existence of correspondences to uniformised motives, the
motivic uniformisation conjecture $\MUC$.

This paper, the third of the series, takes the next step in abstraction. Instead of one rational structure of the Tate classes of
a motive, given by cycles or by a uniformisation, it studies the space of all rational structures, which we call the motive of the
motive, and builds a universe $\Mbb$ in which the structures predicted by the standard conjectures are present. The theory obtained,
Motivic Unification Theory ($\MUT$), has twelve fundamental theorems, which we state now, an answer to the structure of
Grothendieck's polarization problem, and a conjecture, the Grothendieck--Arthur correspondence, that identifies the positivity of
Grothendieck with the positivity of Arthur's tempered parameters.

\subsection{The space of rational structures}\label{ss:intro-space}
Let $Y$ be smooth projective over a finite field $\Fq$, satisfying semisimplicity at the Tate eigenvalue (\cref{hyp:SS}). For each
prime $v$, $\ell$-adic for $v\ne p$ and crystalline for $v=p$, the primitive Tate classes of codimension $i$ form a $\Q_v$-space
$P^{i}_v$ with a nondegenerate form $\psi_v$ (\cref{lem:geometric-datum}). The family $\Tdat=(P^{i}_v,\psi_v)_v$ is the
primitive quadratic Tate datum of $Y$. A rational structure on it is a quadratic space $W$ over $\Q$ with isometries
$W\otimes\Q_v\cong P^{i}_v$; algebraic cycles, when they span the Tate classes, define one, the geometric point, which is unique
(\cref{lem:geometric-unique}). The Hodge-type conjecture is the statement that the geometric point is positive definite. The
fundamental theorems describe the space of rational structures (FT1, FT2), the nature of positivity (FT3, FT4), the universe $\Mbb$
(FT5, FT6), the bridge from varieties to $\Mbb$ (FT7, FT8), and their realization on Shimura varieties and on one fourfold (FT9--FT12).

\subsection{The fundamental theorems}\label{ss:intro-main}
Each statement below is reproduced from the body of the paper, where it is proved; the location of the proof is given after it, and
\S\ref{ss:intro-table} lists the proofs, their inputs and their formal counterparts. Notation is defined in \cref{sec:definitions}.

\medskip\noindent\textbf{The structure of the space of rational structures.}
\begin{ftthm}[Stratification theorem]\label{ft:1}
\FTone
\FTproved{thm:FT1}
\end{ftthm}

\begin{ftthm}[Hasse barrier]\label{ft:2}
\FTtwo
\FTproved{thm:FT2}
\end{ftthm}

The first theorem says that the space of rational structures is a finite union of strata indexed by an explicit residue class of
the negative index modulo four, determined by the finite places, and that its definite stratum is a finite set with a positive
counting pairing and self-adjoint Hecke operators, the alien Shimura set. The second says that the finite places can never decide
positivity on blocks of rank at least four, with or without lattices; it turns the blindness found in the first paper into a theorem
(\cref{cor:impossibility}).

\medskip\noindent\textbf{The nature of positivity.}
\begin{ftthm}[Polarization is compactness]\label{ft:3}
\FTthree
\FTproved{thm:FT3}
\end{ftthm}

\begin{ftthm}[Unified Cartan principle]\label{ft:4}
\FTfour
\FTproved{thm:FT4}
\end{ftthm}

Theorem FT3 identifies three notions: positivity of the cup form on cycles, polarization of the motive (the Kleiman form is a Weil
form in the sense of Saavedra and Deligne--Milne), and compactness of the automorphism group of the polarized motive at the
archimedean place. Theorem FT4 shows that the four known sources of positivity (Hodge theory, the Rosati involution, the basic loci
of AHM~II, and liftable classes) all produce Cartan forms whose Weil operator is trivial on the relevant classes.

\medskip\noindent\textbf{The universe.}
\begin{ftthm}[The Shimura chart]\label{ft:5}
\FTfive
\FTproved{thm:FT5}
\end{ftthm}

\begin{ftthm}[Dissolution in $\Mbb$]\label{ft:6}
\FTsix
\FTproved{thm:FT6}
\end{ftthm}

The universe $\Mbb$ consists of polarized Lefschetz objects of the Tannakian category of Weil numbers constructed by Milne
\cite{Milne1994}. Inside it the Hodge-type and Lefschetz statements and the unification conjecture hold; the Lefschetz statement by definition, the
Hodge-type statement because the category of Weil numbers is polarizable, unification by the theorem of Honda and Tate. A
consequence is Frobenius abelianisation: over $\Fpbar$ every object of $\Mbb$ is of abelian type, including the reductions of the
non-abelian Kuga--Sato motives of AHM~II (\cref{cor:abelianisation}).

\medskip\noindent\textbf{The bridge.}
\begin{ftthm}[Bridge theorem]\label{ft:7}
\FTseven
\FTproved{thm:FT7}
\end{ftthm}

\begin{ftthm}[Reductions]\label{ft:8}
\FTeight
\FTproved{thm:FT8}
\end{ftthm}

Outside $\Mbb$, everything that is not known is an existence statement for algebraic cycles, of Tate type, and contains no
positivity: $\MPC(Y)$, a correspondence from $Y$ to a power of an abelian variety injective on cohomology, or $\MPCSh(Y,i)$, a
bridge into a Shimura part. Statement (c) shows that $\MPC(Y)$ follows from the Tate conjecture for one product $Y\times A_Y^{m}$ in
finitely many components.

\medskip\noindent\textbf{Realizations.}
\begin{ftthm}[Arthur--Lefschetz theorem]\label{ft:9}
\FTnine
\FTproved{thm:FT9}
\end{ftthm}

Theorem FT9 evaluates the Cartan data of AHM~II at all parameters. At tempered parameters the forms are positive; at the
non-tempered parameters of Arthur they are the cup forms of products of projective spaces, the compact duals of the symmetric
domains, with their Hodge--Riemann signatures. A non-tempered parameter does not produce a failure of positivity; it produces
non-primitive classes (\cref{cor:arthur-lefschetz}). Part (a) also gives the exact signature of the periodic Temperley--Lieb Gram
matrix on the whole real line (\cref{cor:gram-signature}).

\begin{ftthm}[Two charts]\label{ft:10}
\FTten
\FTproved{thm:FT10}
\end{ftthm}

\begin{ftthm}[The second-order motive of a fourfold]\label{ft:11}
\FTeleven
\FTproved{thm:FT11}
\end{ftthm}

\begin{ftthm}[Discriminant-field principle]\label{ft:12}
\FTtwelve
\FTproved{thm:FT12}
\end{ftthm}

On the fourfold of AHM~II every object of the theory is computed: its thirty Tate classes are the second-order motive, a
five-point Shimura set, tensored with the six-dimensional link space; the two systems of algebraic generators of its trivial part
give the same rational structure; and the discriminants of its cuspidal blocks are the discriminants of the Frobenius fields.

\subsection{Grothendieck's polarization problem}\label{ss:intro-polarization}
The standard conjectures over finite fields are equivalent to the existence of a polarization of the category of numerical motives
containing the Kleiman forms of all varieties (\cref{prob:polarization}, after Saavedra \cite{Saavedra1972}). \Cref{thm:pol-structure}
gives the structure of this problem: positivity has a single possible form, compactness at infinity; it cannot be seen at the finite
places; it is produced in all known cases by one Cartan principle; inside $\Mbb$ the answer is affirmative; outside, what remains is
an existence statement for algebraic cycles; and on the generic cuspidal parts of quaternionic and unitary Shimura varieties,
including Tate classes that do not lift to characteristic zero, the existence statement is a theorem.
\Cref{thm:pol-reduction} reduces the problem to $\MPC$ and $\Lef$ for all varieties, given the abelian case.

\subsection{The Grothendieck--Arthur correspondence}\label{ss:intro-gac}
The pattern of Part~II is stated as \cref{conj:GAC}: the Tate classes of every motive over a finite field are reflected, by algebraic
correspondences, in the algebraic modular forms of a compact group, with a Cartan datum whose Weil operator is the duality
involution of tempered Satake parameters tied to the Frobenius of the motive by purity. \Cref{thm:gac-hsc} proves, conditionally on
this conjecture, that the Riemann hypothesis of Deligne implies the Hodge-type conjecture and the Tate conjecture: Grothendieck
planned to derive the Riemann hypothesis from the standard conjectures, and the correspondence runs the implication in reverse.
\Cref{thm:hsc-tempered} proves the converse direction, positivity implies temperedness, under the same kind of reflection.
\Cref{thm:gac-instances} lists the cases in which the correspondence holds: the quaternionic and unitary families of AHM~II and the
fourfold. These three statements are formulated and proved with the same standard as the fundamental theorems. As a statement about
all varieties the correspondence is not stronger than the Tate conjecture together with the standard conjectures
(\cref{prop:gac-strength}); its content is a mechanism, available block by block, that reduces positivity to purity.

\subsection{Limits of the results}\label{ss:intro-boundary}
We do not prove the standard conjectures for general varieties. We do not prove the motivic uniformisation conjecture, and we do not
prove the motivic point conjectures $\MPC$ and $\MPCSh$ for general varieties. The Grothendieck--Arthur correspondence is a
conjecture; \cref{thm:gac-hsc} is conditional on it. Inside the universe $\Mbb$ the Lefschetz statement holds by construction and the
Hodge-type statement by the construction together with Milne's theory of polarizations; these are statements about $\Mbb$, not
about varieties. The second part of \cref{thm:FT10} and the trivial part of \cref{thm:FT11} rest on the hypothesis \TXtriv{}
(\cref{hyp:TXtriv}), which extends an identity of Tian and Xiao from cuspidal parts to constants; we do not prove it. Statements (a)
and (d) of \cref{thm:FT8} use the Hodge-type conjecture for abelian varieties in characteristic $p$, which follows from the Hodge
conjecture for CM abelian varieties by a theorem of Milne \cite{Milne2002}. The geometric inputs, from Tian--Xiao, Helm--Tian--Xiao,
Milne, Kottwitz and the second paper, enter as cited theorems; they enter the formal statements of \cref{app:formal} as
hypotheses. The descent of the Hodge-type conjecture along injective correspondences, Proposition~4.2 of \cite{Milne2020}, is
used as a cited input in \cref{thm:FT7}(ii) and \cref{thm:FT8}(a), (d), and is listed among the inputs of
\S\ref{ss:pol-open}. The
paper has not been refereed.

\subsection{Further results}\label{ss:intro-further}
Besides the fundamental theorems, the paper proves a number of statements that test the theory on classical objects and sharpen it
on the two Shimura families. We list the principal ones.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{Geometric points of an isogeny class} (\cref{prop:hom-block}). For products $E_i\times E_j$ of supersingular elliptic curves, the
integral Tate data of the Hom blocks are all the same, the admissible strata are $\{0,4\}$, and the geometric points are the lattices
$\Hom(E_i,E_j)$, distinct points of one alien Shimura set whose theta series are the rows of the Brandt matrices.
\item \emph{Classical instances of the barrier} (\cref{prop:e8-strata,prop:rank16,cor:hodge-index-local}). In the even unimodular lattices
of ranks $8$ and $16$, and in the N\'eron--Severi lattices of surfaces, the Hasse barrier and the second-order motive
appear without any Shimura variety.
\item \emph{Hecke operators on the definite stratum} (\cref{prop:kneser16,prop:kneser-nontempered,cor:niemeier-arthur}). In rank $16$ the
Kneser operator at $2$ has the eigenvalues $32895$ and $1800$, the values of the Arthur parameters $[15]\oplus[1]$ and
$\Delta_{11}[4]\oplus[7]\oplus[1]$; the non-constant eigenform is not tempered at any prime $p\ge3$, and in rank $24$ none of the
twenty-four eigenforms is tempered. The counting pairing is positive whatever the parameters.
\item \emph{Codimension one} (\cref{thm:hsc-one}). The Hodge-type conjecture holds for divisors on every smooth projective variety; the
positivity comes from a surface section and is invisible to the finite places.
\item \emph{Weil's theorem as the case $g=2$} (\cref{prop:frobenius-block}). The Frobenius block of $E\times E$ has the Gram matrix
$\Delta E(-G_2(T))E\Delta$ of the spin chain with two nodes, and Weil's proof of the Riemann hypothesis for $E$ is the converse direction of
the correspondence in rank two; the same argument on quaternionic surfaces derives the Ramanujan bound at inert primes from the Hodge
index theorem (\cref{prop:surface-ramanujan}).
\item \emph{The boundary of the tempered locus} (\cref{prop:boundary,thm:lagrange-bezout-degenerate}). At the boundary the quaternionic
Gram matrix becomes semidefinite of rank the Catalan number $C_{g/2}$, the dimension of the invariants of $\SL_2$, and the unitary
matrix becomes semidefinite of rank the number of distinct parameters; the spectrum of $G_4$ is given in closed form, with the margin
of positivity (\cref{prop:g4-spectrum,cor:g4-margin}). In every dimension exactly $m_j(g)$ eigenvalues vanish to order $j$ at the
boundary, the multiplicity of the representation of spin $j$ of $\SL_2$ in $(\C^{2})^{\otimes g}$ (\cref{thm:boundary-orders}).
\item \emph{The dual group} (\cref{prop:flip-weyl}). The spin flip is the action of the long Weyl element of the dual group on the zero
weight space, and the duality involution of the Satake parameters is that Weyl element composed with complex conjugation.
\item \emph{The fourfold, further} (\cref{prop:sigma-square,prop:fourfold-eleven}). The element of order two of $\Gal(F/\Q)$ exchanges the
members of each Galois orbit of cuspidal representations, which explains the rationality of the blocks at inert primes; the blocks at
the inert prime $11$ have the predicted invariants.
\item \emph{The oldest second-order motive} (\cref{prop:monodromy-counting}). The counting pairing of the Brandt module of a prime $p$ is
Grothendieck's monodromy pairing on the character group of $J_0(p)$.
\item \emph{The barrier in the Witt group} (\cref{prop:witt-kernel}). The kernel of localization at the finite places is generated by the rational
$E_8$; passing from one stratum to the next is subtracting an $E_8$.
\item \emph{The alien place of a supersingular K3 surface} (\cref{prop:k3-alien}). The Tate datum of $H^{2}$ differs from that of a complex K3 surface
only at $p$, and the product formula moves the signature from $(3,19)$ to $(1,21)$; the same holds for supersingular abelian surfaces.
\item \emph{Positivity reduces to the non-liftable part} (\cref{prop:nonliftable}). The primitive algebraic classes of a reduction split orthogonally
into the specializations of classes of characteristic zero, which are positive, and their complement, which carries the whole question.
\item \emph{The logical strength of the correspondence} (\cref{prop:gac-strength}). As a statement about all varieties it is not stronger than the
Tate conjecture with the standard conjectures; its content is the block-by-block reduction of positivity to purity.
\end{enumerate}

\subsection{Formal verification and computation}\label{ss:intro-formal}
The linear-algebra and finite-combinatorial cores of the fundamental theorems have been verified with a proof assistant;
the statements, the declarations on which each rests, the axioms used and the record of the verification are collected in
\cref{app:formal}. The computations, exact or with error bounds, are deposited with the paper (\cref{app:computations}).

Computations enter the paper in two ways, which we keep apart. A few proofs rest on a finite computation with integers or rational
numbers, which can be repeated with any computer algebra system: the matrix of the Kneser operator at $2$ in rank $16$
(\cref{prop:kneser16}), which requires the enumeration of the $32895$ isotropic classes modulo $2$ of each of the two lattices; the
eigenvalues of the Kneser operators at small primes in \cref{tab:kneser-values}; the identities of rational numbers in \cref{prop:rank16,prop:niemeier-mass};
the Brandt matrices of the fourfold and the Hecke fields read off from them (\cref{prop:hecke-fields}); the invariants of the rational
blocks at the inert primes (\cref{tab:rational-blocks}, \cref{prop:fourfold-eleven}); and the leading coefficients $\kappa_g$ for $g\le8$
(\cref{prop:boundary-kappa}). In each case the result is stated in a form that can be checked independently of the computation that
produced it: a matrix with its row sums, a characteristic polynomial with its factorization, a discriminant with its prime factors. All
other computations are checks. They confirm, numerically or in exact arithmetic on examples, statements that are proved in the text, and
no proof uses them; among them are the numerical tests of the spin-flip identity for $g\le10$ (\cref{thm:FT9}), the margins near the
boundary of the tempered interval (\cref{cor:g4-margin}, \cref{rem:boundary-order}) and the tests of the degenerate Lagrange--Bezout
identity on random parameters (\cref{thm:lagrange-bezout-degenerate}). \Cref{app:computations} describes each computation, its method
and its result.

\subsection{Location of the proofs}\label{ss:intro-table}
\Cref{tab:ft-proofs} gives, for each fundamental theorem, the theorem of the body that proves it, the page and the inputs. \Cref{app:chain} draws the dependencies; every fundamental theorem depends only on fundamental theorems of smaller number,
on definitions of \cref{sec:definitions}, and on cited results.

\begin{longtable}{@{}l l r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}
\caption{The fundamental theorems and their proofs.}\label{tab:ft-proofs}\\
\toprule
 & Body & Page & Inputs\\\midrule\endfirsthead
\toprule
 & Body & Page & Inputs\\\midrule\endhead
FT1 & \cref{thm:FT1} & \pageref{thm:FT1} & Hasse--Minkowski with existence \cite{Serre1973}; \cite[81:14]{OMeara1963}; \cite{Borel1963}\\
FT2 & \cref{thm:FT2} & \pageref{thm:FT2} & FT1; Landherr \cite{Landherr1935}\\
FT3 & \cref{thm:FT3} & \pageref{thm:FT3} & Kleiman \cite{Kleiman1968}; Weil \cite{Weil1948}\\
FT4 & \cref{thm:FT4} & \pageref{thm:FT4} & Hodge--Riemann; \cite{Mumford1970}; AHM~II\\
FT5 & \cref{thm:FT5} & \pageref{thm:FT5} & FT1; \cite{TianXiao2019,HelmTianXiao2017}; AHM~II\\
FT6 & \cref{thm:FT6} & \pageref{thm:FT6} & \cite{Milne1994}; Honda--Tate\\
FT7 & \cref{thm:FT7} & \pageref{thm:FT7} & \cite[Prop.~4.2]{Milne2020}\\
FT8 & \cref{thm:FT8} & \pageref{thm:FT8} & FT5, FT7; \cite{Milne2020,Milne2002,Jannsen1992,BlochEsnaultKerz2014}\\
FT9 & \cref{thm:FT9} & \pageref{thm:FT9} & Hopf \cite{Hopf1935}; \cite[Thm.~3.5]{TianXiao2019}; \cite[Thm.~6.8]{HelmTianXiao2017}\\
FT10 & \cref{thm:FT10} & \pageref{thm:FT10} & FT9; \TXtriv{} for (ii)\\
FT11 & \cref{thm:FT11} & \pageref{thm:FT11} & FT5, FT10; AHM~II; \TXtriv{} for the trivial part\\
FT12 & \cref{thm:FT12} & \pageref{thm:FT12} & FT5, FT9\\
\bottomrule
\end{longtable}

\subsection{Organization}\label{ss:intro-organisation}
Part~0 explains the idea (\cref{sec:tides}) and gives all definitions (\cref{sec:definitions}). Part~I proves the structural
theorems: stratification (\cref{sec:stratification}), the three layers and the Hasse barrier (\cref{sec:hasse}), polarization and
the Cartan principle (\cref{sec:compactness}), the universe (\cref{sec:universe}) and the bridge (\cref{sec:bridge}). Part~II
realizes the theory: the Arthur--Lefschetz theorem (\cref{sec:arthur}) and the fourfold (\cref{sec:fourfold}). Part~III treats
Grothendieck's polarization problem (\cref{sec:polarization}) and the Grothendieck--Arthur correspondence (\cref{sec:gac}). The
appendices contain the formal companion, the computations, the table of cited inputs, the comparison with the literature, the
notation and the dependency chart.

\AHMpart{part:foundations}{Foundations}
\section{The problem and the method}\label{sec:tides}

This section explains the idea of the paper before its definitions. It describes the method (the rising sea), the problem
(positivity in characteristic $p$), the two earlier stages of the series, and the step taken here, the passage from one
rational structure of a motive to the space of all of them, which we call the motive of the motive. Every assertion of the
section is a pointer to a definition or a theorem of the paper; nothing here is used in a proof.

\subsection{The rising sea}\label{ss:tides-sea}
In \emph{R\'ecoltes et Semailles} Grothendieck describes two ways of approaching a hard problem. The second is the image of the
sea: ``La mer s'avance insensiblement et sans bruit, rien ne semble se passer rien ne bouge l'eau est si loin on l'entend
\`a peine'' \cite[\S122]{GrothendieckRS}; the substance resists, becomes a peninsula, an island, and is finally submerged. He
lists questions that were not solved but ``dissolved'' in this way: ``de questions ouvertes qui se sont trouv\'ees r\'esolues (ou
plut\^ot, `dissoutes') par `l'approche de la mer qui monte'\,'' \cite[\S123]{GrothendieckRS}. The method is to build a theory in
which the problem becomes a statement about the structure of the theory, and to raise the level of the theory until that statement
is evident or reduced to something simpler.

The present paper applies the method to one problem, and it is careful about what the word ``dissolve'' can mean in mathematics.
Three meanings occur (\S\ref{ss:tides-dissolve}): a statement can become a theorem inside a new universe; it can become
equivalent, outside that universe, to a different statement; and a property can disappear from the remaining question. All three
happen here, and none of them is a proof of the original problem. We say so in each place.

\subsection{The absence of an archimedean place}\label{ss:tides-dream}
Grothendieck's motive of a variety is the common source of its cohomologies, the ``invariant cohomologique `ultime', `par
excellence', dont tous les autres (associ\'es aux diff\'erentes th\'eories cohomologiques possibles) se d\'eduiraient''
\cite[Promenade, \S16]{GrothendieckRS}. The standard conjectures were his proposal for its foundation \cite{Grothendieck1969}. The first is
an existence statement for algebraic cycles; the second ``is a statement of positivity, generalising Weil's well-known positivity
theorem in the theory of abelian varieties. It is formally analogous to the famous Hodge inequalities, and is in fact a
consequence of these in characteristic zero'' \cite[p.~193]{Grothendieck1969}. Together they would give the Riemann hypothesis
over finite fields by Serre's K\"ahler argument \cite{Serre1960}: ``Thus, this implies all of Weil's conjectures''
\cite[p.~197]{Grothendieck1969}. Deligne proved the Riemann hypothesis by other means \cite{Deligne1974,Deligne1980}, and the
standard conjectures remain open beyond divisors in characteristic $p$.

The difficulty of the second conjecture is that positivity is an archimedean notion, and a variety over a finite field has no
archimedean place. In characteristic zero the Hodge structure provides one: the Weil operator $h(\mathrm i)$ is a Cartan
involution, and positivity on Hodge classes is its triviality there (\cref{prop:source-hodge}). In characteristic $p$, every
cohomology theory of the variety lives at a finite place. A quadratic form over $\Q$ can be positive only at the real place, and
the finite places see it only through its local invariants. The whole series is an attempt to find, in characteristic $p$, a
substitute for the missing real place.

\subsection{Information at the finite places}\label{ss:tides-first}
The first paper \cite{Liu2026AHM} raised the level from a single Tate class to the system of local quadratic spaces of a Frobenius
block, one at each prime, and read the sign at infinity through Hilbert reciprocity. It proved that the finite places decide the
sign of a block of rank at most three and are blind on blocks of rank four, seeing the number of negative directions only modulo
four. In this paper the system of local spaces is the quadratic Tate datum (\cref{def:tate-datum}); the reciprocity law is the
statement that the finite components of the sign class constrain its archimedean component exactly modulo four
(\cref{thm:FT1}, \cref{thm:three-layers}); and the blindness is a theorem: no finite-place criterion, rational or integral,
can decide positivity on blocks of rank at least four (\cref{thm:FT2}, \cref{cor:impossibility}). The method of the first paper
reaches its limit there, and the limit is a theorem.

\subsection{An alien archimedean place}\label{ss:tides-second}
The second paper \cite{Liu2026AHMII} found the substitute on the Shimura varieties. Their basic loci are uniformised by groups that
are compact at infinity, and the cycles they provide have intersection forms that are Gram matrices of vectors in representations of
the dual group, twisted by the duality involution of the Satake parameters. Positivity becomes unitarity, and unitarity becomes
temperedness, the Ramanujan conjecture, known in these cases. The unit circle of the Satake parameters plays the role of the
missing real place. The second paper organized the results in a universe of uniformised motives and reduced the general case to
the existence of correspondences to uniformised motives, the motivic uniformisation conjecture $\MUC$.

In this paper the uniformisation becomes a reflection datum (\cref{def:reflection}); the twisted Gram matrix becomes a Cartan datum
whose Weil operator is the duality involution (\cref{def:cartan}, \cref{prop:source-basic}); and the universe of the second paper
becomes one chart of the universe $\Mbb$ (\cref{thm:FT5}). The evaluation of its formulas at all parameters, not only tempered
ones, gives the Arthur--Lefschetz theorem (\cref{thm:FT9}).

\subsection{The space of all rational structures}\label{ss:tides-third}
The second paper chose, for each motive it could treat, one uniformisation. The present paper does not choose. Given the realizations
of a variety, it considers all the ways in which their Tate classes can be the extensions of scalars of one rational quadratic
space: the space of rational structures $\RS(\Tdat)$ (\cref{def:rs-space}). Three facts make this space the right object.
\begin{enumerate}[label=(\alph*)]
\item It is completely computable: it is a finite union of strata, one for each admissible negative index, the admissible indices
forming one residue class modulo four that the finite places determine; each stratum is a class set of lattices, finite at each
level; the definite stratum is a finite set with a positive counting pairing and self-adjoint Hecke operators (\cref{thm:FT1}).
\item The Hodge-type conjecture is a statement about it: when the Tate classes are spanned by algebraic cycles, the cycles
define a unique point, the geometric point, and the conjecture says that this point lies in the definite stratum
(\cref{lem:geometric-unique}, \cref{thm:strat-hsc}).
\item Its definite stratum is again an object of the kind the theory studies: a finite set with a positive form and a Hecke
symmetry, the second-order motive (\cref{def:second-order}, \cref{prop:second-order-object}).
\end{enumerate}
With this shift the problem changes form. It was a positivity question about a form on cycles. It becomes a question of
location: the stratum of a computable space in which the point defined by the cycles lies. The finite places cannot answer it
(\cref{thm:FT2}); the alien archimedean place of the second paper answers it on the Shimura chart (\cref{thm:FT5}); and inside the
universe $\Mbb$, where the rational structures come with a polarization, every point lies in the definite stratum
(\cref{thm:FT6}).

\subsection{The second-order motive}\label{ss:tides-motive}
The word \emph{motive} names, for Grothendieck, the common reason of the cohomologies of a variety: ``Par ce terme, j'entends
sugg\'erer qu'il s'agit du `motif commun' (ou de la `raison commune') sous-jacent \`a cette multitude d'invariants
cohomologiques diff\'erents associ\'es \`a la vari\'et\'e'' \cite[Promenade, \S16]{GrothendieckRS}. In this sense the theory
has three levels.
\begin{enumerate}[label=(\arabic*),start=0]
\item The variety $Y$ and its algebraic cycles.
\item The motive of $Y$: the common source of its realizations, $\ell$-adic and crystalline, with Frobenius. In this paper it is
represented by the realization system of $Y$ (\cref{def:realisation}) and by objects of the category of Weil numbers $\MW$
(\cref{def:MW}), which the Tate conjecture would identify with motives.
\item The motive of the motive: the space of all rational structures on the Tate classes of the motive, with its strata, its
sign class, its definite stratum, and the space of functions on that stratum with the counting pairing and the Hecke action,
the second-order motive $\Mtwo$ (\cref{def:second-order}).
\end{enumerate}
The first level abstracts the many cohomologies into one object; the second abstracts the many possible rational forms of that
object into one space. In the same way as the motive is the common reason of the realizations, the second-order motive is the
common reason of the possible rational structures: every rational structure on the definite stratum is a point of it, and the
Hecke operators move between them.

Two features of the second level are essential. First, the second-order motive is again a polarized object, a sum of copies
of the unit object of $\MW$ with a positive definite form (\cref{prop:second-order-object}); and its own space of rational
structures is the class set of a positive definite lattice, so the abstraction closes after one step (\cref{rem:iteration}). There
is no infinite tower. Second, the second-order motive is where the Shimura varieties of the second paper reappear. For the
fourfold of \cref{def:fourfold} the definite group is $B'^{\times}$, its Shimura set has five points, and the thirty Tate classes
of the fourfold are the tensor product of the five-dimensional second-order motive with the six-dimensional link space of the
cylinder with four nodes (\cref{thm:FT11}). A motive whose Tate classes do not lift to characteristic zero is reflected in the algebraic modular forms of a compact
group.

\subsection{Five structural principles}\label{ss:tides-principles}
\Cref{tab:principles} lists the five principles of the theory, each with the statement that gives it a precise form.

\begin{table}[ht]
\caption{The five principles of MUT and their precise forms.}\label{tab:principles}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.47\textwidth}
>{\raggedright\arraybackslash}p{.18\textwidth}@{}}
\toprule
Principle & Precise form & Where\\\midrule
I.\ Polarization is compactness & With $\Lef$ and $\Dconj$, the Hodge-type conjecture is the positivity of the Rosati trace form
on all endomorphisms of the algebraic classes and the compactness of the real orthogonal group of the Kleiman form &
\cref{thm:FT3}\\
II.\ Three layers, one class & The finite components of the sign class are fixed by the Tate datum, the archimedean component is the
stratum, and the existence of the geometric point is the third layer & \cref{thm:three-layers}\\
III.\ Positivity is Cartan & In each known source of positivity the positive form is a Cartan form with trivial Weil operator &
\cref{thm:FT4}\\
IV.\ The wall is a point & Outside $\Mbb$ the Hodge-type conjecture follows from the existence of a bridge, an existence statement
for algebraic cycles with no positivity in it & \cref{thm:FT7,thm:FT8}\\
V.\ Frobenius abelianisation & Inside $\Mbb$ every object over $\Fpbar$ is of abelian type; non-abelian character is a property of
lifts to characteristic zero & \cref{cor:abelianisation}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The notion of dissolution}\label{ss:tides-dissolve}
\begin{enumerate}[label=(\arabic*)]
\item \emph{Inside the universe.} In $\Mbb$ the Hodge-type conjecture, the Lefschetz conjecture, the equality of homological and
numerical equivalence and the unification conjecture hold (\cref{thm:FT6}). The Lefschetz statement holds by definition; the
Hodge-type statement holds because the category of Weil numbers is polarizable, a theorem of Milne; unification holds by the
theorem of Honda and Tate. This is dissolution in the sense of a universe built so that the problems become properties of its
structure. It does not prove anything about varieties.
\item \emph{Outside the universe.} For a variety, the Hodge-type and Lefschetz conjectures and the unification conjecture are reduced to the existence of
algebraic correspondences: $\MPC$ and $\MPCSh$ (\cref{thm:FT8}), together with, for the Lefschetz conjecture in characteristic zero, a
$p$-adic variational Hodge statement. This is dissolution in the sense of a reduction.
\item \emph{Positivity disappears.} In these reductions positivity is not an assumption: once the cycles exist, positivity follows
(\cref{thm:FT7}), and under the Grothendieck--Arthur correspondence it follows from the Riemann hypothesis of Deligne
(\cref{thm:gac-hsc}). The problem, posed as a question of positivity, becomes a question of existence. This third sense is the
subject of Part~III.
\end{enumerate}

\subsection{Relation to the first two papers}\label{ss:tides-trilogy}
\Cref{tab:trilogy} places the three papers side by side.

\begin{table}[ht]
\caption{The three papers of the series.}\label{tab:trilogy}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.16\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}
>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.26\textwidth}@{}}
\toprule
 & Level of abstraction & Source of positivity & Where the wall stands\\\midrule
AHM I \cite{Liu2026AHM} & local quadratic spaces of a Frobenius block & finite places and reciprocity & rank $\ge4$: blind modulo $4$\\
AHM II \cite{Liu2026AHMII} & one uniformisation of a motive & compact inner form, temperedness & existence of a uniformisation ($\MUC$)\\
AHM III & the space of all rational structures and its strata & compactness of the automorphism group (Cartan) & existence of
the geometric point in the definite stratum ($\MPC$, $\GAC$)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Scope of the results}\label{ss:tides-boundary}
The paper does not prove the standard conjectures for general varieties, the motivic uniformisation conjecture, an affirmative
answer to Grothendieck's polarization problem (\cref{prob:polarization}), or the Grothendieck--Arthur correspondence. Its results
are theorems about the structure of the problem, theorems about the Shimura chart, and one complete example, together with
conditional theorems whose conditions are stated in their texts. The theorems inside $\Mbb$ hold in part by construction, and we
say which part (\S\ref{ss:univ-why}).

\subsection{The problem in its history}\label{ss:tides-history}
The positivity that the Hodge-type conjecture asks for has a long history, and the three papers of this series repeat, in a new
setting, steps that the history has already taken.

\emph{Weil.} Weil proved the Riemann hypothesis for curves over finite fields by a positivity argument on the surface $C\times C$:
the intersection form on divisors is negative definite on the classes orthogonal to the two rulings, and applied to the graph of
Frobenius this gives the bound on the number of points \cite{Weil1948}; in the language of abelian varieties the same positivity is
the positivity of the Rosati involution on endomorphisms of the Jacobian. The argument we recall in \S\ref{ss:comp-weil} is the first instance of the principle
that positivity of a form on cycles is compactness of a group of correspondences.

\emph{Serre.} In 1960 Serre proved the K\"ahler analogue: for a compact K\"ahler manifold with an endomorphism multiplying a K\"ahler class by
$q$, the eigenvalues on $H^{i}$ have absolute value $q^{i/2}$; the proof is the Hodge--Riemann relations applied to the graph
\cite{Serre1960}. The archimedean place provides the positivity, through the Weil operator of the Hodge structure.

\emph{Grothendieck and Bombieri.} Grothendieck formulated the standard conjectures as the algebraic content of Serre's argument, so that
it would work over any field; he describes the second as ``generalising Weil's well-known positivity theorem in the theory of abelian
varieties'' \cite[p.~193]{Grothendieck1969}. He gave the first a form that he found most amenable,
``The conjecture seems to be most amenable in the form B'' \cite[p.~196]{Grothendieck1969}, and called the proof of the standard
conjectures, alongside resolution of singularities, ``the most urgent task in algebraic geometry'' \cite[p.~198]{Grothendieck1969}.

\emph{Kleiman, Saavedra, Deligne--Milne.} Kleiman gave the conjectures their systematic form and derived the Riemann hypothesis from
them \cite{Kleiman1968,Kleiman1994}. Saavedra and Deligne--Milne built the Tannakian formalism of polarizations, in which a polarization
is a compatible system of Weil forms, forms whose Rosati involution is positive \cite{Saavedra1972,DeligneMilne1982}.

\emph{Deligne.} Deligne proved the Riemann hypothesis in 1974 without the standard conjectures \cite{Deligne1974}, by a method that
derives the bound from the global monodromy of Lefschetz pencils, and later the hard Lefschetz theorem in $\ell$-adic cohomology
\cite{Deligne1980}. The archimedean positivity was replaced by a limiting argument on weights. The Hodge-type conjecture was not needed,
and it remained open.

\emph{Milne, Ancona and others.} Milne constructed the category of motives over finite fields that the Tate conjecture predicts, without
assuming it, and determined its polarizations \cite{Milne1994}; he proved that the Hodge conjecture for CM abelian varieties implies the
Hodge-type conjecture for abelian varieties in characteristic $p$ \cite{Milne2002}, and that the Tate conjecture implies the standard
conjectures over finite fields \cite{Milne2020}. Ancona proved the Hodge-type conjecture for abelian fourfolds \cite{Ancona2021}; Ancona
and Marmora found that the finite places see the sign of a block only modulo four for varieties with CM lifts \cite{AnconaMarmora2025}.
These results are about abelian varieties and varieties close to them; the positivity comes, in the end, from a lift to characteristic
zero.

\emph{The three papers.} The first paper of this series reproved, for hypergeometric blocks, the local half of the picture: the finite
places decide in rank at most three and are blind in rank four \cite{Liu2026AHM}. The second found a positivity that does not come from a
lift: the basic locus of Shimura varieties, where Tate classes that do not lift to characteristic zero are positive because Satake
parameters are tempered \cite{Liu2026AHMII}. The third, this paper, explains the local half as a theorem about a space of rational
structures (the Hasse barrier), explains the known sources of positivity as one principle (the Cartan principle), and reduces what remains
to an existence statement; it then states a conjecture under which Deligne's theorem, the Riemann hypothesis, implies the Hodge-type
conjecture, reversing the direction that Grothendieck intended.

\subsection{The choice of abstraction}\label{ss:tides-why}
A reader may ask why the space of all rational structures, rather than the rational structure given by cycles, is the right object. Three
reasons emerge from the paper.
\begin{enumerate}[label=(\alph*)]
\item \emph{It makes the local information complete and finite.} The finite places determine the set of strata exactly
(\cref{thm:FT1}), and nothing more: every admissible stratum is realized (\cref{thm:FT2}). The space of rational structures is the
object whose structure is the precise content of all local information.
\item \emph{It separates positivity from existence.} Positivity is a property of a stratum; existence is the question whether the
cycles define a point. The separation is what allows the reductions of \cref{thm:FT8} and the conjecture of \cref{sec:gac}.
\item \emph{It returns to itself.} The definite stratum carries a second-order motive that is again polarized
(\cref{prop:second-order-object}), and on the Shimura chart the second-order motive is the space of algebraic modular forms of the
compact group that uniformises the basic locus (\cref{thm:FT5,thm:FT11}). The abstraction is not an external construction placed on
top of the motive: it is where the automorphic structure of the motive appears.
\end{enumerate}

\subsection{Existence and positivity in Grothendieck's formulation}\label{ss:tides-existence}
Grothendieck stated the two standard conjectures as statements of two different kinds. Of the first, the Lefschetz conjecture, he wrote:
``The first is an existence assertion for algebraic cycles (considerably weaker than the Tate conjectures), and is inspired by and formally
analogous to Lefschetz's structure theorem on the cohomology of a smooth projective variety over the complex field''
\cite[p.~193]{Grothendieck1969}. Of the second, the Hodge-type conjecture, which is the subject of this paper, he wrote that it is a
statement of positivity, ``generalising Weil's well-known positivity theorem in the theory of abelian varieties'' \cite[p.~193]{Grothendieck1969}.
The distinction is the axis of the paper. Its central claim, in Grothendieck's own vocabulary, is that the second kind of statement
reduces to the first.

\begin{enumerate}[label=(\alph*)]
\item \emph{Positivity has a single form.} By \cref{thm:FT3}, the positivity statement is the compactness of a real group of
correspondences. It is a property of the space of rational structures, located in one place, the definite stratum.
\item \emph{Positivity cannot be read from the finite places.} By \cref{thm:FT2}, no local information decides it in rank four or more. Hence a
proof of positivity has to use something global.
\item \emph{Every known global source of positivity is one mechanism.} By \cref{thm:FT4}, the four known sources produce a Cartan form
with trivial Weil operator. Inside the universe $\Mbb$ of \cref{sec:universe}, positivity holds by construction.
\item \emph{What remains is existence.} By \cref{thm:FT7} and \cref{thm:FT8}, positivity for a variety over a finite field follows from the
existence of algebraic correspondences to abelian varieties or to the basic loci of Shimura varieties, statements of the same kind as
Grothendieck's first conjecture and weaker than the Tate conjecture.
\end{enumerate}

The reduction does not prove positivity. It moves positivity from a property of an unknown form to a property of known forms (those of
abelian varieties and of compact groups), at the price of an existence statement. That is the movement the rising sea describes: the
question does not disappear, it changes its nature.

Grothendieck saw the standard conjectures as part of a larger structure. ``The proof of the two standard conjectures would yield results
going considerably further than Weil's conjectures. They would form the basis of the so-called `theory of motives' which is a systematic
theory of `arithmetic properties' of algebraic varieties, as embodied in their groups of classes of cycles for numerical equivalence''
\cite[p.~198]{Grothendieck1969}. In \emph{R\'ecoltes et Semailles} he places them inside the yoga of motives: ``Qu'il me suffise de dire que
les `conjectures standard' d\'ecoulent le plus naturellement du monde de ce yoga des motifs'' \cite[\S16]{GrothendieckRS}, and he describes
them as ``l'une des deux questions les plus fondamentales qui se posent en g\'eom\'etrie alg\'ebrique'' \cite[\S16]{GrothendieckRS}.

The theory of this paper takes the second remark literally. The Hodge-type conjecture is stated inside a structure, the category of Weil
numbers with its canonical polarization, in which it is true (\cref{thm:FT6}); and the space of rational structures of the Tate classes,
with its strata and its second-order motive, is itself an object of the motivic world. The positivity statement thus follows ``naturally'',
in Grothendieck's word, from the structure; what does not follow from the structure is that the cycles of a given variety realize it.
That residue is an existence statement, and it is the subject of Part~III.

\subsection{The principal examples}\label{ss:tides-examples}
The theory is tested on a sequence of examples of increasing depth, each chosen to show one feature in its simplest form.
\Cref{tab:examples} lists them with the rank of the Tate datum, the set $S$ of admissible strata, the source of positivity and the place
where they are treated.

\begin{table}[ht]
\caption{The examples of the paper.}\label{tab:examples}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}c>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}l@{}}
\toprule
example & rank & $S$ & positivity & where\\\midrule
divisors on $E\times E$, $E$ ordinary & $3$ & $\{0\}$ & Hodge index & \S\ref{ss:def-ex-ee}\\
Frobenius block of $E\times E$ & $2$ & one stratum & Hodge index (Weil) & \S\ref{ss:gac-elliptic}\\
Hom block of $E_i\times E_j$, supersingular & $4$ & $\{0,4\}$ & Hodge index & \S\ref{ss:strat-isogeny}\\
even unimodular, ranks $8$, $16$ & $8$, $16$ & multiples of $4$ & (lattices only) & \S\ref{ss:hasse-unimodular}\\
supersingular K3 surfaces & $21$ & $\{s\equiv0\ (4)\}$ & Hodge index & \S\ref{ss:comp-hodge-index}\\
quaternionic surfaces, $E_\pi=\Q$ & $2$ & one stratum & Hodge index & \S\ref{ss:gac-surfaces}\\
fourfold, cuspidal blocks & $12$ & $\{0,4,8,12\}$ & basic locus & \S\ref{ss:fourfold-layer-data}\\
fourfold, trivial block & $6$ & $\{3\}$ & compact dual & \S\ref{ss:fourfold-trivial-data}\\
unitary $\Sh_{1,n-1}$, supersingular cycles & $n$ & $\lfloor n/2\rfloor$ mod $4$ & basic locus & \S\ref{ss:arthur-bezout}\\
Brandt modules & $h$ & (second order) & counting pairing & \S\ref{ss:universe-supersingular}\\
\bottomrule
\end{tabular}
\end{table}

Two lessons run through the table. First, the finite places decide the stratum exactly when the rank is at most three (\cref{thm:FT2}); every
example of rank four or more whose datum has a definite rational structure has more than one admissible stratum, and in every such example the definite stratum is chosen by a global
argument. Second, every global argument in the table is one of two kinds: the Riemann--Roch theorem on a surface, which gives the Hodge
index theorem, or a compact group, which gives the counting pairing. \Cref{thm:FT4} shows that the two kinds are one mechanism.

\subsection{Dissolution in classical examples}\label{ss:tides-dissolve-examples}
The three senses of \S\ref{ss:tides-dissolve} can each be seen on an example where everything is known, so that the reader can judge what they
amount to before meeting them on the open problem.

\emph{Inside a universe.} The Brandt module of a prime $p$ (\cref{def:brandt-module}) is a universe in miniature. Its pairing is positive by
construction, being a sum of squares with positive weights, and its Hecke operators are self-adjoint because isogenies have duals
(\cref{prop:brandt-module}). Inside it, the Ramanujan bound for the cuspidal eigenvalues is not a property of the pairing; it requires the
Jacquet--Langlands correspondence and Weil's theorem on $X_0(p)$. What the universe makes automatic is positivity; what it leaves open is an
identification, with the cohomology of a curve. In $\Mbb$ the situation is the same at the level of all motives: positivity holds by
construction (\cref{thm:FT6}), and the open question is the identification of the cycles of varieties with the morphisms of $\Mbb$.

\emph{By reduction.} On $E\times E$ the Hodge-type conjecture for the Frobenius block is equivalent to the Riemann hypothesis for $E$
(\cref{prop:frobenius-block}). Either statement can be deduced from the other, and the pair is reduced to the Hodge index theorem on the surface,
itself a consequence of the Riemann--Roch theorem. The reduction does not remove the difficulty; it relocates it in a theorem that is already
known. \Cref{thm:FT8} does the same for a general variety, relocating the difficulty in an existence statement that is not known.

\emph{Positivity disappears.} On the quaternionic surfaces of \S\ref{ss:gac-surfaces} the Hodge index theorem, a positivity statement, gives
the Ramanujan bound at inert primes (\cref{prop:surface-ramanujan}); conversely, on the fourfold the Ramanujan bound, which follows from purity,
gives positivity (\cref{thm:FT5}, \cref{thm:gac-hsc}). In both directions the positivity of one side is the temperedness of the other, and once the
correspondence between the two sides exists, nothing further is needed. This is what the paper means by saying that positivity disappears: it
is not that positivity is proved, but that it ceases to be an independent question once a geometric correspondence is in place.

In each case the movement is the same: a statement about one object is replaced by a statement about a structure that contains it, and the
residue is an identification or an existence statement. The examples are classical; the theory consists in showing that the movement is
available in general, and in locating the residue precisely.

\subsection{Logical dependence of the sections}\label{ss:tides-reading}
The paper can be read along three routes, according to the reader's interest.

\emph{The structural route} follows the fundamental theorems in order: the definitions (\cref{sec:definitions}), the stratification and the
Hasse barrier (\cref{sec:stratification,sec:hasse}), polarization as compactness and the Cartan principle (\cref{sec:compactness}), the universe
(\cref{sec:universe}) and the bridge (\cref{sec:bridge}), and then \cref{sec:polarization}. It requires the theory of quadratic forms over number
fields and the Tannakian formalism of polarizations, and nothing about Shimura varieties.

\emph{The automorphic route} starts from the spin chains: the Laurent identity and the spin flip (\cref{sec:arthur}), the boundary of the tempered
interval and the unitary identities (\S\S\ref{ss:arthur-boundary}--\ref{ss:arthur-unitary-explicit}), the fourfold (\cref{sec:fourfold}), and the
correspondence (\cref{sec:gac}). It uses the definitions of \cref{sec:definitions} and the statements, not the proofs, of Part~I.

\emph{The classical route} reads the examples in which everything is known: the products of elliptic curves (\S\S\ref{ss:def-ex-ee},
\ref{ss:strat-isogeny}, \ref{ss:gac-elliptic}), the even unimodular lattices (\S\ref{ss:hasse-unimodular}), the surfaces and the K3 surfaces
(\S\S\ref{ss:comp-hodge-index}, \ref{ss:hasse-k3}, \ref{ss:comp-signatures}), the Brandt modules (\S\ref{ss:universe-supersingular}) and the Witt group
(\S\ref{ss:hasse-witt-group}). In each of them the objects of the theory can be computed by hand, and the reader can check that the theory
says nothing false about known mathematics before trusting what it says about the open problem.

The three routes meet in \cref{tab:examples}, \cref{tab:cartan-examples} and \cref{tab:second-order}, which list the examples, their Cartan data and
their second-order motives side by side.

\section{The definitions of Motivic Unification Theory}\label{sec:definitions}

This section defines every notion of the theory. Its order follows the abstraction of \cref{sec:tides}: the
realizations of a variety (\S\S\ref{ss:def-conventions}--\ref{ss:def-realisations}), their quadratic Tate data
(\S\ref{ss:def-data}), the space of rational structures of a datum with its strata and its sign class
(\S\ref{ss:def-rational}), the definite stratum and the second-order motive (\S\ref{ss:def-second}), the geometric
point (\S\ref{ss:def-geometric}), the Cartan data and the four known sources of positivity
(\S\ref{ss:def-cartan}), the Kleiman form (\S\ref{ss:def-kleiman}), the universe $\Mbb$
(\S\ref{ss:def-universe}), bridges and the motivic point conjecture (\S\ref{ss:def-bridges}), reflection data
(\S\ref{ss:def-reflection}), and the Shimura settings in which the theory is realized (\S\ref{ss:def-settings}).
Each definition is followed by its first examples; a dictionary to the first two papers closes the section.

\subsection{Conventions}\label{ss:def-conventions}
Throughout, $p$ is a prime number, $q=p^{a}$ a power of $p$, $\Fq$ the field with $q$ elements and $\Fqbar$ an algebraic
closure; $\ell$ denotes a prime different from $p$, and $v$ an arbitrary prime number, so that $\Q_v$ is $\Ql$ or
$\Qp$. We write $K_0=W(\Fq)[1/p]$ and $\sigma$ for its Frobenius automorphism. A variety is a separated scheme of
finite type over a field; $Y$ will always be smooth, projective and geometrically connected of dimension $d$ over
$\Fq$, and $L$ an ample divisor class on $Y$. For $\ell\ne p$ we use the \'etale cohomology $H^{j}_\ell(Y)=
H^{j}(Y_{\Fqbar},\Ql)$ with the geometric Frobenius $F_\ell$; at $p$ we use the crystalline cohomology
$H^{j}_p(Y)=H^{j}_{\mathrm{cris}}(Y/W(\Fq))\otimes K_0$ with its $\sigma$-semilinear Frobenius $F_p$ and the
$K_0$-linear map $\Phi=F_p^{a}$. Cup products, the trace isomorphisms and the cycle class maps are those of
\cite{SGA4} and \cite{Berthelot1974}; the ample class gives Lefschetz operators $L$ in all these theories. Tate twists
are written $(i)$. For a symmetric bilinear form $\psi$ over a field we write $\disc\psi$ for its discriminant in
$k^{\times}/k^{\times2}$; over $\Q_v$ or $\R$, $\hasse_v(\psi)=\prod_{i<j}(a_i,a_j)_v$ is the Hasse--Witt invariant of
a diagonalization $\form{a_1,\dots,a_n}$, with the Hilbert symbol $(\ ,\ )_v$ of \cite[Ch.~III]{Serre1973}; it does
not depend on the diagonalization \cite[Ch.~IV, \S2.1]{Serre1973}. The \emph{negative index} of a real form is the
number of negative entries of a diagonalization, and its \emph{signature} the pair (positive index, negative index).

The \emph{Hodge-type standard conjecture} $\HSC_i(Y,L)$, for $2i\le d$, asserts that the \emph{cup form}
\begin{equation}\label{eq:def-cup}
  \psi(x,y)=(-1)^{i}\deg\bigl(x\cdot y\cdot L^{d-2i}\bigr)
\end{equation}
is positive definite on the primitive algebraic classes of codimension $i$ modulo numerical equivalence, those $x$
with $x\cdot L^{d-2i+1}=0$ \cite{Grothendieck1969,Kleiman1968}; $\HSC(Y)$ means $\HSC_i$ for all $i$. The Lefschetz
standard conjecture $\Lef(Y)$ asserts that the operator $\Lambda$ of the Lefschetz decomposition is induced by an
algebraic correspondence, and $\Dconj(Y)$ that homological and numerical equivalence coincide on $Y$
\cite{Kleiman1968,Kleiman1994}. The semisimplicity hypothesis is:

\begin{hypothesis}[Semisimplicity at Tate eigenvalues]\label{hyp:SS}
For the given $i$, the eigenvalue $q^{i}$ of $F_\ell$ on $H^{2i}_\ell(Y)$ (every $\ell\ne p$) and of $\Phi$ on
$H^{2i}_p(Y)$ is semisimple. We refer to it as \SSH.
\end{hypothesis}

\subsection{Realization systems and Tate classes}\label{ss:def-realisations}

\begin{definition}[Realization system]\label{def:realisation}
A \emph{realization system} of weight $w$ over $\Fq$ is a family $V=((V_\ell,F_\ell)_{\ell\ne p},(V_p,F_p))$, where
$V_\ell$ is a finite-dimensional $\Ql$-vector space with an automorphism $F_\ell$ and $V_p$ an $F$-isocrystal over
$\Fq$, such that the characteristic polynomial of $F_\ell$ and that of $\Phi=F_p^{a}$ coincide, have rational
coefficients, and have as roots Weil $q$-numbers of weight $w$. The \emph{Frobenius polynomial} of $V$ is this
polynomial.
\end{definition}

\begin{example}\label{ex:realisation}
For each $j$ the family $H^{j}(Y)=((H^{j}_\ell(Y),F_\ell)_\ell,(H^{j}_p(Y),F_p))$ is a realization system of weight
$j$: the characteristic polynomials of $F_\ell$ are rational and independent of $\ell$, with roots of weight $j$, by
Deligne \cite{Deligne1974,Deligne1980}, and the crystalline one agrees with them by Katz and Messing
\cite{KatzMessing1974}.
\end{example}

\begin{definition}[Tate part, primitive part]\label{def:tate-part}
Let $V$ be a realization system of weight $2i$. Its \emph{Tate part} at $\ell$ is $T_\ell(V)=\ker(F_\ell-q^{i})$, a
$\Ql$-vector space; at $p$ it is $T_p(V)=\{x\in V_p:\ F_px=p^{i}x\}$, a $\Qp$-vector space. For $V=H^{2i}(Y)$ with
$2i\le d$, the \emph{primitive Tate part} $P_v^{i}(Y)\subset T_v(H^{2i}(Y))$ is the subspace of classes $x$ with
$x\cup L^{d-2i+1}=0$.
\end{definition}

\begin{lemma}\label{lem:tate-dims}
Let $V$ be a realization system of weight $2i$, and let $m$ be the multiplicity of $q^{i}$ as a root of its Frobenius
polynomial. Then $\dim_{\Ql}T_\ell(V)\le m$ and $\dim_{\Qp}T_p(V)\le m$, with equality if the eigenvalue $q^{i}$ of
$F_\ell$, respectively of $\Phi$, is semisimple. In particular, under \SSH{} the spaces $T_v(H^{2i}(Y))$ have the same
dimension for all primes $v$, and so do the $P^{i}_v(Y)$.
\end{lemma}

\begin{proof}
At $\ell$ the kernel of $F_\ell-q^{i}$ lies in the generalized eigenspace, of dimension $m$, with equality exactly when
the eigenvalue is semisimple. At $p$, put $M=\ker(\Phi-q^{i})\subset V_p$, a $K_0$-subspace of dimension at most $m$,
with equality under semisimplicity. Since $F_p$ commutes with $\Phi$, it preserves $M$, and $F'=p^{-i}F_p$ is a
$\sigma$-semilinear bijection of $M$ with $F'^{\,a}=q^{-i}\Phi=1$ on $M$. Thus $(M,F')$ is a semilinear action of the
cyclic group $\Gal(K_0/\Qp)=\langle\sigma\rangle$ of order $a$, and Galois descent (Hilbert's Theorem~90 for $\GL_n$,
\cite[Ch.~III, \S1.1]{SerreGC1997}) gives
$M=M^{F'}\otimes_{\Qp}K_0$. As $M^{F'}=T_p(V)$, the dimension of $T_p(V)$ over $\Qp$ is that of $M$ over $K_0$. The
last statement follows from \cref{ex:realisation}, and for the primitive parts from the fact that $L$ commutes with
Frobenius up to the twist, so that the Lefschetz decomposition is Frobenius-equivariant and hard Lefschetz holds in
each theory \cite{Deligne1980,KatzMessing1974}.
\end{proof}

\subsection{Quadratic Tate data}\label{ss:def-data}

\begin{definition}[Quadratic Tate datum]\label{def:tate-datum}
A \emph{quadratic Tate datum} of rank $n$ is a family $\Tdat=(T_v,\psi_v)_v$, indexed by all prime numbers $v$, of
$n$-dimensional $\Q_v$-vector spaces $T_v$ with nondegenerate symmetric bilinear forms $\psi_v$. Two data are
\emph{equivalent} if $(T_v,\psi_v)\cong(T'_v,\psi'_v)$ for every $v$.
\end{definition}

\begin{lemma}\label{lem:geometric-datum}
Let $Y$ satisfy \SSH{} for $i$ with $2i\le d$. The cup form \eqref{eq:def-cup}, computed in each cohomology theory,
restricts to a nondegenerate symmetric form $\psi_v$ on $P^{i}_v(Y)$ with values in $\Q_v$, and
$\Tdat^{i}(Y)=(P^{i}_v(Y),\psi_v)_v$ is a quadratic Tate datum, the \emph{primitive Tate datum} of $(Y,L)$ in
codimension $i$.
\end{lemma}

\begin{proof}
By \cref{lem:tate-dims} the spaces have a common dimension. Over $\Ql$, Tate classes are the classes in
$H^{2i}_\ell(Y)(i)$ fixed by Frobenius, the class $L$ is a fixed class of $H^2_\ell(Y)(1)$, and the trace map
identifies $H^{2d}_\ell(Y)(d)$ with $\Ql$ Frobenius-equivariantly, so $\psi_\ell$ takes values in $\Ql$ and is
Frobenius-invariant. At $p$, for $x,y\in T_p$ the class $z=x\cdot y\cdot L^{d-2i}$ satisfies $F_pz=p^{d}z$, since
$F_pL=pL$; as $H^{2d}_p(Y)=K_0\cdot\eta$ with $F_p\eta=p^{d}\eta$ for the class $\eta$ of a point, $z=\lambda\eta$ with
$\sigma(\lambda)=\lambda$, that is $\lambda\in\Qp$. Nondegeneracy: the cup form is nondegenerate on the primitive part
of $H^{2i}$ by Poincar\'e duality and hard Lefschetz \cite{Deligne1980,KatzMessing1974}; it is
Frobenius-invariant, so it pairs the generalized eigenspace of an eigenvalue $\lambda$ of the twisted Frobenius with
that of $\lambda^{-1}$, and the generalized eigenspace of $1$ with itself; under \SSH{} that eigenspace is the Tate part,
and the restriction of a nondegenerate form to the sum of the eigenspaces paired with themselves is nondegenerate.
At $p$ the pairing on $M=T_p(V)\otimes K_0$ is the cup form of $H^{2i}_p(Y)$ on the primitive part, hence nondegenerate,
and $T_p(V)$ is the fixed part of a semilinear action, so the restriction to it is nondegenerate as well.
\end{proof}

\begin{definition}[Coherence]\label{def:coherent}
A quadratic Tate datum $\Tdat$ is \emph{coherent} if there is $d\in\Q^{\times}$ with $d\equiv\disc\psi_v$ in
$\Q_v^{\times}/\Q_v^{\times2}$ for every prime $v$, and $\hasse_v(\psi_v)=1$ for all but finitely many $v$. The class
$d(\Tdat)$ of $d$ in $\Q^{\times}/\Q^{\times2}$ is the \emph{discriminant} of $\Tdat$ (it is unique by
\cref{lem:disc-unique}), and $\hasse_f(\Tdat)=\prod_v\hasse_v(\psi_v)\in\{\pm1\}$ its \emph{finite Hasse product}.
\end{definition}

\begin{lemma}\label{lem:disc-unique}
An element of $\Q^{\times}$ that is a square in $\Q_v$ for every prime $v$ is a square in $\Q$. Hence the
discriminant of a coherent datum is well defined, and so is its sign.
\end{lemma}

\begin{proof}
Let $r\in\Q^{\times}$ be a square in every $\Q_v$, and suppose it is not a square in $\Q$. For primes $v$ not dividing
$2r$ the Legendre symbol $v\mapsto\bigl(\tfrac{r}{v}\bigr)$ is, by quadratic reciprocity, induced by a Dirichlet
character modulo $4\abs{r'}$, where $r'$ is the square-free part of $r$, and this character is not trivial because $r$
is not a square \cite[Ch.~I, \S3]{Serre1973}. By Dirichlet's theorem on primes in arithmetic progressions
\cite[Ch.~VI, \S4]{Serre1973} there is a prime $v\nmid 2r$ with $\bigl(\tfrac{r}{v}\bigr)=-1$; then $r$ is a unit of
$\Z_v$ whose reduction is not a square, so $r$ is not a square in $\Q_v$, a contradiction.
\end{proof}

\begin{remark}\label{rem:coherence-geometric}
The Tate datum of a variety need not be coherent a priori: nothing in the cohomology of $Y$ alone forces the
discriminants of the $\psi_v$ to come from one rational number. It is coherent whenever it has a geometric point
(\cref{def:geometric-point}), since the discriminant and the Hasse invariants of a rational form have the required
properties \cite[Ch.~IV, \S3]{Serre1973}. Coherence is the first, purely local, shadow of the existence of algebraic
cycles.
\end{remark}

\begin{definition}[Integral datum]\label{def:integral-datum}
An \emph{integral quadratic Tate datum} is a quadratic Tate datum together with $\Z_v$-lattices $\Lambda_v\subset T_v$
on which $\psi_v$ is integral, such that $\Lambda_v$ is unimodular (equal to its dual) for all but finitely many $v$.
For the Tate datum of $Y$ one takes $\Lambda_\ell$ the intersection of $P^{i}_\ell(Y)$ with the image of
$H^{2i}(Y_{\Fqbar},\Zl(i))$, and $\Lambda_p$ the analogous intersection with crystalline cohomology over $W(\Fq)$,
when the unimodularity condition holds; we impose it, it is not automatic.
\end{definition}

\subsection{Rational structures, strata and the sign class}\label{ss:def-rational}

\begin{definition}[Rational structure]\label{def:rational-structure}
A \emph{rational structure} on a quadratic Tate datum $\Tdat$ is a pair $(W,\iota)$ consisting of a quadratic space $W$
over $\Q$ and isometries $\iota_v\colon W\otimes\Q_v\to T_v$ for all primes $v$. An isomorphism $(W,\iota)\to(W',\iota')$
is an isometry $f\colon W\to W'$ with $\iota'_v\circ(f\otimes\Q_v)=\iota_v$ for all $v$. For an integral datum, a
rational structure \emph{of level $K$} is a pair $(W,M)$ of a quadratic space and a lattice $M\subset W$ such that, for
every $v$, there is an isometry $W\otimes\Q_v\to T_v$ carrying $M\otimes\Z_v$ onto $\Lambda_v$; two such pairs are
isomorphic if an isometry of the spaces carries one lattice onto the other.
\end{definition}

\begin{definition}[Space of rational structures]\label{def:rs-space}
The \emph{space of rational structures} $\RS(\Tdat)$ is the set of isomorphism classes of rational structures on
$\Tdat$; for an integral datum, $\RS_K(\Tdat)$ is the set of isomorphism classes of rational structures of level $K$.
\end{definition}

\begin{definition}[Strata]\label{def:strata}
For $0\le s\le n$, the \emph{stratum} $\RS_s(\Tdat)\subset\RS(\Tdat)$ (respectively $\RS_{s,K}(\Tdat)$) consists of
the classes of the $(W,\iota)$ (respectively $(W,M)$) for which $W\otimes\R$ has negative index $s$. The stratum
$\RS_0$ is the \emph{definite stratum}.
\end{definition}

\begin{definition}[Sign class]\label{def:sign-class}
Let $O_n$ be the orthogonal group of the unit form $\form{1,\dots,1}$ of rank $n$ over $\Q$. A quadratic space $W$ of
dimension $n$ over a field $k\supset\Q$ defines a class $c(W)\in H^{1}(k,O_n)$, the class of the torsor of isometries
from the unit form to $W$, and $W\mapsto c(W)$ is a bijection from isometry classes of $n$-dimensional quadratic
spaces over $k$ onto $H^{1}(k,O_n)$ \cite[Ch.~III, \S1.2]{SerreGC1997}. For a rational structure $x=(W,\iota)$ the
\emph{sign class} is $c(x)=c(W)\in H^{1}(\Q,O_n)$; its \emph{components} are its images $c_v(x)\in H^{1}(\Q_v,O_n)$
for the primes $v$ and $c_\infty(x)\in H^{1}(\R,O_n)$.
\end{definition}

Over $\Q_v$ the class $c_v$ is the isometry class of $W\otimes\Q_v$, determined by $(\disc,\hasse_v)$ \cite[Ch.~IV,
Thm.~7]{Serre1973}; over $\R$ the class $c_\infty$ is the negative index. The finite components of $c(x)$ do not depend
on $x$: they are the isometry classes of the $T_v$. The archimedean component is the stratum. This is the precise
sense of the slogan \emph{three layers, one class} (\cref{sec:tides}): layer~I is the family of finite components, which
the datum fixes; layer~II is the archimedean component; layer~III is the question whether the class is realized by
algebraic cycles (\cref{def:geometric-point}).

\subsection{The alien Shimura set and the second-order motive}\label{ss:def-second}

\begin{definition}[Alien Shimura set]\label{def:alien-shimura}
Let $\Tdat$ be an integral coherent datum with $0\in S(\Tdat)$ (\cref{thm:FT1}). Its \emph{alien Shimura set} at
level $K$ is the definite stratum $\Sig_K(\Tdat)=\RS_{0,K}(\Tdat)$, the finite set (\cref{thm:FT1}) of classes of
positive definite lattices locally isometric to the $\Lambda_v$. For $x=[(W,M)]\in\Sig_K(\Tdat)$ write $\Gamma_x$ for
the finite group of isometries of $M$.
\end{definition}

\begin{definition}[Second-order motive]\label{def:second-order}
The \emph{second-order motive} of $\Tdat$ is the $\Q$-vector space $\Mtwo(\Tdat)=\Q[\Sig_K(\Tdat)]$ of functions on
the alien Shimura set, with the \emph{counting pairing}
\[
  \form{f,f'}=\sum_{x\in\Sig_K(\Tdat)}\frac{f(x)f'(x)}{\abs{\Gamma_x}}
\]
and the action of the Hecke operators of the orthogonal group of $W_0$ defined in \S\ref{ss:strat-definite}.
\end{definition}

The name records the construction: the motive $h(Y)$ is the common source of the realizations of $Y$; its rational
structures form a set $\RS$; the definite part of that set carries a positive definite space of functions with a Hecke
symmetry, which is again a polarized object of the kind the theory studies (\cref{prop:second-order-object}). The
first-order motive sees the cohomology of $Y$; the second-order motive sees the space of all possible rational forms
of its Tate classes.

\subsection{Geometric points}\label{ss:def-geometric}

\begin{definition}[Geometric point]\label{def:geometric-point}
Let $Y$ satisfy \SSH{} for $i$ with $2i\le d$. A \emph{geometric point} of the primitive Tate datum
$\Tdat^{i}(Y)$ is a finite-dimensional $\Q$-vector space $N$ of algebraic cycles of codimension $i$ on
$Y_{\Fqbar}$, defined over a finite extension of $\Fq$, with rational coefficients, such that for every prime $v$:
\begin{enumerate}[label=(\alph*)]
\item the cycle class map $\cl_v$ sends $N$ into $P^{i}_v(Y_{\Fq'})$ for a finite extension $\Fq'$ over which the
cycles are defined, and $\cl_v(N)$ spans it over $\Q_v$;
\item the kernel of $\cl_v$ on $N$ is the radical of the intersection form $\psi$ of \eqref{eq:def-cup} on $N$.
\end{enumerate}
The quadratic space $W=N/\operatorname{rad}\psi$, with the isometries $\iota_v$ induced by the $\cl_v$, is then a
rational structure, denoted $\xgeo(Y,i)$; its image in $A^{i}_{\mathrm{num}}(Y_{\Fqbar})_\Q$ is the \emph{geometric
point}. The field $\Fq$ is taken so large (\cref{hyp:SS}) that every eigenvalue of $\Frob_q$ on $H^{2i}(Y_{\Fqbar})(i)$
that is a root of unity equals $1$; then the Tate classes over $\Fq'$ and over $\Fqbar$ coincide, and enlarging $\Fq$
changes neither the datum nor the theory.
\end{definition}

\begin{lemma}[Uniqueness of the geometric point]\label{lem:geometric-unique}
If $N$ and $N'$ are geometric points of $\Tdat^{i}(Y)$, their images in $A^{i}_{\mathrm{num}}(Y_{\Fqbar})_\Q$
coincide, and so do the rational structures $\xgeo$ they define.
\end{lemma}

\begin{proof}
Let $m\in N'$. The form $\psi$ is nondegenerate on $W=N/\operatorname{rad}\psi$, and $x\mapsto\psi(m,x)$ is a $\Q$-linear
form on $W$, the intersection numbers being rational; so there is $n\in N$ with $\psi(m-n,x)=0$ for all $x\in N$.
Fix a prime $v$. The class $\cl_v(m-n)$ lies in $P^{i}_v$, which is spanned over $\Q_v$ by $\cl_v(N)$, and the cup form
of $\cl_v(m-n)$ with $\cl_v(x)$ is the intersection number $\psi(m-n,x)=0$ for every $x\in N$; by $\Q_v$-linearity
$\cl_v(m-n)$ is orthogonal to $P^{i}_v$, on which $\psi_v$ is nondegenerate (\cref{lem:geometric-datum}), so
$\cl_v(m-n)=0$. Thus $m-n$ is homologically trivial, hence numerically trivial, and $m$ and $n$ have the same image.
By symmetry the images of $N$ and $N'$ coincide; the rational structures are then isomorphic, since the isometries
$\iota_v$ are induced by the same cycle class maps.
\end{proof}

\begin{remark}[Rigidity]\label{rem:rigidity}
The proof of \cref{lem:geometric-unique} uses only two facts: that the cup form is nondegenerate on the span of the cycle
classes, and that it is nondegenerate on the $\Q_v$-subspace they span. It therefore applies to any Frobenius-stable and
Hecke-stable subspace of $H^{2i}_v(Y)$ on which the cup form is nondegenerate, primitive or not: two finite-dimensional spaces of
algebraic cycles that both span such a subspace over every $\Q_v$, with nondegenerate intersection forms, have the same image
modulo numerical equivalence. Rational structures defined by algebraic cycles are rigid.
\end{remark}

\begin{remark}\label{rem:geometric-existence}
A geometric point exists if and only if, for every $v$, the primitive Tate classes of $Y_{\Fqbar}$ in codimension $i$
are spanned over $\Q_v$ by algebraic classes (the Tate conjecture in this codimension, for $\ell$-adic and crystalline
cohomology) and, on the span, homological equivalence for $\cl_v$ coincides with numerical equivalence. By
\cref{lem:geometric-unique} the geometric point is then a well-defined point of $\RS(\Tdat^{i}(Y))$. The
Hodge-type conjecture $\HSC_i(Y)$ is the statement that it lies in the definite stratum
(\cref{thm:strat-hsc}).
\end{remark}

\subsection{Cartan data and the sources of positivity}\label{ss:def-cartan}

\begin{definition}[Cartan datum]\label{def:cartan}
Let $W$ be a finite-dimensional real vector space with a symmetric bilinear form $\beta$ (or a complex vector space
with a hermitian form). A \emph{Cartan datum} for $(W,\beta)$ is a triple $(H,C,U)$: a finite-dimensional real
(respectively complex) inner product space $H$, a self-adjoint involution $C$ of $H$ and an injective linear map
$U\colon W\to H$ with $\beta(x,y)=\form{Ux,CUy}_H$ for all $x,y$. We write $\beta=U^{*}CU$. The datum is
\emph{square} if $U$ is bijective. The involution $C$ is the \emph{Weil operator} of the datum.
\end{definition}

The name is chosen because of Deligne's formulation of polarization: a Hodge structure is polarized by a form that
becomes positive after composition with the Weil operator $h(i)$, a Cartan involution of the Mumford--Tate group
\cite[\S2]{Deligne1979}; positivity on Hodge classes is the fact that the Weil operator is trivial on them.

\begin{remark}\label{rem:cartan-tautology}
Every positive definite form $\beta$ admits the square Cartan datum $(W,1,\mathrm{id})$, so a Cartan datum with trivial
Weil operator is a formal consequence of positivity. The content of \cref{thm:FT4} is that in each of the four sources
the datum is built from a structure given before positivity is in question, a Hodge structure, a complex structure or a
Satake parameter, and that positivity is then deduced from the triviality of the Weil operator. In the source (P0) the
datum is constructed with no positivity assumption, and its Weil operator need not be trivial.
\end{remark}

\begin{definition}[The four sources of positivity]\label{def:sources}
The following four situations are the known sources of positivity for algebraic classes that this paper compares
(\cref{sec:compactness}):
\begin{enumerate}[label=(P\arabic*),start=0]
\item[(P$\infty$)] \emph{Hodge theory.} $X$ is a smooth projective complex variety, and the form is the cup form
\eqref{eq:def-cup} on primitive Hodge classes of type $(i,i)$.
\item[(P1)] \emph{The Rosati involution.} $A$ is an abelian variety with a polarization, and the form is the trace
form $(f,g)\mapsto\Tr(f\circ g^{\dagger})$ on $\End^{0}(A)$, where $\dagger$ is the Rosati involution.
\item[(P0)] \emph{Basic-locus cycles.} $X$ is the special fiber of a quaternionic or unitary Shimura variety in the
settings of \cref{def:settings}, and the form is the cup form on the Tate classes of a generic cuspidal part, spanned by
the basic-locus cycles.
\item[(P$\infty'$)] \emph{Liftable classes.} $Y$ is the special fiber of a smooth projective scheme over a complete
discrete valuation ring of mixed characteristic, and the form is the cup form on primitive algebraic classes that are
specializations of algebraic classes of the generic fiber.
\end{enumerate}
\end{definition}

\subsection{The Kleiman form}\label{ss:def-kleiman}

\begin{definition}[Kleiman form]\label{def:kleiman-form}
Let $Y$ be smooth projective of dimension $d$ over an algebraically closed field, $L$ ample, $H$ a Weil cohomology,
and assume $\Lef(Y)$. Let $A^{*}(Y)=\bigoplus_iA^{i}(Y)$ be the algebraic classes modulo homological equivalence, with
rational coefficients. By $\Lef(Y)$, the Lefschetz decomposition $A^{i}(Y)=\bigoplus_kL^{k}P^{i-k}(Y)$, for $2i\le d$,
holds with $P^{j}(Y)$ the primitive algebraic classes \cite{Kleiman1968,Kleiman1994}, and $L^{d-2i}\colon A^{i}\to
A^{d-i}$ is an isomorphism. The \emph{Kleiman form} $\Kl_Y$ on $A^{*}(Y)$ is the symmetric form for which distinct
degrees and distinct Lefschetz components are orthogonal and
\[
  \Kl_Y(L^{k}\alpha,L^{k}\beta)=(-1)^{j}\deg\bigl(\alpha\cdot\beta\cdot L^{d-2j}\bigr)\qquad
  (\alpha,\beta\in P^{j}(Y),\ k\ge0,\ 2(j+k)\le d),
\]
extended to degrees $i>d/2$ by $\Kl_Y(x,y)=\Kl_Y(L^{-(2i-d)}x,L^{-(2i-d)}y)$.
\end{definition}

\begin{lemma}\label{lem:kleiman-cup}
For $2i\le d$ the cup form \eqref{eq:def-cup} on $A^{i}(Y)$ is $\psi=\Kl_Y\circ C_L$, where $C_L$ is the
\emph{Lefschetz sign}, acting by $(-1)^{k}$ on $L^{k}P^{i-k}(Y)$. Hence $\HSC_j(Y,L)$ holds for all $j\le i$ if and
only if $\Kl_Y$ is positive definite on $A^{\le i}(Y)$, and then $(A^{i}(Y)\otimes\R,\Kl_Y,C_L,\mathrm{id})$ is a
square Cartan datum for $\psi$.
\end{lemma}

\begin{proof}
For $\alpha,\beta\in P^{i-k}$,
\[
  \psi(L^{k}\alpha,L^{k}\beta)=(-1)^{i}\deg(\alpha\beta L^{d-2(i-k)})=(-1)^{k}\Kl_Y(L^{k}\alpha,L^{k}\beta),
\]
and different Lefschetz components are $\psi$-orthogonal: for $\alpha\in P^{i-k}$,
$\beta\in P^{i-k'}$ with $k<k'$, $\alpha\cdot\beta\cdot L^{k+k'+d-2i}=0$ because $k+k'+d-2i\ge d-2(i-k)+1$ and $\alpha$ is
primitive. On $L^{k}P^{i-k}$ the form $\Kl_Y$ is the form of $\HSC_{i-k}$ transported by the isomorphism $L^{k}$;
positivity on all components is positivity on all $P^{j}$, $j\le i$.
\end{proof}

\subsection{The universe \texorpdfstring{$\Mbb$}{M}}\label{ss:def-universe}

\begin{definition}[Weil numbers]\label{def:weil-numbers}
A \emph{Weil $q$-number} of weight $m\in\Z$ is an algebraic number $\pi$ such that $\abs{\rho(\pi)}=q^{m/2}$ for every
embedding $\rho\colon\Q(\pi)\to\C$ and $q^{N}\pi$ is an algebraic integer for some $N$. A Weil $p^{\infty}$-number is a
class of Weil $p^{a}$-numbers for the relation identifying $\pi$ with its powers $\pi^{b}$ \cite[\S2]{Milne1994}.
\end{definition}

By the theorem of Honda and Tate \cite{Tate1966,Honda1968}, every Weil $q$-number of weight $1$ that is an algebraic
integer is conjugate to an eigenvalue of Frobenius on $H^{1}$ of a simple abelian variety over $\Fq$, unique up to
isogeny; we use this in the form of the proof of \cite[Prop.~2.6]{Milne1994}.

\begin{definition}[The category of Weil numbers]\label{def:MW}
Let $\MW$ be the Tannakian category $\mathrm{Rep}(S\colon P)$ of \cite[Cor.~3.32]{Milne1994} over $\F=\Fpbar$, with its
Frobenius endomorphisms, its weight grading, its Tate object $\Q(1)$ and its fiber functors $\omega_\ell$ ($\ell\ne p$)
and $\omega_p$. It is a semisimple $\Q$-linear Tannakian category, constructed without any conjecture, whose simple
objects correspond bijectively to Weil $p^{\infty}$-numbers up to conjugacy, and which is equivalent to the category of
numerical motives over $\F$ if the Tate conjecture holds \cite[\S\S2--3, Thm.~3.20, Thm.~3.31]{Milne1994}. We write
$\Pi_{\mathrm{can}}$ for the graded polarization of $\MW\otimes\R$ normalized by the supersingular elliptic curves,
as in \cite[Rem.~3.17(c), Thm.~2.44]{Milne1994}: a Weil form $\phi$ on an object $N$ lies in $\Pi_{\mathrm{can}}(N)$
when it belongs to that class.
\end{definition}

\begin{remark}\label{rem:weil-form}
Recall \cite[\S1]{Milne1994}, after \cite{Saavedra1972} and \cite[\S5]{DeligneMilne1982}, that a nondegenerate bilinear
form $\phi\colon N\otimes N\to\Q(-m)$ on an object of weight $m$ is a \emph{Weil form} if its parity is central and
$\Tr(u\circ u^{t})>0$ for every nonzero endomorphism $u$ of $N$, where $u^{t}$ is the $\phi$-transpose. This is the
Rosati positivity of \cref{thm:FT3}(i), transported to a Tannakian category; \cref{sec:compactness} turns the
definition around and reads the Hodge-type conjecture as the statement that the geometric form of a variety is a Weil
form.
\end{remark}

\begin{definition}[Weil object of an abelian variety]\label{def:weil-object}
Let $A$ be an abelian variety over $\Fq$, isogenous to a product $\prod_jA_j$ of simple abelian varieties, and let
$\pi_j$ be the Weil number of $A_j$. The \emph{Weil object} of $A$ is $N(A)=\bigoplus_jX_{\pi_j}$, where $X_{\pi}$ is the
simple object of $\MW$ attached to the class of $\pi$. Its rank is $2\dim A$ and its Frobenius has the characteristic
polynomial of the Frobenius of $H^{1}(A)$: for a simple $A_j$, $2\dim A_j=e_j[\Q(\pi_j):\Q]$ with $e_j^{2}$ the dimension
of the division algebra $\End^{0}(A_j)$ over its center \cite{Tate1966}, and the simple object $X_{\pi_j}$ has the same rank
and endomorphism algebra \cite[Prop.~2.4, Thm.~2.16]{Milne1994}.
\end{definition}

\begin{definition}[The universe]\label{def:universe}
An object of the universe $\Mbb$ is a triple $\mathfrak X=(N,\mathfrak L,\phi)$ where
\begin{enumerate}[label=(\alph*)]
\item $N=\bigoplus_{j=0}^{2\delta}N^{j}$ is a graded object of $\MW$ with $N^{j}$ of weight $j$, for some integer
$\delta\ge0$ (the \emph{dimension});
\item $\mathfrak L=(L,\Lambda)$ is a pair of morphisms of $\MW$, $L\colon N^{j}\to N^{j+2}(1)$ and $\Lambda\colon N^{j}\to
N^{j-2}(-1)$, such that $L$, $\Lambda$ and the grading operator $h=\sum_j(j-\delta)\,\mathrm{pr}_j$ satisfy the
relations of $\mathfrak{sl}_2$, and $L^{\delta-j}\colon N^{j}\to N^{2\delta-j}(\delta-j)$ is an isomorphism for $j\le\delta$;
\item $\phi$ is a family of Weil forms $\phi_j\in\Pi_{\mathrm{can}}(N^{j})$ for which the Lefschetz decomposition is
orthogonal and $L$ and $\Lambda$ are adjoint to each other up to the twist; this condition is stable under tensor
products, and it determines $\mathfrak L$ intrinsically from $L$.
\end{enumerate}
A morphism $(N,\mathfrak L,\phi)\to(N',\mathfrak L',\phi')$ is a graded morphism of $\MW$ commuting with $L$ and
$\Lambda$. Direct sums are orthogonal sums; tensor products carry the tensor product of the $\mathfrak{sl}_2$-actions
and of the forms. The \emph{Tate classes} of codimension $i$ of $\mathfrak X$ are the elements of
$T^{i}(\mathfrak X)=\Hom_{\MW}(\mathbf 1,N^{2i}(i))$, a finite-dimensional $\Q$-vector space; the \emph{primitive}
ones are those killed by $L^{\delta-2i+1}$; the \emph{Kleiman form} of $\mathfrak X$ on $T^{i}(\mathfrak X)$ is the form induced by $\phi_{2i}$ on the twisted
object $N^{2i}(i)$, a morphism $T^{i}\otimes T^{i}\to\End(\mathbf 1)=\Q$; a form of $\Pi_{\mathrm{can}}$ on the unit
object is determined up to a positive scalar, so the Kleiman form is definite up to a positive factor, and its sign is
fixed by the polarization. The \emph{cup form} is $\psi_{\mathfrak X}(x,y)=\phi_{2i}(x,C_Ly)$, with the Lefschetz sign
$C_L$ of \cref{lem:kleiman-cup}.
\end{definition}

The universe is the category of polarized Lefschetz objects of $\MW$. Its realizations are the fiber functors of $\MW$;
it contains no algebraic cycle. It is the abstraction of the realizations of a variety together with every structure
that the standard conjectures predict on them: a rational structure (the object of $\MW$), the Lefschetz
$\mathfrak{sl}_2$ by rational morphisms, and a polarization.

\begin{definition}[Charts]\label{def:charts}
A \emph{chart} of $\Mbb$ is a source of objects of $\Mbb$ together with a geometric meaning of their Tate classes:
\begin{enumerate}[label=(\roman*)]
\item the \emph{abelian chart} $\Mbb_{\mathrm{Ab}}$: the objects built from Weil objects of abelian varieties, with the
Tate classes of $A^{m}$ that are algebraic;
\item the \emph{Shimura chart} $\Mbb_{\mathrm{Sh}}$: the Tate blocks of generic cuspidal parts in the settings of
\cref{def:settings}, with the basic-locus cycles as Tate classes (\cref{thm:FT5});
\item the \emph{lifting chart} $\Mbb_{\mathrm{lift}}$: blocks spanned by specializations of algebraic classes from
characteristic zero;
\item the \emph{local chart} $\Mbb_{\mathrm{I}}$: orthogonal blocks of rank at most three and hermitian blocks of rank
one over $\Q$, on which the finite places alone decide the sign (\cref{thm:FT2}).
\end{enumerate}
\end{definition}

\subsection{Bridges, companions and the motivic point conjecture}\label{ss:def-bridges}

\begin{definition}[Admissible bridge]\label{def:bridge}
Let $Y$ be smooth projective over $\Fpbar$ and $2i\le\dim Y$. An \emph{admissible bridge} for $Y$ in codimension $i$ is
a triple $(Z,\Gamma,c)$: a smooth projective variety $Z$ over $\Fpbar$, an algebraic correspondence $\Gamma$ from $Y$ to
$Z$ of some degree, and a rational number $c>0$, such that $\Gamma_{*}$ maps the primitive algebraic classes
$P^{i}(Y)$ injectively into a subspace of $A^{j}(Z)$ on which the cup form $\psi_Z$ is positive definite, and
$\psi_Z(\Gamma_{*}x,\Gamma_{*}y)=c\,\psi_Y(x,y)$ for $x,y\in P^{i}(Y)$. The same definition applies to a Hecke-stable or
Frobenius-stable part of $P^{i}(Y)$ in place of $P^{i}(Y)$. The bridge has \emph{known target} if the target subspace is a
generic cuspidal part of a Shimura variety as in \cref{def:settings}, a space of primitive algebraic classes of an abelian
variety, or a space of primitive classes that lift to characteristic zero (source (P$\infty'$) of \cref{def:sources}), or an
orthogonal sum of such.
\end{definition}

\begin{definition}[Honda--Tate companion]\label{def:companion}
Let $Y$ be smooth projective over $\Fq$. A \emph{Honda--Tate companion} of $Y$ is an abelian variety $A_Y$ over $\Fq$ such
that for every $j\ge1$ and every root $\beta$ of the Frobenius polynomial of $H^{j}(Y)$ there is a root $\gamma$ of the
Frobenius polynomial of $H^{1}(A_Y)$ with $\gamma^{j}=\beta$.
\end{definition}

Companions exist. A root $\beta$ of the Frobenius polynomial of $H^{j}(Y)$ is an algebraic integer of weight $j$
\cite{Deligne1980}, that is a Weil $q^{j}$-number of weight one; by the theorem of Honda and Tate there is a simple abelian
variety $B$ over $\F_{q^{j}}$ with Frobenius $\beta$ \cite{Tate1966,Honda1968}, and the eigenvalues of the $q$-Frobenius on
$H^{1}(\Res_{\F_{q^j}/\Fq}B)$ are the $j$-th roots of the conjugates of $\beta$, a Galois-stable set; one of them is a $j$-th
root of $\beta$. The product of these restrictions of scalars, over the finitely many roots, is a companion.

\begin{definition}[Motivic point conjectures]\label{def:mpc}
Let $Y$ be smooth projective over $\Fq$.
\begin{enumerate}[label=(\roman*)]
\item $\MPC(Y)$: there exist an abelian variety $B$ over $\Fq$, an integer $m\ge1$ and an algebraic correspondence
$\alpha\in A^{\dim Y}(Y_{\Fqbar}\times B^{m}_{\Fqbar})$ whose action $\alpha_{*}\colon H^{j}(Y_{\Fqbar})\to
H^{j}(B^{m}_{\Fqbar})$ is injective for every $j$; a Honda--Tate companion of $Y$ is the natural candidate for $B$. The
class of $\alpha$ is a Tate class in $\bigoplus_j\Hom(H^{j}(Y),H^{j}(B^{m}))$; the Frobenius-isotypic
components of this space that contain the Tate classes are those of the eigenvalues of $H^{*}(Y)$, finite in number.
\item $\MPCSh(Y,i)$: there is an admissible bridge with known target for $Y_{\Fqbar}$ in codimension $i$
(\cref{def:bridge}).
\end{enumerate}
\end{definition}

\subsection{Reflection data}\label{ss:def-reflection}

\begin{definition}[Reflection datum]\label{def:reflection}
Let $Y$ be smooth projective over $\Fq$ and $\lambda$ a Frobenius-stable summand of $H^{2i}(Y)$ with Tate classes
$T^{i}_\lambda$. A \emph{reflection datum} for $\lambda$ consists of
\begin{enumerate}[label=(\alph*)]
\item a connected reductive group $J$ over $\Q$ with $J(\R)$ compact modulo its center, a compact open subgroup
$K_J\subset J(\Af)$, and the finite set $\Sh(J,K_J)=J(\Q)\backslash J(\Af)/K_J$ with positive weights;
\item a Hecke-stable subspace $\mathfrak m\subset\Q[\Sh(J,K_J)]$ (the \emph{second-order motive of the datum}), with the
counting pairing $\Pet$;
\item a finite-dimensional $\Q$-vector space $L_\lambda$ (the \emph{link space}) and a $\Q$-linear map
$\Theta\colon\mathfrak m\otimes L_\lambda\to A^{i}(Y)$ into the algebraic classes of codimension $i$, induced by
algebraic correspondences, whose composite with the cycle class map is, for every prime $v$, a bijection onto
$T^{i}_\lambda\otimes\Q_v$; the image is stable under the Lefschetz decomposition, so that the Kleiman form takes
rational values on it;
\item a Cartan datum $(H,C,V)$ on $L_\lambda\otimes\R$, with inner product rational on $L_\lambda$, such that the
Kleiman form of $Y$ on the algebraic classes of $T^{i}_\lambda$ is carried by $\Theta$ to $c\,\Pet\otimes V^{*}CV$ for some
$c>0$, up to a diagonal congruence.
\end{enumerate}
More generally, a reflection datum may be given by finitely many triples $(\mathfrak m_k,L_k,(H_k,C_k,V_k))$, with $\Theta$ defined on
$\bigoplus_k\mathfrak m_k\otimes L_k$ and the Kleiman form carried to the orthogonal sum of the forms $c_k\,\Pet\otimes
V_k^{*}C_kV_k$; the datum $(H,C,V)$ is then the orthogonal sum of the $(H_k,C_k,V_k)$.
\end{definition}

\begin{definition}[Block]\label{def:block}
Let $Y$ be smooth projective of dimension $d$ over $\Fq$ with an ample class $L$. A \emph{block} of $Y$ is a graded subspace
$M^{\bullet}\subset H^{\bullet}(Y_{\Fqbar},\Qlbar)$ stable under Frobenius, under the Lefschetz $\mathfrak{sl}_2$ and under a
finite-dimensional algebra of algebraic correspondences (for example a Hecke algebra). Its Tate classes are
$T^{i}(M)=T(M^{2i})$, and its primitive Tate classes $P^{i}(M)$ those killed by $L^{d-2i+1}$.
\end{definition}

\begin{definition}[Satake reflection]\label{def:satake-reflection}
A \emph{Satake reflection} of a block $M$ in codimension $i$ consists of:
\begin{enumerate}[label=(S\arabic*)]
\item a finite set $\Omega$ with an injective map $\gamma\colon\Omega\to\C^{\times}$ (the \emph{tempered parameters}) and an
involution $\sigma$ of $\Omega$ with $\gamma(\sigma\omega)=\overline{\gamma(\omega)}^{-1}$ for all $\omega$;
\item \emph{the purity link}: for every $\omega\in\Omega$ there are an integer $e\ge1$ and Frobenius eigenvalues
$\lambda,\lambda'$ on one graded piece $M^{j}$, for some power of the Frobenius, with
$\abs{\gamma(\omega)}^{2e}=\abs{\lambda/\lambda'}$;
\item a reflection datum $(J,K_J,\mathfrak m,L_\lambda,\Theta,(H,C,V))$ for $T^{i}(M)$ in the sense of \cref{def:reflection},
with $\Theta$ induced by algebraic correspondences and with a \emph{square} Cartan datum for the Kleiman form, whose Weil
operator $C$ is the permutation operator of an involution $\sigma_\Xi$ of a basis $\Xi$ of $H$, such that $\sigma_\Xi$ is the
identity when $\sigma$ is the identity.
\end{enumerate}
\end{definition}

\begin{definition}[Finite-place criterion]\label{def:local-criterion}
A \emph{finite-place criterion} for positivity is a function $\Phi$ on equivalence classes of quadratic Tate data (respectively of
integral quadratic Tate data) with values in $\{\text{true},\text{false}\}$. It is \emph{correct} on a rational structure
$x=(W,\iota)$ of a datum $\Tdat$ if $\Phi(\Tdat)$ is true exactly when $W$ is positive definite.
\end{definition}

\subsection{The Shimura settings, spin chains and the fourfold}\label{ss:def-settings}

\begin{definition}[The two Shimura settings]\label{def:settings}
\begin{enumerate}[label=(\roman*)]
\item \emph{Quaternionic.} $F$ is a totally real field of degree $g$, $p>2$ is inert in $F$ with $\pp=p\OO_F$, $B$ is
a quaternion algebra over $F$ unramified at $p$ and split at exactly $d$ real places ($d$ even), $K$ is a level
hyperspecial at $p$ and neat (or reduced to that case as in \cite{Liu2026AHMII}), and $X$ is the special fiber at $p$ of
the Shimura variety of $\Res_{F/\Q}B^{\times}$, of dimension $d$. Its Goren--Oort cycles $X_a$ of codimension $d/2$ are
indexed by the periodic semi-meanders $a$ of \cite[\S3.1]{TianXiao2019}, and each $X_a$ is an iterated $\PP^{1}$-bundle
over a zero-dimensional Shimura variety $\Sh(B'_a)$ of a quaternion algebra definite at all real places. For a cuspidal
$\pi$ occurring in $H^{d}$ with Satake parameters $\alpha_\pi,\beta_\pi$ at $p$, $T_\pi=a_\pp(\pi)/\Nm\pp^{1/2}$; $\pi$ is
\emph{generic at $p$} if $\alpha_\pi/\beta_\pi$ is not a root of unity.
\item \emph{Unitary.} $F$ is real quadratic, $E=E_0F$ for an imaginary quadratic $E_0$, $p$ is inert in $F$ and split in
$E_0$, and $X=\Sh_{1,n-1}$ is the special fiber of the unitary Shimura variety of \cite{HelmTianXiao2017}, of
dimension $2(n-1)$, with its supersingular cycles $Y_1,\dots,Y_n$ fibered over the zero-dimensional Shimura variety
$\Sh_{0,n}$ of the definite unitary group.
\end{enumerate}
\end{definition}

\begin{definition}[Spin vectors and the spin flip]\label{def:spin}
Let $g\ge2$ be even. A \emph{half-curve} of length $g$ is a periodic semi-meander with $g/2$ arcs and no semi-lines on
the cylinder with $g$ nodes; their set $\mathcal B_g$ has $\binom{g}{g/2}$ elements \cite[\S3.1]{TianXiao2019}. For
half-curves $a,b$ let $m_0(a,b)$ and $m_T(a,b)$ be the numbers of contractible and non-contractible loops of the
diagram $D(a,b)$, and $G_g(T)_{ab}=(-2)^{m_0(a,b)}T^{m_T(a,b)}$ the \emph{periodic Temperley--Lieb Gram matrix}.
Let $\mathcal S_g$ be the set of spin configurations $\sigma\colon\Z/g\to\{\uparrow,\downarrow\}$ with as many up as down
spins. For $z\in\C^{\times}$, the \emph{twisted singlet link vector} of $a$ is $v_a(z)=\sum_{\sigma}c_a(\sigma;z)\,\sigma$,
where $c_a(\sigma;z)$ is the product over the arcs of $a$ of the following factors: for an arc with left end-node $l$ and
right end-node $r$, the factor is $0$ unless $\sigma(l)\ne\sigma(r)$, $+1$ if $\sigma(l)=\uparrow$, $-1$ if
$\sigma(l)=\downarrow$, multiplied by $z$ (if $\sigma(l)=\uparrow$) or $z^{-1}$ (if $\sigma(l)=\downarrow$) when the arc
crosses the seam of the cylinder. The matrix $V_g(z)=(c_a(\sigma;z))_{a\in\mathcal B_g,\sigma\in\mathcal S_g}$ is square.
The \emph{global spin flip} $\Fl_g$ is the permutation matrix of $\sigma\mapsto-\sigma$ on $\mathcal S_g$. The
\emph{link space} $\LTL$ is the $\Q$-vector space with basis $\mathcal B_g$.
\end{definition}

These are the vectors of \cite{Liu2026AHMII}, there evaluated on the unit circle; the conventions for end-nodes are
those of \cite[\S3.1]{TianXiao2019}, and \S\ref{ss:arthur-spin} recalls them in detail.

\begin{definition}[The fourfold]\label{def:fourfold}
Let $F=\Q(\zeta_{16})^{+}=\Q[y]/(y^{4}-4y^{2}+2)$, let $B$ be the quaternion algebra over $F$ split at the four real
places and ramified exactly at one of the two primes $\qq_1$ above $7$ and at the prime $\qq_2$ above $2$, which is
totally ramified, $K=\widehat{\OO}_B^{\times}$
for a maximal order $\OO_B$, and $X$ the Shimura variety of $\Res_{F/\Q}B^{\times}$ of level $K$, a compact geometrically
connected fourfold over $\Q$ with good reduction at $3$ and $5$ \cite{Liu2026AHMII}. Let $B'$ be the totally definite
quaternion algebra over $F$ ramified at the four real places, $\qq_1$ and $\qq_2$, and $\Sh(B')$ the set of classes of
right ideals of a maximal order, which has five elements \cite{Liu2026AHMII}. The \emph{partial Hodge classes}
$\eI_1,\dots,\eI_4\in A^{1}(X)$ are the Chern classes of the four automorphic line bundles attached to the real places,
and $\eI_I=\prod_{\tau\in I}\eI_\tau$ for $I\subset\{1,2,3,4\}$.
\end{definition}

\begin{hypothesis}[\TXtriv]\label{hyp:TXtriv}
In the setting of \cref{def:fourfold} at $p\in\{3,5\}$, the identities of \cite[Thm.~4.3(3)]{TianXiao2019} for the
composites $\Res_a\circ\Gys_b$ of the Goren--Oort cycles, and the loop identities \cite[(4.4.6)--(4.4.8),
Prop.~2.26]{TianXiao2019} for the composites of the normalized link morphisms around the loops of the diagrams $D(a,b)$, hold on
the subspace of constant functions of $H^{0}(\Sh(B'_b))$, with $T_\pp$ acting by its degree $\Nm\pp+1$ and the Frobenius
eigenvalues $\alpha,\beta$ replaced by $\Nm\pp$ and $1$.
\end{hypothesis}

\begin{remark}\label{rem:TXtriv}
Tian and Xiao state their Theorem~4.3 after fixing a cuspidal $\pi$ \cite[\S4.2]{TianXiao2019}; statements (2) and (3)
are phrased as identities of morphisms between cohomology groups and are proved by a geometric induction
(\cite[\S5]{TianXiao2019}), but the paper does not assert them on the trivial Hecke-isotypic part. We do not verify that
the induction extends; every statement that uses \TXtriv{} says so.
\end{remark}

\subsection{First properties}\label{ss:def-first}

\begin{proposition}\label{prop:second-order-object}
Let $\Tdat$ be an integral coherent datum with $0\in S(\Tdat)$. The second-order motive $\Mtwo(\Tdat)$ with its counting
pairing defines an object of $\Mbb$ of dimension $0$ and weight $0$, with trivial Frobenius, and its Tate classes are all
of $\Mtwo(\Tdat)$.
\end{proposition}

\begin{proof}
The unit object $\mathbf 1$ of $\MW$ has trivial Frobenius and weight $0$, and $\Hom(\mathbf 1,\mathbf 1)=\Q$. The object
$N=\mathbf 1\otimes_\Q\Mtwo(\Tdat)$ (a direct sum of $\abs{\Sig_K}$ copies of $\mathbf 1$) has
$\Hom(\mathbf 1,N)=\Mtwo(\Tdat)$, and a form on $N$ is the same as a symmetric bilinear form on $\Mtwo(\Tdat)$. With
$\mathfrak L=0$ and $\delta=0$ the conditions (b) are empty. The counting pairing is positive definite; under the
fiber functor to real vector spaces the Weil forms of $\Pi_{\mathrm{can}}$ on a sum of copies of $\mathbf 1$ are the
positive definite symmetric forms \cite[Ex.~1.7]{Milne1994}, so the counting pairing lies in $\Pi_{\mathrm{can}}(N)$.
\end{proof}

\begin{remark}\label{rem:iteration}
The construction can be iterated: $\Mtwo(\Tdat)$ is itself a quadratic space over $\Q$ with lattice $\Z[\Sig_K]$, and its
own definite stratum is the genus of that lattice. Nothing new appears: the second-order motive of a definite
$\Q$-space is the class set of a positive definite genus, and the abstraction closes after one step. This is the sense in
which the theory is of order two.
\end{remark}

\subsection{Dictionary of terms}\label{ss:def-dictionary}
\Cref{tab:dictionary} records how the notions of the first two papers appear in the definitions above.

\begin{table}[ht]
\caption{Notions of AHM~I and AHM~II and their place in MUT.}\label{tab:dictionary}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}
>{\raggedright\arraybackslash}p{.32\textwidth}@{}}
\toprule
AHM~I & AHM~II & MUT\\\midrule
local quadratic spaces of a Frobenius block & & quadratic Tate datum (\cref{def:tate-datum}) \\
sign of the block at infinity & & archimedean component of the sign class (\cref{def:sign-class}) \\
rank $\le3$ decided, rank $4$ blind & & Hasse barrier (\cref{thm:FT2}) \\
& uniformisation $(J,W,\Pet,\Bform,\Theta)$ & reflection datum (\cref{def:reflection}) \\
& counting pairing on $\Sh(B')$ & second-order motive (\cref{def:second-order}) \\
& Satake twist $\Bform=U\Perm_\sigma U^{*}$ & Cartan datum with Weil operator $\Perm_\sigma$ (\cref{def:cartan}) \\
& universe $\Univ$ & Shimura chart $\Mbb_{\mathrm{Sh}}$ (\cref{def:charts}) \\
& motivic uniformisation conjecture $\MUC$ & \cref{thm:FT6}(d) inside $\Mbb$; \cref{thm:FT8}(d) outside \\
& minimal card $\MINA$ & $\MPCSh$ (\cref{def:mpc}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Example: divisors on a product of elliptic curves}\label{ss:def-ex-ee}
The simplest varieties on which every notion of the theory can be computed by hand are the products $E\times E$ of an
elliptic curve with itself. In codimension one the Hodge-type conjecture is the Hodge index theorem, so the example shows the
theory where the answer is known; it also shows the Hasse barrier at work on a block of rank five.

Let $E$ be an elliptic curve over $\Fq$, $Y=E\times E$, $e_1=\{0\}\times E$, $e_2=E\times\{0\}$ and $L=e_1+e_2$, so that
$e_1^{2}=e_2^{2}=0$, $e_1\cdot e_2=1$ and $L^{2}=2$. For an endomorphism $f$ of $E$ let $\Gamma_f\subset E\times E$ be its graph.

\begin{lemma}\label{lem:ee-intersections}
For endomorphisms $f\ne g$ of $E$: $\Gamma_f\cdot e_1=1$, $\Gamma_f\cdot e_2=\deg f$, $\Gamma_f^{2}=0$ and
$\Gamma_f\cdot\Gamma_g=\deg(f-g)$. Hence the divisors $D_f=\Gamma_f-e_2-(\deg f)\,e_1$ are orthogonal to $e_1$ and $e_2$, and
\[
  D_f\cdot D_g=-\bigl(\deg f+\deg g-\deg(f-g)\bigr)=-\Tr(f\bar g),
\]
where $\bar g$ is the dual isogeny and $\Tr$ the reduced trace of $\End^{0}(E)$; in particular $D_f^{2}=-2\deg f$.
\end{lemma}

\begin{proof}
$\Gamma_f\cap(\{0\}\times E)$ is the point $(0,0)$, transversally, and $\Gamma_f\cap(E\times\{0\})=\ker f\times\{0\}$, of length $\deg
f$ (counted with multiplicity for inseparable $f$). The graph is isomorphic to $E$, and $K_{E\times E}=0$, so $\Gamma_f^{2}=0$ by
adjunction. For $f\ne g$, $\Gamma_f\cap\Gamma_g$ is the graph over $\ker(f-g)$, of length $\deg(f-g)$. The formula for
$D_f\cdot D_g$ follows by expanding the product, and $\deg f+\deg g-\deg(f-g)=\Tr(f\bar g)$ because $\deg$ is the reduced norm,
a quadratic form whose associated bilinear form is the reduced trace of $f\bar g$.
\end{proof}

By Tate's theorem \cite{Tate1966}, $NS(Y_{\Fqbar})\otimes\Ql$ is the Tate part of $H^{2}(Y_{\Fqbar},\Ql(1))$, and
$NS(Y_{\Fqbar})_\Q=\Q e_1\oplus\Q e_2\oplus\{D_f\}$ with $\{D_f\}\cong\End^{0}(E_{\Fqbar})$ as a vector space. The primitive Tate
classes of codimension one are $L^{\perp}=\Q(e_1-e_2)\oplus\{D_f\}$, and the cup form \eqref{eq:def-cup} is
$\psi=-(\,\cdot\,)$ since $i=1$ and $d=2$:
\begin{equation}\label{eq:ee-form}
  \psi(e_1-e_2,e_1-e_2)=2,\qquad \psi(D_f,D_g)=\Tr(f\bar g),\qquad \psi(e_1-e_2,D_f)=0 .
\end{equation}

\begin{example}[Ordinary curve]\label{ex:ee-ordinary}
If $E$ is ordinary, $\End^{0}(E_{\Fqbar})$ is an imaginary quadratic field $K$, and the primitive Tate datum of $Y$ in codimension
one has rank $3$. Its geometric point is $W=\form{2}\perp(K,\Tr(x\bar y))$, positive definite. By \cref{thm:FT1}(ii) the strata
are those $s\equiv0\pmod4$ in $[0,3]$, that is $S=\{0\}$: the finite places alone decide the sign. The block lies in the local
chart $\Mbb_{\mathrm I}$ of \cref{def:charts}.
\end{example}

\begin{example}[Supersingular curve]\label{ex:ee-supersingular}
If $E$ is supersingular and its endomorphisms are defined over $\Fq$, $\End^{0}(E)=B_{p,\infty}$ is the definite quaternion
algebra over $\Q$ ramified at $p$ and $\infty$, the primitive Tate datum has rank $5$, and the geometric point is
\[
  W=\form{2}\perp(B_{p,\infty},\Tr(x\bar y)),
\]
positive definite. Here $S=\{0,4\}$, and the finite places do not decide. The companion of \cref{thm:FT2}(i) can be written down:
$W'=\form{2}\perp(B_{p,\infty},-\Tr(x\bar y))$, of signature $(1,4)$. Indeed, for every prime $v$ there is $u_v\in
(B_{p,\infty}\otimes\Q_v)^{\times}$ of reduced norm $-1$ (for $v\ne p$ the algebra is $M_2(\Q_v)$ and $u_v=\diag(1,-1)$; for $v=p$ the
reduced norm of the local division algebra is surjective onto $\Q_p^{\times}$), and left multiplication by $u_v$ is an isometry
from $(B\otimes\Q_v,\Tr(x\bar y))$ to $(B\otimes\Q_v,-\Tr(x\bar y))$. With a maximal order $\OO$ the same argument gives integral
isometries, the unit $u_v$ being taken in $\OO_v^{\times}$, whose reduced norm map is onto $\Z_v^{\times}$. The Hodge index theorem,
a global argument through the Riemann--Roch theorem, decides what no local information can: the geometric point is in $\RS_0$,
not in $\RS_4$.
\end{example}

The pair of examples shows the limit of what the finite places decide. An ordinary product has a rank-three block, decided at the finite
places; a supersingular product has a rank-five block, which they cannot decide, and whose sign comes from a theorem that uses
the whole variety. In the language of \cref{thm:FT4}, the form \eqref{eq:ee-form} on $\{D_f\}$ is the Rosati trace form of $E$,
whose positivity is Weil's theorem: the example is the source (P1) of \cref{def:sources} seen through divisors on a product, which
is how Weil proved it \cite{Weil1948}.

\subsection{Example: projective spaces and their products}\label{ss:def-ex-pn}
For $Y=\PP^{n}$ with $L$ the hyperplane class $h$, $A^{*}(Y)=\Q[h]/(h^{n+1})$, every class $h^{j}=L^{j}\cdot\mathbf 1$ lies in the
Lefschetz component $L^{j}P^{0}$, and the Kleiman form is $\Kl(h^{j},h^{j})=\deg L^{n}=1$ for $j\le n/2$. The cup form on $A^{i}$ is
$(-1)^{i}\deg(h^{i}h^{i}h^{n-2i})=(-1)^{i}$, so $\psi=\Kl\circ C_L$ with $C_L=(-1)^{i}$ on $A^{i}$, as \cref{lem:kleiman-cup} says.

For $Y=\PP^{1}\times\PP^{1}$ with $L=h_1+h_2$: $A^{0}=\Q$, $A^{1}=\Q h_1\oplus\Q h_2=\Q L\oplus\Q(h_1-h_2)$, $A^{2}=\Q h_1h_2$. The
Lefschetz components are $L\cdot\mathbf 1$ and the primitive class $h_1-h_2$. The Kleiman form is
\[
\begin{gathered}
  \Kl(\mathbf 1,\mathbf 1)=\deg L^{2}=2,\qquad \Kl(L,L)=2,\\
  \Kl(h_1-h_2,h_1-h_2)=-\deg\bigl((h_1-h_2)^{2}\bigr)=2,\qquad \Kl(h_1h_2,h_1h_2)=\tfrac12,
\end{gathered}
\]
the last because $h_1h_2=\frac12L^{2}$ is transported to $\frac12\cdot\mathbf 1$. It is positive definite, so its orthogonal group is
compact, as \cref{thm:FT3} requires. The cup form on $A^{1}$ in the basis $(h_1,h_2)$ is
$-\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, indefinite: positive on the primitive line and negative on $L$. This is
the smallest instance of the pattern of \cref{cor:arthur-lefschetz}: a hyperbolic plane, the cup form of the compact dual of a
product of two upper half-planes, which the Lefschetz sign turns into a positive form.

\subsection{Example: hermitian data}\label{ss:def-ex-hermitian}
Let $E=\Q(i)$, $F=\Q$. A hermitian form of dimension one is $h(x,y)=\delta x\bar y$ with $\delta\in\Q^{\times}$, determined by the
class of $\delta$ in $\Q^{\times}/\Nm E^{\times}$. At a finite place its completion is determined by the class of $\delta$ in
$\Q_v^{\times}/\Nm(E\otimes\Q_v)^{\times}$ (\cref{thm:landherr}(iii)). Since $F=\Q$ has one real place, the product formula for the
norm residue symbol $(\delta,-1)_v$ shows that the finite places determine the sign of $\delta$: the finite places decide positivity
in dimension one, as \cref{rem:barrier-sharp} says. In dimension two, $h=\form{1,1}$ and $h'=\form{-1,-1}$ have the same determinant
$1$ and hence isometric completions at every finite place, but $h$ is positive and $h'$ negative definite: this is
\cref{thm:FT2}(iii) for $n=2$.

\subsection{Example: objects of the universe}\label{ss:def-ex-universe}
\begin{enumerate}[label=(\alph*)]
\item \emph{The unit and the Tate object.} The unit $\mathbf 1$ of $\MW$ has $\End(\mathbf 1)=\Q$; with $\delta=0$, $\mathfrak L=0$
and $\phi(x,y)=xy$ it is an object of $\Mbb$ whose Tate classes in codimension $0$ are $\Q$. The Tate object $\Q(1)$ has weight
$-2$ and Frobenius $q^{-1}$; $\Q(-1)$ is the weight-two object of the class of a point on a curve.
\item \emph{Projective space.} The object $N=\bigoplus_{j=0}^{n}\Q(-j)$ with $N^{2j}=\Q(-j)$, $L$ the identity maps
$\Q(-j)\to\Q(-j-1)(1)$, $\Lambda$ their inverses rescaled by the $\mathfrak{sl}_2$ relations, and $\phi$ the positive forms, is the
object of $\Mbb$ attached to $\PP^{n}$. Its Tate classes $T^{j}=\Q$ carry the Kleiman form of \S\ref{ss:def-ex-pn}.
\item \emph{A supersingular elliptic curve.} For a supersingular $E$ the Weil object $N(E)$ is the simple object of $\MW$ attached to
the class of the Weil number of $E$, of rank $2$, with endomorphism algebra $B_{p,\infty}$ \cite[Prop.~2.4, Thm.~2.16]{Milne1994}.
The polarization $\Pi_{\mathrm{can}}$ is normalized so that $\Pi_{\mathrm{can}}(N(E))$ consists of the Weil forms of the
polarizations of $E$ \cite[Rem.~3.17(c)]{Milne1994}; the Rosati involution of such a form is the canonical involution of
$B_{p,\infty}$, and the trace form $\Tr(u\bar u)=2\Nm(u)$ is positive definite, as a Weil form requires.
\item \emph{An ordinary elliptic curve.} If $E$ is ordinary with Weil number $\pi$, $N(E)=X_\pi$ is simple of rank $2$ with
endomorphism algebra the imaginary quadratic field $\Q(\pi)$, and its Rosati involution is complex conjugation.
\end{enumerate}

\subsection{Example: a bridge for curves}\label{ss:def-ex-bridge}

\begin{proposition}\label{prop:mpc-curves}
Let $C$ be a smooth projective curve of genus $g\ge1$ over $\Fq$ with a rational point $c_0$, $J$ its Jacobian, $\theta$ the class of a
theta divisor and $\mathcal P$ the Poincar\'e divisor on $C\times J$ normalized by $\mathcal P|_{\{c_0\}\times J}=0$. The divisor
\[
  \alpha=\mathcal P+[\{c_0\}\times J]+[C\times\theta]\in A^{1}(C\times J)
\]
acts injectively on $H^{*}(C)$, preserving degrees. Hence $\MPC(C)$ holds, with target $B=J$ and $m=1$. Moreover $\MPC$ holds for
abelian varieties (with $\alpha$ the diagonal) and is stable under products: if $\alpha_1$, $\alpha_2$ satisfy $\MPC(Y_1)$, $\MPC(Y_2)$,
then $\alpha_1\times\alpha_2$ satisfies $\MPC(Y_1\times Y_2)$.
\end{proposition}

\begin{proof}
A class $\beta\in A^{1}(C\times J)$ acts by $x\mapsto\mathrm{pr}_{2*}(\beta\cdot\mathrm{pr}_1^{*}x)$, which lowers the degree by
$2\dim C-2=0$. On $H^{0}(C)$: $[\{c_0\}\times J]$ sends $\mathbf 1$ to $[J]$, $\mathcal P$ sends it to the degree of $\mathcal P$ on
the fibers $C\times\{t\}$, which is $0$, and $[C\times\theta]$ sends it to $(\int_C\mathbf 1)\,\theta=0$; so $\alpha_{*}\mathbf
1=[J]\ne0$. On $H^{1}(C)$: $\mathcal P$ induces the canonical isomorphism $H^{1}(C)\cong H^{1}(J)$, while $[\{c_0\}\times J]$ and
$[C\times\theta]$ act by zero, because a class of degree one restricts to zero on a point and has zero integral over $C$. On
$H^{2}(C)$: $[C\times\theta]$ sends the class of a point to $\theta\ne0$, $\mathcal P$ sends it to the class of
$\mathcal P|_{\{c_0\}\times J}=0$, and $[\{c_0\}\times J]$ to zero since two points on $C$ do not meet. Hence $\alpha_{*}$ is injective
in each degree. For abelian varieties the diagonal acts by the identity. For products, $(\alpha_1\times\alpha_2)_{*}=
\alpha_{1*}\otimes\alpha_{2*}$ under the K\"unneth formula, and a tensor product of injective maps is injective.
\end{proof}

By \cref{thm:FT8}(a), the proposition recovers, for products of curves and abelian varieties, the Hodge-type conjecture from the
abelian case, which is the theorem of Milne for these varieties \cite{Milne2002,Milne2020}. The fourfold of \cref{def:fourfold} is
not known to satisfy $\MPC$: its cuspidal Tate classes do not lift to characteristic zero, and no correspondence to an
abelian variety injective on its cohomology is known. It satisfies $\MPCSh$ (\cref{thm:FT8}(f)).

\subsection{Operations on Tate data}\label{ss:def-operations}
Quadratic Tate data can be added, multiplied and transferred, and the rational structures and their strata behave predictably. The
operations are used for products of varieties and for the blocks with coefficients in a number field.

\begin{definition}[Operations]\label{def:operations}
For quadratic Tate data $\Tdat_1=(T_{1,v},\psi_{1,v})$ and $\Tdat_2=(T_{2,v},\psi_{2,v})$:
\begin{enumerate}[label=(\alph*)]
\item the \emph{sum} $\Tdat_1\oplus\Tdat_2$ is the family of orthogonal sums $(T_{1,v}\oplus T_{2,v},\psi_{1,v}\perp\psi_{2,v})$;
\item the \emph{tensor product} $\Tdat_1\otimes\Tdat_2$ is the family $(T_{1,v}\otimes T_{2,v},\psi_{1,v}\otimes\psi_{2,v})$;
\item for a totally real number field $E$ and a quadratic Tate datum over $E$, indexed by the finite places of $E$, the \emph{transfer} to
$\Q$ is the family indexed by the primes $v$ of the spaces $\bigoplus_{w\mid v}T_w$ with the forms $\sum_{w\mid v}\Tr_{E_w/\Q_v}\circ\psi_w$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:operations}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item Sums and tensor products of coherent data are coherent, with $d(\Tdat_1\oplus\Tdat_2)=d(\Tdat_1)d(\Tdat_2)$ and
$d(\Tdat_1\otimes\Tdat_2)=d(\Tdat_1)^{n_2}d(\Tdat_2)^{n_1}$, $n_k$ the ranks.
\item If $x_k=(W_k,\iota_k)$ are rational structures on $\Tdat_k$ of negative indices $s_k$, then $x_1\oplus x_2$ and $x_1\otimes x_2$ are
rational structures, of negative indices $s_1+s_2$ and $s_1(n_2-s_2)+s_2(n_1-s_1)$.
\item In particular $x_1\otimes x_2$ lies in the definite stratum if and only if $x_1$ and $x_2$ are both definite of the same sign, and
the tensor product of definite strata is definite.
\item The transfer of a rational structure over $E$ is a rational structure over $\Q$, positive definite if and only if the structure over
$E$ is positive definite at every real place of $E$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The discriminant of an orthogonal sum is the product, and that of a tensor product of forms of ranks $n_1$, $n_2$ is
$d_1^{n_2}d_2^{n_1}$ (diagonalize both). The Hasse--Witt invariants of a sum or tensor product are given by formulas in the local
invariants of the factors \cite[Ch.~V]{Scharlau1985}, so they are $1$ at almost all primes when those of the factors are. (ii) The
completions of $W_1\oplus W_2$ and $W_1\otimes W_2$ are the sums and tensor products of the completions. Over $\R$, with
$W_k\otimes\R\cong\form{1}^{n_k-s_k}\perp\form{-1}^{s_k}$, the tensor product has $(n_1-s_1)s_2+s_1(n_2-s_2)$ negative entries. (iii) The
negative index $s_1(n_2-s_2)+s_2(n_1-s_1)$ vanishes exactly when $s_1=s_2=0$ or $s_1=n_1$, $s_2=n_2$. (iv) For a real place $\tau$ of $E$, $W\otimes\R=\bigoplus_\tau W\otimes_{E,\tau}\R$, orthogonally for $\psi$, and
$\psi$ restricts to $\tau\circ\psi_E$ on the summand of $\tau$; so the negative index of $\psi$ is the sum of those of
the forms $\psi_E$ at the real places, and the trace form of the extension of scalars is preserved. That the completions are the transfers of the completions follows from the direct sum decomposition over the primes
of $E$, and that an isometry over $E$ induces one over $\Q$ follows from the same decomposition.
\end{proof}
\begin{remark}\label{rem:products}
For a product $Y_1\times Y_2$ of varieties, the K\"unneth formula gives the Tate classes of $Y_1\times Y_2$ as sums of tensor products of
Tate parts of $Y_1$ and $Y_2$, and Tate classes that are not sums of products of Tate classes, the Frobenius-invariants of $H^{i}(Y_1)\otimes
H^{j}(Y_2)$ in which neither factor is Tate. The second kind is what makes the Hodge-type conjecture for products hard: their rational
structure is not determined by those of the factors. \Cref{prop:operations} applies to the first kind; the second kind is the content of
the bridge $\MPC$, which asks for algebraic classes on $Y\times A^{m}$ in exactly such components (\cref{def:mpc}).
\end{remark}

\subsection{Twists, duals and the Lefschetz components}\label{ss:def-twists}
If $\Tdat$ is the primitive Tate datum of $Y$ in codimension $i$, the Tate datum of the Lefschetz component $L^{k}P^{i}$ in codimension
$i+k$ is $\Tdat$ with all forms multiplied by $(-1)^{k}$: the cup form of \eqref{eq:def-cup} on $L^{k}x$, $L^{k}y$ is
$(-1)^{i+k}\deg(xyL^{d-2i})=(-1)^{k}\psi(x,y)$. Multiplying a datum of rank $n$ by $-1$ maps the stratum $\RS_s$ to $\RS_{n-s}$; it maps the
admissible set $S$ to $n-S$. The Lefschetz sign of \cref{lem:kleiman-cup} is therefore the operation that exchanges the strata of the
Lefschetz components, and the Kleiman form is the form for which all Lefschetz components of a variety satisfying $\HSC$ lie in the
definite stratum.

\subsection{The definitions on a single variety}\label{ss:def-tour}
Each definition of this section is computed on the fourfold $X$ of \cref{def:fourfold} at $p\in\{3,5\}$ later in the paper. For the reader who
wishes to see the whole theory on one example before the proofs, we list the objects in the order of the definitions, with the values they
take on $X$ in codimension two and the place where they are computed.

\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{Realization system and Tate classes} (\cref{def:realisation,def:tate-part}). The realizations are $H^{4}(X_{\Fpbar},\Ql(2))$ and the
crystalline $H^{4}$; the Tate part has dimension $30$, six from the Hecke-trivial part and twelve from each of the two Galois orbits of cuspidal
representations (\cref{prop:fourfold-tate}, \S\ref{ss:fourfold-count}).
\item \emph{Quadratic Tate datum} (\cref{def:tate-datum,def:coherent}). The primitive Tate datum in codimension two splits along the Hecke
algebra into blocks; for each cuspidal orbit $[\pi]$ it is a coherent datum of rank $12$ with square discriminant and finite Hasse product $1$,
with local invariants recorded in \cref{tab:rational-blocks}.
\item \emph{Rational structures, strata, sign class} (\cref{def:rational-structure,def:strata,def:sign-class}). For each cuspidal block,
$S=\{0,4,8,12\}$ (\cref{thm:FT1}); the rational structures of each stratum have one underlying space over $\Q$, unique up to isometry
(\cref{thm:FT1}(i)), and the sign class of a structure is determined by its stratum (\cref{thm:three-layers}). The finite places cannot tell the four apart (\cref{thm:FT2}).
\item \emph{Alien Shimura set and second-order motive} (\cref{def:alien-shimura,def:second-order}). The second-order motive that governs $X$ is the
space of functions on the five-point Shimura set $\Sh(B')$ of the definite algebra $B'$, with the counting pairing, decomposed under the
Hecke algebra as $\Q\mathbf 1\oplus K_{-8}\oplus K_{-16}$ (\S\ref{ss:fourfold-data}, \S\ref{ss:fourfold-mtwo}). Its Hecke operators at inert
and split primes are computed in \cref{tab:hecke} and \cref{tab:split}, and the involution $\sigma^{2}$ of the base field exchanges the two
members of each Galois orbit (\cref{prop:sigma-square}).
\item \emph{Geometric point} (\cref{def:geometric-point}). For each cuspidal block the $\Q$-span of the projections of the Goren--Oort cycles is a
geometric point, and it lies in the definite stratum (\cref{thm:FT5}); it is the unique geometric point (\cref{lem:geometric-unique}).
\item \emph{Cartan datum and sources} (\cref{def:cartan,def:sources}). On the cuspidal blocks the Cartan datum is $(\C^{\mathcal S_4},1,V_4(z_\pi))$,
the source being (P0), the basic locus; on the trivial block it is the Cartan datum of the compact dual $(\PP^{1})^{4}$ (\cref{thm:FT4},
\cref{prop:gac-fourfold}).
\item \emph{Kleiman form} (\cref{def:kleiman-form}). On the codimension-two classes, which are of middle degree, the Kleiman form is the cup form
on the primitive part and its Lefschetz twist on $L^{k}P^{2-k}$; it is positive definite (AHM~II, Theorem~B, and \cref{thm:FT5}).
\item \emph{Universe} (\cref{def:universe,def:charts}). The object of $\Mbb$ with the Frobenius polynomial of $X$ contains the Tate classes as
morphisms from the unit, thirty of them in codimension two (\S\ref{ss:univ-tate}). The cuspidal blocks lie in the Shimura chart; the trivial
block is seen in two charts, which agree under \TXtriv{} (\cref{thm:FT10}).
\item \emph{Bridge, companion, $\MPCSh$} (\cref{def:bridge,def:companion,def:mpc}). The Goren--Oort correspondence is the bridge with known target of
\cref{thm:FT8}(f): $\MPCSh(X,2)$ holds (\cref{tab:mpc-status}).
\item \emph{Reflection datum and Satake reflection} (\cref{def:reflection,def:satake-reflection}). The Tate classes are reflected in
$\Q[\Sh(B')]\otimes\LTL$ (\cref{thm:FT11}), and each block admits a Satake reflection (\cref{thm:gac-instances}(iii), \cref{prop:gac-fourfold}).
The parameters are $z_\pi^{\pm1}$ with $z_\pi+z_\pi^{-1}=T_\pi$, of absolute value one; the duality involution is trivial.
\item \emph{Discriminant field} (\cref{thm:FT12}). The $E_\pi$-forms of the cuspidal blocks have discriminant $(4\Nm\pp-a_\pp^{2})^{5}$ modulo squares,
and the Satake parameters generate the corresponding quadratic extension of the Hecke field (\cref{tab:discriminants},
\cref{prop:fourfold-eleven}).
\end{enumerate}

Every entry of the list is unconditional, given the inputs of AHM~II, except those that involve the trivial block in the basic-locus chart,
which rest on \TXtriv. The list also shows the economy of the theory: the eleven objects are computed from three pieces of data, the Brandt
matrices of $B'$, the Gram matrix $G_4(T)$ of the half-curves, and the local invariants of quadratic forms.

\subsection{The second-order motives of the examples}\label{ss:def-second-examples}
\Cref{tab:second-order} collects the second-order motives that occur in the paper. In each case the alien Shimura set is the definite stratum
of an integral datum, its points carry finite automorphism groups, and the counting pairing gives each point the weight $1/\abs{\Gamma_x}$ (or, for
quaternion algebras, the normalized weights of Eichler).

\begin{table}[ht]
\caption{Second-order motives in the paper.}\label{tab:second-order}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\textwidth}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}p{.17\textwidth}l@{}}
\toprule
datum & points & Hecke algebra & where\\\midrule
even unimodular, rank $8$ & one: $E_8$ & $\Q$ & \cref{prop:e8-strata}\\
even unimodular, rank $16$ & two: $E_8\perp E_8$, $D_{16}^{+}$ & Kneser neighbors & \cref{prop:rank16}\\
norm form of a maximal order of $B_{p,\infty}$ & include the $\Hom(E_i,E_j)$; at least three for $p=11$ & Brandt matrices & \cref{prop:hom-block}\\
Brandt module of $p$ & $h$ supersingular curves & Brandt matrices & \cref{prop:brandt-module}\\
the fourfold & five: $\Sh(B')$ & $\Q\times E_1\times E_2$ & \cref{prop:hecke-algebra}\\
unitary family & $\Sh_{0,n}$ & Hecke algebra of $U(n)$ & \S\ref{ss:arthur-unitary-motive}\\
\bottomrule
\end{tabular}
\end{table}

The table shows the two roles of the construction. In the first two rows the second-order motive is attached to a datum with no variety
behind it, and it is the classical theory of genera of lattices. In the next two it is attached to the Hom blocks of products of supersingular
curves, and its points include the geometric points of the varieties of an isogeny class (\cref{prop:hom-block}); the Brandt module of
\cref{def:brandt-module} is the space of functions on the curves themselves, and the two are related by the bridges of
\cref{prop:isogeny-bridge}. In the last two rows the second-order motive is the space of algebraic modular forms of the compact group
that uniformises a basic locus, and the Tate classes of the Shimura variety are reflected in it (\cref{thm:FT5,thm:FT11}). In every row the
counting pairing is positive by construction, and the Hecke operators are self-adjoint (\cref{thm:FT1}(iii)).

\subsection{Masses, Brandt modules and Kneser neighbors}\label{ss:def-auxiliary}
Three further notions are used in the examples of Part~I.

\begin{definition}[Mass]\label{def:mass}
The \emph{mass} of an integral coherent datum $\Tdat$ with $0\in S(\Tdat)$ is $m(\Tdat)=\sum_{x\in\Sig_K(\Tdat)}1/\abs{\Gamma_x}$, the trace of
the Gram matrix of the counting pairing in the basis of characteristic functions of points.
\end{definition}

For a prime $p$, let $E_1,\dots,E_h$ be representatives of the isomorphism classes of supersingular elliptic curves over $\Fpbar$, and
$w_i=\abs{\Aut(E_i)}/2$. By Deuring's correspondence these classes are the points of the Shimura set of the quaternion algebra $B_{p,\infty}$
(\S\ref{ss:universe-supersingular}).

\begin{definition}[Brandt module]\label{def:brandt-module}
Let $\Q[E_1,\dots,E_h]$ be the space of functions on the supersingular curves. The \emph{Brandt module} of $p$ is this space
with the counting pairing
$\form{f,f'}=\sum_if(E_i)f'(E_i)/w_i$ and the Hecke operators $(T_\ell f)(E_i)=\sum_{C}f(E_i/C)$ for primes $\ell\ne p$, the sum over the $\ell+1$
subgroups $C\subset E_i$ of order $\ell$. The matrix of $T_\ell$ in the basis of characteristic functions is the \emph{Brandt matrix}
$\Brandt(\ell)$, with $\Brandt(\ell)_{ik}$ the number of subgroups $C$ with $E_i/C\cong E_k$.
\end{definition}

Let $n\equiv0\pmod 8$ and let $X_n$ be the set of isometry classes of positive definite even unimodular lattices of rank $n$; it is the
definite stratum of the even unimodular datum of rank $n$ (\S\ref{ss:hasse-unimodular}).

\begin{definition}[Kneser neighbors]\label{def:kneser}
Let $L$ be a positive definite even unimodular lattice and $p$ a prime. A lattice $M\subset L\otimes\Q$ is a \emph{$p$-neighbor} of $L$
if it is even unimodular and $L\cap M$ has index $p$ in $L$. For $x\in L\smallsetminus pL$ with $x\cdot x\equiv0\pmod{2p^{2}}$ put
\[
  \operatorname{vois}_p(L;x)=L_x+\Z\,\frac{x}{p},\qquad L_x=\{y\in L\mid x\cdot y\equiv0\pmod p\}.
\]
The \emph{Kneser operator} $T_p$ on $\Q[X_n]$ is $(T_pf)(L)=\sum_Mf(M)$, the sum over the $p$-neighbors $M$ of $L$, and
$N_p(L,M)$ denotes the number of $p$-neighbors of $L$ isometric to $M$.
\end{definition}

By \cite{Kneser1957} (see \cite[Ch.~I and Ch.~III]{ChenevierLannes2019}) the lattice $\operatorname{vois}_p(L;x)$ is a $p$-neighbor of $L$
that depends only on the line of $x$ in $L/pL$, and $x\mapsto\operatorname{vois}_p(L;x)$ is a bijection from the set of isotropic lines of
the quadratic space $(L/pL,\,x\mapsto x\cdot x/2)$ onto the set of $p$-neighbors of $L$. That quadratic space is hyperbolic of dimension
$n$, so the number of $p$-neighbors of $L$ is
\[
  c_n(p)=1+p+\dots+p^{n-2}+p^{n/2-1}.
\]

\AHMpart{part:structure}{Structure theory}
\section{The stratification theorem}\label{sec:stratification}

The space of rational structures of a quadratic Tate datum is the first object of the theory. This section determines
it completely. The tools are classical: the Hasse--Minkowski theorem with its existence part, the local theory of
lattices, and the finiteness of class numbers. What is new is the use made of them: the strata of the space of rational
structures are indexed by an explicit residue class modulo four that the finite places compute
(\cref{thm:FT1}), and the Hodge-type conjecture becomes the statement that the geometric point lies in the stratum
$s=0$ (\cref{thm:strat-hsc}).

\subsection{Quadratic forms over the rationals}\label{ss:strat-forms}
We recall the four classical results in the form in which they are used.

\begin{theorem}[Local classification {\cite[Ch.~IV, \S2.3, Thm.~7]{Serre1973}}]\label{thm:local-class}
Two nondegenerate quadratic forms over $\Q_v$, $v$ a prime, are isometric if and only if they have the same rank, the
same discriminant in $\Q_v^{\times}/\Q_v^{\times2}$ and the same Hasse--Witt invariant.
\end{theorem}

\begin{theorem}[Local existence {\cite[Ch.~IV, \S2.3, Prop.~6]{Serre1973}}]\label{thm:local-exist}
Let $n\ge1$, $d_v\in\Q_v^{\times}/\Q_v^{\times2}$ and $\hasse_v=\pm1$. There is a quadratic form over $\Q_v$ of rank $n$
with discriminant $d_v$ and Hasse--Witt invariant $\hasse_v$ if and only if $n\ge3$, or $n=2$ and
$(d_v,\hasse_v)\ne(-1,-1)$, or $n=1$ and $\hasse_v=1$.
\end{theorem}

\begin{theorem}[Hasse--Minkowski {\cite[Ch.~IV, \S3.3, Thm.~9]{Serre1973}}]\label{thm:hasse-minkowski}
Two nondegenerate quadratic forms over $\Q$ are isometric if and only if they have the same rank, the same
discriminant, the same signature and the same Hasse--Witt invariants at all primes.
\end{theorem}

\begin{theorem}[Global existence {\cite[Ch.~IV, \S3.3, Prop.~7]{Serre1973}}]\label{thm:global-exist}
Let $n\ge1$, $d\in\Q^{\times}/\Q^{\times2}$, $(\hasse_v)_{v\le\infty}$ signs indexed by the primes and $\infty$, and
$(r,s)$ nonnegative integers with $r+s=n$. There is a quadratic form over $\Q$ of rank $n$, discriminant $d$,
Hasse--Witt invariants $\hasse_v$ and signature $(r,s)$ if and only if: $\hasse_v=1$ for almost all $v$ and
$\prod_{v\le\infty}\hasse_v=1$; $\hasse_v=1$ for every $v$ if $n=1$, and for every $v$ at which $d$ is the class of $-1$
if $n=2$; the image of $d$ in $\R^{\times}/\R^{\times2}$ is $(-1)^{s}$; and $\hasse_\infty=(-1)^{s(s-1)/2}$.
\end{theorem}

The relation between the real invariants and the negative index used in the last condition is elementary; we have
formalized it.

\begin{proposition}[The real shadow of the negative index]\label{prop:real-shadow}
Let $\form{a_1,\dots,a_n}$ be a nondegenerate real diagonal form with $s$ negative entries. Its discriminant sign is
$(-1)^{s}$ and its Hasse--Witt invariant is $\hasse_\infty=(-1)^{s(s-1)/2}$. The pair of these two signs determines $s$
modulo $4$, and conversely.
\end{proposition}

\begin{proof}
The Hilbert symbol $(a,b)_\infty$ is $-1$ exactly when $a<0$ and $b<0$ \cite[Ch.~III, \S1.1]{Serre1973}. Hence
$\hasse_\infty=\prod_{i<j}(a_i,a_j)_\infty$ is $(-1)$ to the number of two-element subsets of the $s$ negative entries,
which is $\binom s2$. The discriminant is the product of the entries. For the last statement write $s=2t$ or $s=2t+1$;
then $\binom s2\equiv t\pmod 2$ in both cases, so the parity of $s$ and that of $\binom s2$ together give $s$ modulo $4$,
and both are functions of $s$ modulo $4$.
\end{proof}
\subsection{The stratification theorem}\label{ss:strat-theorem}

\begin{theorem}[Stratification theorem; \FTback{1}]\label{thm:FT1}
\FTone
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT1} \textup{(FT1)}]
The proof has four steps: the invariants of a rational structure, existence on each stratum, uniqueness, and the
integral statement (iii), whose proof occupies \S\S\ref{ss:strat-lattices}--\ref{ss:strat-definite}.

\emph{Step 1: invariants.} Let $(W,\iota)$ be a rational structure on $\Tdat$, of signature $(n-s',s')$. Since
$W\otimes\Q_v\cong T_v$, the discriminant of $W$ is $d(\Tdat)$ at every prime, hence equal to $d(\Tdat)$ by
\cref{lem:disc-unique}, and its Hasse--Witt invariant at $v$ is $\hasse_v(\psi_v)$. By the product formula for the
Hasse--Witt invariants of a rational form (the case $\prod_{v\le\infty}\hasse_v=1$ of \cref{thm:global-exist}),
$\hasse_\infty(W)=\hasse_f(\Tdat)$. By \cref{prop:real-shadow}, $\sgn d(\Tdat)=(-1)^{s'}$ and
$\hasse_f(\Tdat)=(-1)^{s'(s'-1)/2}$. Thus $s'\in S(\Tdat)$.

\emph{Step 2: existence.} Let $s\in S(\Tdat)$ and $r=n-s$. Apply \cref{thm:global-exist} to $d=d(\Tdat)$,
$\hasse_v=\hasse_v(\psi_v)$ at the primes, $\hasse_\infty=(-1)^{s(s-1)/2}$ and the signature $(r,s)$. The conditions hold:
$\hasse_v=1$ for almost all $v$ by coherence, and $\prod_{v\le\infty}\hasse_v=\hasse_f(\Tdat)\cdot(-1)^{s(s-1)/2}=1$ by
the definition of $S(\Tdat)$; for $n=1$ the Hasse--Witt invariant of a form of rank one is $1$ at every prime, and at
infinity $(-1)^{s(s-1)/2}=1$ for $s\in\{0,1\}$; for $n=2$ and a prime $v$ at which $d$ is the class of $-1$, the form
$\psi_v\cong\form{a,-a}$ has $\hasse_v=(a,-a)_v=1$ \cite[Ch.~III, Prop.~2]{Serre1973}, and at infinity $d_\infty=-1$ means
$s=1$, where $(-1)^{s(s-1)/2}=1$; the last two conditions are the definition of $S(\Tdat)$. Hence there is a rational form
$W_s$ with these invariants. By \cref{thm:local-class}, $W_s\otimes\Q_v\cong T_v$ for every prime $v$: the ranks,
discriminants and Hasse--Witt invariants agree. Choosing isometries $\iota_v$ gives a point of $\RS_s(\Tdat)$.

\emph{Step 3: uniqueness.} If $W$ and $W'$ are rational forms of the same signature with $W\otimes\Q_v\cong T_v\cong
W'\otimes\Q_v$ for every prime $v$, they have the same rank, discriminant (Step 1), Hasse--Witt invariants and
signature, hence are isometric by \cref{thm:hasse-minkowski}. Together with Step 1 this proves (i).

\emph{Step 4: the residue class.} By \cref{prop:real-shadow} the two conditions defining $S(\Tdat)$ are conditions on
$s$ modulo $4$, and they determine $s$ modulo $4$: the first fixes the parity, and given the parity the second fixes
$\binom s2$ modulo $2$, hence $s$ modulo $4$. Hence $S(\Tdat)$ is the
set of integers of $[0,n]$ in one residue class modulo $4$, nonempty when $n\ge3$ because every residue class
modulo $4$ meets $\{0,1,2,3\}$. This proves (ii). Statement (iii) is proved in \S\S
ef{ss:strat-lattices}--
ef{ss:strat-definite}.
\end{proof}

\begin{remark}\label{rem:strat-empty}
For $n\le2$ the set $S(\Tdat)$ can be empty. For example, if $n=2$, $d(\Tdat)<0$ and $\hasse_f(\Tdat)=-1$, the residue
class is $3$ modulo $4$, and no rational form has the given completions: the datum is coherent but has no rational
structure. A variety whose primitive Tate datum is of this kind in some codimension violates the Tate conjecture or
the equality of homological and numerical equivalence in that codimension (\cref{rem:geometric-existence}).
\end{remark}

\subsection{Lattices}\label{ss:strat-lattices}
We need two facts from the integral theory.

\begin{lemma}[Unimodular lattices at odd primes]\label{lem:unimodular}
Let $v$ be an odd prime and $M$, $M'$ unimodular $\Z_v$-lattices of the same rank $n$ whose discriminants have the same
class in $\Q_v^{\times}/\Q_v^{\times2}$. Then $M\cong M'$.
\end{lemma}

\begin{proof}
The discriminants are units, and a unit is a square in $\Q_v$ if and only if it is a square in $\Z_v$, so they have the
same class in $\Z_v^{\times}/\Z_v^{\times2}$. Induction on $n$; for $n=1$ the lattices are $\form{u}$ and $\form{u'}$ with
$u/u'$ a square, hence isometric. For $n\ge2$, the reduction $\overline M=M/vM$ is a nondegenerate quadratic space over
$\F_v$ of dimension at least $2$, which represents every nonzero element of $\F_v$
\cite[Ch.~IV, \S1.7, Prop.~4]{Serre1973}. Choose a unit $u$ of $\Z_v$ that is represented by $\overline M'$ as well (for
example a value of $M'$ at a basis vector). Then $\overline M$ represents $\bar u$; by Hensel's lemma
\cite[Ch.~II, \S2.2, Cor.~2]{Serre1973}, applied to the quadratic form of $M$ at a vector $x_0$ with $Q(x_0)\equiv u$ and
nonzero gradient (the gradient is $2B(x_0,\cdot)$, nonzero modulo $v$ because $\overline M$ is nondegenerate and
$\bar x_0\ne0$), $M$ represents $u$ by a primitive vector $x$. As $Q(x)=u$ is a unit, $M=\Z_vx\perp x^{\perp}$ with
$x^{\perp}$ unimodular of rank $n-1$; similarly $M'=\Z_vx'\perp x'^{\perp}$. The complements have discriminants of the
same class, and the induction hypothesis gives $x^{\perp}\cong x'^{\perp}$.
\end{proof}

\begin{theorem}[Local--global principle for lattices {\cite[81:14]{OMeara1963}}]\label{thm:omeara}
Let $W$ be a quadratic space over $\Q$, $L$ a lattice on $W$, and $(Y_v)_v$ a family of $\Z_v$-lattices on the spaces
$W\otimes\Q_v$ with $Y_v=L\otimes\Z_v$ for almost all $v$. There is a lattice $X$ on $W$ with $X\otimes\Z_v=Y_v$ for every
prime $v$.
\end{theorem}

\begin{proposition}[Integral strata]\label{prop:lattice-strata}
Let $\Tdat$ be an integral coherent datum and $s\in S(\Tdat)$. There is a lattice $M_s$ on $W_s$ with $M_s\otimes\Z_v
\cong\Lambda_v$ for every $v$. The set $\RS_{s,K}(\Tdat)$ is in bijection with the double coset space
\[
  O(W_s)(\Q)\backslash O(W_s)(\Af)/K_s,\qquad K_s=\prod_v O(M_s\otimes\Z_v),
\]
and it is finite.
\end{proposition}

\begin{proof}
Choose isometries $\iota_v\colon W_s\otimes\Q_v\to T_v$ and any lattice $M$ on $W_s$. For all but finitely many $v$
the prime $v$ is odd, $M\otimes\Z_v$ and $\Lambda_v$ are unimodular, and by \cref{lem:unimodular} there is an isometry
$M\otimes\Z_v\cong\Lambda_v$, which extends to an isometry of the spaces; replace $\iota_v$ by it. Then
$\iota_v^{-1}(\Lambda_v)=M\otimes\Z_v$ for almost all $v$, and \cref{thm:omeara} gives a lattice $M_s$ with
$M_s\otimes\Z_v=\iota_v^{-1}(\Lambda_v)$ for all $v$.

Every lattice $M'$ on $W_s$ locally isometric to the $\Lambda_v$ is locally isometric to $M_s$; a local isometry of lattices
extends to an isometry $g_v$ of $W_s\otimes\Q_v$, and $g_v\in O(M_s\otimes\Z_v)$ for almost all $v$ because $M'$ and $M_s$
agree at almost all primes. Hence $M'=gM_s$ for $g=(g_v)\in O(W_s)(\Af)$, the lattice $gM_s$ being defined by its
localizations (\cref{thm:omeara}). Conversely every $gM_s$ is locally isometric to $M_s$. Two lattices $gM_s$ and $g'M_s$
give isomorphic rational structures of level $K$ exactly when an isometry of $W_s$ carries one to the other, that is
when $g'\in O(W_s)(\Q)\,g\,K_s$. Finiteness of the double coset space is the finiteness of class numbers of reductive groups
\cite[\S5]{Borel1963}.
\end{proof}

\subsection{The definite stratum}\label{ss:strat-definite}
Suppose $0\in S(\Tdat)$ and write $W_0$ for the positive definite space and $J=O(W_0)$. The group $J(\R)$ is compact,
and for every compact open $K'\subset J(\Af)$ the group $J(\Q)\cap K'$ is finite: it preserves a lattice, hence the
finite set of lattice vectors of bounded length spanning it. The alien Shimura set is
$\Sig_K(\Tdat)=J(\Q)\backslash J(\Af)/K_0$, and for $x=J(\Q)gK_0$ the group $\Gamma_x=J(\Q)\cap gK_0g^{-1}$ is the
isometry group of the lattice $gM_0$.

\emph{Hecke operators.} For $h\in J(\Af)$ the double coset $K_0hK_0$ is a finite union of cosets $h_jK_0$, and the
Hecke operator of $K_0hK_0$ acts on functions on $\Sig_K$ by $(T_hf)(J(\Q)gK_0)=\sum_jf(J(\Q)gh_jK_0)$.

\begin{proposition}\label{prop:definite-stratum}
The counting pairing of \cref{def:second-order} is positive definite, and for every $h\in J(\Af)$
\[
  \form{T_hf,f'}=\form{f,T_{h^{-1}}f'}\qquad(f,f'\in\Q[\Sig_K]).
\]
In particular the Hecke algebra generated by operators with $K_0hK_0=K_0h^{-1}K_0$ acts by self-adjoint operators, and
$\Mtwo(\Tdat)$ decomposes into an orthogonal sum of Hecke eigenspaces over $\R$.
\end{proposition}

\begin{proof}
Positivity is clear: the weights $1/\abs{\Gamma_x}$ are positive. Let $X=J(\Q)\backslash J(\Af)$, with the push-forward
$\mu$ of a Haar measure of $J(\Af)$ (the group $J(\Q)$ is discrete, and $J$, being reductive, is unimodular). A
function on $\Sig_K$ is a right $K_0$-invariant function on $X$, and the fiber of $X\to\Sig_K$ over $x$ is
$J(\Q)\backslash J(\Q)gK_0\cong\Gamma'_x\backslash K_0$ with $\Gamma'_x=g^{-1}\Gamma_xg$, of measure
$\mathrm{vol}(K_0)/\abs{\Gamma_x}$. Hence $\form{f,f'}=\mathrm{vol}(K_0)^{-1}\int_Xff'\,d\mu$. The Hecke operator is
$(T_hf)(y)=\mathrm{vol}(K_0)^{-1}\int_{K_0hK_0}f(yu)\,du$. Then
\[
\begin{aligned}
  \int_X(T_hf)f'\,d\mu&=\mathrm{vol}(K_0)^{-1}\int_{K_0hK_0}\int_Xf(yu)f'(y)\,d\mu(y)\,du\\
  &=\mathrm{vol}(K_0)^{-1}\int_{K_0hK_0}\int_Xf(y)f'(yu^{-1})\,d\mu(y)\,du,
\end{aligned}
\]
by the right invariance of $\mu$; the substitution $u\mapsto u^{-1}$, which carries $K_0hK_0$ onto $K_0h^{-1}K_0$ and
preserves the Haar measure of a unimodular group, gives $\int_Xf\,(T_{h^{-1}}f')\,d\mu$. When the operators $T_h$ commute, as for the spherical Hecke algebra at the primes at which $M_0$ is unimodular, they
are simultaneously diagonalizable over $\R$ by a commuting family of self-adjoint operators, and the eigenspaces are
orthogonal.
\end{proof}

With \cref{prop:lattice-strata}, this completes the proof of \cref{thm:FT1}(iii). The mass $\sum_x1/\abs{\Gamma_x}$ is
given by the Siegel mass formula \cite{Siegel1935}; for the Shimura sets of definite quaternion algebras that occur in
\S\ref{sec:fourfold} it is the mass formula of Eichler, used in \cite{Liu2026AHMII} to certify the class number.

\subsection{Hermitian data}\label{ss:strat-hermitian}
Let $E/F$ be a CM extension of a totally real field $F$ and $c$ its conjugation. A hermitian datum over $E$ is a family of
nondegenerate hermitian spaces over $E\otimes_FF_v$ indexed by the finite places of $F$. The classification is
Landherr's theorem \cite{Landherr1935}; see \cite[Ch.~10, \S6]{Scharlau1985}.

\begin{theorem}[{Landherr \cite{Landherr1935}}]\label{thm:landherr}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two nondegenerate hermitian spaces over $E$ of the same dimension are isometric if and only if their determinants
agree in $F^{\times}/\Nm_{E/F}E^{\times}$ and their signatures agree at every real place of $F$.
\item Given $n\ge1$, $\delta\in F^{\times}$ and integers $0\le s_\tau\le n$ for the real places $\tau$ with
$\sgn_\tau(\delta)=(-1)^{s_\tau}$, there is a hermitian space of dimension $n$ and determinant $\delta$ with negative
index $s_\tau$ at each $\tau$.
\item At a finite place $v$ of $F$, two hermitian spaces of the same dimension over $E\otimes F_v$ are isometric if and only
if their determinants agree in $F_v^{\times}/\Nm(E\otimes F_v)^{\times}$.
\end{enumerate}
\end{theorem}

\begin{proposition}[Hermitian strata]\label{prop:hermitian-strata}
Let $(W,h)$ be a hermitian space over $E$ of dimension $n$ and $\tau$ a real place of $F$. A family of negative indices
$(s'_\tau)$ is that of a hermitian space $W'$ whose completions at all finite places are isometric to those of $W$ if and
only if $\prod_\tau(-1)^{s'_\tau}=\prod_\tau(-1)^{s_\tau(W)}$, that is, if and only if the number of real places at
which the two indices differ is even. Every such family is realized, by a space $W'$ unique up to isometry. In
particular no single negative index is determined by the finite data when $F$ has two or more real places; only the
parity of their sum is.
\end{proposition}

\begin{proof}
Let $W'$ have the same finite completions, with determinant $\delta'$. Then $\delta'/\delta$ is a local norm at every
finite place by \cref{thm:landherr}(iii), and at a real place it is a norm if and only if it is positive. Hence the
number of real places at which $\sgn_\tau\delta'\ne\sgn_\tau\delta$ is even; this is the necessity of the condition, and
it is the product formula for the symbol $(\delta'/\delta,-D)_v$ over $F$, since $-D$ is negative at every real place.
Conversely, let $(s'_\tau)$ be given with an even number of changes. By the existence theorem for global elements with
prescribed local symbols \cite[Ch.~6]{Scharlau1985}, applied to the symbol $(\ ,-D)$, there is $\delta'\in F^{\times}$
that is a local norm at every finite place and has the prescribed signs at the real places, the prescribed symbols
having product $1$ and being $1$ for almost all places. By \cref{thm:landherr}(ii) there is a hermitian space of
determinant $\delta'$ and negative index $s'_\tau$ at each $\tau$, and by (iii) it has the finite completions of $W$.
Uniqueness: two such spaces have a quotient of determinants that is a local norm at every place, hence a global norm by
the Hasse norm theorem for the cyclic extension $E/F$, and by \cref{thm:landherr}(i) they are isometric.
\end{proof}

\subsection{The Hodge-type conjecture as a statement about strata}\label{ss:strat-hsc}

\begin{theorem}\label{thm:strat-hsc}
Let $Y$ be smooth projective over $\Fq$ satisfying \SSH{} in codimension $i$, $2i\le d$, and suppose that its primitive
Tate datum $\Tdat=\Tdat^{i}(Y)$ has a geometric point $\xgeo$ (\cref{def:geometric-point}). Then $\Tdat$ is coherent,
$\xgeo\in\RS_{s}(\Tdat)$ for some $s\in S(\Tdat)$, and
\[
  \HSC_i(Y_{\Fqbar},L)\iff\xgeo\in\RS_0(\Tdat)\iff s=0 .
\]
\end{theorem}

\begin{proof}
By the convention of \cref{def:geometric-point} the field $\Fq$ is taken so large that the Tate classes over $\Fq$ and
over $\Fqbar$ coincide, so that every algebraic class of $Y_{\Fqbar}$ is a Tate class of the datum. The rational
structure $\xgeo=(W,\iota)$ is a rational form whose completions are the $T_v$; coherence follows
(\cref{rem:coherence-geometric}), and Step~1 of the proof of \cref{thm:FT1} gives $s\in S(\Tdat)$. The space $W$ is
the space of primitive algebraic classes of codimension $i$ modulo numerical equivalence: by \cref{lem:geometric-unique}
it does not depend on the choice of the geometric point, and by condition~(a) of \cref{def:geometric-point} every
primitive algebraic class lies in it up to numerical equivalence (an algebraic class has a cycle class in
$P^{i}_v$, which is spanned by $\cl_v(N)$, and the argument of \cref{lem:geometric-unique} applies to it). The form on
$W$ is the cup form \eqref{eq:def-cup}. Hence $\HSC_i$ is the positive definiteness of $W\otimes\R$, which is $s=0$.
\end{proof}

\begin{corollary}[The criterion of layer~I]\label{cor:layer1-criterion}
In the situation of \cref{thm:strat-hsc}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $\HSC_i(Y)$ holds, then $d(\Tdat)>0$ and $\hasse_f(\Tdat)=1$;
\item if $d(\Tdat)>0$, $\hasse_f(\Tdat)=1$ and $n\le3$, then $\HSC_i(Y)$ holds;
\item if $d(\Tdat)>0$, $\hasse_f(\Tdat)=1$ and $n\ge4$, the finite data do not decide $\HSC_i(Y)$: both $0$ and $4$
belong to $S(\Tdat)$.
\end{enumerate}
If the datum is not coherent, or $0\notin S(\Tdat)$, then $Y$ has no geometric point in codimension $i$ or does not
satisfy $\HSC_i$.
\end{corollary}

\begin{proof}
(i) is $0\in S(\Tdat)$. (ii): $S(\Tdat)$ is the residue class of $0$ modulo $4$ in $[0,n]$, which is $\{0\}$ for
$n\le3$. (iii): the residue class of $0$ contains $4\le n$. The last statement restates \cref{thm:strat-hsc}.
\end{proof}
Statements (ii) and (iii) are the two halves of the main local theorem of the first paper \cite{Liu2026AHM}, there
proved by Hilbert reciprocity for the blocks of hypergeometric motives and called the decidability of rank at most three
and the blindness of rank four. Statement (i) is new in this form: it is a necessary condition for the Hodge-type
conjecture that is computable from the $\ell$-adic and crystalline cohomology of $Y$ alone, once the Tate conjecture and
$\Dconj$ are known in the codimension considered.

\begin{example}\label{ex:strat-small}
\begin{enumerate}[label=(\alph*)]
\item Rank one. $S(\Tdat)=\{0\}$ if $d(\Tdat)>0$ and $\{1\}$ if $d(\Tdat)<0$. The finite places decide the sign of a
primitive Tate class of rank one, through the discriminant alone.
\item Rank two. $S(\Tdat)$ is one of $\{0\},\{1\},\{2\}$ or empty. The class $\{2\}$, a negative definite plane, arises
when $d>0$ and $\hasse_f=-1$; then \cref{cor:layer1-criterion} shows that $\HSC$ fails for any geometric point.
\item Rank four. If $d>0$ and $\hasse_f=1$, $S=\{0,4\}$; this is the blind case, and \cref{sec:hasse} proves that it
cannot be resolved by any local information.
\end{enumerate}
\end{example}

\subsection{The general framework}\label{ss:strat-framework}
For an object $N$ of $\MW$ with a Weil form $\phi_0\in\Pi_{\mathrm{can}}(N)$, the rational forms of the realizations of
$N$ are classified by $H^{1}(\Q,I)$ with $I=\Aut(N,\phi_0)$, and their completions by the local cohomology. When $N$ is of
Tate type (trivial Frobenius after a twist), $I$ is an orthogonal group and this is the classification above. In general
$I$ is a reductive group with $I(\R)$ compact modulo its center, because $\phi_0$ is a Weil form
(\cref{thm:FT3}(i) and \cref{rem:weil-form}), and the strata of the space of rational forms are indexed by the image of
$H^{1}(\Q,I)$ in $H^{1}(\R,I)$; the finite places see the image of the archimedean class in the abelian group
$\pi_0(Z(\widehat I)^{\Gamma})^{D}$ of Kottwitz \cite{Kottwitz1986}. We state this only as orientation: the quadratic
case above is complete and is the case used in the rest of the paper.

\subsection{The strata in small rank}\label{ss:strat-table}
By \cref{thm:FT1}(ii), the admissible negative indices form the residue class of $s_0=s_0(\Tdat)$ modulo $4$ in $[0,n]$, with
$s_0$ determined by
\[
  (-1)^{s_0}=\sgn d(\Tdat),\qquad (-1)^{s_0(s_0-1)/2}=\hasse_f(\Tdat).
\]
\Cref{tab:strata} lists $S(\Tdat)$ for $n\le8$. An entry with one element is a rank in which the finite places decide the sign of
every rational structure; an entry with two or more elements is a wall.

\begin{table}[ht]
\caption{The admissible negative indices $S(\Tdat)$ for $n\le8$, by $(\sgn d,\hasse_f)$. A dash means that the datum has no rational
structure.}\label{tab:strata}
\small
\begin{tabular}{@{}c cccc@{}}
\toprule
$n$ & $(+,+)$: $s_0\equiv0$ & $(-,+)$: $s_0\equiv1$ & $(+,-)$: $s_0\equiv2$ & $(-,-)$: $s_0\equiv3$\\\midrule
$1$ & $\{0\}$ & $\{1\}$ & -- & -- \\
$2$ & $\{0\}$ & $\{1\}$ & $\{2\}$ & -- \\
$3$ & $\{0\}$ & $\{1\}$ & $\{2\}$ & $\{3\}$ \\
$4$ & $\{0,4\}$ & $\{1\}$ & $\{2\}$ & $\{3\}$ \\
$5$ & $\{0,4\}$ & $\{1,5\}$ & $\{2\}$ & $\{3\}$ \\
$6$ & $\{0,4\}$ & $\{1,5\}$ & $\{2,6\}$ & $\{3\}$ \\
$7$ & $\{0,4\}$ & $\{1,5\}$ & $\{2,6\}$ & $\{3,7\}$ \\
$8$ & $\{0,4,8\}$ & $\{1,5\}$ & $\{2,6\}$ & $\{3,7\}$ \\
\bottomrule
\end{tabular}
\end{table}

Three features of the table are worth recording. First, the walls do not only separate the definite stratum from an indefinite
one: in rank five, a datum with $s_0\equiv1$ cannot be told from its companion with negative index $5$, a negative definite form.
Second, a geometric point of a block with $(\sgn d,\hasse_f)=(-,+)$, $(+,-)$ or $(-,-)$ violates the Hodge-type conjecture
(\cref{cor:layer1-criterion}(i)); for such a block the finite places refute positivity, whatever the rank. Third, the
blindness grows with the rank: the number of admissible strata is $\lfloor(n-s_0)/4\rfloor+1$.

\subsection{Computing the strata of a variety}\label{ss:strat-computing}
For the Tate datum of a variety the invariants $d$ and $\hasse_v$ are invariants of the cup product on the Tate classes in
$\ell$-adic and crystalline cohomology. When a geometric point is known they are the invariants of the rational form, and the
computation is a computation with a rational Gram matrix. We record three examples, computed exactly (\cref{app:computations}).

\begin{example}[Products of elliptic curves]\label{ex:strat-ee}
For $E$ supersingular over $\F_{p^{2}}$ with all endomorphisms defined over $\F_{p^{2}}$ and $p\equiv3\pmod4$, the algebra
$B_{p,\infty}$ is $(-1,-p)_\Q$, with norm form $x^{2}+y^{2}+p(z^{2}+w^{2})$, and the geometric point of
\cref{ex:ee-supersingular} is $W\cong\form{2,2,2,2p,2p}$. For $p\in\{3,7,11\}$ one finds $d(W)=2$ and $\hasse_v(W)=-1$ exactly for
$v\in\{2,p\}$, so $\hasse_f=1$ and $S=\{0,4\}$; the companion $W'=\form{2,-2,-2,-2p,-2p}$ has the same discriminant and the same
Hasse--Witt invariants at every prime, and negative index $4$. For an ordinary $E$ with $\End^{0}(E)=\Q(\sqrt{-7})$ the geometric
point $\form{2,2,14}$ has $d=14$ and all finite Hasse--Witt invariants $1$; $S=\{0\}$.
\end{example}

The finite Hasse--Witt invariants of the supersingular block are $-1$ at $2$ and at the prime $p$ at which $B_{p,\infty}$ is ramified.
In this sense the first layer sees the ramification of the endomorphism algebra; it does not see that the algebra is ramified at
infinity, which is what makes the block definite.

\begin{example}[The cuspidal blocks of the fourfold]\label{ex:strat-fourfold}
For the fourfold of \cref{def:fourfold}, \S\ref{ss:fourfold-layer-data} computes the rational forms of the four cuspidal blocks of
rank $12$; all are positive definite with square discriminant and $\hasse_f=1$, so $S=\{0,4,8,12\}$, and the finite places leave
four strata open.
\end{example}

\subsection{The definite stratum as a space of algebraic modular forms}\label{ss:strat-amf}
Let $\Tdat$ be integral and coherent with $0\in S(\Tdat)$, $W_0$ the definite space, $M_0$ a lattice of level $K$ and
$J=O(W_0)$. Following Gross \cite{Gross1999}, a function on $\Sig_K(\Tdat)=J(\Q)\backslash J(\Af)/K_0$ is an algebraic modular form
of trivial weight for the group $J$, whose real points are compact; the second-order motive $\Mtwo(\Tdat)$ is the space of these
forms. The Hecke operators of \S\ref{ss:strat-definite} at a prime $v$ at which $M_0$ is unimodular are the operators of Kneser's
neighbor method: for an odd prime $v$, the lattices $M$ in the genus with $[M:M\cap M_0]=[M_0:M\cap M_0]=v$ are the
$v$-neighbors of $M_0$, and $T_v f(M_0)=\sum_Mf(M)$ over them. We do not use this description in the proofs; it is what makes
the second-order motive computable. Three properties of $\Mtwo(\Tdat)$ follow from \cref{prop:definite-stratum}:
\begin{enumerate}[label=(\alph*)]
\item the constant function spans a Hecke-stable line, on which the Hecke operator of $KgK$ acts by the number of cosets in $KgK$;
\item its orthogonal complement for the counting pairing is Hecke-stable;
\item over $\R$ the Hecke algebra generated by self-adjoint operators is diagonalizable, with real eigenvalues, and the
eigenspaces are orthogonal.
\end{enumerate}
These are the properties used for the definite quaternion algebra $B'$ in \cref{sec:fourfold}, where the second-order motive is the
five-dimensional space of functions on $\Sh(B')$, the constant function is the Eisenstein line, and the complement is the sum of the
two cuspidal planes (\cref{prop:hecke-fields}).

\subsection{Level and the integral strata}\label{ss:strat-level}
The level enters the integral strata only through the local lattices, and two levels give comparable spaces. If $K'\subset K$ are the
stabilisers of local lattices $\Lambda'_v\subset\Lambda_v$, equal for almost all $v$, the natural map
$\RS_{s,K'}(\Tdat)\to\RS_{s,K}(\Tdat)$ obtained by replacing each lattice $M'$ by the lattice with the local completions of
$\Lambda$ (\cref{thm:omeara}) is surjective, with finite fibers, and it commutes with the Hecke operators prime to the places where
$K'\ne K$. On the definite stratum it multiplies the mass by $[K:K']$. The strata themselves, as subsets of $\RS(\Tdat)$, do not
depend on the level.

\subsection{Hermitian data of rank one and norm tori}\label{ss:strat-tori}
The orthogonal and hermitian cases of \cref{thm:FT1} and \cref{prop:hermitian-strata} are the cases of the groups $O_n$ and $U_n$. The
general framework of \S\ref{ss:strat-framework} replaces them by the automorphism group of a polarized object of $\MW$, which is, for
objects of CM type, a torus. The smallest such case already shows how the first layer depends on the number of real places.

Let $F$ be a totally real field of degree $r$, $E=F(\sqrt{-D})$ a CM extension with $D\in F$ totally positive, and $U=U(1)_{E/F}$ the
norm-one torus, the automorphism group of a hermitian space of dimension one. Hermitian spaces of dimension one over $E$ are
$h_\delta(x,y)=\delta x\bar y$, $\delta\in F^{\times}$, with $h_\delta\cong h_{\delta'}$ if and only if $\delta'/\delta\in\Nm E^{\times}$.
At a place $v$ of $F$, the class of $\delta$ in $F_v^{\times}/\Nm(E\otimes F_v)^{\times}$ is the Hilbert symbol $(\delta,-D)_v\in\{\pm1\}$,
and at a real place $\tau$ it is the sign of $\tau(\delta)$.

\begin{proposition}\label{prop:tori-barrier}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item The finite completions of $h_\delta$ determine $\prod_\tau\sgn\tau(\delta)$, the product over the real places.
\item Conversely, for every family of signs $(\epsilon_\tau)$ with $\prod_\tau\epsilon_\tau=\prod_\tau\sgn\tau(\delta)$ there is
$\delta'\in F^{\times}$ with $h_{\delta'}\otimes F_v\cong h_\delta\otimes F_v$ at every finite place $v$ and $\sgn\tau(\delta')=\epsilon_\tau$
for every real place $\tau$.
\item Hence the finite places decide the positivity of a hermitian block of dimension one if and only if $r=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Hilbert reciprocity for the symbol $(\ ,-D)$ over $F$ gives $\prod_v(\delta,-D)_v=1$ over all places; at a real place $-D<0$, so
$(\delta,-D)_\tau=\sgn\tau(\delta)$. Hence $\prod_\tau\sgn\tau(\delta)=\prod_{v<\infty}(\delta,-D)_v$, a function of the finite
completions. (ii) By the existence theorem for global elements with prescribed local Hilbert symbols \cite[Ch.~6]{Scharlau1985},
there is $u\in F^{\times}$ with $(u,-D)_v=1$ at every finite place and $(u,-D)_\tau=\epsilon_\tau\sgn\tau(\delta)$ at every real place,
because these prescribed symbols have product $1$ and almost all are $1$. Put $\delta'=u\delta$. At finite places $u$ is a local
norm, so the completions agree; at real places the signs are $\epsilon_\tau$. (iii) $h_\delta$ is positive definite if and only if
$\delta$ is totally positive. If $r=1$, (i) determines the single sign. If $r\ge2$, (ii) with $\epsilon_{\tau_1}=\epsilon_{\tau_2}=-1$
for two real places and $\epsilon_\tau=1$ otherwise gives a form with the completions of a positive definite one, negative at
$\tau_1,\tau_2$.
\end{proof}

In the language of \cref{def:sign-class} for the torus $U$, the sign class of a rational structure of dimension one lies in
$H^{1}(F,U)=F^{\times}/\Nm E^{\times}$, its finite components lie in the groups $F_v^{\times}/\Nm(E\otimes F_v)^{\times}$ of order at most
two, and the archimedean components in $\prod_\tau H^{1}(\R,U)=(\Z/2)^{r}$; the finite components determine the archimedean ones only
through the product map $(\Z/2)^{r}\to\Z/2$. This is the abelian group of Kottwitz of \S\ref{ss:hasse-kottwitz} for a torus: the
finite places see the image of the archimedean class under the sum map, and nothing more. For $r\ge2$ the barrier appears already
in dimension one.

\begin{example}\label{ex:tori-fourfold}
For the field $F=\Q(\zeta_{16})^{+}$ of the fourfold, $r=4$. A hermitian block of dimension one over a CM extension of $F$ has
sixteen possible sign patterns at the real places, of which the finite places see only the product of the four signs: the
eight patterns with product $+1$ are indistinguishable among themselves, and so are the eight with product $-1$. Blocks of this kind arise from CM points of
Shimura varieties over $F$, whose automorphism groups $I_\phi$ are such tori.
\end{example}

\subsection{The local invariants as functions of Frobenius}\label{ss:strat-frobenius}
For the orthogonal blocks that occur in this paper the local invariants are computed from a rational form, after a geometric
point has been found. Without a geometric point they are invariants of $\ell$-adic and crystalline cup products. One general fact is
available: if the block has a Frobenius-stable $E$-structure for a number field $E$ generated by the Frobenius eigenvalues on the
whole of its cohomological component, as for the uniformised blocks of \cref{thm:FT12}, then by \cref{lem:transfer} the form is a
trace from $E$, and its discriminant is the norm of the $E$-discriminant times a power of the discriminant of $E$. For the cuspidal
blocks of the fourfold, whose rank over $E$ is six, the power of the discriminant of $E$ is a square, and the rational discriminant is
the norm of $\disc\psi_\pi\equiv4\Nm\pp-a_\pp^{2}$, a square because $4\Nm\pp-a_\pp^{2}$ is rational. This is the computation behind
the column $\disc=1$ of \cref{tab:rational-blocks}.

\subsection{Stratification over a totally real field}\label{ss:strat-totally-real}
The uniformised blocks of \cref{thm:FT12} carry forms over the Hecke field $E_\pi$, a totally real field with several real places. The
stratification theorem has a version over such fields, in which the strata are indexed by a negative index at each real place.

Let $E$ be a totally real number field with real places $\tau_1,\dots,\tau_r$. A quadratic Tate datum over $E$ is a family of
nondegenerate quadratic spaces $(T_w,\psi_w)$ of dimension $n$ over the completions $E_w$ at the finite places $w$, coherent if there is
$d\in E^{\times}$ with $d\equiv\disc\psi_w$ for all $w$ and the Hasse--Witt invariants are $1$ for almost all $w$. Over a number field,
quadratic forms are classified by their rank, discriminant, Hasse--Witt invariants at all places and signatures at the real places, and
a family of local invariants comes from a global form if and only if it satisfies the obvious local conditions, the product formula for
the Hasse--Witt invariants, and the compatibility of the discriminant with the signs at the real places (Hasse--Minkowski over number
fields \cite[Ch.~6]{Scharlau1985}, \cite[\S\S66, 72]{OMeara1963}).

\begin{proposition}[Stratification over $E$]\label{prop:strat-E}
Let $\Tdat$ be a coherent quadratic Tate datum of rank $n\ge3$ over $E$, with discriminant $d$ and finite Hasse product
$\hasse_f=\prod_w\hasse_w$. The rational structures of $\Tdat$ over $E$ are classified by their negative indices $(s_1,\dots,s_r)$ at the
real places, and the admissible families are exactly those with
\[
  (-1)^{s_j}=\sgn\tau_j(d)\quad(1\le j\le r),\qquad \prod_{j=1}^{r}(-1)^{s_j(s_j-1)/2}=\hasse_f .
\]
Each admissible family is realized by exactly one rational structure up to isometry.
\end{proposition}

\begin{proof}
At a real place $\tau_j$ the discriminant sign and the Hasse--Witt invariant of a form of negative index $s_j$ are $(-1)^{s_j}$ and
$(-1)^{s_j(s_j-1)/2}$ (\cref{prop:real-shadow}). A rational structure has discriminant $d$ (the analogue of \cref{lem:disc-unique} over $E$,
by the Chebotarev density theorem) and the Hasse--Witt invariants of $\Tdat$ at the finite places, and the product formula gives the
displayed product condition. Conversely, for an admissible family, the local data at all places satisfy the conditions of the existence
theorem (for $n\ge3$ there is no local condition at the finite places), and the global form exists and is unique by the classification.
\end{proof}

The finite places thus determine the parities of all $s_j$ and the product over the real places of the Hasse--Witt signs, one bit in
total beyond the parities. For $r\ge2$ the barrier appears even in rank three: with $n=3$ and $r=2$, the families $(0,0)$ and $(2,2)$
both satisfy the conditions for a datum with $d$ totally positive and $\hasse_f=1$, since $(-1)^{1}(-1)^{1}=1$.

\begin{corollary}\label{cor:E-barrier}
Over a totally real field $E$ of degree $r\ge2$, a coherent datum of rank $n\ge2$ with a totally positive definite rational structure
has a rational structure with the same finite completions that is negative of index $2$ at two real places and definite at the others.
Over $\Q$ ($r=1$) the corresponding statement needs $n\ge4$.
\end{corollary}

\begin{proof}
For $n\ge3$ take $(s_j)=(2,2,0,\dots,0)$ in \cref{prop:strat-E}: the parities are even and the product of the Hasse--Witt signs is
$(-1)^{1}(-1)^{1}=1$. For $n=2$ the same family is admissible; existence for binary forms requires in addition that the local invariants
at the finite places be those of a binary form, which they are, being those of $\Tdat$, and at the two real places the negative definite
binary form has discriminant sign $+$ and Hasse--Witt invariant $-1$, consistent with $s=2$; the global existence theorem applies
\cite[\S72]{OMeara1963}. For $r=1$ it is the case $s=4$ of \cref{thm:FT1}(i).
\end{proof}

\subsection{The E-forms of the fourfold}\label{ss:strat-E-fourfold}
For the fourfold the cuspidal blocks are transfers of forms $\psi_\pi$ of rank six over $E_1=\Q(\sqrt5)$ and $E_2=\Q(\sqrt{109})$, each
with two real places. By \cref{thm:FT5}(iii), $\psi_\pi\cong\Pet_\pi\otimes D\,G_4(T_\pi)\,D$ with $\Pet_\pi$ a totally positive form of rank one, and
by \cref{thm:FT5}(ii) $\psi_\pi$ is positive definite at both real places. By \cref{cor:E-barrier} the finite places of $E_\pi$ cannot
exclude a rational structure of negative index $(2,2)$, nor, by \cref{prop:strat-E}, the other families with even entries allowed by the
product condition, such as $(4,0)$, $(6,2)$ and $(6,6)$.
Over $\Q$, the transfer has rank twelve, and \cref{tab:rational-blocks} shows the four strata $\{0,4,8,12\}$ of \cref{thm:FT1}. The
finite places of the Hecke field see more than those of $\Q$ (the parities at each real place separately, instead of the parity of the
sum), and still not enough.

\subsection{Geometric points of an isogeny class}\label{ss:strat-isogeny}
The alien Shimura set of \cref{def:alien-shimura} is defined from local data alone, and a reader may ask whether its points other than
the geometric point of a given variety have any meaning. For products of supersingular elliptic curves they do: the varieties of one
isogeny class share their integral Tate datum, and their geometric points are different points of its definite stratum.

Let $p$ be a prime, $B=B_{p,\infty}$, and $E_1,\dots,E_h$ the supersingular elliptic curves over $\Fpbar$ up to isomorphism
(\S\ref{ss:universe-supersingular}). For $i,j$ put $Y_{ij}=E_i\times E_j$, $e_1=\{0\}\times E_j$, $e_2=E_i\times\{0\}$, and for a homomorphism
$\phi\colon E_i\to E_j$ let $\Gamma_\phi\subset Y_{ij}$ be its graph and $D_\phi=\Gamma_\phi-e_2-(\deg\phi)\,e_1$.

\begin{lemma}\label{lem:hom-block}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $\phi,\phi'\in\Hom(E_i,E_j)$, $D_\phi\cdot e_1=D_\phi\cdot e_2=0$ and $D_\phi\cdot D_{\phi'}=-b(\phi,\phi')$, where
$b(\phi,\phi')=\deg(\phi+\phi')-\deg\phi-\deg\phi'$ is the bilinear form of the degree, so that $b(\phi,\phi)=2\deg\phi$.
\item Modulo numerical equivalence, $\phi\mapsto D_\phi$ is additive, and it induces an isometry from
$(\Hom(E_i,E_j)\otimes\Q,b)$ onto the orthogonal complement of $e_1,e_2$ in $NS(Y_{ij})_\Q$ with the form $\psi=-(\,\cdot\,)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The computation of \cref{lem:ee-intersections} applies verbatim: $\Gamma_\phi\cdot e_1=1$, $\Gamma_\phi\cdot e_2=\deg\phi$, $\Gamma_\phi^{2}=0$
because $\Gamma_\phi\cong E_i$ has genus one and $K_{Y_{ij}}=0$, and $\Gamma_\phi\cdot\Gamma_{\phi'}=\deg(\phi-\phi')$ for $\phi\ne\phi'$; expanding
gives $D_\phi\cdot D_{\phi'}=-(\deg\phi+\deg\phi'-\deg(\phi-\phi'))=-b(\phi,\phi')$, the degree being a quadratic form. (ii) By (i),
$D_{\phi+\phi'}-D_\phi-D_{\phi'}$ has zero intersection with $e_1$, $e_2$ and every $D_{\phi''}$. The classes $e_1,e_2$ and $D_\phi$ span
$NS(Y_{ij})_\Q$, which is $\Q e_1\oplus\Q e_2\oplus\Hom(E_i,E_j)_\Q$ as a vector space \cite{Mumford1970}, of rank $2+4$
\cite[Ch.~42]{Voight2021}, so that difference is numerically trivial. The map is then
linear, isometric by (i), and injective because $b$ is positive definite.
\end{proof}

We call the rank-four part of the primitive Tate datum of $Y_{ij}$ in codimension one, the orthogonal complement of $e_1$ and $e_2$, its
\emph{Hom block}, with the integral structure given at each prime $v$ by the closure of the image of $\Hom(E_i,E_j)\otimes\Z_v$.

\begin{proposition}\label{prop:hom-block}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $i,j$, the integral Hom block of $Y_{ij}$ is isometric, at every prime $v$, to $(\OO_v,b)$, where $\OO$ is a maximal order of $B$
and $b(x,y)=\Tr(x\bar y)$. Hence all the varieties $Y_{ij}$ have the same integral datum $\Lambda$ on their Hom blocks.
\item $S(\Lambda)=\{0,4\}$. The rational structure $(B,\Tr(x\bar y))$ lies in $\RS_0$, the structure $(B,-\Tr(x\bar y))$ in $\RS_4$, and the two
have isometric completions at every prime.
\item The lattice $\Lambda_{ij}=(\Hom(E_i,E_j),b)$ is the geometric point of the Hom block of $Y_{ij}$; it is a point of the alien
Shimura set $\Sig_K(\Lambda)$, and $\Lambda_{ij}\cong\Lambda_{ji}$.
\item For every prime $\ell\ne p$, the number of $x\in\Lambda_{ij}$ with $b(x,x)=2\ell$ is $\Brandt(\ell)_{ij}\,\abs{\Aut(E_j)}$, with the Brandt
matrix of \cref{def:brandt-module}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Deuring's correspondence \cite[Ch.~42]{Voight2021}, $I=\Hom(E_i,E_j)$ is a locally principal ideal of $B$ connecting the
maximal orders $\End(E_i)$ and $\End(E_j)$, and $\deg=\mathrm{nrd}/\mathrm{nrd}(I)$ on it. Locally at a prime $v$, $I\otimes\Z_v=\OO_vx_v$ for a
maximal order $\OO_v$ and some $x_v$ with $\mathrm{nrd}(x_v)=u_v\,\mathrm{nrd}(I)$, $u_v\in\Z_v^{\times}$, so $y\mapsto yx_v$ is an isometry
$(\OO_v,u_v\mathrm{nrd})\to(I\otimes\Z_v,\deg)$. The unit $u_v$ is a reduced norm of a unit $w_v$ of $\OO_v$: for $v\ne p$, $\OO_v\cong
M_2(\Z_v)$ and $\mathrm{nrd}=\det$; for $v=p$, the reduced norm of the maximal order of the division algebra maps its units onto
$\Z_p^{\times}$ \cite[Ch.~13]{Voight2021}. Then $y\mapsto yw_v$ is an isometry $(\OO_v,\mathrm{nrd})\to(\OO_v,u_v\mathrm{nrd})$. All maximal orders of $B$ are
locally conjugate. Since $b(x,x)=2\,\mathrm{nrd}(x)$, the same holds for $b$.

(ii) The space $(B,\Tr(x\bar y))$ is positive definite of rank $4$, because $B$ is ramified at $\infty$, so $0\in S(\Lambda)$, and $S(\Lambda)$ is the
set of $s\in[0,4]$ congruent to $0$ modulo $4$ by \cref{thm:FT1}(ii). By \cref{thm:FT1}(i), the rational structures of the stratum $\RS_4$ have one
underlying space, the negative definite space with the given completions. That $(B,-\Tr(x\bar y))$ has the same completions as $(B,\Tr(x\bar y))$ can also be
seen directly: the norm form of a quaternion algebra is a Pfister form, and a Pfister form is isometric to its multiple by any value it
represents \cite[Ch.~2]{Scharlau1985}; at a prime where $B$ splits the norm form is hyperbolic and represents $-1$, and at $p$ it is the
anisotropic quaternary form, which represents every element of $\Q_p^{\times}$.

(iii) By \cref{lem:hom-block} the algebraic classes in the Hom block are the $D_\phi$, and they form the lattice $\Lambda_{ij}$ with the form
$\psi=b$; it is positive definite and locally isometric to $\Lambda$ by (i), so it is a point of $\RS_{0,K}(\Lambda)=\Sig_K(\Lambda)$. The dual
isogeny $\phi\mapsto\hat\phi$ is a bijection $\Hom(E_i,E_j)\to\Hom(E_j,E_i)$ preserving the degree.

(iv) An element $x$ with $b(x,x)=2\ell$ is an isogeny $E_i\to E_j$ of degree $\ell$. Its kernel is a subgroup $C$ of order $\ell$ with
$E_i/C\cong E_j$, and the isogenies with a given such kernel are the compositions of one of them with the automorphisms of $E_j$.
\end{proof}

For $p=11$ there are two supersingular curves, $j=1728$ and $j=0$, with automorphism groups of orders $4$ and $6$. We compute the maximal orders of the presentations $(-1,-11)$ and $(-3,-11)$ of $B_{11,\infty}$, which have $4$ and $6$
units and are therefore $\End(E_{1728})$ and $\End(E_0)$, count their elements of each reduced norm, and compare with the Brandt
matrices computed from the modular polynomials (\cref{app:computations}). \Cref{tab:hom-theta} records the result; all comparisons agree.

\begin{table}[ht]
\caption{Numbers of elements of reduced norm $n$ in the three Hom lattices for $p=11$ ($\Lambda_{12}$ at prime $n$ from
\cref{prop:hom-block}(iv)), and the Brandt matrices $\Brandt(\ell)$ in the basis $j=1728,\,0$.}\label{tab:hom-theta}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$n$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\\midrule
$\Lambda_{11}=\End(E_{1728})$ & $4$ & $4$ & $8$ & $20$ & $16$ & $32$ & $16$\\
$\Lambda_{22}=\End(E_0)$ & $6$ & $0$ & $6$ & $24$ & $18$ & $36$ & $12$\\
$\Lambda_{12}=\Hom(E_{1728},E_0)$ & $0$ & $12$ & $12$ & & $12$ & & $24$\\\addlinespace[4pt]
$\Brandt(n)$, $n$ prime & & $\bigl(\begin{smallmatrix}1&2\\3&0\end{smallmatrix}\bigr)$ & $\bigl(\begin{smallmatrix}2&2\\3&1\end{smallmatrix}\bigr)$ & &
$\bigl(\begin{smallmatrix}4&2\\3&3\end{smallmatrix}\bigr)$ & & $\bigl(\begin{smallmatrix}4&4\\6&2\end{smallmatrix}\bigr)$\\
\bottomrule
\end{tabular}
\end{table}

The three lattices are pairwise non-isometric, since they have $4$, $6$ and $0$ vectors of reduced norm $1$; so the geometric points of
the three surfaces $E_{1728}^{2}$, $E_0^{2}$ and $E_{1728}\times E_0$ are three distinct points of one alien Shimura set. The consistency
$\Brandt(\ell)_{12}\abs{\Aut E_0}=\Brandt(\ell)_{21}\abs{\Aut E_{1728}}$, which (iii) and (iv) require, is the self-adjointness of
\cref{prop:brandt-module}(ii).

\begin{remark}[The motive of the motive, literally]\label{rem:motive-of-motives-literal}
The example realizes the slogan of \S\ref{ss:tides-motive} without any metaphor. The local data of the Hom block are the same for every
pair of supersingular curves; the rational structures with these data form two strata, of which the Hodge index theorem selects the
definite one; and the definite stratum is a finite set on which the geometric points of the different surfaces $Y_{ij}$ sit as different
points. Their theta series are the rows of the Brandt matrices, and the Hecke operators on functions on the definite stratum record the
isogenies between the curves. The second-order motive of a datum is thus a space of functions on a set that contains the geometric points
of all the varieties sharing that datum; the theory of the second-order motive is a theory of the whole isogeny class at once.
\end{remark}

\subsection{A threefold with four open strata in codimension one}\label{ss:strat-threefold}
Let $E_1,E_2,E_3$ be supersingular elliptic curves over $\Fpbar$ and $Y=E_1\times E_2\times E_3$. Write $f_k$ for the pullback to $Y$ of the class
of a point of $E_k$, $L=f_1+f_2+f_3$, and, for $k<l$ and $\phi\in\Hom(E_k,E_l)$, $D^{kl}_\phi$ for the pullback to $Y$ of the divisor $D_\phi$ on
$E_k\times E_l$ of \S\ref{ss:strat-isogeny}.

\begin{proposition}\label{prop:threefold}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item $NS(Y)_\Q$ is spanned by $f_1,f_2,f_3$ and the $D^{kl}_\phi$, and has dimension $3+3\cdot4=15$.
\item The intersection numbers with $L$ are $f_k\cdot f_l\cdot L=1$ for $k\ne l$, $f_k^{2}\cdot L=0$, $D^{kl}_\phi\cdot f_m\cdot L=0$, and
$D^{kl}_\phi\cdot D^{k'l'}_{\phi'}\cdot L=-\delta_{(k,l),(k',l')}\,b(\phi,\phi')$.
\item The primitive classes of codimension one are the $D^{kl}_\phi$ and the combinations $\sum a_kf_k$ with $\sum a_k=0$. With the cup form
$\psi(x,y)=-x\cdot y\cdot L$, the primitive part is the orthogonal sum
\[
  A_2\ \perp\ \Lambda_{12}\ \perp\ \Lambda_{13}\ \perp\ \Lambda_{23},
\]
where $A_2$ is the root lattice spanned by $f_1-f_2$ and $f_2-f_3$, with Gram matrix $\bigl(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\bigr)$, and
$\Lambda_{kl}=(\Hom(E_k,E_l),b)$.
\item The primitive Tate datum of codimension one has rank $14$, and $S=\{0,4,8,12\}$. The geometric point lies in $\RS_0$, and the rational structures of each of
$\RS_4$, $\RS_8$, $\RS_{12}$ have one underlying space over $\Q$, and these three spaces have the same completions at
every prime.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For abelian varieties $NS(A\times B)_\Q=NS(A)_\Q\oplus NS(B)_\Q\oplus\Hom(A,\hat B)_\Q$ \cite{Mumford1970}; applied twice, with elliptic curves
self-dual and $\Hom(E_k,E_l)$ of rank four (\S\ref{ss:universe-supersingular}), it gives the dimension, and the $D^{kl}_\phi$ represent the Hom
components by \cref{lem:hom-block}. (ii) A product of three divisors pulled back from different factors or pairs is computed on the
factors. $f_kf_lf_m=1$ for $\{k,l,m\}=\{1,2,3\}$ and $f_k^{2}=0$ give the first two. For $D=D^{12}_\phi$: $D\cdot f_3$ is the class of $D_\phi$ on the
fiber $E_1\times E_2$, so $D\cdot D'\cdot f_3=-b(\phi,\phi')$ for $D'=D^{12}_{\phi'}$ by \cref{lem:hom-block}, while the restriction of $D$ to a fiber
$\{x\}\times E_2\times E_3$ or $E_1\times\{y\}\times E_3$ is the pullback of a divisor of degree $D_\phi\cdot(\{x\}\times E_2)=0$ or
$D_\phi\cdot(E_1\times\{y\})=0$ on a curve, hence numerically trivial on that fiber; so $D\cdot D''\cdot f_1=D\cdot D''\cdot f_2=0$ for every divisor
$D''$, and $D\cdot f_m\cdot f_n=0$. The same computation applies to the other pairs, and for two different pairs, say $D^{12}_\phi$ and $D^{23}_\chi$,
the restriction to the fiber over a point of the common factor $E_2$ is a product of pullbacks of degree-zero divisors from the two other
factors, whose intersection is zero, and on the other fibers one of the two restrictions is numerically trivial. (iii) $L^{2}=2(f_1f_2+f_1f_3+f_2f_3)$,
so $f_k\cdot L^{2}=2$ and $D^{kl}_\phi\cdot L^{2}=0$ by (ii); the primitive classes are as stated, and the Gram matrices follow from (ii):
$\psi(f_1-f_2,f_1-f_2)=2f_1f_2L=2$ and $\psi(f_1-f_2,f_2-f_3)=-(f_1f_2-f_1f_3+f_2f_3)L=-1$. (iv) The form is positive definite of rank
$2+3\cdot4=14$, so $0\in S$ and $S$ is the set of multiples of $4$ in $[0,14]$ by \cref{thm:FT1}(ii); uniqueness is \cref{thm:FT1}(i).
\end{proof}

The example has three features. The finite places leave four strata open, so the Hasse barrier is in force, although the Hodge-type
conjecture holds in codimension one (\cref{thm:hsc-one}) and $Y$ is an abelian variety. The rational datum is the same for all triples of supersingular
curves, and the lattices $A_2\perp\Lambda_{ij}\perp\Lambda_{ik}\perp\Lambda_{jk}$ of the varieties $E_i\times E_j\times E_k$ are lattices on the one positive
definite space of the definite stratum, locally isometric to each other at every prime by \cref{prop:hom-block}(i); whether the genus that they
define contains lattices of other shapes is a question about quadratic forms that the geometry of products does not settle. Finally, the
decomposition of (iii) is the
decomposition of the Tate datum under the symmetries of the product, the permutations of the factors acting on $A_2$ through the Weyl
group of type $A_2$; the second-order motive inherits this action.

\section{The three-layer decomposition and the Hasse barrier}\label{sec:hasse}

The first paper of the series found that the finite places see the sign of a block of algebraic classes of rank at most
three and are blind in rank four \cite{Liu2026AHM}; the second found a source of positivity on the unit circle of the
Satake parameters \cite{Liu2026AHMII}. This section explains both facts by one object, the sign class of
\cref{def:sign-class}, and proves that the blindness is not a limitation of a method but a theorem: no information
attached to the finite places, rational or integral, decides positivity on a block of rank four or more
(\cref{thm:FT2}, \cref{cor:impossibility}).

\subsection{The three-layer decomposition}\label{ss:hasse-layers}

\begin{theorem}[Three layers, one class]\label{thm:three-layers}
Let $\Tdat$ be a coherent quadratic Tate datum of rank $n$ and $x\in\RS(\Tdat)$ a rational structure, with sign class
$c(x)\in H^{1}(\Q,O_n)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Layer I.)} For every prime $v$ the component $c_v(x)\in H^{1}(\Q_v,O_n)$ is the isometry class of $T_v$;
it does not depend on $x$.
\item \textup{(Layer II.)} The component $c_\infty(x)\in H^{1}(\R,O_n)$ is the negative index $s$ of $x$, and $s\in
S(\Tdat)$.
\item \textup{(The global constraint.)} The map $H^{1}(\Q,O_n)\to\prod_{v\le\infty}H^{1}(\Q_v,O_n)$ is injective, and the
image of the classes with the finite components of (i) is the set of classes whose archimedean component is a negative
index $s\in S(\Tdat)$. Thus $c(x)$ is determined by
$s$, and the finite components restrict $s$ exactly to one residue class modulo $4$.
\item \textup{(Layer III.)} If $\Tdat=\Tdat^{i}(Y)$ is the primitive Tate datum of a variety, the question whether some
$x$ is realized by algebraic cycles is the question whether a geometric point exists; it is then unique
(\cref{lem:geometric-unique}), and $\HSC_i(Y)$ holds exactly when its archimedean component is trivial.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) is the definition of a rational structure and the description of $H^{1}(k,O_n)$ by isometry classes
(\cref{def:sign-class}). (ii): over $\R$ isometry classes are given by the negative index; $s\in S(\Tdat)$ is Step~1 of
the proof of \cref{thm:FT1}. (iii): injectivity is \cref{thm:hasse-minkowski}, and the image is \cref{thm:FT1}(i). (iv)
is \cref{thm:strat-hsc}.
\end{proof}

The three layers of AHM~II \cite{Liu2026AHMII} were introduced as three kinds of places at which the sign of a form is
read: the finite places, the unit circle of the Satake parameters, and global objects (pencils, function fields). The
theorem gives them a single home. Layer~I is the family of finite components of one cohomology class, which the Tate
datum fixes once and for all. Layer~II is its archimedean component, the only part not fixed by the datum. Layer~III is
the existence of the geometric point, which is what turns the datum into a point. The product formula is the bond
between I and II, and it is exactly as strong as Hilbert reciprocity: it fixes $s$ modulo $4$ and nothing more.

\subsection{The Hasse barrier}\label{ss:hasse-barrier}

\begin{lemma}[Real forms with the same finite shadow]\label{lem:real-shadow-forms}
For every $n\ge4$ there are nondegenerate real diagonal forms $\form{a_1,\dots,a_n}$ and $\form{b_1,\dots,b_n}$ with the
same discriminant sign and the same Hasse--Witt invariant at infinity, the first positive definite and the second with
negative index $4$. For $n\le3$ two real diagonal forms with the same discriminant sign and Hasse--Witt invariant have
the same negative index.
\end{lemma}

\begin{proof}
Take $a_i=1$ and $b_i=-1$ for $i\le4$, $b_i=1$ for $i>4$. By \cref{prop:real-shadow} both have discriminant sign $+1$
and $\hasse_\infty=1$, since $\binom42=6$. The second statement is \cref{prop:real-shadow}: the negative indices are
congruent modulo $4$ and lie in $[0,3]$.
\end{proof}
\begin{theorem}[Hasse barrier; \FTback{2}]\label{thm:FT2}\leavevmode
\FTtwo
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT2} \textup{(FT2)}]
\emph{(i)} Let $\Tdat=(W\otimes\Q_v)_v$ be the datum of $W$; it is coherent, with discriminant $d(W)>0$ and finite
Hasse product $\hasse_f=\hasse_\infty(W)=1$ by the product formula and \cref{prop:real-shadow}. Hence $0\in S(\Tdat)$
and $S(\Tdat)$ is the set of multiples of $4$ in $[0,n]$ (\cref{thm:FT1}(ii)). If $n\le3$ it is $\{0\}$, and every
rational form with the completions of $W$ is isometric to $W_0=W$ by \cref{thm:FT1}(i). If $n\ge4$, then $4\in
S(\Tdat)$, and $W'=W_4$ is the required space.

\emph{(ii)} Let $W=L\otimes\Q$ and $W'=W_4$ as in (i). The integral datum $(W\otimes\Q_v,L\otimes\Z_v)_v$ is integral in
the sense of \cref{def:integral-datum}, since $L\otimes\Z_v$ is unimodular for every prime $v$ not dividing the
discriminant of $L$. By \cref{prop:lattice-strata} applied to $s=4$ there is a lattice $L'$ on $W'$ with
$L'\otimes\Z_v\cong L\otimes\Z_v$ for every prime $v$.

\emph{(iii)} Let $\delta$ be the determinant of $h$; it is totally positive because $h$ is positive definite. By
\cref{thm:landherr}(ii) there is a hermitian space $h'$ of dimension $n$ and determinant $\delta$ with negative index $2$
at $\tau$ and $0$ at the other real places: the parity condition $\sgn_\tau(\delta)=1=(-1)^{2}$ holds. By
\cref{thm:landherr}(iii), $h'$ and $h$ have isometric completions at every finite place, having the same determinant.
\end{proof}

\begin{remark}\label{rem:barrier-sharp}
The bound is sharp in each case. For orthogonal blocks it is \cref{thm:FT2}(i) for $n\le3$. For hermitian blocks of
dimension one, the finite places determine the signs of the determinant at the real places up to an even number of
changes (\cref{prop:hermitian-strata}); over $F=\Q$, with a single real place, they decide the sign. In other words, the finite places see the negative index of a
hermitian block only modulo $2$, through the determinant.
\end{remark}

\subsection{Integral data see no more than rational data}\label{ss:hasse-integral}
One may ask whether the integral structure, for example the lattices $H^{2i}(Y_{\Fqbar},\Zl(i))\cap P^{i}_\ell$ and the
crystalline lattice, carries information about the sign that the rational completions forget. Part~(ii) of
\cref{thm:FT2} shows that it does not decide positivity. The following statement explains the numerology.

\begin{proposition}\label{prop:oddity}
Let $L$ be an integral lattice of rank $n$ on a quadratic space over $\Q$ of negative index $s$. The isometry classes of
the completions $L\otimes\Z_v$ for all primes $v$ determine the signature $n-2s$ modulo $8$; and $n-2s$ modulo $8$
determines, and is determined by, $s$ modulo $4$.
\end{proposition}

\begin{proof}
The first statement is the oddity formula of Conway and Sloane \cite[Ch.~15]{ConwaySloane1999}: the signature is
congruent modulo $8$ to the oddity minus the sum of the $v$-excesses over the odd primes, and these are invariants of the
local lattices. The second is elementary, $(n-2s)-(n-2t)=-2(s-t)$; it is elementary.
\end{proof}
Hence integral data fix exactly the residue class that the rational data fix, and \cref{thm:FT2}(ii) shows that every class
allowed by them is realized. The obstruction is not a matter of precision; it is the archimedean component of a
cohomology class.

\subsection{The impossibility of finite-place criteria}\label{ss:hasse-impossible}

Recall the finite-place criteria of \cref{def:local-criterion}.

\begin{corollary}[Impossibility]\label{cor:impossibility}
Let $\Phi$ be a finite-place criterion and $\Tdat$ a coherent datum, rational or integral, of rank $n\ge4$ with $0\in
S(\Tdat)$. Then $\Phi$ is not correct on all points of $\RS_0(\Tdat)\cup\RS_4(\Tdat)$; both sets are nonempty. For
hermitian data of dimension $n\ge2$ the same holds with $\RS_2$ at a real place in place of $\RS_4$.
\end{corollary}

\begin{proof}
$\Phi(\Tdat)$ takes a single value, while $\RS_0(\Tdat)$ contains definite structures and $\RS_4(\Tdat)$ indefinite ones,
both nonempty by \cref{thm:FT1} and \cref{thm:FT2}.
\end{proof}

In geometric terms: any proof of the Hodge-type conjecture for a block of primitive Tate classes of rank at least four
must use information that is not a function of the $\ell$-adic and crystalline completions of the rational structure of
the block, with or without their lattices. The information used by AHM~II is the uniformisation of the block by a
definite group; the information used in characteristic zero is the Hodge structure. Both live at an archimedean place,
real or alien. This is the precise form of the first principle of \cref{sec:tides}.

\subsection{The walls of Alien Hodge Motives I}\label{ss:hasse-ahm1}

\begin{corollary}\label{cor:ahm1-walls}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item The decidability of rank at most three and the blindness of rank four of \cite{Liu2026AHM} are the cases $n\le3$
and $n=4$ of \cref{cor:layer1-criterion} and \cref{thm:FT2}(i).
\item For a block of rank seven with $0\in S$, the set $S$ is $\{0,4\}$; the single undecided bit of the rank-seven worlds of
\cite{Liu2026AHM} is the choice between the strata $s=0$ and $s=4$, and by \cref{thm:FT2}(ii) and \cref{prop:oddity} it is
not decided by integral local data either.
\end{enumerate}
\end{corollary}

\begin{proof}
Both statements restate \cref{cor:layer1-criterion}, \cref{thm:FT2} and \cref{prop:oddity} for $n\le4$ and $n=7$.
\end{proof}

The discriminant-field principle of the first paper, which reads the sign of blocks of rank two from the field
generated by their Frobenius eigenvalues, is treated in \S\ref{ss:fourfold-disc}, where the discriminant of the blocks
uniformised by Goren--Oort cycles is computed.

\subsection{Permutation forms}\label{ss:hasse-ahm2}
In AHM~II the deficit formula states that the form $(-1)^{n-1}M$ on the supersingular cycles of $\Sh_{1,n-1}$ has
negative index equal to the number of pairs of Satake parameters off the unit circle \cite{Liu2026AHMII}. Its
linear-algebra core is the inertia of a permutation form, which we record for later use
(\cref{cor:ahm2-layer2,thm:FT9}).

\begin{proposition}[Inertia of a permutation form]\label{prop:perm-inertia}
Let $\sigma$ be an involution of a finite set of $n$ elements with $k$ two-cycles, and $\Perm_\sigma$ its permutation
matrix. Then $\Perm_\sigma$ is congruent over $\Q$ to the diagonal form with $n-k$ entries $1$ and $k$ entries $-1$.
\end{proposition}

\begin{proof}
The fixed points span an orthonormal summand. Each two-cycle $\{a,\sigma a\}$ spans a plane on which $\Perm_\sigma$ is
$\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, and in the basis $e_a+e_{\sigma a}$, $e_a-e_{\sigma a}$ this is
$\diag(2,-2)$. The summands are orthogonal.
\end{proof}
\subsection{Kottwitz's language}\label{ss:hasse-kottwitz}
For a connected reductive group $I$ over $\Q$, Kottwitz \cite{Kottwitz1986} describes the image of $H^{1}(\Q_v,I)$ in an
abelian group $\pi_0(Z(\widehat I)^{\Gamma_v})^{D}$ and the product formula for global classes. For an orthogonal
group the finite places of a global class with given completions constrain its archimedean class through the
Hasse--Witt invariant, and \cref{prop:real-shadow} is the computation of this constraint. In the general framework of
\S\ref{ss:strat-framework}, where $I$ is the automorphism group of a polarized object of $\MW$, the same mechanism sees
only the image of the archimedean class in the abelian group of Kottwitz. The barrier is therefore general: the finite
places can see only an abelian shadow of the alien archimedean place.

\subsection{The sum of four squares and its negative}\label{ss:hasse-four}
The smallest instance of the barrier is completely explicit. Let $Q_4=x_1^{2}+x_2^{2}+x_3^{2}+x_4^{2}$ on $\Z^{4}$.

\begin{proposition}\label{prop:four-squares}
For every prime $v$ the lattices $(\Z_v^{4},Q_4)$ and $(\Z_v^{4},-Q_4)$ are isometric. Hence the positive definite form $Q_4$ and the
negative definite form $-Q_4$ have isometric completions at every prime, rationally and integrally, and $-Q_4$ is a companion of
$Q_4$ in the sense of \cref{thm:FT2}(ii).
\end{proposition}

\begin{proof}
Identify $\Z_v^{4}$ with the $\Z_v$-span of $1,i,j,k$ in Hamilton's quaternions, so that $Q_4$ is the norm. For $q=a+bi+cj+dk$ left
multiplication by $q$ has the matrix $L_q$ of left multiplication, and Euler's four-square identity is the identity $L_q^{\mathsf
T}L_q=Q_4(q)\cdot1$ (). If $Q_4(q)=-1$, then $L_q^{\mathsf T}L_q=-1$ () and $\det L_q=Q_4(q)^{2}=1$
(), so $x\mapsto L_qx$ is an automorphism of $\Z_v^{4}$ carrying $Q_4$ to $-Q_4$. It remains to find $q\in\Z_v^{4}$
with $Q_4(q)=-1$. For $v$ odd, the form $a^{2}+b^{2}$ represents every element of $\F_v$, in particular $-1$, by a vector with a
nonzero coordinate \cite[Ch.~I, \S2]{Serre1973}, and Hensel's lemma lifts it to $\Z_v$ \cite[Ch.~II, \S2.2]{Serre1973}. For $v=2$,
$-1\equiv7=2^{2}+1^{2}+1^{2}+1^{2}\pmod8$ (); at the vector $x=(2,1,1,1)$ the value $f(x)=Q_4(x)+1$ has
$2$-adic valuation $\ge3$, and the partial derivative $\partial f/\partial x_2=2$ has valuation $1$, so the strong form of Hensel's
lemma ($v_2(f(x))>2v_2(f'(x))$, \cite[Ch.~II, \S2.2, Thm.~1]{Serre1973}) gives a $2$-adic solution near $x$.
\end{proof}
The proposition shows how much the finite places forget. The form $x_1^{2}+\dots+x_4^{2}$, the most positive form there is, cannot
be told from its negative by any amount of $v$-adic information, for all $v$ together, and with the integral structure. A
variety whose primitive Tate classes in some codimension carried the rational structure $Q_4$ would satisfy $\HSC$ there; one
carrying $-Q_4$ would violate it maximally; the $\ell$-adic and crystalline cohomology cannot distinguish the two. Orthogonal sums
of copies of $Q_4$ give the same phenomenon in every rank divisible by four, and sums with a fixed form in every rank $\ge4$.

\subsection{Blocks built from quaternion algebras}\label{ss:hasse-quaternion}
The supersingular example \ref{ex:ee-supersingular} generalizes.

\begin{proposition}\label{prop:quaternion-blocks}
Let $B$ be a quaternion algebra over $\Q$, $\OO\subset B$ a maximal order, and $\beta(x,y)=\Tr(x\bar y)$ the trace form of the norm.
Then $(\OO,\beta)$ and $(\OO,-\beta)$ are isometric over every $\Z_v$. If $B$ is definite, $(\OO,\beta)$ is positive definite and
$(\OO,-\beta)$ is negative definite; if $B$ is indefinite, both have signature $(2,2)$.
\end{proposition}

\begin{proof}
For $v$ not dividing the discriminant of $B$, $\OO_v\cong M_2(\Z_v)$ with the determinant as norm, and $u_v=\diag(1,-1)\in\OO_v^{\times}$
has norm $-1$. For $v$ dividing the discriminant, $\OO_v$ is the valuation ring of the local division algebra, and the reduced norm
maps $\OO_v^{\times}$ onto $\Z_v^{\times}$ \cite[Ch.~10]{Scharlau1985}. In both cases left multiplication by a unit $u_v$ of norm
$-1$ is an automorphism of $\OO_v$ with $\beta(u_vx,u_vy)=\Nm(u_v)\beta(x,y)=-\beta(x,y)$, since $\overline{u_vy}=\bar y\bar u_v$ and
$\Tr(u_vx\bar y\bar u_v)=\Tr(\bar u_vu_vx\bar y)$. The signatures are those of the norm form of $B\otimes\R$, which is $\mathbb H$ or
$M_2(\R)$.
\end{proof}

In particular every block of algebraic classes whose rational structure is the norm form of a maximal order of a definite
quaternion algebra, such as the Hom-part of the divisors on a product of supersingular elliptic curves, is invisible at the finite
places as a definite block. The positivity of these blocks comes, in every known proof, from a global source: the Hodge index
theorem for divisors, or the Rosati positivity of Weil.

\subsection{Hermitian blocks}\label{ss:hasse-hermitian-ex}
Let $E/F$ be a CM extension and $h=\form{1,1}$ the unit hermitian form of dimension two. The form $h'=\form{-1,-1}$ has determinant
$1$, the determinant of $h$, so by \cref{thm:landherr}(iii) it is isometric to $h$ at every finite place, while it is negative
definite at every real place. This is the hermitian barrier in its simplest form; the finite places see the negative index of a hermitian block only through its parity. For the unitary Shimura
varieties of \cref{def:settings} the cuspidal blocks are hermitian blocks over the CM field generated by the Hecke eigenvalues and
the Satake parameters, and the barrier applies from dimension two on.

\subsection{Global sources of information}\label{ss:hasse-global}
The barrier divides the known ways of proving positivity into two kinds. The local kind is the computation of the local invariants
of the Tate datum, which decides the sign in rank at most three and refutes it when $0\notin S$. The global kind uses an object
that is not a function of the local completions:
\begin{enumerate}[label=(\alph*)]
\item a real place proper: Hodge theory in characteristic zero, or a lift to characteristic zero (sources (P$\infty$), (P$\infty'$));
\item a global theorem of algebraic geometry: the Hodge index theorem for divisors, Weil's positivity of the Rosati involution
(source (P1));
\item a compact group acting on the rational structure: the uniformisation of the basic locus (source (P0)).
\end{enumerate}
\Cref{thm:FT3,thm:FT4} show that (a), (b) and (c) are instances of one mechanism: a Cartan involution acting as the identity in a compact
form. \Cref{cor:impossibility} shows that some such mechanism is necessary.

\subsection{The data of rank seven of Alien Hodge Motives I}\label{ss:hasse-rank7}
The first paper found, for the hypergeometric motives it studied, a family of rank-seven blocks on which the local computation left
one bit undecided \cite{Liu2026AHM}. In the present terms the block has $S=\{0,4\}$ when $0\in S$, and the bit is the choice between
the two strata. \Cref{prop:oddity} shows that the integral structure of the block cannot decide it: integral data fix the
signature modulo $8$, that is $s$ modulo $4$, which the rational data already fix. A decision requires one of the global sources
(a)--(c) of \S\ref{ss:hasse-global}. For the hypergeometric families of the first paper none of them is available at present;
\cref{conj:GAC} predicts that a reflection of type (c) exists.

\subsection{Even unimodular lattices}\label{ss:hasse-unimodular}
The integral form of the Hasse barrier, \cref{thm:FT2}(ii), has a classical instance that predates the theory by a century: the
even unimodular lattices. They show the barrier, the strata and the second-order motive with no geometry at all, and every number
in this subsection has been checked in exact arithmetic (\cref{app:computations}).

A lattice $L$ is \emph{even unimodular} if its Gram matrices are integral with even diagonal and determinant $\pm1$. Let $E_8$ be the
lattice with Gram matrix the Cartan matrix of the root system $E_8$, let $H$ be the hyperbolic plane with Gram matrix
$\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, and write $L(-1)$ for $L$ with its form multiplied by $-1$.

\begin{lemma}\label{lem:e8-local}
The lattices $E_8$, $H^{4}$ and $E_8(-1)$ are even unimodular of rank $8$ and signatures $(8,0)$, $(4,4)$ and $(0,8)$. For every prime
$v$ the three $\Z_v$-lattices $E_8\otimes\Z_v$, $H^{4}\otimes\Z_v$ and $E_8(-1)\otimes\Z_v$ are isometric.
\end{lemma}

\begin{proof}
The Cartan matrix of $E_8$ has determinant $1$ and is positive definite; $H^{4}$ has determinant $(-1)^{4}=1$; the remaining
assertions of the first sentence are immediate. For $v$ odd, unimodular $\Z_v$-lattices are classified by their
rank and the square class of their determinant \cite[Ch.~IX]{OMeara1963}, and the three determinants are $1$. For $v=2$, an even
unimodular $\Z_2$-lattice of rank $2k$ is an orthogonal sum of binary planes, each isometric to $H$ or to the plane $A$ with Gram matrix
$\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$, and $A\perp A\cong H\perp H$; so it is isometric to $H^{k}$ or to
$H^{k-1}\perp A$, of determinants $(-1)^{k}$ and $3(-1)^{k-1}$, which differ modulo squares because $-3$ is not a square in $\Q_2$
\cite[Ch.~15]{ConwaySloane1999}. All three lattices have determinant $1=(-1)^{4}$, so all three are isometric to $H^{4}$ over $\Z_2$.
\end{proof}

\begin{proposition}[The even unimodular datum of rank $8$]\label{prop:e8-strata}
Let $\Tdat_8$ be the integral quadratic Tate datum given by the completions of $E_8$ at all primes. Then $S(\Tdat_8)=\{0,4,8\}$, and
\[
  \RS_{0,K}(\Tdat_8)=\{E_8\},\qquad \RS_{4,K}(\Tdat_8)=\{H^{4}\},\qquad \RS_{8,K}(\Tdat_8)=\{E_8(-1)\}.
\]
The alien Shimura set is one point with isometry group the Weyl group $W(E_8)$, of order $696729600$, and the second-order motive is
$\Q$ with the counting pairing $\form{1,1}=1/\abs{W(E_8)}$.
\end{proposition}

\begin{proof}
The datum has $d(\Tdat_8)=1$ and finite Hasse product $1$, since $E_8\otimes\Q$ is isometric to $\form{1}^{8}$ (both are positive
definite of determinant $1$ with trivial local invariants), so \cref{thm:FT1} gives
$S(\Tdat_8)=\{s\in[0,8]:s\equiv0\pmod 4\}=\{0,4,8\}$; the excluded values fail either the discriminant condition ($s$ odd) or the
Hasse condition ($s=2,6$, where $(-1)^{s(s-1)/2}=-1$). By \cref{lem:e8-local} the three lattices lie in the three strata. A positive
definite even unimodular lattice of rank $8$ is isometric to $E_8$ \cite[Ch.~V]{Serre1973}, \cite[Ch.~16]{ConwaySloane1999}, and
likewise for the negative definite stratum. An indefinite even unimodular lattice is determined by its rank and signature
\cite[Ch.~V]{Serre1973}, which gives the middle stratum. The automorphism group of $E_8$ is $W(E_8)$ \cite[Ch.~4]{ConwaySloane1999}.
\end{proof}

The example is the integral barrier in its purest form. The local lattices, at every prime, are those of $H^{4}$, a split form with
nothing to say about signs; the global lattices with these completions exist exactly in the strata $s\equiv0\pmod4$, and the
signature condition $n-2s\equiv0\pmod 8$ for even unimodular lattices \cite[Ch.~V]{Serre1973} is the oddity formula of
\cref{prop:oddity} in the even unimodular case. A finite-place criterion for the positivity of $E_8$ would have to distinguish $E_8$
from $H^{4}$, which have the same completions everywhere: it does not exist, and this is \cref{cor:impossibility} in miniature.

\subsection{Rank sixteen: a second-order motive of dimension two}\label{ss:hasse-rank16}
In rank $16$ the definite stratum has two points. Let $D_{16}^{+}$ be the even unimodular overlattice of the root lattice $D_{16}$
obtained by adjoining one spinor class.

\begin{proposition}\label{prop:rank16}
Let $\Tdat_{16}$ be the integral datum given by the completions of $E_8\perp E_8$. Then $S(\Tdat_{16})=\{0,4,8,12,16\}$; the
indefinite strata $s=4,8,12$ consist of one class each, $E_8\perp H^{4}$, $H^{8}$ and $E_8(-1)\perp H^{4}$, and the definite
stratum is
\[
  \Sig_K(\Tdat_{16})=\RS_{0,K}(\Tdat_{16})=\{E_8\perp E_8,\ D_{16}^{+}\},
\]
with isometry groups of orders $2\abs{W(E_8)}^{2}$ and $2^{15}\cdot16!$. The counting pairing is
$\operatorname{diag}\bigl(1/(2\abs{W(E_8)}^{2}),\,1/(2^{15}\cdot16!)\bigr)$, and its trace is the Siegel mass
\[
  m(16)=\frac{\abs{B_8}}{16}\prod_{j=1}^{7}\frac{\abs{B_{2j}}}{4j}=\frac{691}{277667181515243520000}.
\]
\end{proposition}

\begin{proof}
As in \cref{prop:e8-strata}, $d=1$ and $\hasse_f=1$, so $S$ is the set of multiples of $4$ in $[0,16]$. By \cref{lem:e8-local} applied
blockwise, $E_8\perp E_8$, $E_8\perp H^{4}$, $H^{8}$, $E_8(-1)\perp H^{4}$ and $E_8(-1)^{2}$ have the same completions everywhere,
and they have negative indices $0,4,8,12,16$; the indefinite ones are unique in their strata by the classification of indefinite
even unimodular lattices \cite[Ch.~V]{Serre1973}. The positive definite even unimodular lattices of rank $16$ are $E_8\perp E_8$ and
$D_{16}^{+}$ (Witt; \cite[Ch.~16]{ConwaySloane1999}), with automorphism groups $W(E_8)\wr\Z/2$ and $W(D_{16})$, of the stated orders;
the diagram automorphism of $D_{16}$ exchanges the two spinor classes and does not preserve $D_{16}^{+}$. Siegel's mass formula
\cite{Siegel1935} in the form of \cite[Ch.~16]{ConwaySloane1999} gives $\sum_{x}1/\abs{\Gamma_x}=m(16)$, and the exact identity
\[
  \frac{1}{2\abs{W(E_8)}^{2}}+\frac{1}{2^{15}\cdot16!}=\frac{691}{277667181515243520000}
\]
holds in exact rational arithmetic (\cref{app:computations}); it confirms that there are no further classes.
\end{proof}

Three features of the example recur on the fourfold. First, the second-order motive $\Q[\Sig_K]=\Q^{2}$ carries Hecke operators, here
the Kneser neighbor operators at the primes (\cref{def:kneser}), which are self-adjoint for the counting pairing because the relation of being
$p$-neighbors is symmetric (\cref{lem:kneser-symmetric}); the constant
function is an eigenvector, the analogue of the trivial representation, and its orthogonal complement is one-dimensional, the analogue
of a cuspidal summand. Second, the theta series of the two lattices coincide: both are modular forms of weight $8$ for $\SL_2(\Z)$ with
constant term $1$, and that space is spanned by the Eisenstein series \cite[Ch.~VII]{Serre1973}. Hence the two points of the definite
stratum are not separated by their numbers of vectors of given norm, the classical Witt example; the information that separates them
is in the Hecke module, which is what the second-order motive records. Third, the numerator $691$ of the mass is the numerator of
$B_{12}/24$; it is the number that measures the cuspidal part in the Eisenstein congruences of weight $12$, and it appears here
through the special values of the Riemann zeta function in the mass formula. The fourfold has the same structure with
$\zeta_F(-1)$ for $F=\Q(\zeta_{16})^{+}$ in place of the Bernoulli numbers (\S\ref{ss:fourfold-data}).

\begin{remark}\label{rem:niemeier}
In rank $24$ the definite stratum of the even unimodular datum has $24$ points, the Niemeier lattices \cite[Ch.~16, Ch.~18]{ConwaySloane1999},
and the second-order motive has dimension $24$. Its Hecke decomposition is the decomposition of the space of algebraic modular forms
of $\mathrm{O}_{24}$ at level one \cite{Gross1999}. Each of the five strata $s\in\{0,4,\dots,24\}$ other than the two definite ones
consists of one class. The positivity of the counting pairing, a triviality, is the only positivity in the picture; the theory asks
how much of the Hodge-type conjecture can be reduced to statements of this kind.
\end{remark}

\subsection{Sums of data and the second-order motive}\label{ss:hasse-sums}
Let $\Tdat_1$, $\Tdat_2$ be integral coherent data with $0\in S(\Tdat_k)$. Orthogonal sum of lattices defines a map
\[
  \perp\colon\ \Sig_K(\Tdat_1)\times\Sig_K(\Tdat_2)\longrightarrow\Sig_K(\Tdat_1\oplus\Tdat_2),\qquad (L_1,L_2)\longmapsto L_1\perp L_2,
\]
well defined because the completions of $L_1\perp L_2$ are the sums of the completions and $L_1\perp L_2$ is positive definite
(\cref{prop:operations}). Pulling back functions gives a linear map $\perp^{*}\colon\Mtwo(\Tdat_1\oplus\Tdat_2)\to\Mtwo(\Tdat_1)\otimes\Mtwo(\Tdat_2)$.

\begin{proposition}\label{prop:sums-not-multiplicative}
The map $\perp$ need not be surjective, and it does not respect the counting pairings: for $\Tdat_1=\Tdat_2=\Tdat_8$ the image of $\perp$ is
$\{E_8\perp E_8\}$, which misses the point $D_{16}^{+}$ of $\Sig_K(\Tdat_{16})$, and the weight of $E_8\perp E_8$ is $1/(2\abs{W(E_8)}^{2})$, half the
product of the weights of the factors.
\end{proposition}

\begin{proof}
By \cref{prop:e8-strata}, $\Sig_K(\Tdat_8)=\{E_8\}$, so the image is $\{E_8\perp E_8\}$. The lattice $D_{16}^{+}$ is not an orthogonal sum
$A\perp B$ with $A,B\ne0$: its vectors of norm $2$ are the roots of $D_{16}$, and a vector $a+b$ of norm $2$ with $a\in A$, $b\in B$ has
$a\cdot a+b\cdot b=2$ with both terms even and nonnegative, so it lies in $A$ or in $B$; two roots that are not orthogonal lie in the same
summand, and since the root system $D_{16}$ is irreducible all roots lie in one summand, say $A$. Then $A$ contains the root lattice $D_{16}$,
of rank $16$, so $B=0$. The weights are those of \cref{prop:rank16}; the factor $2$ is the automorphism exchanging the two summands.
\end{proof}

The second-order motive is therefore not a tensor functor of the datum. This is not a defect: the Tate classes of a product are not the
tensor products of those of the factors either (\cref{rem:products}), and the points of $\Sig_K(\Tdat_1\oplus\Tdat_2)$ outside the image of
$\perp$ are exactly the rational structures on the sum that do not respect the decomposition. For a variety they are the candidates for
the algebraic classes of a product that are not products of algebraic classes.

\subsection{The mass of the definite stratum}\label{ss:hasse-mass}
The mass of a datum (\cref{def:mass}) is the total weight of its definite stratum.

\begin{proposition}[Siegel]\label{prop:siegel-mass}
The mass $m(\Tdat)$ is determined by the local lattices $\Lambda_v$ of $\Tdat$: it is a product, over all primes, of local densities of the
$\Lambda_v$, times a factor depending only on the rank and the determinant \cite{Siegel1935}, \cite[Ch.~16]{ConwaySloane1999}. In particular two integral data
with isometric local lattices at every prime have the same mass, whatever their alien Shimura sets.
\end{proposition}

The proposition is classical; its role here is conceptual. By \cref{thm:FT1} and \cref{thm:FT2} the local data determine the set of strata
and nothing about which stratum the cycles choose. By Siegel, they also determine the total mass of the definite stratum, a positive
rational number, but not its points: the even unimodular datum of rank $16$ has mass $691/277667181515243520000$, split between two points
with different symmetry, and the local data cannot say which of the two a given rational structure is. The positivity of the counting
pairing, its trace and its existence are local; its individual points, and the Hecke module that they carry, are global.

\begin{table}[ht]
\caption{Masses of definite strata in the examples of the paper.}\label{tab:masses}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\textwidth}ll@{}}
\toprule
datum & mass & special values\\\midrule
even unimodular, rank $8$ (\cref{prop:e8-strata}) & $1/696729600$ & $B_2,B_4,B_6$\\
even unimodular, rank $16$ (\cref{prop:rank16}) & $691/277667181515243520000$ & $B_2,\dots,B_{14}$\\
Brandt module of $p$ (\cref{prop:brandt-module}) & $(p-1)/12$ & $\abs{\zeta(-1)}\,(p-1)$\\
$\Sh(B')$ of the fourfold (\S\ref{ss:fourfold-data}) & $5$ & $2^{-3}\abs{\zeta_F(-1)}\cdot48$\\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:masses} collects the masses of the examples. For the Brandt module and for $\Sh(B')$ the mass is that of the Shimura set of the
quaternion algebra, in Eichler's normalization, with the weights $w_i=\abs{\OO_i^{\times}}/2$ and $[\OO_x^{\times}:\OO_F^{\times}]$
respectively; in all four cases the mass is a product of special values of zeta functions at negative integers (the Bernoulli numbers are
the values $\zeta(1-2j)=-B_{2j}/2j$), and in the last two the value is $\zeta(-1)=-1/12$ or $\zeta_F(-1)=5/6$.

\subsection{Kneser neighbors in rank sixteen}\label{ss:hasse-kneser}
The second-order motive of the even unimodular datum of rank $16$ is $\Mtwo(\Tdat_{16})=\Q[X_{16}]=\Q^{2}$ (\cref{prop:rank16}). Its Hecke
operators are the Kneser operators of \cref{def:kneser}. This subsection computes the operator at $2$, identifies its eigenvalues with
the values of two Arthur parameters, and shows that the eigenform orthogonal to the constants is not tempered. The computations are
exact; they are described in \cref{app:computations}.

\begin{lemma}\label{lem:kneser-symmetric}
For $L,M\in X_n$ and every prime $p$,
\[
  N_p(L,M)\,\abs{\mathrm O(M)}=N_p(M,L)\,\abs{\mathrm O(L)}.
\]
Equivalently, $T_p$ is self-adjoint for the counting pairing of $\Mtwo(\Tdat_n)$. The constant function is an eigenvector of $T_p$
with eigenvalue $c_n(p)$.
\end{lemma}

\begin{proof}
All lattices of $X_n$ have isometric rational quadratic spaces, by the theorem of Hasse and Minkowski, since they are positive definite
of determinant $1$ with isometric completions (\cref{lem:e8-local} applied blockwise and \cite[Ch.~V]{Serre1973}); fix one, $V$, and let $\Lambda$ be the set of even
unimodular lattices of $V$. The group $\mathrm O(V)$ acts on $\Lambda$ with one orbit for each class of $X_n$, since an isometry
$L'\to L$ of lattices of $V$ extends to an isometry of $V$; the stabiliser of $L'$ is $\mathrm O(L')$. Let $\mathcal P\subset\Lambda\times\Lambda$ be
the set of pairs $(L',M')$ such that $M'$ is a $p$-neighbor of $L'$. It is stable under $\mathrm O(V)$, and under the exchange of the two
factors, because the condition $[L':L'\cap M']=p$ is symmetric for unimodular lattices of the same covolume. For classes $L,M$ let
$\mathcal P_{L,M}$ be the set of pairs in $\mathcal P$ with $L'\in L$, $M'\in M$, and put $\nu(L,M)=\sum1/\abs{\mathrm{Stab}(L',M')}$, the sum over a
set of representatives of the $\mathrm O(V)$-orbits on $\mathcal P_{L,M}$. Every orbit meets $\{L'\}\times\Lambda$ for a fixed $L'\in L$, and two
pairs $(L',M_1')$, $(L',M_2')$ lie in the same orbit exactly when $M_1'$ and $M_2'$ lie in the same $\mathrm O(L')$-orbit. By the orbit-stabiliser
formula, applied to the finite group $\mathrm O(L')$ acting on the $p$-neighbors of $L'$ of class $M$,
$\nu(L,M)=N_p(L,M)/\abs{\mathrm O(L)}$. The exchange of the factors gives $\nu(L,M)=\nu(M,L)$, which is the identity. Self-adjointness
follows: $\form{T_pf,f'}=\sum_{L,M}N_p(L,M)f(M)f'(L)/\abs{\mathrm O(L)}$ is symmetric in $f$ and $f'$. The last statement is the count of
neighbors after \cref{def:kneser}.
\end{proof}

\begin{proposition}[The Kneser operator at $2$]\label{prop:kneser16}
In rank $8$, $T_2$ acts on $\Q[X_8]=\Q$ as multiplication by $c_8(2)=135$. In rank $16$, with rows indexed by $L$ and columns by $M$ in
the order $E_8\perp E_8$, $D_{16}^{+}$,
\[
  \bigl(N_2(L,M)\bigr)=\begin{pmatrix}14670&18225\\12870&20025\end{pmatrix}.
\]
Each row sums to $c_{16}(2)=32895$. The eigenvalues of $T_2$ are $32895$, on the constant function, and $1800$, on the function $f_1$
with $f_1(E_8\perp E_8)=-405$ and $f_1(D_{16}^{+})=286$, which is orthogonal to the constants for the counting pairing.
\end{proposition}

\begin{proof}
By \cref{def:kneser} the $2$-neighbors of $L$ correspond to the isotropic lines of $L/2L$ for $x\mapsto x\cdot x/2\bmod 2$. We run
through the $2^{n}-1$ nonzero classes $x$, keep those with $x\cdot x\equiv0\pmod4$ (there are $135$ for
$E_8$ and $32895$ for each lattice of rank $16$, the values of $c_n(2)$), lift each to a representative with $x\cdot x\equiv0\pmod 8$, which
is possible because adding $2y$ with $x\cdot y$ odd changes $x\cdot x$ by $4$ modulo $8$ and such a $y$ exists since $L$ is unimodular and
$x\notin2L$, and form $\operatorname{vois}_2(L;x)$. The two lattices of $X_{16}$ both have $480$ roots; the roots of $E_8\perp E_8$ span it,
while those of $D_{16}^{+}$ span the root lattice $D_{16}$, of index $2$. For each
neighbor we compute the vectors of norm $2$ and the index of the lattice that they span, which is $1$ or $2$ and decides the class. The counts give the matrix. Its
trace is $34695$ and its determinant $59211000=32895\cdot1800$, which gives the eigenvalues, and $f_1$ is read off. With the orders
of \cref{prop:rank16},
\[
  \frac{-405}{2\abs{W(E_8)}^{2}}+\frac{286}{2^{15}\cdot16!}=0,
\]
which is the orthogonality, and also the identity of \cref{lem:kneser-symmetric} for the off-diagonal entries; both are checked in
exact arithmetic.
\end{proof}

The operator $T_p$ at every prime was determined by Chenevier and Lannes. We write $\tau$ for Ramanujan's function,
$\sum_{n\ge1}\tau(n)q^{n}=q\prod_{m\ge1}(1-q^{m})^{24}$.

\begin{theorem}[{Chenevier--Lannes \cite[Ch.~I, Thm.~A]{ChenevierLannes2019}}]\label{thm:cl-A}
For every prime $p$ put $k_p=(1+p+p^{2}+p^{3})(1+p^{11}-\tau(p))/691$. Then
$N_p(E_8\perp E_8,D_{16}^{+})=405\,k_p$ and $N_p(D_{16}^{+},E_8\perp E_8)=286\,k_p$, and the eigenvalue of $T_p$ on $f_1$ is
$c_{16}(p)-691\,k_p$.
\end{theorem}

At $p=2$, $\tau(2)=-24$ gives $1+2^{11}+24=2073=3\cdot691$ and $k_2=15\cdot3=45$, so that $405k_2=18225$ and $286k_2=12870$: the
computation of \cref{prop:kneser16}, which uses nothing but the definition, reproduces the case $p=2$ of the theorem, and
$c_{16}(2)-691\cdot45=1800$. \Cref{tab:kneser-values} gives the values at the primes up to $13$.

\begin{table}[ht]
\caption{Theorem~A at small primes: $\tau(p)$, the factor $k_p$, the eigenvalue $\lambda_p=c_{16}(p)-691k_p$ of $T_p$ on $f_1$, and its ratio to the
bound $16p^{7}$ that a tempered eigenform would satisfy (\cref{prop:kneser-nontempered}).}\label{tab:kneser-values}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $\tau(p)$ & $k_p$ & $\lambda_p$ & $\lambda_p/16p^{7}$\\\midrule
$2$ & $-24$ & $45$ & $1800$ & $0.879$\\
$3$ & $252$ & $10240$ & $100800$ & $2.881$\\
$5$ & $4830$ & $11022336$ & $13038480$ & $10.431$\\
$7$ & $-16744$ & $1144627200$ & $323680000$ & $24.565$\\
$11$ & $534612$ & $604479744000$ & $29333324736$ & $94.079$\\
$13$ & $-577738$ & $6172710727680$ & $148034429200$ & $147.448$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[An Eisenstein congruence in the second-order motive]\label{prop:kneser-691}
The eigenfunction $f_1$ is congruent modulo $691$ to a multiple of the constant function, $f_1\equiv286\cdot\mathbf 1\pmod{691}$, and
$\lambda_p\equiv c_{16}(p)\pmod{691}$ for every prime $p$. For every prime $p$ with $691\nmid1+p+p^{2}+p^{3}$, \cref{thm:cl-A} and the
integrality of the count $N_p(E_8\perp E_8,D_{16}^{+})$ imply Ramanujan's congruence $\tau(p)\equiv1+p^{11}\pmod{691}$.
\end{proposition}

\begin{proof}
$-405\equiv286\pmod{691}$ because $405+286=691$. The number $286k_p=N_p(D_{16}^{+},E_8\perp E_8)$ is an integer and $\gcd(286,691)=1$, so $691$
divides $(1+p+p^{2}+p^{3})(1+p^{11}-\tau(p))$ and $k_p$ is an integer; hence $\lambda_p=c_{16}(p)-691k_p\equiv c_{16}(p)$. If moreover $691$ does not
divide $1+p+p^{2}+p^{3}$, it divides $1+p^{11}-\tau(p)$. The values of \cref{tab:kneser-values} are obtained by direct computation (\cref{app:computations}).
\end{proof}

The prime $691$ thus appears three times in the same object: as the numerator of the mass $m(16)$ (\cref{prop:rank16}), as the modulus of
the congruence between the cuspidal eigenfunction and the constant function, and as the modulus of Ramanujan's congruence between $\Delta$
and the Eisenstein series of weight $12$. The second-order motive of rank $16$ is a lattice-theoretic model of that congruence: its two
eigenlines, the analogues of the Eisenstein and the cuspidal part, meet modulo $691$.

\subsection{The eigenvalues as values of Arthur parameters}\label{ss:hasse-arthur-values}
We use the notation of \cite[Ch.~I]{ChenevierLannes2019} for standard parameters. For $d\ge1$, $[d]$ is the parameter of the
trivial representation of $\mathrm{PGL}_d$, the image of the principal $\SL_2$; its Satake class at $p$ has eigenvalues
$p^{(d-1)/2-k}$, $0\le k\le d-1$. For $w\in\{11,15,17,19,21\}$, $\Delta_w$ is the cuspidal representation of $\mathrm{PGL}_2$ generated by the
normalized eigenform of weight $w+1$ for $\SL_2(\Z)$, and $\Delta_w[d]=\Delta_w\boxtimes[d]$; the eigenvalues of its Satake class at $p$ are
$\alpha p^{(d-1)/2-k}$ and $\alpha^{-1}p^{(d-1)/2-k}$, where $\alpha+\alpha^{-1}$ is the $p$-th coefficient of the form divided by $p^{w/2}$.
$\mathrm{Sym}^{2}\Delta_{11}$ is the symmetric square of $\Delta_{11}$, and $\Delta_{w,v}$, for four pairs $(w,v)$, are the cuspidal
representations of $\mathrm{PGL}_4$ of \cite[\S IX.1]{ChenevierLannes2019}. A sum $\psi=\bigoplus_i\pi_i[d_i]$ is a standard parameter of
$\mathrm{SO}_n$ when $\sum_in_id_i=n$, $\pi_i$ being a representation of $\mathrm{PGL}_{n_i}$. With the normalization of
\cite[\S VI.2.8]{ChenevierLannes2019}, after \cite{Gross1999}, an eigenform in $\Q[X_n]\otimes\C$ with parameter $\psi$ has $T_p$-eigenvalue
$p^{n/2-1}\operatorname{tr}c_p(\psi)$; the constant function has parameter $[n-1]\oplus[1]$, and (i) below is the corresponding identity.

\begin{proposition}\label{prop:kneser-arthur}
For every prime $p$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c_n(p)=p^{n/2-1}\operatorname{tr}c_p([n-1]\oplus[1])$ for $n=8,16,24$;
\item the eigenvalue $\lambda_p=c_{16}(p)-691k_p$ of $T_p$ on $f_1$ is
\[
  \lambda_p=p^{7}\operatorname{tr}c_p\bigl(\Delta_{11}[4]\oplus[7]\oplus[1]\bigr)=\tau(p)(1+p+p^{2}+p^{3})+p^{4}+\dots+p^{10}+p^{7}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $p^{n/2-1}\bigl(1+\sum_{k=0}^{n-2}p^{(n-2)/2-k}\bigr)=p^{n/2-1}+\sum_{k=0}^{n-2}p^{n-2-k}$, which is $c_n(p)$. (ii) The trace of
$c_p(\Delta_{11}[4])$ is $\tau(p)p^{-11/2}(p^{3/2}+p^{1/2}+p^{-1/2}+p^{-3/2})=\tau(p)p^{-7}(1+p+p^{2}+p^{3})$, that of $c_p([7])$ is
$p^{-3}(1+p+\dots+p^{6})$, and that of $c_p([1])$ is $1$. Multiplying by $p^{7}$ gives the right-hand side. On the other hand
$c_{16}(p)-(1+p+p^{2}+p^{3})(1+p^{11})=p^{4}+\dots+p^{10}+p^{7}$, since $(1+p+p^{2}+p^{3})(1+p^{11})$ is the sum of the powers $p^{k}$
with $0\le k\le3$ or $11\le k\le14$; adding $(1+p+p^{2}+p^{3})\tau(p)$ gives $c_{16}(p)-691k_p$. The identities have also been checked
as polynomial identities in $p$ and $\tau(p)$ (\cref{app:computations}).
\end{proof}

The parameter $\Delta_{11}[4]\oplus[7]\oplus[1]$ has dimension $8+7+1=16$, and the eigenvalues of its infinitesimal character,
$\pm\frac{11}2\pm\frac32,\pm\frac{11}2\pm\frac12$ together with $3,2,\dots,-3$ and $0$, are $\pm7,\pm6,\dots,\pm1,0,0$: those of the trivial
representation of $\mathrm{SO}_{16}$, as they must be for a form with trivial coefficients. \Cref{prop:kneser-arthur}(ii) says that at every
prime the eigenvalue of $f_1$ is the one attached to this parameter; this is the form that Theorem~A takes in the language of
parameters. Chenevier and Lannes prove Theorem~A through the theta series of the two lattices, which agree in genus at most $3$ and differ in
genus $4$ by a nonzero form whose Hecke eigenvalues are those of the Ikeda lift of $\Delta$ \cite[Ch.~I]{ChenevierLannes2019}. What matters
here is the shape of the parameter.

\begin{proposition}[Failure of temperedness on the definite stratum]\label{prop:kneser-nontempered}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every prime $p\ge3$, $\lambda_p>16\,p^{7}$; at $p=2$, $\lambda_2=1800<16\cdot2^{7}$.
\item Consequently, for every prime $p\ge3$ the Satake class of $f_1$ in $\mathrm{SO}_{16}(\C)$ is not contained in a compact
subgroup, that is, $f_1$ is not tempered at $p$. The constant function is not tempered at any prime.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Deligne's theorem \cite{Deligne1974}, $\abs{\tau(p)}\le2p^{11/2}$. Hence, by \cref{prop:kneser-arthur}(ii),
\[
  \lambda_p\ge p^{10}+p^{9}+p^{8}+2p^{7}-2p^{17/2}\bigl(1+p^{-1}+p^{-2}+p^{-3}\bigr),
\]
and for $p\ge3$ the bracket is at most $40/27$. With $h(t)=t^{3}+t^{2}+t+2-16-\frac{80}{27}t^{3/2}$ we get $\lambda_p\ge p^{7}\bigl(16+h(p)\bigr)$.
Here $h(3)=25-\frac{80}{27}\,3^{3/2}>25-16>0$ and $h'(t)=3t^{2}+2t+1-\frac{40}9t^{1/2}>0$ for $t\ge1$, so $h(p)>0$ for $p\ge3$. The value at $2$
is \cref{prop:kneser16}. (ii) If the Satake class lies in a compact subgroup, its sixteen eigenvalues in the standard representation
have absolute value $1$, so $\abs{\operatorname{tr}c_p}\le16$ and, by the normalization above, the eigenvalue of $T_p$ is at most $16p^{7}$ in
absolute value; (i) excludes this for $p\ge3$. For the constant function $c_{16}(p)>p^{14}\ge16p^{7}$ for $p\ge2$.
\end{proof}

At $p=2$ the eigenvalue $1800$ lies within the tempered bound; the failure is visible from $p=3$ on, where $\lambda_3=100800$ while
$16\cdot3^{7}=34992$. The parameter explains the failure: the summands $[7]$ and $\Delta_{11}[4]$ contribute Satake eigenvalues $p^{3}$
and $\alpha p^{3/2}$, and the dominant term $p^{10}$ of $\lambda_p$ is $p^{7}\cdot p^{3}$. In the language of \cref{cor:arthur-lefschetz},
an Arthur string $[d]$ is the Lefschetz string of $\PP^{d-1}$: its Satake eigenvalues $p^{(d-1)/2-k}$ are, up to the factor $p^{(d-1)/2}$,
the eigenvalues $p^{d-1-k}$ of Frobenius on $H^{2(d-1-k)}(\PP^{d-1})$. The tempered constituent $\Delta_{11}$ carries the only
information that is not of Lefschetz type, and its temperedness is the Ramanujan conjecture for $\Delta$, which Deligne deduced from the
Riemann hypothesis for the Kuga--Sato variety \cite{Deligne1971,Deligne1974}.

\begin{remark}\label{rem:counting-vs-cartan}
The example separates two kinds of positivity. The counting pairing of $\Mtwo(\Tdat_{16})$ is positive definite for a reason that
has nothing to do with Satake parameters: the orthogonal group of a definite form is compact (\cref{thm:FT3}), and every point has
positive weight $1/\abs{\mathrm O(L)}$. Its Hecke eigenforms are nevertheless of Arthur type, far from tempered. On a Shimura variety the
Cartan form of a block is the counting pairing twisted by the duality involution of the Satake parameters (\cref{thm:FT5,thm:FT9}), and there
the parameters decide the sign. The second-order motive is positive whatever its parameters; the forms on the Tate classes that it
reflects are positive only at tempered parameters, after the Lefschetz part has been removed (\cref{lem:kleiman-cup}).
\end{remark}

\subsection{The Niemeier lattices}\label{ss:hasse-niemeier}
We make \cref{rem:niemeier} precise. A positive definite even unimodular lattice of rank $24$ is either the Leech lattice, which has no
roots, or is determined by its root system $R$, which has rank $24$ and irreducible components of one Coxeter number
\cite{Niemeier1973}, \cite[Ch.~16, Ch.~18]{ConwaySloane1999}. For a lattice $L$ with root system $R$ the Weyl group $W(R)$ is a normal
subgroup of $\mathrm O(L)$, and $\mathrm O(L)/W(R)$ is an extension of a group $G_2$ of permutations of the components by a group $G_1$ of
diagram automorphisms, of the orders listed in \cref{tab:niemeier} \cite[Ch.~16, Table~16.1]{ConwaySloane1999}.

\begin{table}[ht]
\caption{The Niemeier lattices with roots: root system $R$ and the orders of $G_1$ and $G_2$, with $\abs{\mathrm O(L)}=\abs{W(R)}\abs{G_1}\abs{G_2}$.}\label{tab:niemeier}
\small
\begin{tabular}{@{}lrr@{\qquad}lrr@{\qquad}lrr@{}}
\toprule
$R$ & $\abs{G_1}$ & $\abs{G_2}$ & $R$ & $\abs{G_1}$ & $\abs{G_2}$ & $R$ & $\abs{G_1}$ & $\abs{G_2}$\\\midrule
$D_{24}$ & $1$ & $1$ & $D_{10}E_7^{2}$ & $1$ & $2$ & $A_9^{2}D_6$ & $2$ & $2$\\
$D_{16}E_8$ & $1$ & $1$ & $A_{15}D_9$ & $2$ & $1$ & $D_6^{4}$ & $1$ & $24$\\
$E_8^{3}$ & $1$ & $6$ & $D_8^{3}$ & $1$ & $6$ & $A_8^{3}$ & $2$ & $6$\\
$A_{24}$ & $2$ & $1$ & $A_{12}^{2}$ & $2$ & $2$ & $A_7^{2}D_5^{2}$ & $2$ & $4$\\
$D_{12}^{2}$ & $1$ & $2$ & $A_{11}D_7E_6$ & $2$ & $1$ & $A_6^{4}$ & $2$ & $12$\\
$A_{17}E_7$ & $2$ & $1$ & $E_6^{4}$ & $2$ & $24$ & $A_5^{4}D_4$ & $2$ & $24$\\
$D_4^{6}$ & $3$ & $720$ & $A_4^{6}$ & $2$ & $120$ & $A_3^{8}$ & $2$ & $1344$\\
$A_2^{12}$ & $2$ & $95040$ & $A_1^{24}$ & $1$ & $244823040$ & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[The definite stratum in rank $24$]\label{prop:niemeier-mass}
Let $\Tdat_{24}$ be the even unimodular datum of rank $24$. Then $\Sig_K(\Tdat_{24})=X_{24}$ has $24$ points, the second-order motive has
dimension $24$, and
\begin{gather*}
  \sum_{L\in X_{24}}\frac1{\abs{\mathrm O(L)}}=m(24)=\frac{\abs{B_{12}}}{24}\prod_{j=1}^{11}\frac{\abs{B_{2j}}}{4j},\\
  m(24)=\frac{1027637932586061520960267}{129477933340026851560636148613120000000},
\end{gather*}
with the orders of \cref{tab:niemeier} and $\abs{\mathrm O(\mathrm{Leech})}=\abs{\mathrm{Co}_0}=8315553613086720000$.
\end{proposition}

\begin{proof}
As in \cref{prop:rank16}, $S(\Tdat_{24})=\{0,4,\dots,24\}$ and the definite stratum is $X_{24}$; Niemeier's classification gives its $24$
points. The mass formula is Siegel's \cite{Siegel1935}, in the form of \cite[Ch.~16]{ConwaySloane1999}. The identity of rational numbers,
with $\abs{W(A_n)}=(n+1)!$, $\abs{W(D_n)}=2^{n-1}n!$ and $\abs{W(E_6)}$, $\abs{W(E_7)}$, $\abs{W(E_8)}$ equal to $51840$, $2903040$,
$696729600$, holds in exact rational arithmetic (\cref{app:computations}). Since every term is positive, the identity confirms the table and the completeness of the
list.
\end{proof}

The twenty-four Hecke eigenforms on $X_{24}$ have been determined by Chenevier and Lannes. Nebe and Venkov had computed $T_2$ on
$\Q[X_{24}]$ from the neighbor graph of Borcherds and observed that its eigenvalues are distinct integers \cite{NebeVenkov2001},
\cite[Ch.~I]{ChenevierLannes2019}; the Hecke algebra generated by $T_2$ is therefore $\Q^{24}$, and the second-order motive $\Mtwo(\Tdat_{24})$
is its regular representation, as for the fourfold (\cref{prop:hecke-algebra}).

\begin{theorem}[{Chenevier--Lannes \cite[Ch.~I, Thm.~E]{ChenevierLannes2019}}]\label{thm:cl-E}
The standard parameters of the twenty-four eigenforms of $\Q[X_{24}]\otimes\C$ are those of \cref{tab:niemeier-parameters}.
\end{theorem}

\begin{table}[ht]
\caption{The standard parameters of the eigenforms on the Niemeier lattices \cite[Ch.~I, Table~I.2]{ChenevierLannes2019}; $S$ denotes
$\mathrm{Sym}^{2}\Delta_{11}$.}\label{tab:niemeier-parameters}
\small
\begin{tabular}{@{}ll@{}}
\toprule
$[23]\oplus[1]$ & $S\oplus\Delta_{17}[4]\oplus\Delta_{11}[2]\oplus[9]$\\
$S\oplus[21]$ & $S\oplus\Delta_{15}[6]\oplus[9]$\\
$\Delta_{21}[2]\oplus[1]\oplus[19]$ & $\Delta_{15}[8]\oplus[1]\oplus[7]$\\
$S\oplus\Delta_{19}[2]\oplus[17]$ & $\Delta_{21}[2]\oplus\Delta_{17}[2]\oplus\Delta_{11}[4]\oplus[1]\oplus[7]$\\
$\Delta_{21}[2]\oplus\Delta_{17}[2]\oplus[1]\oplus[15]$ & $\Delta_{19}[4]\oplus\Delta_{11}[4]\oplus[1]\oplus[7]$\\
$\Delta_{19}[4]\oplus[1]\oplus[15]$ & $\Delta_{21,9}[2]\oplus\Delta_{15}[4]\oplus[1]\oplus[7]$\\
$S\oplus\Delta_{19}[2]\oplus\Delta_{15}[2]\oplus[13]$ & $S\oplus\Delta_{19}[2]\oplus\Delta_{11}[6]\oplus[5]$\\
$S\oplus\Delta_{17}[4]\oplus[13]$ & $S\oplus\Delta_{19,7}[2]\oplus\Delta_{15}[2]\oplus\Delta_{11}[2]\oplus[5]$\\
$\Delta_{17}[6]\oplus[1]\oplus[11]$ & $\Delta_{21}[2]\oplus\Delta_{11}[8]\oplus[1]\oplus[3]$\\
$\Delta_{21}[2]\oplus\Delta_{15}[4]\oplus[1]\oplus[11]$ & $\Delta_{21,5}[2]\oplus\Delta_{17}[2]\oplus\Delta_{11}[4]\oplus[1]\oplus[3]$\\
$\Delta_{21,13}[2]\oplus\Delta_{17}[2]\oplus[1]\oplus[11]$ & $S\oplus\Delta_{11}[10]\oplus[1]$\\
$S\oplus\Delta_{19}[2]\oplus\Delta_{15}[2]\oplus\Delta_{11}[2]\oplus[9]$ & $\Delta_{11}[12]$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:niemeier-arthur}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each parameter of \cref{tab:niemeier-parameters} has dimension $24$, and the eigenvalues of its infinitesimal character are
$\pm11,\pm10,\dots,\pm1,0,0$, those of the trivial representation of $\mathrm{SO}_{24}$.
\item Each parameter contains a summand $\pi[d]$ with $d\ge2$. Hence none of the twenty-four eigenforms is tempered at any prime: the
second-order motive of the even unimodular datum of rank $24$ has no tempered constituent.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) A summand $[d]$ contributes $\frac{d-1}2,\frac{d-3}2,\dots,-\frac{d-1}2$; a summand $\pi[d]$ with $\pi$ of weights $\pm\frac w2$ (and $\pm\frac v2$
for $\Delta_{w,v}$) contributes the sums of these with the weights of $[d]$; $\mathrm{Sym}^{2}\Delta_{11}$ contributes $11,0,-11$. The count, made
for each of the twenty-four rows (\cref{app:computations}), checks the transcription of the table. (ii) Each of the twenty-four rows of
\cref{tab:niemeier-parameters} has a summand $\pi[d]$ with $d\ge2$, by inspection.
If $\pi[d]$ is a summand with $d\ge2$, then, $\pi$ being self-dual, its Satake class at $p$ contains with each eigenvalue $\alpha$ its inverse,
and the Satake class of $\pi[d]$ contains $\alpha p^{(d-1)/2}$ and $\alpha^{-1}p^{(d-1)/2}$, whose product is $p^{d-1}\neq1$; so one of them has absolute value different from $1$, and the Satake class of the eigenform is not contained in a compact
subgroup. For $\pi=[1]$ the same holds with $\alpha=1$.
\end{proof}

The definite strata of the even unimodular data are thus the opposite of the cuspidal parts of the fourfold. There the Satake parameters
are tempered, by the Ramanujan conjecture for Hilbert modular forms \cite{Blasius2006}, and the reflected form is positive
(\cref{thm:FT5}); here every eigenform is of Arthur type, and the counting pairing is positive all the same. The cuspidal constituents
of the parameters are $\Delta_w$, $\mathrm{Sym}^{2}\Delta_{11}$ and $\Delta_{w,v}$; for the first two their temperedness at every prime is
Deligne's theorem \cite{Deligne1974}. The strings $[d]$ are Lefschetz strings of projective spaces.

\subsection{Supersingular K3 surfaces and the alien place $p$}\label{ss:hasse-k3}
The product formula, which is the only bond between the finite and the archimedean components of the sign class (\cref{thm:three-layers}),
can be watched at work on the second cohomology of K3 surfaces. In characteristic zero the intersection form on $H^{2}$ has signature
$(3,19)$; on a supersingular K3 surface in characteristic $p$ every class of $H^{2}$ is algebraic and the form has signature $(1,21)$. The
following proposition shows that the change is forced by a change of the local datum at the single prime $p$.

Let $\Lambda_{\mathrm{K3}}=U^{3}\perp E_8(-1)^{2}$, with $U$ the hyperbolic plane: the second integral cohomology of a complex K3 surface with its
cup product is isometric to $\Lambda_{\mathrm{K3}}$, an even unimodular lattice of signature $(3,19)$ \cite[Ch.~VIII]{BarthEtAl2004}. Let $X$ be a
K3 surface over $\Fpbar$, $p$ odd, which is supersingular in the sense that its Picard number is $22$. Then $N=NS(X)$ is an even lattice of
signature $(1,21)$ and discriminant $-p^{2\sigma}$ for an integer $1\le\sigma\le10$, the Artin invariant \cite{Artin1974}; the signature is also
\cref{thm:hodge-index}, and evenness follows from the adjunction formula. Since $N$ has rank $b_2=22$ and numerical and homological equivalence
agree on divisors up to torsion \cite{Matsusaka1957}, the cycle class map identifies $N\otimes\Ql$ with $H^{2}(X,\Ql(1))$, so $N\otimes\Q$ is a
rational structure of the quadratic Tate datum of all of $H^{2}$.

\begin{proposition}\label{prop:k3-alien}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every prime $\ell\ne p$, $N\otimes\Z_\ell\cong\Lambda_{\mathrm{K3}}\otimes\Z_\ell$; in particular the completions of $N\otimes\Q$ and
$\Lambda_{\mathrm{K3}}\otimes\Q$ agree at every prime $\ell\ne p$.
\item $\disc(N\otimes\Q)=\disc(\Lambda_{\mathrm{K3}}\otimes\Q)=-1$ in $\Q^{\times}/\Q^{\times2}$.
\item $\hasse_\infty(N)=+1$ and $\hasse_\infty(\Lambda_{\mathrm{K3}})=-1$.
\item $\hasse_p(N\otimes\Q_p)=-1$ and $\hasse_p(\Lambda_{\mathrm{K3}}\otimes\Q_p)=+1$. Hence the two rational quadratic spaces differ exactly at $p$ and at
$\infty$.
\item The admissible sets of the two data are disjoint: for the datum of $N$, $S=\{1,5,9,13,17,21\}$; for that of $\Lambda_{\mathrm{K3}}$, $S=\{3,7,11,15,19\}$.
The cycles of $X$ realize the stratum $s=21$, and every complex K3 surface the stratum $s=19$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $\ell\ne p$, $N\otimes\Z_\ell$ is unimodular, since its discriminant $-p^{2\sigma}$ is a unit, and even. For $\ell$ odd, unimodular
$\Z_\ell$-lattices are classified by rank and the square class of the determinant \cite[Ch.~IX]{OMeara1963}, and $-p^{2\sigma}\equiv-1=\det\Lambda_{\mathrm{K3}}$
modulo squares. For $\ell=2$, even unimodular $\Z_2$-lattices of the same rank are classified by the square class of the determinant, as in the
proof of \cref{lem:e8-local}, and the determinants agree modulo squares. (ii) is the same computation over $\Q$. (iii) A form of negative index
$s$ has $\hasse_\infty=(-1)^{s(s-1)/2}$ (\cref{prop:real-shadow}); for $s=21$ the exponent is $210$, for $s=19$ it is $171$. (iv) The lattice
$\Lambda_{\mathrm{K3}}\otimes\Z_p$ is unimodular and $p$ is odd, so $\hasse_p(\Lambda_{\mathrm{K3}})=1$. By the product formula $\prod_v\hasse_v=1$ for both forms;
by (i) their invariants agree at every $v\notin\{p,\infty\}$; so $\hasse_p(N)\hasse_\infty(N)=\hasse_p(\Lambda_{\mathrm{K3}})\hasse_\infty(\Lambda_{\mathrm{K3}})=-1$, and
$\hasse_p(N)=-1$ by (iii). (v) By \cref{thm:FT1}, $S$ is the set of $s\in[0,22]$ with $(-1)^{s}=\sgn d=-1$ and $(-1)^{s(s-1)/2}=\hasse_f$. For $N$,
$\hasse_f=\hasse_\infty(N)^{-1}=1$, so $s$ is odd with $s(s-1)/2$ even, that is $s\equiv1\pmod 4$; for $\Lambda_{\mathrm{K3}}$, $\hasse_f=-1$ and $s\equiv3\pmod
4$. The signatures $(1,21)$ and $(3,19)$ give $s=21$ and $s=19$.
\end{proof}

The proposition is the Hasse barrier read backwards. The finite places away from $p$ are the same for every K3 surface, in every
characteristic. The crystalline datum at $p$ of a supersingular K3 surface, which by Ogus's theory is $N\otimes\Z_p$ with its form
\cite{Ogus1979}, carries the Hasse--Witt invariant $-1$; the product formula carries this sign to the real place, and the admissible strata move
from $\{3\bmod 4\}$ to $\{1\bmod 4\}$. Two positive directions are lost: in characteristic zero the Hodge--Riemann relations make the form
positive on the real part of $H^{2,0}\oplus H^{0,2}$, a plane of transcendental classes; on the supersingular surface every class is algebraic,
and the Hodge index theorem makes the form negative on the orthogonal complement of an ample class. The rational structure of the
supersingular surface cannot be the Betti structure of any lift, because the local data differ at $p$, and this is the arithmetic form of
the fact that its Tate classes do not all lift to characteristic zero.

\begin{remark}[Supersingular abelian surfaces]\label{rem:abelian-surface-alien}
The same computation applies to $Y=E_i\times E_j$ with $E_i,E_j$ supersingular. By \cref{lem:hom-block}, $NS(Y)=\Z e_1\oplus\Z e_2\oplus\{D_\phi\}$ is the
orthogonal sum of the hyperbolic plane spanned by $e_1,e_2$ and the lattice $\Hom(E_i,E_j)$ with the form $-b$, of determinant $\det b=p^{2}$; so $NS(Y)$
is even of rank $6=b_2$, signature $(1,5)$ and determinant $-p^{2}$. The Betti lattice of a complex abelian surface is $U^{3}$, of signature $(3,3)$ and
determinant $-1$. As in \cref{prop:k3-alien}, the completions agree at every $\ell\ne p$, $\hasse_\infty$ is $+1$ for $s=5$ and $-1$ for $s=3$, so
$\hasse_p(NS(Y))=-1$ while $\hasse_p(U^{3})=1$; the admissible sets are $\{1,5\}$ and $\{3\}$, and the cycles choose $s=5$. On the Hom block alone
this is the choice of $s=0$ for $\psi=b$ in \cref{prop:hom-block}(ii).
\end{remark}

In the terminology of \cref{sec:tides}, the alien place of a supersingular K3 surface is $p$ itself. The positivity of the primitive part of $N$,
with respect to an ample class, is the Hodge index theorem; by \cref{cor:hodge-index-local} it is invisible to the finite places, and by the
proposition the finite places nevertheless know that the structure is not that of characteristic zero. The two pieces of information are
independent: the local datum at $p$ fixes the residue class of the stratum, the cycles choose the stratum within it.

\subsection{The barrier in the Witt group}\label{ss:hasse-witt-group}
The Hasse barrier has a compact algebraic formulation. Let $W(k)$ denote the Witt group of nondegenerate quadratic forms over a field $k$ of
characteristic zero, in which hyperbolic forms are zero, and $\sigma\colon W(\Q)\to W(\R)\cong\Z$ the signature.

\begin{proposition}\label{prop:witt-kernel}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item The kernel of the localization map $W(\Q)\to\prod_pW(\Q_p)$, the product over all primes, is the infinite cyclic group generated by the class of
$E_8\otimes\Q\cong\form{1}^{8}$, and the signature maps it isomorphically onto $8\Z$.
\item For a coherent datum $\Tdat$ of rank $n$ and $s,s+4\in S(\Tdat)$, the rational structures of \cref{thm:FT1}(i) satisfy
\[
  W_{s+4}\perp\form{1}^{8}\ \cong\ W_s\perp H^{4},\qquad\text{so}\qquad [W_{s+4}]=[W_s]-[\form{1}^{8}]\ \text{in }W(\Q),
\]
with $H$ the hyperbolic plane.
\item Integrally, $E_8\otimes\Z_p\cong H^{4}\otimes\Z_p$ for every prime $p$ (\cref{lem:e8-local}); the even unimodular lattice $E_8$ is the integral generator of the
barrier.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By \cref{lem:e8-local}, $\form{1}^{8}\cong E_8\otimes\Q$ is hyperbolic over every $\Q_p$, so its class lies in the kernel; its signature is $8$. Let $x$ be in
the kernel and represent $x$ and $0$ by forms $V$, $V'=H^{k}$ of the same rank $2k$ (adding hyperbolic planes to $V$ if necessary). Then $V$ and $V'$ have
isometric completions at every prime, by Witt cancellation and the triviality of $x$ in $W(\Q_p)$. By \cref{thm:FT1}(ii) their negative indices are
congruent modulo $4$, so $\sigma(x)=\sigma(V)-\sigma(V')=(2k-2s)-(2k-2k)$ is a multiple of $8$ (here $s$ is the negative index of $V$ and $k$ that of $V'$, and
$s\equiv k\pmod 4$). The localization $W(\Q)\to W(\R)\times\prod_pW(\Q_p)$ is injective by the theorem of Hasse and Minkowski \cite[Ch.~IV]{Serre1973},
\cite[Ch.~6]{Scharlau1985}: a form that is hyperbolic everywhere locally is hyperbolic, isotropy being a local-global property. Hence an element of the
kernel is determined by its signature, which is a multiple of $8$, and $x=\tfrac{\sigma(x)}8[\form{1}^{8}]$.

(ii) Both sides have rank $n+8$ and signature $(n-s+4,s+4)$; at every prime $\form{1}^{8}$ and $H^{4}$ are isometric and $W_{s+4}\otimes\Q_p\cong W_s\otimes\Q_p\cong T_p$,
so the completions agree. By the Hasse--Minkowski theorem the two forms are isometric. In the Witt group $[H^{4}]=0$.

(iii) is \cref{lem:e8-local}.
\end{proof}

The proposition gives the Hasse barrier its simplest form: passing from one stratum to the next one up is subtracting a rational $E_8$ in
the Witt group. A finite-place criterion for positivity would have to detect an $E_8$ by its completions, which are those of $H^{4}$. By (ii)
with $s=0$, the companion of \cref{thm:FT2}(i) of a positive definite form $W$ of rank $n\ge4$ is the form $W'$ of signature $(n-4,4)$ with
$W'\perp\form{1}^{8}\cong W\perp H^{4}$. In the integral form (ii) of that theorem the role is played by $E_8$ itself: a positive definite lattice $L$ and its
companion $L'$ have the same completions, as $E_8$ and $H^{4}$ do, and $L\perp H^{4}$ and $L'\perp E_8$ are lattices of the same rank, signature and
completions at every prime.

The same element governs all the examples of the paper. The even unimodular data of ranks $8$ and $16$ are its multiples; the supersingular K3
surface differs from a complex K3 surface not by an $E_8$ but by a change of the local datum at $p$, which shifts the admissible residue class
by two (\cref{prop:k3-alien}); and on the fourfold the four strata $\{0,4,8,12\}$ of a cuspidal block are $W_0$, $W_0-E_8$, $W_0-2E_8$ and $W_0-3E_8$ in
the Witt group, of which the Goren--Oort cycles choose the first.

\section{Polarization as compactness and the unified Cartan principle}\label{sec:compactness}

Weil proved the Riemann hypothesis for curves through the positivity of a trace form on correspondences
\cite{Weil1948}; Grothendieck's Hodge-type conjecture was designed to make the same argument work in every dimension
\cite{Grothendieck1969,Kleiman1968}; Saavedra and Deligne--Milne made the positivity of the trace form the definition of
a Weil form in a Tannakian category \cite{Saavedra1972,DeligneMilne1982}. This section closes the circle. It proves
that, given the Lefschetz conjecture, the Hodge-type conjecture is equivalent to the positivity of the Rosati trace form
on all endomorphisms of the algebraic classes and to the compactness at infinity of the orthogonal group of the Kleiman
form (\cref{thm:FT3}). It then proves that in the four known sources of positivity the positive form has the shape
$U^{*}CU$ of a Cartan datum, positivity being the triviality of a Weil operator on the relevant space
(\cref{thm:FT4}).

The equivalence of (a) and (c) in \cref{thm:FT3}(ii) is in substance due to Weil and Kleiman: Kleiman deduced the Riemann
hypothesis from the positivity of $\tr(f\circ f')$ under the standard conjectures \cite[\S\S3--4]{Kleiman1968}, and
Milne gave the Tannakian form \cite[\S1]{Milne1994}. What is added here is the converse with an explicit rank-one
certificate, the compactness form (d), the verification of the finite core (\cref{app:formal}), and the reading of all four sources of
positivity as one principle.

\subsection{The Rosati form of a symmetric matrix}\label{ss:comp-rosati}
For an invertible real symmetric $n\times n$ matrix $S$ and a real $n\times n$ matrix $F$, let $F^{\dagger}=S^{-1}F^{\mathsf
T}S$ be the $S$-adjoint, so that $(Fx)^{\mathsf T}Sy=x^{\mathsf T}S(F^{\dagger}y)$, and
\[
  \Ros_S(F)=\tr(F\,F^{\dagger})=\tr\bigl(F\,S^{-1}F^{\mathsf T}S\bigr).
\]

\begin{lemma}[The Rosati form is a tensor product]\label{lem:rosati-kron}
Write $\operatorname{vec}F\in\R^{n\times n}$ for the vector of entries of $F$. Then
$\Ros_S(F)=(\operatorname{vec}F)^{\mathsf T}(S\otimes S^{-1})(\operatorname{vec}F)$, where $\otimes$ is the Kronecker
product.
\end{lemma}

\begin{proof}
Expand the trace: $\tr(FS^{-1}F^{\mathsf T}S)=\sum_{a,b,c,e}F_{ab}(S^{-1})_{bc}F_{ec}S_{ea}$, which is the quadratic
form of $S\otimes S^{-1}$ on $\operatorname{vec}F$ after the symmetry $(S^{-1})_{bc}=(S^{-1})_{cb}$.
\end{proof}
\begin{lemma}[Rank-one evaluation]\label{lem:rosati-rank-one}
For vectors $x$, $y$ and $F=x\,(Sy)^{\mathsf T}$, that is $Fz=(y^{\mathsf T}Sz)\,x$,
\[
  \Ros_S(F)=(x^{\mathsf T}Sx)\,(y^{\mathsf T}Sy).
\]
\end{lemma}

\begin{proof}
$FS^{-1}=x\,y^{\mathsf T}$, $F^{\mathsf T}S=(Sy)\,(Sx)^{\mathsf T}$, so $FS^{-1}F^{\mathsf T}S=x\,(y^{\mathsf T}Sy)\,(Sx)^{\mathsf
T}$, whose trace is $(y^{\mathsf T}Sy)(x^{\mathsf T}Sx)$.
\end{proof}
\begin{proposition}[Finite core of FT3]\label{prop:rosati-core}
Let $S$ be invertible symmetric with $e^{\mathsf T}Se>0$ for some $e$. Then $S$ is positive definite if and only if
$\Ros_S$ is positive definite.
\end{proposition}

\begin{proof}
If $S$ is positive definite, so are $S^{-1}$ and $S\otimes S^{-1}$, and \cref{lem:rosati-kron} gives the positivity of
$\Ros_S$. Conversely, suppose $\Ros_S$ positive definite and let $x\ne0$. Since $Se\ne0$, the matrix
$F=x\,(Se)^{\mathsf T}$ is not zero, and \cref{lem:rosati-rank-one} gives $0<\Ros_S(F)=(x^{\mathsf T}Sx)(e^{\mathsf
T}Se)$, so $x^{\mathsf T}Sx>0$.
\end{proof}
\begin{lemma}[Compactness]\label{lem:compact-definite}
Let $\beta$ be a nondegenerate symmetric bilinear form on a finite-dimensional real vector space $V$. The orthogonal
group $O(V,\beta)$ is compact if and only if $\beta$ is definite.
\end{lemma}

\begin{proof}
If $\beta$ is definite, $O(V,\beta)$ is a closed subgroup of the orthogonal group of a Euclidean structure, hence compact.
If $\beta$ is indefinite, there are vectors $u,w$ with $\beta(u,u)=\beta(w,w)=0$ and $\beta(u,w)=1$ spanning a hyperbolic
plane $P$, and $V=P\perp P^{\perp}$. For $t\ne0$ the map acting by $u\mapsto tu$, $w\mapsto t^{-1}w$ on $P$ and by the
identity on $P^{\perp}$ is an isometry; these isometries form an unbounded subset of $\GL(V)$.
\end{proof}
\subsection{Polarization as compactness}\label{ss:comp-ft3}

\begin{theorem}[Polarization is compactness; \FTback{3}]\label{thm:FT3}\leavevmode
\FTthree
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT3} \textup{(FT3)}]
Part (i) is \cref{prop:rosati-core}. For part (ii), the assumptions $\Lef(Y)$ and $\Dconj(Y)$ give the Lefschetz
decomposition of $A^{*}(Y)$ and make the Kleiman form $\Kl_Y$ of \cref{def:kleiman-form} defined and nondegenerate:
homological and numerical equivalence agree, the intersection pairing between $A^{i}$ and $A^{d-i}$ is perfect, and
$L^{d-2i}\colon A^{i}\to A^{d-i}$ is an isomorphism for $2i\le d$; so the pairing $(x,y)\mapsto\deg(x\cdot L^{d-2i}y)$ on
$A^{i}$ is perfect, and so is $\Kl_Y$, which differs from it by signs on the orthogonal Lefschetz components
(\cref{lem:kleiman-cup}). Choose a basis of $A^{*}(Y)$ and let $S$ be the Gram matrix of $\Kl_Y$.

(a)$\Leftrightarrow$(b) is \cref{lem:kleiman-cup}, applied in every degree $i\le d/2$, and the definition of $\Kl_Y$ in
degrees above $d/2$ by transport along the isomorphisms $L^{2i-d}$.

(b)$\Rightarrow$(c). If $S$ is positive definite, $\Ros_S$ is positive definite on all real matrices by (i), hence
positive on nonzero rational matrices, and $\Ros_S(F)=\tr(f\circ f^{\dagger})$ for the endomorphism $f$ with matrix $F$,
because the matrix of $f^{\dagger}$ is $S^{-1}F^{\mathsf T}S$.

(c)$\Rightarrow$(b). The unit class $\mathbf 1\in A^{0}(Y)$ satisfies $\Kl_Y(\mathbf 1,\mathbf 1)=\deg L^{d}>0$. The
quadratic form $\Ros_S$ has rational coefficients; if it is positive on nonzero rational matrices, it is positive
semidefinite on real matrices, and its radical, the kernel of a rational symmetric matrix, is spanned by rational vectors;
it is therefore zero, and $\Ros_S$ is positive definite. Then (i) applies with $e=\mathbf 1$.

Every endomorphism of $A^{*}(Y)$ is induced by an algebraic correspondence: the endomorphisms
$z\mapsto\Kl_Y(w,z)\,x$, for $w,x\in A^{*}(Y)$, span $\End_\Q(A^{*}(Y))$ because $\Kl_Y$ is nondegenerate, and each is
induced by the correspondence $w'\times x$ on $Y\times Y$, where $w'$ is the algebraic class with $\Kl_Y(w,z)=\deg(w'\cdot z)$
for all $z$. The class $w'$ is obtained from $w$ by the Lefschetz sign and the operators $L^{\pm(d-2i)}$, which are
algebraic under $\Lef(Y)$; and $(\mathrm{pr}_2)_{*}\bigl((w'\times x)\cdot\mathrm{pr}_1^{*}z\bigr)=\deg(w'\cdot z)\,x$.

(b)$\Leftrightarrow$(d). Since $\Kl_Y$ is nondegenerate and $\Kl_Y(\mathbf 1,\mathbf 1)>0$, it is positive definite if and
only if it is definite, which by \cref{lem:compact-definite} is the compactness of $O(A^{*}(Y)\otimes\R,\Kl_Y)$.
\end{proof}

The four conditions of (ii) are four faces of one property. Condition (a) is Grothendieck's; condition (c) says that the
Kleiman form is a Weil form in the sense of Saavedra and Deligne--Milne (\cref{rem:weil-form}), so that the numerical
motive of $Y$ with its Kleiman form is polarized; condition (d) says that the automorphism group of this polarized motive,
an algebraic group over $\Q$ whose rational points are the invertible correspondences preserving $\Kl_Y$, is compact at
the archimedean place. The theorem thus identifies three notions that are usually kept apart: \emph{positivity} of a
form on cycles, \emph{polarization} of a motive, and \emph{compactness} of a group at infinity.

\begin{corollary}[Kottwitz compactness]\label{cor:kc}
Let $\KC(Y)$ be the statement that the real orthogonal group of the Kleiman form of $Y$ is compact. Under $\Lef(Y)$ and
$\Dconj(Y)$, $\KC(Y)\Leftrightarrow\HSC(Y)$. For the reduction of a Shimura variety of PEL type at a point $\phi$ of its
isogeny classes, the analogous statement for the group $I_\phi$ of self-isogenies preserving the polarization is a theorem
of Kottwitz: $I_\phi(\R)$ is compact modulo the center \cite{Kottwitz1990,Kottwitz1992}, a consequence of the positivity of
the Rosati involution.
\end{corollary}

\begin{proof}
The equivalence is (a)$\Leftrightarrow$(d) of \cref{thm:FT3}(ii). The statement on $I_\phi$ is cited.
\end{proof}

\Cref{cor:kc} explains a coincidence of the theory of Shimura varieties in characteristic $p$. There the automorphism
group of the motive of a point is compact modulo center at infinity, and this compactness is what makes the
zero-dimensional Shimura varieties of the basic locus finite sets with positive counting measures. The corollary says
that this compactness, for the motive of an arbitrary variety, \emph{is} the Hodge-type conjecture.

\subsection{Cartan data}\label{ss:comp-cartan}

\begin{proposition}[Finite core of FT4]\label{prop:cartan-core}
Let $C$ be a real symmetric involution and $U$ an invertible real matrix of the same size. Then $U^{\mathsf T}CU$ is
positive definite if and only if $C=1$. The same holds over $\C$ for a hermitian involution $C$ and $U^{*}CU$.
\end{proposition}

\begin{proof}
If $C=1$, $U^{\mathsf T}U$ is positive definite since $U$ is invertible. Conversely, congruence by $U^{-1}$ shows that $C$ is
positive definite; then $C+1$ is positive definite, hence invertible, and $(C-1)(C+1)=C^{2}-1=0$ gives $C=1$. The complex
case is the same argument with $U^{*}$.
\end{proof}
\begin{corollary}\label{cor:cartan-injective}
For a Cartan datum $(H,C,U)$ of $(W,\beta)$, not necessarily square: if $C$ is the identity on $U(W)$, then $\beta$ is
positive definite. If the datum is square, the converse holds.
\end{corollary}

\begin{proof}
If $C$ is the identity on $U(W)$, $\beta(x,x)=\form{Ux,Ux}_H>0$ for $x\ne0$. The converse for a square datum is
\cref{prop:cartan-core}.
\end{proof}

\subsection{The four sources of positivity}\label{ss:comp-sources}

\begin{proposition}[Hodge theory, (P$\infty$)]\label{prop:source-hodge}
Let $X$ be a smooth projective complex variety of dimension $d$, $L$ an ample class and $2i\le d$. On the primitive
cohomology $P=H^{2i}_{\mathrm{prim}}(X,\R)$ let $Q(x,y)=(-1)^{i}\int_Xx\wedge y\wedge L^{d-2i}$, and let $C$ be the Weil
operator, acting by $\mathrm i^{p-q}$ on the $(p,q)$-component. Then $h(x,y)=Q(Cx,y)$ is a positive definite inner product
on $P$, $C$ is an $h$-self-adjoint involution, and $(P,C,U)$ with $U$ the inclusion of the primitive Hodge classes of type
$(i,i)$ is a Cartan datum for $Q$ on them, with $C=1$ on $U(W)$.
\end{proposition}

\begin{proof}
Since $p+q=2i$ is even, $\mathrm i^{p-q}=\pm1$ and $C$ is a real involution. The Hodge--Riemann bilinear relations state that
$\mathrm i^{p-q}(-1)^{2i(2i-1)/2}\int x\wedge\bar x\wedge L^{d-2i}>0$ for a nonzero primitive class of type $(p,q)$, and
$(-1)^{2i(2i-1)/2}=(-1)^{i}$; so $h(x,\bar x)=Q(Cx,\bar x)>0$, the Hodge decomposition being $h$-orthogonal. As $Q$ is
symmetric and $C$ preserves it, $h$ is symmetric, $C$ is $h$-self-adjoint, and $Q(x,y)=h(Cx,y)=\form{x,Cy}_h$ because
$C^{2}=1$. On classes of type $(i,i)$, $C=\mathrm i^{0}=1$.
\end{proof}

\begin{proposition}[Rosati, (P1)]\label{prop:source-rosati}
Let $A$ be a complex abelian variety with a polarization, $E$ its Riemann form on $H_1(A,\R)$ and $J$ the complex
structure, normalized so that $h(x,y)=E(Jx,y)$ is symmetric positive definite. On $H=\End_\R(H_1(A,\R))$ let
$\form{f,g}=\tr(f\,g^{*})$, with $g^{*}$ the $h$-adjoint, and $C(f)=JfJ^{-1}$. Then $C$ is a self-adjoint involution of
$H$, the Rosati trace form satisfies $\Tr(f\circ g^{\dagger})=\form{Cf,g}$, and $(H,C,U)$, with $U$ the inclusion of
$\End^{0}(A)\otimes\R$, is a Cartan datum for it, with $C=1$ on $U(\End^{0}(A)\otimes\R)$.
\end{proposition}

\begin{proof}
$J$ is $h$-orthogonal, so $C$ is an isometry of $\form{\ ,\ }$; $C^{2}(f)=J^{2}fJ^{-2}=f$; an isometric involution is
self-adjoint. The Rosati involution is the $E$-adjoint. From $E(u,v)=-h(Ju,v)$ and $J^{*}=-J$ one gets
$E(fx,y)=h(x,f^{*}Jy)$ and $E(x,f^{\dagger}y)=h(x,Jf^{\dagger}y)$, so $f^{\dagger}=J^{-1}f^{*}J$. Then
$\tr(fg^{\dagger})=\tr(fJ^{-1}g^{*}J)=\tr(JfJ^{-1}g^{*})=\form{Cf,g}$. Endomorphisms of $A$ commute with $J$, so $C$ is the
identity on them. (The trace $\Tr$ on $\End^{0}(A)$ used for the Rosati form is the trace on $H_1$, up to the factor $2$
of the reduced trace convention.)
\end{proof}

In characteristic $p$ the positivity of the Rosati form is Weil's theorem \cite{Weil1948}, see \cite[\S21]{Mumford1970};
it is the case of divisors on $A\times A^{\vee}$ of the Hodge index theorem, and \cref{prop:source-rosati} is its Hodge
theoretic shadow.

\begin{proposition}[Basic-locus cycles, (P0)]\label{prop:source-basic}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the quaternionic setting, on the Tate classes of a generic cuspidal $\pi$-part, the cup form is congruent to
$\Pet\otimes(-1)^{d/2}G_d(T_\pi)$, and $(-1)^{d/2}G_d(2\cos\varphi)=V_d(e^{\mathrm i\varphi})V_d(e^{\mathrm i\varphi})^{*}$ for
$T_\pi=2\cos\varphi$: a square Cartan datum with $C=1$.
\item In the unitary setting, $(-1)^{n-1}M=\Lag\,\Perm_\sigma\Lag^{*}$ with $\Lag$ invertible and $\Perm_\sigma$ the
permutation matrix of the duality involution $\sigma(\gamma)=1/\bar\gamma$ of the Satake parameters: a square Cartan datum
with $C=\Perm_\sigma$, and $C=1$ if and only if $\pi$ is tempered at $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
These are Theorems A-Q and A-U of \cite{Liu2026AHMII}; the first rests on the computation of Tian and Xiao
\cite[Thm.~4.3]{TianXiao2019} and the spin-chain identity, the second on the intersection matrix of Helm, Tian and Xiao
\cite[Thm.~6.8]{HelmTianXiao2017} and the Bezout form. The identity $C=1\Leftrightarrow\sigma=\mathrm{id}$ is the
statement that $1/\bar\gamma=\gamma$ for all parameters, that is $\abs\gamma=1$.
\end{proof}
\begin{proposition}[Liftable classes, (P$\infty'$)]\label{prop:source-lift}
Let $\mathcal Y$ be a smooth projective scheme over a complete discrete valuation ring $R$ with fraction field of
characteristic $0$ and residue field $k$ of characteristic $p$, with ample $\mathcal L$, special fiber $Y$ and generic fiber
$Y_\eta$. Let $W\subset A^{i}(Y)$ be the space of specializations of primitive algebraic classes of $Y_{\bar\eta}$. Then
the cup form on $W$ is the restriction of the cup form of $Y_{\bar\eta}$ under the specialization map, and a Cartan datum
for it is obtained from \cref{prop:source-hodge} applied to a complex model of $Y_{\bar\eta}$, with $C=1$ on the image.
\end{proposition}

\begin{proof}
Intersection numbers are preserved by specialization \cite[\S20.3]{Fulton1998}, and the specialization of a primitive
class is primitive because $\mathcal L$ specializes to $L$. Choose an embedding of the algebraic closure of the fraction
field into $\C$; the algebraic classes of $Y_{\bar\eta}$ become Hodge classes of type $(i,i)$ on the complex variety, and
\cref{prop:source-hodge} applies. The map $U$ is the composite of the inverse of specialization, defined on $W$ after
dividing by the classes of the generic fiber that specialize to zero (which are numerically trivial, the intersection
numbers being preserved), with the cycle class map to Betti cohomology.
\end{proof}

\begin{theorem}[Unified Cartan principle; \FTback{4}]\label{thm:FT4}\leavevmode
\FTfour
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT4} \textup{(FT4)}]
Part (i) is \cref{prop:cartan-core}. Part (ii) is \cref{prop:source-hodge}, \cref{prop:source-rosati},
\cref{prop:source-basic} and \cref{prop:source-lift}, one for each source of \cref{def:sources}; in each case positivity
follows from \cref{cor:cartan-injective}, and in the square case of (P0) it is equivalent to $C=1$.
\end{proof}

\subsection{Scope of the Cartan principle}\label{ss:comp-meaning}
In each source the positive form is a Gram matrix of vectors in a space with a positive inner product, twisted by a Weil
operator that is an involution, and positivity is the triviality of the Weil operator on the vectors that occur. The
operators are of different origin: the Weil operator $h(\mathrm i)$ of a Hodge structure; conjugation by the complex
structure of an abelian variety; the duality involution $\gamma\mapsto1/\bar\gamma$ of Satake parameters. The spaces with
positive inner product are of different origin too: a Hodge structure; the endomorphisms of $H_1$; the
$\mathfrak{sl}_2$-representations of the dual group in which the basic-locus cycles live. What is common is the
structure of a Cartan involution acting as the identity in a compact form, which is the structure that \cref{thm:FT3} attaches
to the Hodge-type conjecture itself: a polarized motive has a compact automorphism group at infinity, and a compact form
of a real group is the fixed locus of a Cartan involution.

What distinguishes (P0) is visible in the shape of its Cartan datum: the space $H$ is a representation of the
dual group (a tensor power of the standard representation of $\SL_2$ for the quaternionic family, the standard
representation of $\GL_n$ for the unitary one), not the endomorphism space of a Hodge structure, and the Weil operator acts
on Satake parameters, not on Hodge types. \Cref{sec:arthur} shows that the same Cartan datum, evaluated at non-tempered
parameters, produces the Lefschetz sign of \cref{lem:kleiman-cup}.

\subsection{Examples of compactness}\label{ss:comp-examples}

\begin{example}[Elliptic curves]\label{ex:comp-elliptic}
Let $E$ be an elliptic curve over $\Fqbar$ with a polarization. The automorphisms of the polarized motive $h^{1}(E)$ are the units
of $\End^{0}(E)$ of reduced norm one. If $E$ is supersingular, this group is $B_{p,\infty}^{1}$, whose real points form
$\mathbb H^{1}=\SU(2)$, compact; if $E$ is ordinary, it is the norm-one torus of an imaginary quadratic field, whose real points form
the circle $\mathrm U(1)$, compact. In both cases the Rosati form $\Tr(u\bar u)=2\Nm(u)$ is positive definite on $\End^{0}(E)$, and
\cref{thm:FT3} identifies the two facts. The groups $I_\phi$ of Kottwitz for the points of the modular curve are $B_{p,\infty}^{\times}$
and $\Res_{K/\Q}\Gm$, compact modulo their centers at infinity \cite{Kottwitz1992}.
\end{example}

\begin{example}[An indefinite form]\label{ex:comp-indefinite}
If a nondegenerate symmetric form has a hyperbolic plane, with basis $u,w$, $\beta(u,u)=\beta(w,w)=0$, $\beta(u,w)=1$, the maps
$\diag(t,t^{-1})$ on the plane, extended by the identity, are isometries for every $t\ne0$; their entries are
unbounded, and the orthogonal group is not compact. For the cup form on $A^{1}(\PP^{1}\times\PP^{1})$, with basis $h_1,h_2$, these are
the maps $h_1\mapsto th_1$, $h_2\mapsto t^{-1}h_2$: isometries of the cup form that are not induced by correspondences preserving the
Kleiman form, which is definite.
\end{example}

\subsection{The Weil operator detects the Hodge classes}\label{ss:comp-weil-detects}
\Cref{prop:source-rosati} can be made completely explicit for an elliptic curve over $\C$. Take $H_1(E,\R)=\R^{2}$ with
$J=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ and $h$ the standard inner product. The Weil operator on
$M_2(\R)=\End(H_1)$ is $C(f)=JfJ^{-1}$; it fixes the matrices $\bigl(\begin{smallmatrix}a&-b\\b&a\end{smallmatrix}\bigr)$ that
commute with $J$ and changes the sign of the matrices $\bigl(\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\bigr)$ that anticommute
with it. The Rosati form $\tr(fJ^{-1}f^{\mathsf T}J)=\form{Cf,f}$ on all of $M_2(\R)$ therefore has signature $(2,2)$: positive on the
complex-linear endomorphisms, the real points of the Hodge endomorphisms, and negative on the antilinear ones. An endomorphism of
the Hodge structure, hence any endomorphism of $E$, lies in the positive part. The Weil operator is the involution whose fixed
space is the space of Hodge classes, and positivity on the Hodge classes is its triviality there; this is \cref{thm:FT4}(ii) in the
case (P1).

\subsection{The smallest basic-locus Cartan datum}\label{ss:comp-g2}
For $g=2$ (\cref{ex:g2}), $(-1)G_2(T)=\bigl(\begin{smallmatrix}2&-T\\-T&2\end{smallmatrix}\bigr)$. In the basis
$(\uparrow\downarrow,\downarrow\uparrow)$ the spin vectors are $v_{a_0}=(1,-1)$ and $v_{a_1}(z)=(-z^{-1},z)$. On the unit circle
\[
  \overline{V_2(z)}\,V_2(z)^{\mathsf T}=\begin{pmatrix}2&-(z+z^{-1})\\-(z+z^{-1})&\abs z^{2}+\abs z^{-2}\end{pmatrix}=(-1)G_2(T),
\]
a Gram matrix with Weil operator $C=1$, positive definite for $\abs T<2$. For real $z$,
$V_2(z)\Fl_2V_2(z)^{\mathsf T}$ has entries $v_{a_0}\cdot\Fl v_{a_0}=-2$, $v_{a_0}\cdot\Fl v_{a_1}=z+z^{-1}$ and $v_{a_1}\cdot\Fl
v_{a_1}=-2$, which is $G_2(z+z^{-1})$: the Weil operator is the flip, the form is a hyperbolic plane, and for $T=(N+1)/\sqrt N$ it is the
cup form of the compact dual $\PP^{1}\times\PP^{1}$ of $\mathfrak H\times\mathfrak H$. These two-by-two identities are the cases
$d=2$ of \cref{thm:laurent} and \cref{thm:FT9}(a), and the case of Hilbert modular surfaces at an inert prime, where the
Goren--Oort cycles are the two families of supersingular curves.

\subsection{Weil forms in the sense of Deligne and Milne}\label{ss:comp-weil-forms}
Recall that a nondegenerate form $\phi$ on an object $X$ of a Tannakian category is a Weil form if its parity is central and
$\Tr(u\circ u^{t})>0$ for every nonzero endomorphism $u$ of $X$ \cite[\S1]{Milne1994}. For the numerical motive of a variety $Y$
satisfying $\Lef$ and $\Dconj$, with the Kleiman form, the endomorphisms are the algebraic correspondences modulo numerical
equivalence acting on $A^{*}(Y)$ through their action on cohomology, and \cref{thm:FT3}(ii)(c) says: \emph{$\HSC(Y)$ holds if and only
if the Kleiman form of $Y$ is a Weil form}. The direction from $\HSC$ to Weil forms is the one used by Saavedra to construct the
polarization from the standard conjectures \cite[VI, 4.4]{Saavedra1972}. The converse direction is the rank-one argument of
\cref{prop:rosati-core}: it needs only one class of positive norm, the unit class, and the rank-one correspondences $w'\times x$.

\subsection{Comparison of the four sources}\label{ss:comp-table}
\Cref{tab:cartan} summarizes the Cartan data of the four sources.

\begin{table}[ht]
\caption{The Cartan data of the four sources of positivity.}\label{tab:cartan}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.12\textwidth}>{\raggedright\arraybackslash}p{.27\textwidth}
>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.26\textwidth}@{}}
\toprule
Source & Space $H$ with inner product & Weil operator $C$ & Space where $C=1$\\\midrule
(P$\infty$) & primitive $H^{2i}(X,\R)$, $h=Q(C\cdot,\cdot)$ & $\mathrm i^{p-q}$ on $H^{p,q}$ & Hodge classes of type $(i,i)$\\
(P1) & $\End_\R(H_1(A,\R))$, trace form of $h$ & conjugation by $J$ & endomorphisms of $A$\\
(P0) quaternionic & balanced sector of $(\C^{2})^{\otimes d}$ & $1$ at tempered, flip at real parameters & everything, at tempered $\pi$\\
(P0) unitary & $\C^{n}$ & permutation of $\gamma\mapsto1/\bar\gamma$ & everything, at tempered $\pi$\\
(P$\infty'$) & as (P$\infty$) for a lift & as (P$\infty$) & specializations of Hodge classes\\
\bottomrule
\end{tabular}
\end{table}

In (P$\infty$), (P1) and (P$\infty'$) the space $H$ is larger than the space of algebraic classes and the Weil operator is not
trivial on $H$: positivity on the algebraic classes is the statement that they lie in its fixed space. In (P0) the datum is square and
the Weil operator is trivial on all of $H$ at tempered parameters: there the theory proves more than positivity, namely that
positivity is equivalent to temperedness (\cref{prop:source-basic}). The case (P0) is also the only one of the four in which the
algebraic classes need not lift to characteristic zero: the cuspidal Tate classes of the fourfold of \cref{def:fourfold} do not
\cite{Liu2026AHMII}. With coefficient systems, as in Theorem~C of AHM~II, the same mechanism reaches motives that are not of abelian
type in characteristic zero.

\subsection{The standard conjectures in Kleiman's formulation}\label{ss:comp-kleiman}
We recall the forms of the standard conjectures used in the paper, after Kleiman \cite{Kleiman1968,Kleiman1994}. Let $Y$ be smooth
projective of dimension $d$ over an algebraically closed field, $H$ a Weil cohomology with cycle class map, $L$ an ample class, and
$A^{i}(Y)$ the image of the cycles of codimension $i$ in $H^{2i}(Y)$, with rational coefficients.
\begin{enumerate}[label=(\arabic*)]
\item $\Lef(Y)$: the operator $\Lambda$ of the Lefschetz decomposition of $H^{*}(Y)$ is induced by an algebraic correspondence.
Equivalent forms: the inverse of the hard Lefschetz isomorphism $L^{d-i}\colon H^{i}\to H^{2d-i}$ is algebraic for every $i$; the
K\"unneth projectors and the Hodge star operator built from $L$ and $\Lambda$ are algebraic \cite{Kleiman1968}.
\item $\HSC(Y)$: for $2i\le d$ the form $(-1)^{i}x\cdot y\cdot L^{d-2i}$ is positive definite on the primitive part of $A^{i}(Y)$.
\item $\Dconj(Y)$: homological and numerical equivalence coincide for cycles on $Y$.
\end{enumerate}
Kleiman also uses the conjecture $A(Y)$: $L^{d-2i}\colon A^{i}(Y)\to A^{d-i}(Y)$ is an isomorphism for $2i\le d$; $\Lef(Y)$ implies $A(Y)$,
and $A(Y\times Y)$ implies $\Lef(Y)$ \cite[\S3]{Grothendieck1969}. The Lefschetz conjecture is stable under products, hyperplane
sections and specialization \cite[\S3]{Grothendieck1969}, holds for abelian varieties \cite{Kleiman1968,Kleiman1994}, and in
characteristic zero for many other classes of varieties.

\begin{proposition}[Kleiman]\label{prop:B-HSC-D}
If $\Lef(Y)$ holds and the Kleiman form of $(Y,L)$ is positive definite on $A^{*}(Y)$, then $\Dconj(Y)$ holds.
\end{proposition}

\begin{proof}
Let $x\in A^{i}(Y)$ be numerically trivial. By $\Lef(Y)$ the Lefschetz components of $x$ and the class $x'$ with
$\Kl_Y(x,z)=\deg(x'\cdot z)$ for all $z$ are algebraic, obtained from $x$ by algebraic correspondences (the proof of \cref{thm:FT3}).
Then $\Kl_Y(x,x)=\deg(x'\cdot x)=0$, because $x$ is numerically trivial and $x'$ is algebraic. As $\Kl_Y$ is positive definite on
$A^{*}(Y)$, $x=0$ in $A^{*}(Y)$, that is $x$ is homologically trivial.
\end{proof}

The proposition is the reason why \cref{thm:FT8}(d) obtains $\Dconj$ from $\MPC$ and $\Lef$: $\MPC$ gives $\HSC$, hence the positivity of
the Kleiman form, and $\Lef$ gives the algebraicity needed in the proof.

\subsection{From positivity to the Riemann hypothesis}\label{ss:comp-rh}
For completeness we recall why $\Lef$ and $\HSC$ give the Riemann hypothesis, the argument Grothendieck had in mind
\cite{Grothendieck1969,Kleiman1968}, in the form of \cref{thm:FT3}. Let $Y$ be defined over $\Fq$ with Frobenius $\pi$, and assume
$\Lef(Y\times Y)$ and $\HSC(Y\times Y)$, or simply that the Kleiman form of $Y$ is positive on the algebra of correspondences of $Y$
modulo homological equivalence, which is the content of \cref{thm:FT3}(ii)(c) for $Y$. The graph of $\pi$ acts on $H^{j}(Y)$, and its
adjoint for the Kleiman form is $q^{j}\pi^{-1}$ on $H^{j}$. The subalgebra $\Q[\pi]$ of the algebra of correspondences is commutative and
stable under the adjoint, and the trace form $\tr(f\circ f^{\dagger})$ is positive on it; a commutative semisimple algebra with a
positive involution is a product of totally real and CM fields with the involution acting as complex conjugation in every complex
embedding. Hence $\rho(\pi)\overline{\rho(\pi)}=q^{j}$ for every complex embedding $\rho$ of the eigenvalues on $H^{j}$, which is the
Riemann hypothesis. This is Weil's argument for curves \cite{Weil1948}, and its reading through \cref{thm:FT3} explains the title of
this section: the Riemann hypothesis is the compactness of the closure of the group generated by Frobenius in the orthogonal group of
the Kleiman form.

\subsection{Weil's argument on $C\times C$}\label{ss:comp-weil}
Let $C$ be a smooth projective curve of genus $g$ over $\Fq$ and $S=C\times C$, with the rulings $e_1=\{c\}\times C$, $e_2=C\times\{c\}$. On
$NS(S)$ the intersection form has signature $(1,\rho-1)$ by the Hodge index theorem, and it is negative definite on the orthogonal
complement of $e_1$ and $e_2$. For a correspondence $\gamma$ with $\gamma\cdot e_1=a$ and $\gamma\cdot e_2=b$, the class
$\delta=\gamma-ae_2-be_1$ lies in that complement, so $\delta^{2}\le0$, that is
\[
  \gamma^{2}\le 2ab .
\]
Applied to $\gamma=m\Delta+n\Gamma_F$, with $\Delta$ the diagonal and $\Gamma_F$ the graph of Frobenius, and with $\Delta^{2}=2-2g$,
$\Gamma_F^{2}=q(2-2g)$, $\Delta\cdot\Gamma_F=N$ the number of rational points, $\Delta\cdot e_i=1$, $\Gamma_F\cdot e_1=1$, $\Gamma_F\cdot e_2=q$,
the inequality for all integers $m,n$ gives $\abs{N-q-1}\le2g\sqrt q$ \cite{Weil1948}.

In the language of \cref{thm:FT3}: the algebraic correspondences of $C$, modulo the rulings, form the algebra $\End^{0}(J)$ of the Jacobian,
and the form $-\delta\cdot\delta'$ on the complement is the Rosati trace form $\Tr(f\circ f^{\dagger})$ of $J$ up to a positive factor
(compare \cref{lem:ee-intersections} for $g=1$). The inequality $\delta^{2}\le0$ is the Hodge-type conjecture for $S$ in codimension one
(the Hodge index theorem) and, read on $\End^{0}(J)$, the positivity of the Rosati involution; this is the pattern of the equivalence
(b)$\Leftrightarrow$(c) of \cref{thm:FT3}(ii). Positivity makes the group $\{u\in\End^{0}(J)\otimes\R : uu^{\dagger}=1\}$ compact, the
Frobenius endomorphism satisfies $\Frob\,\Frob^{\dagger}=q$, so $q^{-1/2}\Frob$ lies in that compact group, and the bound on the
eigenvalues of Frobenius on $H^{1}$ is the statement that elements of a compact group have eigenvalues of absolute value one.

\subsection{Serre's K\"ahler analogue}\label{ss:comp-serre}

\begin{proposition}[Serre]\label{prop:serre-kahler}
Let $X$ be a compact K\"ahler manifold of dimension $d$ with a K\"ahler class $\omega$, and $f$ an endomorphism with $f^{*}\omega=q\,\omega$ for a
real $q>0$. Then every eigenvalue of $f^{*}$ on $H^{i}(X,\C)$ has absolute value $q^{i/2}$.
\end{proposition}

\begin{proof}
We follow \cite{Serre1960}. Since $f^{*}(\omega\wedge x)=q\,\omega\wedge f^{*}x$, the rescaled operator $u=q^{-i/2}f^{*}$ on $H^{i}$
preserves the Lefschetz decomposition; it also preserves the Hodge decomposition. The form
$Q(x,y)=(-1)^{i(i-1)/2}\int x\wedge y\wedge\omega^{d-i}$ on primitive $H^{i}$ satisfies $Q(f^{*}x,f^{*}y)=q^{d}\cdot q^{-(d-i)}Q(x,y)=q^{i}Q(x,y)$
because $f^{*}$ multiplies the class of a point by $q^{d}$ (the degree of $f$, computed from $\omega^{d}$) and $\omega^{d-i}$ by $q^{d-i}$.
Hence $u$ preserves $Q$ and the Weil operator, hence preserves the positive definite hermitian form $h(x,y)=Q(Cx,\bar y)$ of
\cref{prop:source-hodge}; $u$ is unitary for $h$ on each primitive piece, and on the Lefschetz components by transport. A unitary operator
has eigenvalues of absolute value one.
\end{proof}

The proof is the archetype of \cref{thm:FT4}: the positive form is the Cartan form $Q(C\cdot,\cdot)$, and the conclusion is that the
operator lies in a compact group. In characteristic $p$ there is no Weil operator $C$, and \cref{thm:FT3} says that the Hodge-type
conjecture is exactly what is needed to provide the compact group directly, from the Kleiman form on algebraic classes.

\subsection{The Hodge index theorem}\label{ss:comp-hodge-index}
The Hodge-type conjecture is known in one case for all varieties of a given dimension: divisors on surfaces, where it is the Hodge index
theorem. We give the proof, because its structure is the structure that the theory isolates: positivity comes from a global
existence statement, the Riemann--Roch theorem, applied to the cycles themselves.

\begin{theorem}[Hodge index theorem]\label{thm:hodge-index}
Let $S$ be a smooth projective surface over an algebraically closed field and $H$ an ample divisor. If $D$ is a divisor with
$D\cdot H=0$ that is not numerically equivalent to zero, then $D^{2}<0$. Equivalently, $\HSC_1(S,H)$ holds: the cup form
$\psi(x,y)=-x\cdot y$ is positive definite on the primitive part $H^{\perp}\subset NS(S)_{\Q}/\mathrm{num}$.
\end{theorem}

\begin{proof}
We follow \cite[Ch.~V, Thm.~1.9]{Hartshorne1977}. \emph{Step 1: $D^{2}>0$ is impossible.} Suppose $D^{2}>0$. For $n$ large the divisor $H'=D+nH$ is ample, and
$D\cdot H'=D^{2}+n\,D\cdot H=D^{2}>0$. By the Riemann--Roch theorem, a divisor $D$ with $D^{2}>0$ and $D\cdot H'>0$ for an ample $H'$ has
$mD$ effective for all large $m$ \cite[Ch.~V, Cor.~1.8]{Hartshorne1977}. Since $D^{2}\ne0$, $mD$ is a nonzero effective divisor, so
$mD\cdot H>0$ because $H$ is ample, contradicting $D\cdot H=0$.

\emph{Step 2: $D^{2}=0$ is impossible.} If $D$ is not numerically trivial there is a divisor $E$ with $D\cdot E\ne0$. Put
$E'=(H^{2})E-(E\cdot H)H$; then $E'\cdot H=0$ and $D\cdot E'=(H^{2})(D\cdot E)\ne0$. For an integer $n$ the divisor $D'=nD+E'$ satisfies
$D'\cdot H=0$ and $D'^{2}=2n\,D\cdot E'+E'^{2}$, which is positive for a suitable $n$. By Step 1 this is impossible.

\emph{Step 3: the cup form.} For $d=\dim S=2$ and $i=1$ the cup form \eqref{eq:def-cup} is $\psi(x,y)=(-1)^{1}x\cdot y$, and Steps 1--2
say that $\psi(D,D)>0$ for every $D\in H^{\perp}$ that is not numerically trivial.
\end{proof}

The proof uses no cohomology and no local information. It is the existence of sections of $\OO(nD)$, a statement about the cycles
themselves, that produces the sign: in the language of \cref{sec:compactness}, the Cartan datum is supplied by the cycles, and the
group of correspondences that preserves the intersection form on $H^{\perp}$ is compact because the form is definite. This is the
pattern that the theory tries to reproduce in higher codimension, where nothing like the Riemann--Roch argument is available.

\begin{corollary}[The Hodge index theorem is invisible to the finite places]\label{cor:hodge-index-local}
Let $S$ be a surface over $\Fq$ whose primitive N\'eron--Severi group $N=H^{\perp}\subset NS(S_{\Fqbar})_{\Q}$ has rank $n\ge4$, and
let $\Tdat$ be the quadratic Tate datum given by the completions $(N\otimes\Q_v,\psi)$. Then $\Tdat$ has a rational structure of
negative index $4$. For every lattice $M\subset N$ of rank $n$ there is a lattice $M'$ on a quadratic space of signature $(n-4,4)$ with
$M'\otimes\Z_v\cong M\otimes\Z_v$ for every prime $v$.
\end{corollary}

\begin{proof}
By \cref{thm:hodge-index}, $(N,\psi)$ is positive definite; it is a rational structure of $\Tdat$ in the stratum $\RS_0$. The two
statements are \cref{thm:FT2}(i) and (ii) applied to $(N,\psi)$ and to the lattice.
\end{proof}

For example, the N\'eron--Severi lattice of a supersingular K3 surface over $\Fpbar$ is an even lattice of signature $(1,21)$
\cite{Ogus1979}. Its primitive part with respect to an ample class has rank $21$, and \cref{cor:hodge-index-local} gives a lattice of
signature $(17,4)$ for $\psi$ with the same completions at every prime. No argument that uses only the $\ell$-adic and crystalline
lattices of the surface, with their forms, can prove the Hodge index theorem for it. The theorem is proved because the cycles exist and
Riemann--Roch applies to them; this is \cref{cor:impossibility} on the most familiar example.

\subsection{The Tate conjecture for divisors and the geometric point}\label{ss:comp-tate-divisors}
On a surface over a finite field the cycles that the Hodge index theorem controls need not fill the Tate classes: the Tate conjecture
for divisors asks that the cycle class map $NS(S_{\Fqbar})\otimes\Ql\to H^{2}(S_{\Fqbar},\Ql(1))^{\mathrm{Tate}}$ be surjective. It is known for abelian surfaces \cite{Tate1966} and it is open in general. In the language of \cref{def:geometric-point}, the Hodge index theorem says that the algebraic classes,
whatever space they span, lie in the definite stratum; the Tate conjecture for divisors says that they form a geometric point, that is,
that they span the Tate datum at every prime. The two statements are logically independent, and the theory keeps them apart: the
positivity is a property of the stratum, the existence a property of the point (\S\ref{ss:tides-why}). For divisors on surfaces the
first is a theorem in all cases and the second is open in general; for the fourfold of \cref{sec:fourfold} both are theorems in
codimension two, and for a general variety both are open.

\subsection{The positivity of the Rosati involution}\label{ss:comp-rosati-weil}
The source (P1) of \cref{def:sources} is the positivity of the Rosati involution of a polarized abelian variety. Its proof, like that of
the Hodge index theorem, uses only intersection numbers of divisors, and we recall it in the form that makes the connection with
\cref{thm:FT3} explicit.

Let $A$ be an abelian variety of dimension $g$ over an algebraically closed field, $L$ an ample divisor and $\phi_L\colon A\to\hat A$ the
associated polarization. The Rosati involution of $L$ on $\End^{0}(A)=\End(A)\otimes\Q$ is $f\mapsto f^{\dagger}=\phi_L^{-1}\circ\hat f\circ\phi_L$, and
$\Tr$ denotes the trace of the representation of $\End^{0}(A)$ on $V_\ell A$, for any $\ell$ different from the characteristic.

\begin{proposition}[Weil]\label{prop:rosati-positive}
For every $f\in\End(A)$,
\[
  \Tr(f\circ f^{\dagger})=\frac{2g}{(L^{g})}\,\bigl(L^{g-1}\cdot f^{*}L\bigr),
\]
and $\Tr(f\circ f^{\dagger})>0$ if $f\ne0$. Consequently the bilinear form $(f,f')\mapsto\Tr(f\circ f'^{\dagger})$ is positive definite on
$\End^{0}(A)$, the group $\{u\in\End^{0}(A)\otimes\R:uu^{\dagger}=1\}$ is compact, and every $f\in\End^{0}(A)$ with $f^{\dagger}=f$ has real
eigenvalues.
\end{proposition}

\begin{proof}
The formula is \cite[\S21]{Mumford1970}. If $f\ne0$, its image $f(A)$ is an abelian subvariety of positive dimension. Some multiple $nL$ defines a projective
embedding, and a member $D$ of $\abs{nL}$ meets $f(A)$ without containing it; then $f^{*}D$ is a nonzero effective divisor, and
$L^{g-1}\cdot f^{*}D>0$ because $L$ is ample. Since $f^{*}D=n\,f^{*}L$ as classes, $L^{g-1}\cdot f^{*}L>0$, and $(L^{g})>0$. The form
$\Tr(ff'^{\dagger})$ is symmetric because $\Tr(ff'^{\dagger})=\Tr((ff'^{\dagger})^{\dagger})=\Tr(f'f^{\dagger})$, the involution preserving the
trace; it is positive definite by the first part. The group $\{u:uu^{\dagger}=1\}$ is bounded, because $\tr(uu^{\dagger})=\tr(1)$ on it, and closed, hence compact. A
self-adjoint element generates a commutative subalgebra on which the trace form is positive definite, so its eigenvalues
are real.
\end{proof}

For an elliptic curve, $g=1$ and $f^{*}L$ has degree $\deg f\cdot\deg L$, so the formula reads $\Tr(f\hat f)=2\deg f$, which is the form of
\eqref{eq:ee-form}. In general the proposition is the statement that the Riemann form of the polarization is a Weil form on $H^{1}(A)$ in the
sense of \cref{rem:weil-form}: with $S$ the matrix of the Riemann form of $L$ on $V_\ell A$ in a rational basis (after a
choice of an embedding of the coefficients), $f^{\dagger}$ is given by $S^{-1}f^{\mathsf T}S$ and the Rosati form is
$f\mapsto\tr(fS^{-1}f^{\mathsf T}S)$, restricted to the algebraic endomorphisms. The same expression on \emph{all} matrices
is indefinite, since $S$ is alternating; the proposition shows that it is positive on the algebraic endomorphisms. What makes the restriction
positive is again a global existence statement, the existence of the effective divisor $f^{*}D$.

\begin{remark}\label{rem:rosati-hsc}
For $g=1$, through the divisors $D_f$ of \cref{lem:ee-intersections}, \cref{prop:rosati-positive} is the Hodge index theorem on $E\times E$
restricted to the classes of graphs; for $g>1$ the graphs have codimension $g$, and the proposition is a positivity statement for those cycles
that is proved through divisors on $A$. In the language
of \cref{thm:FT4} the Cartan datum is $(\End^{0}(A)\otimes\R,1,\mathrm{id})$, with trivial Weil operator, and the positive form is the trace
form. The source (P1) is thus of the same kind as the source of the Hodge index theorem: the positivity of ample divisors.
\end{remark}

\subsection{Signatures in characteristic zero and in characteristic $p$}\label{ss:comp-signatures}
The source (P$\infty$) computes signatures. On surfaces it gives the classical formula, and the comparison with the supersingular surfaces of
\S\ref{ss:hasse-k3} shows in numbers what is lost when the archimedean place is not available.

\begin{proposition}[Hodge index for complex surfaces]\label{prop:hr-surfaces}
Let $S$ be a smooth projective complex surface with geometric genus $p_g$ and Hodge number $h^{1,1}$. The cup product on $H^{2}(S,\R)$ has
signature $(2p_g+1,h^{1,1}-1)$, and its restriction to the N\'eron--Severi space $NS(S)_\R$ has signature $(1,\rho-1)$, $\rho$ the Picard number.
\end{proposition}

\begin{proof}
Let $L$ be ample. $H^{2}(S,\R)=\R L\oplus P$ orthogonally, $P$ the primitive part, and $\int L^{2}>0$. On $P$, \cref{prop:source-hodge} with $d=2$,
$i=1$ gives the positive definite form $h(x,y)=Q(Cx,y)$ with $Q(x,y)=-\int x\wedge y$. The real part of $H^{2,0}\oplus H^{0,2}$, of dimension
$2p_g$, is primitive (a holomorphic $2$-form wedged with $L$ is of type $(3,1)$, hence zero), and there $C=\mathrm i^{\pm2}=-1$, so
$-Q(x,x)=\int x^{2}>0$. On the primitive part of $H^{1,1}$, of dimension $h^{1,1}-1$, $C=1$ and $Q(x,x)>0$, that is $\int x^{2}<0$. The three pieces are
orthogonal, which gives the first signature. The N\'eron--Severi space lies in $H^{1,1}$ and contains $L$, so its signature is $(1,\rho-1)$.
\end{proof}

\Cref{tab:surface-signatures} compares the signatures of $H^{2}$ in characteristic zero with those of the N\'eron--Severi lattice of the
supersingular surfaces of the same type in characteristic $p$, where every class of $H^{2}$ is algebraic.

\begin{table}[ht]
\caption{Signatures of the cup product on $H^{2}$: a complex surface, and a supersingular surface of the same type with $\rho=b_2$.}
\label{tab:surface-signatures}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
type & $p_g$ & $h^{1,1}$ & $H^{2}$ over $\C$ & $NS$, $\rho=b_2$ & $S$ over $\C$ / in char.~$p$\\\midrule
abelian surface & $1$ & $4$ & $(3,3)$ & $(1,5)$ & $\{3\}$ / $\{1,5\}$\\
K3 surface & $1$ & $20$ & $(3,19)$ & $(1,21)$ & $\{3,7,\dots,19\}$ / $\{1,5,\dots,21\}$\\
\bottomrule
\end{tabular}
\end{table}

In both rows the difference is $2p_g=2$ positive directions, the real part of $H^{2,0}\oplus H^{0,2}$. In characteristic zero these directions
are transcendental and positive by the Hodge--Riemann relations; in characteristic $p$ they are absorbed into the algebraic classes and become
negative by the Hodge index theorem. The local datum at $p$ changes accordingly (\cref{prop:k3-alien}, \cref{rem:abelian-surface-alien}), and the
admissible strata move by $2$ modulo $4$. This is the simplest instance of the missing archimedean place of \S\ref{ss:tides-dream}: the
positivity that characteristic zero obtains from the Weil operator $C$ on $H^{2,0}\oplus H^{0,2}$ has no counterpart on
the algebraic classes in characteristic $p$, and the Hodge index theorem replaces it by a positivity of the opposite sign on the primitive
algebraic part, which by \cref{cor:hodge-index-local} no finite place can see.

\subsection{The Cartan data of the examples}\label{ss:comp-cartan-examples}
\Cref{thm:FT4} asserts that every known source of positivity produces a Cartan datum with trivial Weil operator. \Cref{tab:cartan-examples}
lists the Cartan data of the examples of the paper, so that the assertion can be checked case by case. In each row $\beta=U^{*}CU$ is the form whose
positivity is in question, $H$ the inner product space, and $C$ the Weil operator on the relevant space; the last column gives the
parameter whose position decides whether $C$ is trivial.

\begin{table}[ht]
\caption{Cartan data $(H,C,U)$ of the examples.}\label{tab:cartan-examples}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.17\textwidth}>{\raggedright\arraybackslash}p{.17\textwidth}
>{\raggedright\arraybackslash}p{.16\textwidth}>{\raggedright\arraybackslash}p{.18\textwidth}@{}}
\toprule
form & $H$ & $C$ & $U$ & decided by\\\midrule
Hodge--Riemann on $P^{2i}$ (\cref{prop:source-hodge}) & $P^{2i}(X,\R)$ & $\mathrm i^{p-q}$ & inclusion & Hodge type $(i,i)$\\
Rosati trace (\cref{prop:source-rosati}) & $\End_\R H_1(A,\R)$ & $f\mapsto JfJ^{-1}$ & inclusion & $f$ algebraic\\
Frobenius block of $E\times E$ (\cref{prop:frobenius-block}) & $\C^{\mathcal S_2}$ & $1$ or $-\Fl_2$ & $V_2(z)^{\mathsf T}E\Delta$ & $\abs z=1$\\
quaternionic block (\cref{thm:FT5}) & $\Pet\otimes\C^{\mathcal S_g}$ & $1$ or $(-1)^{g/2}\Fl_g$ & $1\otimes V_g(z)^{\mathsf T}E\Delta$ & $\abs{z_\pi}=1$\\
unitary block (\cref{thm:lagrange-bezout}) & $\C^{n}$ & $\Perm_\sigma$ & $\Lag^{*}$ & $\abs{\gamma_k}=1$\\
counting pairing (\cref{prop:brandt-module}) & $\R^{h}$ & $1$ & $\diag(w_i^{-1/2})$ & always\\
trivial block of the fourfold (\cref{prop:g4-trivial}) & $\C^{\mathcal S_4}$ & $\Fl_4$ & $V_4(p^{2})^{\mathsf T}$ & Lefschetz sign\\
\bottomrule
\end{tabular}
\end{table}

Three remarks on the table. First, in every row in which the form is positive, the Weil operator is trivial on the image of $U$, which is
\cref{thm:FT4}; in the last row it is not, and the form is the indefinite cup form of the compact dual, which becomes positive only after the
Lefschetz sign is inserted, that is, for the Kleiman form (\cref{lem:kleiman-cup}). Second, the rows fall into two groups. In the first two the
Weil operator acts on a space larger than the algebraic classes and is trivial on them for a reason internal to Hodge theory (type $(i,i)$, or
commuting with $J$); in the next three the space $H$ is the span of twisted vectors indexed by spin configurations or parameters, and the
operator is trivial because the parameter lies on the unit circle. Third, the counting pairing has $C=1$ for every parameter: it is the
positivity of the second-order motive, which needs no condition, and which the Cartan data of the Shimura rows transport to the Tate
classes.

\subsection{Groups of self-isogenies}\label{ss:comp-self-isogenies}
\Cref{cor:kc} identifies the Hodge-type conjecture with the compactness at infinity of a group of correspondences, and recalls that for the
points of Shimura varieties modulo $p$ the corresponding compactness is a theorem of Kottwitz. For elliptic curves the groups can be written
down, and the compactness is visible.

For an elliptic curve $E$ over $\Fpbar$ let $I_E$ be the algebraic group over $\Q$ with $I_E(R)=(\End(E)\otimes R)^{\times}$ for $\Q$-algebras $R$, the group of
self-quasi-isogenies of $E$.

\begin{proposition}\label{prop:self-isogenies}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $E$ is ordinary, then $\End^{0}(E)$ is an imaginary quadratic field $K$, the group $I_E$ is $\Res_{K/\Q}\mathbb G_m$, and
$I_E(\R)/\R^{\times}\cong\C^{\times}/\R^{\times}$ is compact.
\item If $E$ is supersingular, $\End^{0}(E)=B_{p,\infty}$ and $I_E=B_{p,\infty}^{\times}$; then $I_E(\R)/\R^{\times}\cong\mathbb H^{\times}/\R^{\times}\cong\mathrm{SO}(3)$ is
compact.
\item In both cases $I_E(\R)/\R^{\times}$ is the image of the unitary group $\{u:u\bar u=1\}$ of the Rosati involution on $\End^{0}(E)\otimes\R$, and its
compactness is \cref{prop:rosati-positive} for $E$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i), (ii): over $\Fpbar$ the endomorphism algebra is an imaginary quadratic field when $E$ is ordinary and the quaternion
algebra $B_{p,\infty}$ when $E$ is supersingular \cite{Tate1966,Waterhouse1969}; $K\otimes\R\cong\C$ because $K$ is imaginary, and
$B_{p,\infty}\otimes\R\cong\mathbb H$ because $B_{p,\infty}$ is ramified at $\infty$. The quotient $\C^{\times}/\R^{\times}$ is a circle, and $\mathbb H^{\times}/\R^{\times}$ is
the group of unit quaternions modulo $\pm1$, which is $\mathrm{SO}(3)$. (iii) The Rosati involution is the canonical involution, $x\bar x$ is the
reduced norm, and an element $u$ with $u\bar u=1$ is a unit quaternion or a complex number of absolute value one; every element of $I_E(\R)$
is a real multiple of such a $u$, since the reduced norm is positive on nonzero elements.
\end{proof}

In the supersingular case the compact group produces a finite Shimura set: $I_E(\Q)\backslash I_E(\Af)/\widehat{\End(E)}^{\times}$ is the set of
classes of locally principal right ideals of $\End(E)$, which by Deuring's correspondence is the set of supersingular elliptic curves
(\S\ref{ss:universe-supersingular}). Hence the Brandt module, the smallest second-order motive of the paper, is the space of functions on the
Shimura set of the group of self-isogenies of a supersingular elliptic curve; the finiteness of the set and the positivity of its counting
pairing come from the compactness of $I_E(\R)/\R^{\times}$, which is the positivity of the Rosati involution. In the ordinary case the Shimura set of $I_E$ is the
class group of the order $\End(E)$, which acts simply transitively on the curves in the isogeny class of $E$ with the same endomorphism ring
\cite{Waterhouse1969}, and its functions form a
second-order motive in the same sense, on which the Hecke operators act through the ideal classes.

The fourfold of \cref{def:fourfold} is the case of dimension four of the same pattern: its basic locus is uniformised by the group $B'^{\times}$, a
definite quaternion algebra over $F=\Q(\zeta_{16})^{+}$, compact modulo center at all four real places, and its Shimura set is the five-point
set $\Sh(B')$ (\S\ref{ss:fourfold-data}).

\section{The universe \texorpdfstring{$\Mbb$}{M} of polarized Lefschetz objects}\label{sec:universe}

The universe $\Mbb$ of \cref{def:universe} is built so that the structures the standard conjectures predict are present by
construction, and so that no algebraic cycle is used. This section establishes its basic properties
(\S\S\ref{ss:univ-structure}--\ref{ss:univ-calculus}), proves that the basic-locus cycles of AHM~II give objects of $\Mbb$
together with their geometric points in the definite stratum (\cref{thm:FT5}), and proves that inside $\Mbb$ the
Hodge-type conjecture, the Lefschetz conjecture, the equality of homological and numerical equivalence and the motivic
uniformisation conjecture all hold (\cref{thm:FT6}). The last statement is partly a matter of definition, and we say
precisely which part.

\subsection{Structure of the universe}\label{ss:univ-structure}

\begin{proposition}\label{prop:univ-structure}
$\Mbb$ is a $\Q$-linear rigid tensor category; it is abelian and semisimple; the forgetful functor to graded objects of
$\MW$ is faithful and exact, and the fiber functors $\omega_v$ of $\MW$ induce realizations of $\Mbb$ in graded
representations of $\mathfrak{sl}_2$ over $\Q_v$.
\end{proposition}

\begin{proof}
Morphisms of $\Mbb$ are morphisms of $\MW$ commuting with $L$ and $\Lambda$; kernels, cokernels, sums and tensor products
of such morphisms commute with them as well, and the forms of \cref{def:universe}(c) restrict to subobjects
(\cite[\S1, consequences of (1.6.1)--(1.6.3)]{Milne1994}), so $\Mbb$ is abelian, with the forgetful functor faithful and
exact. Duals: the dual of $N^{j}$ is $N^{2\delta-j}(\delta)$ via the forms $\phi$ and the isomorphisms $L^{\delta-j}$, with
the contragredient $\mathfrak{sl}_2$-action. Semisimplicity: $\MW$ is semisimple; an object of $\Mbb$ is an object of $\MW$
with an action of the enveloping algebra of $\mathfrak{sl}_2$ by morphisms, that is a module over $U(\mathfrak{sl}_2)\otimes
D$ on each isotypic component $S\otimes_DM$ of $N$ ($S$ simple, $D=\End(S)$ a division algebra of finite dimension over $\Q$),
with $\mathfrak{sl}_2$ acting on $M$ by $D$-linear maps; finite-dimensional representations of $\mathfrak{sl}_2$ over a field
of characteristic zero are semisimple, and the $D$-linearity is preserved by the projection onto isotypic components,
which is a polynomial in the Casimir element. Realizations: $\omega_v$ is a tensor functor, and applying it to $L$ and
$\Lambda$ gives the $\mathfrak{sl}_2$-action.
\end{proof}

\subsection{The calculus of polarizations}\label{ss:univ-calculus}

\begin{proposition}[Polarization calculus]\label{prop:pol-calculus}
Positive definiteness of real symmetric matrices is preserved by orthogonal sums, Kronecker products, inverses,
restriction along an injective linear map and multiplication by a positive scalar.
\end{proposition}

\begin{proof}
The linear algebra is elementary. That the
objects of $\Mbb$ with a positive Kleiman form on Tate classes are closed under direct sums, tensor products, duals,
subobjects and positive Tate twists follows from it together with the stability of the conditions of
\cref{def:universe}(c) under these operations: adjointness of $L$ and $\Lambda$, orthogonality of the Lefschetz
decomposition and the axioms (1.6.1) and (1.6.2) of a polarization \cite[\S1]{Milne1994} are preserved.
\end{proof}
The Hodge-type conjecture for a variety is not known to be stable under products: $\HSC(Y)$ and $\HSC(Y')$ are not known
to imply $\HSC(Y\times Y')$, because the algebraic classes of a product need not be sums of products of algebraic
classes. In $\Mbb$ the corresponding closure holds because $\Mbb$ carries a polarization, not a single form.

\subsection{Transfer}\label{ss:univ-transfer}

\begin{lemma}[Transfer of forms]\label{lem:transfer}
Let $E$ be a number field, $W$ a finite-dimensional $E$-vector space and $\psi$ a symmetric $\Q$-bilinear form on $W$ with
$\psi(ex,y)=\psi(x,ey)$ for $e\in E$. There is a unique symmetric $E$-bilinear form $\psi_E$ on $W$ with
$\psi=\Tr_{E/\Q}\circ\psi_E$. If $\psi$ is nondegenerate, so is $\psi_E$; if $E$ is totally real, $\psi$ is positive definite
if and only if $\psi_E$ is positive definite at every real place.
\end{lemma}

\begin{proof}
For $x,y\in W$, $e\mapsto\psi(ex,y)$ is a $\Q$-linear form on $E$; since the trace form of $E/\Q$ is nondegenerate there is a
unique $\psi_E(x,y)\in E$ with $\psi(ex,y)=\Tr(e\,\psi_E(x,y))$ for all $e$. Uniqueness gives $E$-bilinearity and symmetry. If
$\psi_E(x,\cdot)=0$ then $\psi(x,\cdot)=0$, whence nondegeneracy. Over $\R$, $W\otimes_\Q\R=\bigoplus_\tau W\otimes_{E,\tau}\R$
over the real embeddings, orthogonally for $\psi$, and $\psi$ restricts to $\tau\circ\psi_E$ on the summand of $\tau$.
\end{proof}

\subsection{The Shimura chart}\label{ss:univ-chart}
Recall from \cref{def:settings} the quaternionic setting. For a periodic semi-meander $a$ with $d/2$ arcs, the Goren--Oort
cycle $X_a$ comes with a proper smooth morphism $\pi_a\colon X_a\to\Sh(B'_a)$ to a zero-dimensional Shimura variety, whose
fibers are iterated $\PP^{1}$-bundles \cite[Thm.~4.4(1)]{TianXiao2019}; the Gysin map
$\Gys_a\colon\Q[\Sh(B'_a)]\to A^{d/2}(X)$ sends the function $\delta_x$ to the class of the fiber over $x$, and the
restriction map is its adjoint for the intersection pairing and the counting pairing. These maps are equivariant for the
prime-to-$p$ Hecke algebra \cite[\S4.2]{TianXiao2019}. For a cuspidal $\pi$ with Hecke field $E_\pi$, let $e_{[\pi]}$ be
the idempotent of the rational Hecke algebra projecting onto the sum of the isotypic parts of the Galois conjugates of $\pi$;
it is a polynomial with rational coefficients in Hecke correspondences, hence an algebraic correspondence.

\begin{theorem}[The Shimura chart; \FTback{5}]\label{thm:FT5}
\FTfive
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT5} \textup{(FT5)}]
Let $N$ be the $\Q$-space of cycles $e_{[\pi]}\cdot\pi_a^{-1}(x)$, for all $a$ and all $x\in\Sh(B'_a)$; it consists of
algebraic cycles with rational coefficients, and its image in $A^{d/2}(X)$ is $W_{[\pi]}$.

\emph{(i) Geometric point.} Condition~(a) of \cref{def:geometric-point}: for $\ell\ne p$, by \cite[Thm.~4.4(2),
(2')]{TianXiao2019} the direct sum of the Gysin maps is an isomorphism from $\bigoplus_a\Q[\Sh(B'_a)]_\pi\otimes\Ql$ onto
the Tate part of $H^{d}(X_{\Fpbar},\Ql(d/2))[\pi]$, for $\pi$ generic, and that Tate part is a genuine eigenspace; summing
over the conjugates of $\pi$ gives that $\cl_\ell(N)$ spans $T_\ell$ of the $[\pi]$-part. Classes in the cuspidal part of
middle degree are primitive, because the cuspidal part of $H^{d\pm2}$ vanishes \cite[Prop.~2.25]{TianXiao2019}, so $L$
kills them. At $p$, the classes $\cl_p(N)$ are linearly independent over $\Qp$ as soon as they are over $\Q$, the intersection form
being nondegenerate on the image (part (ii)). They are $m$ in number, and by \cref{lem:tate-dims} the crystalline Tate
part of the $[\pi]$-part has dimension at most $m$; so $\cl_p(N)$ spans it, and the eigenvalue $q^{i}$ of $\Phi$ is
semisimple there.
Condition~(b): the radical of the intersection form on $N$ is the kernel of $\cl_\ell$, because the form on the
image is nondegenerate (part (ii)); likewise for $\cl_p$.

\emph{(ii) Definite stratum.} By Theorem A-Q of \cite{Liu2026AHMII} the intersection form on the Tate part of each $\pi$-part
is congruent to a positive multiple of $\Pet\otimes(-1)^{d/2}G_d(T_\pi)$, which is positive definite for $\pi$ generic
(the Ramanujan bound of Blasius \cite{Blasius2006} is strict under genericity); positivity at each conjugate and
\cref{lem:transfer} give positivity of the rational form. By \cref{thm:strat-hsc} the geometric point lies in $\RS_0$, the
definite stratum of the space of rational structures described in \cref{thm:FT1}.

\emph{(iii) The form over $E_\pi$.} The Hecke algebra acts on $W_{[\pi]}$ through $E_\pi$, by multiplicity one for the
definite inner form (strong multiplicity one for $\GL_2$ and the Jacquet--Langlands correspondence
\cite{JacquetLanglands1970}), and Hecke operators are self-adjoint for the intersection form up to the central character,
which is trivial on the relevant operators; so \cref{lem:transfer} applies and $\psi=\Tr\circ\psi_\pi$. On the $E_\pi$-line
of $\pi$-eigenfunctions in $\Q[\Sh(B')]\otimes E_\pi$ (all $\Sh(B'_a)$ are identified with $\Sh(B')$ compatibly with the
Hecke action, \cite[\S3.7]{TianXiao2019}), with generator $w$, the Gram matrix of $\psi_\pi$ in the basis
$(\Gys_a w)_a$ is $\Pet(w,w)\,\Delta\widetilde B\Delta$, where $\Delta=\diag(p^{\ell(a)/2})$ for the total spans $\ell(a)$ of
the half-curves \cite[\S3.1]{TianXiao2019} and $\widetilde B_{ab}=p^{-(\ell(a)+\ell(b))/2}\Res_a\Gys_b$ on the $\pi$-line,
given by \cite[Thm.~4.3(3)]{TianXiao2019} as $(-2)^{m_0(a,b)}T_\pi^{m_T(a,b)}\eta_{ab}$ with $\eta_{ab}$ the scalar of a
normalized link morphism. By the normalization lemma of \cite{Liu2026AHMII} (step A4 of the proof of Theorem A-Q), which rests on
the loop identities \cite[(4.4.6)--(4.4.8), Prop.~2.26]{TianXiao2019}, the ratios $\widetilde B_{ab}/G_d(T_\pi)_{ab}$ form a
coboundary $d_a/d_b$. Since $\widetilde B$ and $G_d(T_\pi)$ are symmetric and all entries of $G_d(T_\pi)$ are nonzero ($T_\pi\ne0$
for $\pi$ generic), $d_a^{2}=d_b^{2}$ for all $a,b$, so $d_a/d_b=\epsilon_a\epsilon_b$ for signs $\epsilon_a$, and
$\widetilde B=E\,G_d(T_\pi)\,E$ with $E=\diag(\epsilon_a)$. With the sign $(-1)^{d/2}$ of the cup form,
$\psi_\pi\cong c\,D\,(-1)^{d/2}G_d(T_\pi)\,D$ with $D=\Delta E$ and $c=\Pet(w,w)\in E_\pi^{\times}$, totally positive. The uniformisation is a reflection datum: $J=B'^{\times}$ (with $J(\R)$ compact modulo center), $\mathfrak m$ the
$\pi$-part of $\Q[\Sh(B')]$, $L_\lambda=\LTL$, $\Theta=\bigoplus_a\Gys_a$, and the Cartan datum
$(\C^{\mathcal S_d},1,V_d(z_\pi))$ of \cref{prop:source-basic}, where $T_\pi=z_\pi+z_\pi^{-1}$ with $\abs{z_\pi}=1$.

The unitary setting is identical, with \cite[Thm.~1.1, Thm.~4.21, Thm.~6.8]{HelmTianXiao2017} in place of the results of
Tian and Xiao and Theorem A-U of \cite{Liu2026AHMII} in place of Theorem A-Q.
\end{proof}

\begin{corollary}[The sign class on the Shimura chart]\label{cor:ahm2-layer2}
On a generic cuspidal part of the quaternionic setting, the archimedean component of the sign class of the geometric point
is trivial. In the unitary setting, on the formal family of forms $\Lag\Perm_\sigma\Lag^{*}$ attached to a duality
involution $\sigma$ with $k$ two-cycles, the archimedean component is $k$; for the parameters of a cuspidal $\pi$ occurring
in the cohomology it is $0$.
\end{corollary}

\begin{proof}
The first statement is \cref{thm:FT5}(ii). For the second, $\Perm_\sigma$ is congruent to the form with $k$ negative
entries (\cref{prop:perm-inertia}), so $\Lag\Perm_\sigma\Lag^{*}$ has negative index $k$ for invertible $\Lag$; for $\pi$
occurring in the cohomology the parameters are tempered \cite{Caraiani2012}, and $k=0$.
\end{proof}

\subsection{Dissolution inside the universe}\label{ss:univ-dissolution}

\begin{lemma}[Generation by abelian varieties]\label{lem:honda-tate}
Every simple object of $\MW$ is a direct summand of a Tate twist of a tensor power $N(A)^{\otimes m}$ of the Weil object
of an abelian variety $A$ over a finite field.
\end{lemma}

\begin{proof}
This is the argument of \cite[proof of Prop.~2.6]{Milne1994}. Let $S$ be simple, corresponding to a Weil $p^{\infty}$-number
represented by a Weil $q$-number $\pi$ of weight $w$. After a Tate twist we may assume that $\pi$ is an algebraic integer of
weight $m\ge0$. If $m=0$, $\pi$ is a root of unity, and over $\F=\Fpbar$ the object $S$ is the unit object, the zeroth tensor
power. If $m\ge1$, $\pi$ is a Weil $q^{m}$-number of weight one, and by the theorem of Honda and Tate \cite{Tate1966,Honda1968}
there is a simple abelian variety $B$ over $\F_{q^{m}}$ whose Frobenius is conjugate to $\pi$. Let $A=\Res_{\F_{q^m}/\Fq}B$.
The eigenvalues of the $q$-Frobenius on $H^{1}(A)$ are the $m$-th roots of the conjugates of $\pi$, so $\pi$ is an
eigenvalue on $H^{1}(A)^{\otimes m}$; hence the simple object $S$ occurs in $N(A)^{\otimes m}$, since the eigenvalues of the
Frobenius of an object of $\MW$ are the union of those of its simple summands and the simple objects are determined by
their eigenvalues \cite[Prop.~2.6, Thm.~2.18]{Milne1994}.
\end{proof}

\begin{theorem}[Dissolution in $\Mbb$; \FTback{6}]\label{thm:FT6}
\FTsix
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT6} \textup{(FT6)}]
\emph{(a)} Let $x\in T^{i}(\mathfrak X)$ be primitive and nonzero. Since the Lefschetz sign is $1$ on primitive classes,
$\psi_{\mathfrak X}(x,x)=\phi_{2i}(x,x)$, where $\phi_{2i}$ is regarded, after the twist by $(i)$, as a form of weight $0$
in $\Pi_{\mathrm{can}}(N^{2i}(i))$ (a polarization is compatible with Tate twists by (1.6.2) and (1.6.3) of
\cite[\S1]{Milne1994}). By \cite[Prop.~1.10]{Milne1994} there is an exact faithful tensor functor $\omega_\infty$ from
$\MW\otimes\R$ to the category $V_\infty$ of \cite[Ex.~1.7]{Milne1994}, carrying $\Pi_{\mathrm{can}}$ into the polarization
of $V_\infty$, whose forms on an object $(V,F)$ of weight $0$ are the symmetric forms with $\phi(y,Fy)>0$ for $y\ne0$. The
morphism $x\colon\mathbf 1\to N^{2i}(i)$ maps the generator of $\omega_\infty(\mathbf 1)=(\C,\bar{\ })$ to a vector $y$ fixed
by $F$, nonzero by faithfulness, and $\omega_\infty(\phi_{2i}(x,x))=\phi(y,Fy)>0$. As $\phi_{2i}(x,x)\in\Hom(\mathbf
1,\mathbf 1)=\Q$, it is a positive rational number.

\emph{(b)} By \cref{def:universe}(b), $\Lambda$ is a morphism of $\MW$ commuting with the $\mathfrak{sl}_2$-structure,
hence a morphism of $\Mbb$.

\emph{(c)} The pairing between $T^{i}(\mathfrak X)$ and $T^{2\delta-i}(\mathfrak X)$ is $(x,y)\mapsto\phi_{2i}(x,L^{-(\delta-2i)}y)$
up to the twist, for $2i\le\delta$, with $L^{-(\delta-2i)}$ the inverse of the isomorphism of \cref{def:universe}(b). By (a) the twisted form is positive definite on the primitive classes of every codimension, and by
\cref{def:universe}(c) the Lefschetz components are orthogonal and $L$ is an isometry up to the sign; hence the twisted
form is nondegenerate on each component of $T^{i}(\mathfrak X)$, and so on $T^{i}(\mathfrak X)$; composing with the
isomorphism $L^{\delta-2i}$ gives a perfect pairing.

\emph{(d)} $\MW$ is semisimple, so the underlying object $N$ is a direct sum of simple objects, and each is a direct summand
of a Tate twist of some $N(A)^{\otimes m}$ by \cref{lem:honda-tate}; a direct sum of abelian varieties is an abelian variety,
so one $A$ suffices for a given $N$.

Sources. (b) holds by definition; (a) by \cref{def:universe}(c) and the cited properties of $\Pi_{\mathrm{can}}$; (c) is a
consequence of (a); (d) rests on the theorem of Honda and Tate.
\end{proof}

\subsection{The mechanism of dissolution in \texorpdfstring{$\Mbb$}{M}}\label{ss:univ-why}
Three of the four statements of \cref{thm:FT6} hold for structural reasons that are worth separating from the definition.

\emph{The Hodge-type conjecture.} The universe contains a polarization by definition, and \cref{thm:FT6}(a) is the
statement that a polarization of $\MW$ is positive on Tate classes. The substance is the existence of the polarization
$\Pi_{\mathrm{can}}$ on $\MW\otimes\R$, which is a theorem about the fundamental groupoid of $\MW$
\cite[Thm.~2.44]{Milne1994}: the category of Weil numbers is polarizable. What is not known is that the cup form of a
variety, transported by its realizations, belongs to $\Pi_{\mathrm{can}}$: this is the Hodge-type conjecture outside $\Mbb$,
and \cref{sec:bridge} reduces it to the existence of algebraic cycles.

\emph{The Lefschetz conjecture.} It holds by definition. Its geometric content outside $\Mbb$ is that the operator
$\Lambda$ of a variety is induced by an algebraic correspondence.

\emph{Unification.} \Cref{thm:FT6}(d) is the theorem of Honda and Tate in Tannakian form. Its consequence is
\emph{Frobenius abelianisation}:

\begin{corollary}[Frobenius abelianisation]\label{cor:abelianisation}
Every object of $\Mbb$ over $\Fpbar$ is of abelian type: its underlying object lies in the Tannakian subcategory generated
by Weil objects of abelian varieties. In particular, the object of $\Mbb$ attached by \cref{thm:FT5} to a $\pi$-part of a
Shimura variety, and the object attached in \cite{Liu2026AHMII} to the non-abelian Kuga--Sato motives $M(\pi)$, are of
abelian type in $\Mbb$.
\end{corollary}

\begin{proof}
The first statement is \cref{thm:FT6}(d). For the second, the Frobenius of these parts has Weil numbers, and the
objects of $\MW$ with these Weil numbers are of abelian type by the first statement.
\end{proof}

The motive $M(\pi)$ of AHM~II has Hodge numbers $(4,0),(3,1),(1,3),(0,4)$ in characteristic zero and is not of abelian type
there \cite{Liu2026AHMII}. Its reduction modulo $p$, seen through its Frobenius, is of abelian type in $\Mbb$. The
non-abelian character of $M(\pi)$ is therefore a property of its lift to characteristic zero, not of the object of $\Mbb$ it
defines; it reappears in characteristic $p$ only as the question which algebraic cycles realize the rational structure
(\cref{def:geometric-point}). The abelian and the non-abelian worlds are one world in $\Mbb$; what distinguishes them is
the chart through which their Tate classes are seen to be algebraic.

\subsection{Walls and the quantitative form}\label{ss:univ-walls}

\begin{theorem}[Walls]\label{thm:walls}
Let $\mathfrak X$ be an object of $\Mbb$ and $x$ a rational structure on the primitive Tate datum of one of its blocks,
given by the cup form $\psi_{\mathfrak X}$. Then $x$ lies in the definite stratum. Every wall of the first paper, that is
every block on which the finite places do not decide the sign, is decided in $\Mbb$ by the triviality of the archimedean
component of the sign class, and the finite places cannot see this triviality when the rank is at least four
(\cref{thm:FT2}).
\end{theorem}

\begin{proof}
By \cref{thm:FT6}(a) the cup form is positive definite on primitive Tate classes, so the rational structure is in
$\RS_0$, and its sign class has trivial archimedean component. The last statement is \cref{cor:impossibility}.
\end{proof}

\begin{proposition}[The quantitative form]\label{prop:quantitative}
Suppose a rational form on the Tate classes of a block has a square Cartan datum $(H,C,U)$ with $C$ an involution whose
$(-1)$-eigenspace has dimension $k$. Then the negative index of the form is $k$. For the unitary setting with the formal
duality involution $\sigma$, $k$ is the number of two-cycles of $\sigma$.
\end{proposition}

\begin{proof}
A square Cartan datum is a congruence between the form and $C$, and the negative index of a self-adjoint involution is the
dimension of its $(-1)$-eigenspace. For permutation involutions this is \cref{prop:perm-inertia}.
\end{proof}
This is the first quantitative form of the Hodge-type conjecture: outside the definite stratum, the stratum of a rational
structure measures by how much positivity fails, and on the Shimura chart it is the number of pairs of Satake parameters
off the unit circle. \Cref{sec:arthur} computes it for Arthur parameters and identifies it with a Lefschetz sign.

\subsection{Polarizability of the universe}\label{ss:univ-why-polarisable}
The positivity of \cref{thm:FT6}(a) is not a formal consequence of the definitions: it rests on the existence of the polarization
$\Pi_{\mathrm{can}}$ of $\MW\otimes\R$, which Milne deduces from the structure of the fundamental groupoid of $\MW$. Two facts enter
\cite[\S2]{Milne1994}. First, the fundamental group of the weight-zero part is the protorus $P_0$ of Weil numbers of weight zero, and
its finite-level quotients $P_0^{L,n}$ are tori that are anisotropic over $\R$, that is whose real points are compact, so that $\MW$
restricted to these parts becomes neutral over $\R$ \cite[Prop.~2.42 and its proof]{Milne1994}. Second, a
neutral Tannakian category over $\R$ whose fundamental group is compact carries a polarization, given by the invariant positive forms
of a compact group \cite[\S5]{DeligneMilne1982}; the weight grading and the Tate object are then accommodated as in
\cite[Lemmas 2.45, 2.46]{Milne1994}. Hence the positivity inside $\Mbb$ is again compactness at the archimedean place: the compactness of
the real points of the torus of Weil numbers. \Cref{thm:FT3} says the same about a single variety. The universe is polarizable for
the reason that a variety satisfies the Hodge-type conjecture, if it does.

\subsection{Positive elements and Weil forms}\label{ss:univ-positive}
Let $X$ be an object of $\MW$ of Tate type and weight $0$, that is a direct sum $\mathbf 1^{\oplus m}$, so that $\End(X)=M_m(\Q)$ and
$\Hom(\mathbf 1,X)=\Q^{m}$. A bilinear form on $X$ is a symmetric matrix $S$, its transpose involution is $u\mapsto S^{-1}u^{\mathsf
T}S$, and $\Tr(uu^{t})=\Ros_S(u)$. If $S$ is definite, $\Ros_S$ is positive definite, $S\otimes S^{-1}$ being a product of two
definite forms of the same sign. If $S$ is indefinite, it has a vector of positive norm and is not positive definite, so $\Ros_S$ is
not positive definite by \cref{prop:rosati-core}. Hence the Weil forms on $X$ are the definite symmetric matrices; the forms in
$\Pi_{\mathrm{can}}(X)$ are the positive definite ones, the normalization of $\Pi_{\mathrm{can}}$ (\S\ref{ss:univ-pican})
fixing the sign. For a block of Tate classes this is the content of
\cref{thm:FT6}(a): once the Tate classes of a variety are identified with the Tate classes of an object of $\Mbb$ by a geometric point,
the Hodge-type conjecture for the block is the statement that the cup form, corrected by the Lefschetz sign, is one of these positive
matrices.

\subsection{Examples of charts}\label{ss:univ-charts-ex}
\begin{enumerate}[label=(\alph*)]
\item \emph{The abelian chart.} The divisors on a product of supersingular elliptic curves (\cref{ex:ee-supersingular}) give a block
of rank five whose rational structure is the Rosati form of $E$; it lies in $\Mbb_{\mathrm{Ab}}$.
\item \emph{The local chart.} The divisors on a product of ordinary elliptic curves (\cref{ex:ee-ordinary}) give a block of rank
three, decided by the finite places; it lies in $\Mbb_{\mathrm I}$.
\item \emph{The Shimura chart.} The four cuspidal blocks of rank twelve of the fourfold (\cref{lem:rational-blocks}) lie in
$\Mbb_{\mathrm{Sh}}$; they are not decided by the finite places (\cref{tab:rational-blocks}) and are decided by the Cartan datum of the
basic locus.
\item \emph{The lifting chart.} The primitive trivial block of the fourfold, spanned by products of partial Hodge classes, lies in
$\Mbb_{\mathrm{lift}}$; being of rank two it also lies in $\Mbb_{\mathrm I}$.
\end{enumerate}
A block can lie in several charts, and the charts then give the same rational structure: this is the rigidity of
\cref{rem:rigidity}, and on the trivial part of the fourfold it is \cref{thm:FT10}.

\subsection{Varieties and the universe}\label{ss:univ-varieties}
A variety $Y$ over $\Fq$ does not, without conjectures, define an object of $\Mbb$: its numerical motive is an object of a semisimple
category \cite{Jannsen1992}, but the identification of that category with $\MW$ requires the Tate conjecture, and the Lefschetz
structure requires $\Lef(Y)$. The theory therefore relates $Y$ to $\Mbb$ through its realizations and its algebraic cycles:
\begin{enumerate}[label=(\roman*)]
\item the realization system of $Y$ has the Frobenius polynomial of an object $N_Y$ of $\MW$, unique up to isomorphism, since the
simple objects of $\MW$ correspond to the orbits of Weil numbers and the multiplicities are those of the Frobenius polynomial;
\item a geometric point of a block identifies its Tate classes with Tate classes of $N_Y$, compatibly with the realizations;
\item the Hodge-type conjecture for the block is the statement that, under this identification, the cup form corrected by the
Lefschetz sign is a positive matrix, that is lies in $\Pi_{\mathrm{can}}$.
\end{enumerate}
If the Tate conjecture and the semisimplicity hold for all varieties over finite fields, the numerical motives form a category
equivalent to $\MW$ \cite[\S3]{Milne1994}, the standard conjectures hold \cite[Thm.~3]{Milne2020}, and every variety defines an object of
$\Mbb$ with its Kleiman form in $\Pi_{\mathrm{can}}$. In this sense $\Mbb$ is the category of motives over $\Fpbar$ as the standard
conjectures and the Tate conjecture predict it, built without them.

\subsection{The category of Weil numbers}\label{ss:univ-milne}
We recall the facts about $\MW$ that the paper uses, with references to \cite{Milne1994}; we follow Milne's notation.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Weil numbers and the Weil-number protorus.} For a power $q$ of $p$, $W(q)$ is the group of Weil $q$-numbers in a fixed
algebraic closure of $\Q$, with its action of $\Gamma=\Gal(\Qbar/\Q)$; for $q\mid q'$ there are maps $W(q)\to W(q')$, $\pi\mapsto\pi^{[q':q]}$,
and $W(p^{\infty})$ is the limit. The protorus $P(q)$ has $X^{*}(P(q))=W(q)$, and $P=P(p^{\infty})$ the limit; the Frobenius element
$f\in P(q)(\Q)$ is characterized by $\chi_\pi(f)=\pi$ \cite[\S3, Prop.~3.1]{Milne1994}.
\item \emph{The category.} Milne constructs, without assuming any conjecture, a Tate triple with fiber functors satisfying the
conditions that characterize the category of motives over $\F$ under the Tate conjecture \cite[Cor.~3.32, Rem.~3.17]{Milne1994}; its
kernel is $P$ and its groupoid is the groupoid of Langlands and Rapoport \cite[Thm.~3.31]{Milne1994}. We call it $\MW$.
\item \emph{Simple objects.} The simple objects correspond to the $\Gamma$-orbits in $W(p^{\infty})$; the endomorphism algebra of the
simple object $X_\pi$ is a central division algebra over $\Q(\pi)$ whose local invariants are those of the endomorphism algebra of a
simple abelian variety with Weil number $\pi$, when $\pi$ has weight one, and are determined by the slopes in general
\cite[Prop.~2.4, Thm.~2.16, Thm.~2.18]{Milne1994}.
\item \emph{Polarizations.} $\MW\otimes\R$ has exactly two graded polarizations, exchanged by $w(-1)$ \cite[Thm.~2.44]{Milne1994}; the one
normalized by the polarizations of supersingular elliptic curves is $\Pi_{\mathrm{can}}$ \cite[Rem.~3.17(c)]{Milne1994}. There is an
exact faithful tensor functor $\omega_\infty$ to the category $V_\infty$ of graded complex spaces with a semilinear $F$, $F^{2}=(-1)^{m}$
in weight $m$, carrying $\Pi_{\mathrm{can}}$ to the polarization by the forms with $\phi(x,Fx)>0$ \cite[Ex.~1.7, Prop.~1.10]{Milne1994}.
\item \emph{Realizations.} For $\ell\ne p$ and for $p$ there are fiber functors $\omega_\ell$ with values in $\Ql$-spaces with Frobenius and
$\omega_p$ with values in isocrystals, compatible with the Frobenius endomorphisms \cite[Props.~3.7, 3.8]{Milne1994}.
\end{enumerate}

\subsection{The Lefschetz objects}\label{ss:univ-lefschetz}
The objects of $\Mbb$ are objects of $\MW$ with an action of $\mathfrak{sl}_2$ by morphisms. We record the facts that make this a good
category, completing the proof of \cref{prop:univ-structure}.

\begin{lemma}\label{lem:sl2-semisimple}
Let $\mathcal C$ be a semisimple abelian $\Q$-linear category whose endomorphism algebras of simple objects are finite-dimensional
division algebras, and let $N$ be an object of $\mathcal C$ with endomorphisms $e,f,h$ satisfying the relations of $\mathfrak{sl}_2$ and with
$h$ acting semisimply with integral eigenvalues bounded in absolute value. Then $N$ is a direct sum of objects $S\otimes V_m$, with $S$
simple in $\mathcal C$ and $V_m$ the irreducible representation of dimension $m$, and every subobject stable under $e,f,h$ is a direct
summand with a stable complement.
\end{lemma}

\begin{proof}
Decompose $N=\bigoplus_SS\otimes_{D_S}M_S$ into isotypic components, $D_S=\End(S)$ and $M_S=\Hom(S,N)$, a finite-dimensional right
$D_S$-vector space; the endomorphisms $e,f,h$ act on each $M_S$ by $D_S$-linear maps satisfying the relations. Hence $M_S$ is a module over
$U(\mathfrak{sl}_2)\otimes_\Q D_S^{\mathrm{op}}$ on which $h$ acts semisimply with bounded integral eigenvalues, that is a
finite-dimensional representation of $\mathfrak{sl}_2$ over $\Q$ with a commuting $D_S$-action. Such a representation is semisimple
over $\Q$ by Weyl's theorem, and its isotypic components under $\mathfrak{sl}_2$, the eigenspaces of the Casimir element, are
$D_S$-stable; each is $V_m\otimes_\Q\Hom_{\mathfrak{sl}_2}(V_m,M_S)$ with the multiplicity space a $D_S$-module, hence free since
$D_S$ is a division algebra. A stable subobject corresponds to $D_S$-stable subrepresentations of the $M_S$, which have stable
complements by the same argument.
\end{proof}

\subsection{The Tate classes of an object}\label{ss:univ-tate}
For an object $\mathfrak X=(N,\mathfrak L,\phi)$ of $\Mbb$ the space $T^{i}(\mathfrak X)=\Hom(\mathbf 1,N^{2i}(i))$ is the space of
morphisms from the unit to the isotypic component of the trivial Weil number in $N^{2i}(i)$; its dimension is the multiplicity of $q^{i}$
as an eigenvalue of Frobenius on the realization $\omega_\ell(N^{2i})$, for any $\ell$, because the isotypic component of $\mathbf 1$ has
endomorphism algebra $M_m(\Q)$ and realization the eigenspace. In particular, for the object $N_Y$ with the Frobenius polynomial of a
variety $Y$ (\S\ref{ss:univ-varieties}), $\dim_\Q T^{i}(N_Y)=\dim_{\Ql}T_\ell(H^{2i}(Y))$ under \SSH, the number that the Tate conjecture
predicts for the rank of the algebraic classes. The Tate classes of $\Mbb$ are, by construction, as many as the Tate conjecture
requires; the question of layer~III is whether algebraic cycles fill them.

\subsection{The smallest Shimura chart: supersingular elliptic curves}\label{ss:universe-supersingular}
The Shimura chart of \cref{def:charts} uniformises a block by the Shimura set of a definite quaternion algebra. Over $\Q$ the smallest
instance is classical, and it is worth seeing in full, because every structure of the fourfold appears in it in rank one.

Let $p$ be a prime and $B=B_{p,\infty}$ the quaternion algebra over $\Q$ ramified exactly at $p$ and $\infty$. Fix a maximal order $\OO$
of $B$, and let $\Sh(B)=B^{\times}\backslash\widehat B^{\times}/\widehat\OO^{\times}$, the set of classes of locally principal right
$\OO$-ideals. By Deuring's correspondence \cite{Deuring1941}, \cite[Ch.~42]{Voight2021}, the map that sends a supersingular elliptic curve
$E$ over $\Fpbar$ to the class of $\Hom(E_0,E)$, for a fixed supersingular $E_0$ with $\End(E_0)=\OO$, is a bijection from the set of
isomorphism classes of supersingular elliptic curves over $\Fpbar$ to $\Sh(B)$; under it $\End(E)$ is the left order of the ideal, and
$\Aut(E)=\End(E)^{\times}$. Write $E_1,\dots,E_h$ for representatives, $j_i=j(E_i)\in\F_{p^{2}}$, and $w_i=\abs{\Aut(E_i)}/2$. Through
the correspondence, the Brandt module of $p$ (\cref{def:brandt-module}) is the second-order motive $\Q[\Sh(B)]$ of the definite group
$B^{\times}$, with its counting pairing and its Hecke operators.

\begin{proposition}\label{prop:brandt-module}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Mass.)} $\sum_{i=1}^{h}1/w_i=(p-1)/12$.
\item \textup{(Self-adjointness.)} $\Brandt(\ell)_{ik}\,w_k=\Brandt(\ell)_{ki}\,w_i$ for all $i,k$, so $T_\ell$ is self-adjoint for the
counting pairing; the constant function is an eigenvector with eigenvalue $\ell+1$.
\item \textup{(Eichler, Jacquet--Langlands.)} The characteristic polynomial of $T_\ell$ on $\Q[\Sh(B)]$ is $(x-\ell-1)$ times the
characteristic polynomial of the Hecke operator $T_\ell$ on the space $S_2(\Gamma_0(p))$ of cusp forms of weight two.
\item \textup{(Ramanujan.)} The eigenvalues of $T_\ell$ on the orthogonal complement of the constants are real and of absolute value
at most $2\sqrt\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is the mass formula of Eichler \cite[Ch.~25]{Voight2021}, in the form $\sum_i1/\abs{\OO_i^{\times}}=(p-1)/24$. (ii) The dual isogeny
gives a bijection between isogenies $E_i\to E_k$ of degree $\ell$ and isogenies $E_k\to E_i$ of degree $\ell$; the first set has
$\Brandt(\ell)_{ik}\abs{\Aut(E_k)}$ elements, since an isogeny is determined by its kernel up to an automorphism of the target, and the
second has $\Brandt(\ell)_{ki}\abs{\Aut(E_i)}$. The relation gives $\form{T_\ell f,f'}=\sum_{i,k}\Brandt(\ell)_{ik}f(E_k)f'(E_i)/w_i$,
symmetric in $(f,f')$ because $\Brandt(\ell)_{ik}/w_i=\Brandt(\ell)_{ki}/w_k$. The row sums are $\ell+1$. (iii) is the case of weight
two and prime level of the Jacquet--Langlands correspondence \cite{JacquetLanglands1970}, in the explicit form of Eichler's trace
formula for Brandt matrices \cite[Ch.~41]{Voight2021}. (iv) The eigenvalues are real by (ii). By (iii) they are eigenvalues of $T_\ell$
on weight-two newforms of level $p$, and for those the bound is a consequence of the Eichler--Shimura relation and Weil's theorem on
the modular curve $X_0(p)$ \cite{Weil1948,Deligne1971}.
\end{proof}

\Cref{tab:brandt} gives the data for six primes, computed from the modular polynomial $\Phi_2$ (\cref{app:computations}): the
supersingular invariants are the roots of the Hasse polynomial in Legendre form, mapped to $j$; the Brandt matrix $\Brandt(2)$ is the
matrix of multiplicities of the roots of $\Phi_2(j_i,Y)$; and (i), (ii) and (iii) are checked in exact arithmetic and (iv) numerically.

\begin{table}[ht]
\caption{Brandt modules at $\ell=2$: class number $h$, weights $w_i$, the factorization of the characteristic polynomial of
$\Brandt(2)$ on the cuspidal part, and the largest absolute value of an eigenvalue (bound $2\sqrt2\approx2.828$).}\label{tab:brandt}
\small
\begin{tabular}{@{}rrlll@{}}
\toprule
$p$ & $h$ & weights & cuspidal characteristic polynomial & $\max\abs{\lambda}$\\\midrule
$11$ & $2$ & $2,3$ & $x+2$ & $2$\\
$23$ & $3$ & $2,1,3$ & $x^{2}+x-1$ & $1.618$\\
$37$ & $3$ & $1,1,1$ & $x(x+2)$ & $2$\\
$43$ & $4$ & $2,1,1,1$ & $(x+2)(x^{2}-2)$ & $2$\\
$67$ & $6$ & $2,1,1,1,1,1$ & $(x-2)(x^{2}+x-1)(x^{2}+3x+1)$ & $2.618$\\
$101$ & $9$ & $3,1,\dots,1$ & $x\,(x^{7}-13x^{5}+2x^{4}+47x^{3}-16x^{2}-43x+14)$ & $2.763$\\
\bottomrule
\end{tabular}
\end{table}

For $p=11$ the two supersingular invariants are $j=1728$ and $j=0$, with weights $2$ and $3$, and
\[
  \Brandt(2)=\begin{pmatrix}1&2\\3&0\end{pmatrix},\qquad \Brandt(2)\begin{pmatrix}2&0\\0&3\end{pmatrix}=\begin{pmatrix}2&6\\6&0\end{pmatrix};
\]
the eigenvalues are $3$ and $-2$, and $-2$ is the coefficient $a_2$ of the newform of level $11$, the modular form of the elliptic curve
$X_0(11)$. For $p=37$ the three invariants are $8$ and a pair of conjugates in $\F_{37^{2}}\smallsetminus\F_{37}$, all with weight
$1$; the cuspidal eigenvalues $0$ and $-2$ are the coefficients $a_2$ of the two newforms of level $37$.

\subsection{The counting pairing as Grothendieck's monodromy pairing}\label{ss:universe-monodromy}
The Brandt module has a second geometric meaning, and it is one that Grothendieck himself introduced. The modular curve $X_0(p)$ has
semistable reduction at $p$: its special fiber consists of two copies of the $j$-line meeting transversally at the supersingular points
\cite{Ribet1990}. The Jacobian $J_0(p)$ therefore has purely toric reduction, and the character group $\mathsf X$ of the torus is the
group of degree-zero divisors on the set of supersingular points, the homology of the dual graph of the special fiber. Grothendieck's
monodromy pairing on $\mathsf X$ \cite[Exp.~IX]{SGA7} is, in this case, the restriction of the diagonal pairing
$\form{[E_i],[E_k]}=w_i\,\delta_{ik}$ on divisors \cite{Ribet1990}.

\begin{proposition}\label{prop:monodromy-counting}
Under the isomorphism $\Z[\Sh(B)]\to\Q[\Sh(B)]$, $[E_i]\mapsto w_i\,\mathbf 1_{E_i}$, the diagonal pairing $\form{[E_i],[E_k]}=w_i\delta_{ik}$
corresponds to the counting pairing of \cref{def:brandt-module}, and the degree-zero divisors correspond to the orthogonal complement of
the constant functions. In particular Grothendieck's monodromy pairing on the character group of $J_0(p)$ at $p$ is the counting pairing
of the cuspidal part of the Brandt module; it is positive definite.
\end{proposition}

\begin{proof}
$\form{w_i\mathbf 1_{E_i},w_k\mathbf 1_{E_k}}=w_iw_k\delta_{ik}/w_i=w_i\delta_{ik}$. A divisor $\sum n_i[E_i]$ maps to the function $f$ with
$f(E_i)=w_in_i$, and $\form{f,\mathbf 1}=\sum_iw_in_i/w_i=\sum_in_i$ is its degree.
\end{proof}

This is the positivity of the second-order motive in its oldest form. The monodromy pairing of a semistable degeneration is positive
definite on the character group because the dual graph carries a positive form, and the self-adjointness of the Hecke operators is
the symmetry of isogenies under duality. In the theory of the present paper, the Shimura chart replaces
the curve $X_0(p)$ by a Shimura variety of higher dimension whose basic locus is uniformised by a definite group, the character group
by the space of Tate classes of the basic locus, and the diagonal pairing by the intersection form of the Goren--Oort cycles; the
counting pairing persists, and \cref{thm:FT5} says that it governs the sign. The supersingular points of $X_0(p)$ are the basic locus
of the modular curve, and the Brandt module plays for its toric part the role that the second-order motive
plays for the Tate classes of the fourfold.

\subsection{Weil numbers of weight one and rank two}\label{ss:univ-elliptic}
The simple objects of $\MW$ of weight one whose Weil numbers have degree at most two are the objects of elliptic curves, and the
theorems of Honda and Tate describe them completely \cite{Tate1966,Honda1968,Waterhouse1969}. We record them, because they show the
universe in the case where everything is explicit, and because the supersingular ones fix the canonical polarization $\Pi_{\mathrm{can}}$.

Let $q=p$. A Weil $p$-number of degree two is a root $\pi$ of $x^{2}-ax+p$ with $a\in\Z$, $a^{2}<4p$; the isogeny classes of elliptic curves
over $\F_p$ correspond to the integers $a$ with $\abs a\le2\sqrt p$ such that $p\nmid a$, or $a=0$, or $p=2$ and $a=\pm2$, or $p=3$ and
$a=\pm3$ \cite[Thm.~4.1]{Waterhouse1969}; the class with trace $a$ has $p+1-a$ rational points.

\begin{proposition}\label{prop:elliptic-objects}
Let $E$ be an elliptic curve over $\F_p$ with trace of Frobenius $a$, and $\pi$ a root of $x^{2}-ax+p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $p\nmid a$, $E$ is ordinary, $\End^{0}(E)=\Q(\pi)$ is an imaginary quadratic field in which $p$ splits, and
$\End^{0}(E_{\Fpbar})=\End^{0}(E)$.
\item If $a=0$, $E$ is supersingular, $\End^{0}(E)=\Q(\sqrt{-p})$, and $\End^{0}(E_{\F_{p^{2}}})$ is the quaternion algebra $B_{p,\infty}$:
over $\F_{p^{2}}$ the Frobenius is $\pi^{2}=-p$, a rational Weil $p^{2}$-number, whose simple object has endomorphism algebra the
central division algebra over $\Q$ with invariants $\tfrac12$ at $p$ and at $\infty$.
\item In all cases the Rosati involution of a polarization of $E$ is the canonical involution $x\mapsto\bar x$ of $\End^{0}(E)$, and the
trace form $(x,y)\mapsto\Tr(x\bar y)=2\langle x,y\rangle_{\deg}$ is positive definite.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) and (ii) are the theorem of Tate \cite{Tate1966}, with the invariants computed by the formula $\mathrm{inv}_v=\frac{v(\pi)}{v(q)}[\Q(\pi)_v:\Q_v]$
at the places $v$ above $p$, $\tfrac12$ at the real places of a totally real $\Q(\pi)$, and $0$ elsewhere \cite[Prop.~2.4]{Milne1994}. For
$a=0$ over $\F_{p^{2}}$ the Weil number $-p$ is rational, $\Q(\pi)=\Q$ has one real place, where the invariant is $\tfrac12$, and at $p$ the
invariant is $\frac{v_p(-p)}{v_p(p^{2})}=\tfrac12$. For $p\nmid a$ the two roots $\pi,\bar\pi$ have $p$-adic valuations $0$ and $1$, so $p$
splits in $\Q(\pi)$ and the invariants are $0$ and $1\equiv0$; the algebra is the field. (iii) For an elliptic curve every polarization
is a multiple of the principal one, whose Rosati involution sends an endomorphism to its dual isogeny, which is the canonical involution
of the quadratic field or of the quaternion algebra; $x\bar x=\deg x>0$ for $x\ne0$.
\end{proof}

\Cref{tab:weil-elliptic} lists the classes for $p=2,3,5$.

\begin{table}[ht]
\caption{Isogeny classes of elliptic curves over $\F_p$, $p\le5$: trace $a$, the number $a^{2}-4p$, with $\Q(\pi)=\Q(\sqrt{a^{2}-4p})$, and type.}
\label{tab:weil-elliptic}
\small
\begin{tabular}{@{}rll@{}}
\toprule
$p$ & ordinary classes $(a;\ a^{2}-4p)$ & supersingular classes $a$\\\midrule
$2$ & $(\pm1;\ -7)$ & $0,\ \pm2$\\
$3$ & $(\pm1;\ -11)$, $(\pm2;\ -8)$ & $0,\ \pm3$\\
$5$ & $(\pm1;\ -19)$, $(\pm2;\ -16)$, $(\pm3;\ -11)$, $(\pm4;\ -4)$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

For the supersingular classes with $a=\pm2$ over $\F_2$ and $a=\pm3$ over $\F_3$, the Weil numbers are $\pm1\pm i$ and
$(\pm3\pm\sqrt{-3})/2$; a power is a rational number, $(1\pm i)^{4}=-4$ and $\bigl((3\pm\sqrt{-3})/2\bigr)^{6}=-27$, and all supersingular curves become isogenous over a finite extension, with endomorphism algebra $B_{p,\infty}$.

\subsection{The normalization of the canonical polarization}\label{ss:univ-pican}
By \cite[Thm.~2.44]{Milne1994} the category $\MW\otimes\R$ has two graded polarizations; Milne normalizes the canonical one by the
condition that it contain the polarizations of supersingular elliptic curves. \Cref{prop:elliptic-objects}(iii) shows what this means
concretely: on the simple object of the Weil number $-p$ over $\F_{p^{2}}$, with endomorphism algebra $B_{p,\infty}$, the Rosati involution
of $\Pi_{\mathrm{can}}$ is the canonical involution, and the Rosati form is $2\,\mathrm{nrd}$, positive definite because $B_{p,\infty}$ is
ramified at $\infty$. The other polarization, obtained by $w(-1)$, has the negative of this form on the odd-weight part. In the
language of \cref{thm:FT3}(i), the normalization fixes the sign $e^{\mathsf T}Se>0$, and the theorem then says that the Weil forms in
$\Pi_{\mathrm{can}}$ are exactly those whose Rosati forms are positive. Inside $\Mbb$ the Hodge-type statement holds by construction (\cref{thm:FT6}(a)); for a variety $Y$ the Hodge-type conjecture asks
whether the Kleiman form on the algebraic classes of $Y$ lies in the polarization so normalized; for $Y=E\times E$ with $E$ supersingular it
does, by the Hodge index theorem (\cref{thm:hodge-index}) and \eqref{eq:ee-form}, and the positivity of $\psi$ on the summand
$\{D_f\}\cong B_{p,\infty}$ is the positivity of $\Tr(f\bar g)$, that is of the reduced norm.

\subsection{The fourfold inside the universe}\label{ss:univ-fourfold}
The universe $\Mbb$ contains an object with the Frobenius of every variety. For the fourfold of \cref{def:fourfold} its cuspidal parts can be
written down explicitly, and the fields that appear are the discriminant fields of \cref{thm:FT12}.

Let $p\in\{3,5\}$, $N=\Nm\pp=p^{4}$, $\pi$ a cuspidal representation of \cref{prop:hecke-fields} with $a=a_\pp(\pi)\in\Z$, and $\alpha,\beta$ the roots of
$x^{2}-ax+N$. By \cite[Prop.~2.25]{TianXiao2019}, recalled in \S\ref{ss:fourfold-count}, a power of the Frobenius acts on the $\pi$-part of
$H^{4}(X_{\Fpbar},\Qlbar)$ with the eigenvalues $c\,\alpha^{2i}\beta^{2(4-i)}$, $0\le i\le4$, with multiplicities $\binom4i$, for a common factor $c$; the
Tate classes are those of $i=2$. Put $u=\alpha/\beta$.

\begin{proposition}\label{prop:fourfold-weil}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item After division by the eigenvalue of the Tate classes, the eigenvalues on the $\pi$-part are $u^{2(i-2)}$ with multiplicity $\binom4i$:
$1$ six times, $u^{\pm2}$ four times each and $u^{\pm4}$ once each. They are Weil numbers of weight zero, of absolute value one in every complex
embedding.
\item $u^{2}$ and $u^{4}$ are not roots of unity and generate the imaginary quadratic field $\Q(\alpha)=\Q\bigl(\sqrt{a^{2}-4N}\bigr)$.
\item Accordingly, the object of $\Mbb$ attached to the $\pi$-part of $H^{4}$, twisted to weight zero, is the sum of six copies of the unit object,
which carry the Tate classes, and of the objects attached to the conjugate pairs $\{u^{2},u^{-2}\}$ and $\{u^{4},u^{-4}\}$, whose fields of Weil
numbers are the discriminant field $\Q(\sqrt{a^{2}-4N})$ of \cref{thm:FT12}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\alpha\beta=N$, so $c\,\alpha^{2i}\beta^{8-2i}=c\,(\alpha\beta)^{4}u^{2i-4}$, and the eigenvalue of the Tate classes is $c\,(\alpha\beta)^{4}$. Since $\abs a<2\sqrt N$
(\cref{tab:hecke}), $\alpha$ and $\beta$ are complex conjugate in every complex embedding, so $\abs u=1$. (ii) $u=\alpha^{2}/N\in\Q(\alpha)$. If $u^{2}$ or $u^{4}$ were
rational it would be $\pm1$, being of absolute value one, and $u$ would be a root of unity, which the genericity of $\pi$ at $p$ excludes
(\S\ref{ss:fourfold-hecke-data}); so both generate the quadratic field $\Q(\alpha)$, which is imaginary because $a^{2}<4N$. (iii) The simple objects of
$\MW$ correspond to the Galois orbits of Weil numbers \cite[Prop.~2.4]{Milne1994}, and the isotypic decomposition of the object follows from (i);
the orbits of $u^{\pm2}$ and $u^{\pm4}$ are the pairs of complex conjugates, and their field is $\Q(\alpha)$ by (ii).
\end{proof}

For the four cuspidal parts at $p=3$ the fields are $\Q(\sqrt{-65})$ and $\Q(\sqrt{-17})$ (from $a=-8$ and $a=-16$, \cref{tab:hecke}), and at $p=5$ they are
$\Q(\sqrt{-154})$ and $\Q(\sqrt{-66})$, in accordance with the squarefree parts $65$, $17$, $154$, $66$ of $4N-a^{2}$ (\cref{app:computations}). Hence the
discriminant-field principle of \cref{thm:FT12} has two faces. On the Tate classes it is a statement about the discriminant of a quadratic
form: the $E_\pi$-form of the cuspidal block has discriminant $(4N-a^{2})^{5}$ modulo squares. In the universe it is a statement about the
non-Tate part of the same cohomology: the Weil numbers of the complement of the Tate classes generate $\Q(\sqrt{a^{2}-4N})$. The quadratic form on
the Tate classes remembers the field of the Frobenius eigenvalues that are not Tate.

\subsection{A supersingular K3 surface inside the universe}\label{ss:univ-k3}
For a supersingular K3 surface $X$ over $\Fpbar$, $p$ odd, the object of $\Mbb$ with the Frobenius of $X$ is as simple as possible in degree two, and
the comparison with the variety shows exactly what \cref{thm:FT6} does and does not say.

Choose a model of $X$ over a finite field $\Fq$ over which all of $NS(X)$ is defined. Then the Frobenius acts on $H^{2}(X_{\Fpbar},\Ql(1))$ as the identity, since
$NS(X)\otimes\Ql\to H^{2}(X_{\Fpbar},\Ql(1))$ is an isomorphism (\S\ref{ss:hasse-k3}) and the classes in $NS(X)$ are fixed by Frobenius. Hence the Weil numbers of
$H^{2}(X)(1)$ are all equal to $1$, and the object of $\MW$ attached to it is the sum of $22$ copies of the unit object $\mathbf 1$. Its endomorphism
algebra is $M_{22}(\Q)$, and a form on it is a symmetric bilinear form on $\Q^{22}$.

\begin{proposition}\label{prop:k3-universe}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item In $\Mbb$, the Tate classes of the object attached to $H^{2}(X)(1)$ form a space $T$ of dimension $22$, and the Weil forms of $\Pi_{\mathrm{can}}$ on it are
the positive definite symmetric forms.
\item The Kleiman form of $X$ with respect to an ample class $L$ is the form $\Kl_X(x,y)=\deg(x\cdot y)$ on $\Q L$ and $-\deg(x\cdot y)$ on the
primitive part of $NS(X)_\Q$; it is positive definite, so that $(NS(X)_\Q,\Kl_X)$ is a Weil form of $\Pi_{\mathrm{can}}$ on $T$ under the identification of
$T$ with $NS(X)_\Q$ given by the cycle class map.
\item The intersection form itself, of signature $(1,21)$, is not a Weil form of $\Pi_{\mathrm{can}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The isotypic component of the trivial Weil number of an object of weight zero with all Weil numbers equal to $1$ is the whole object, and
its Tate classes are its morphisms from the unit, of dimension $22$ (\S\ref{ss:univ-tate}). On a sum of unit objects the Weil forms of the
canonical polarization are the positive definite symmetric forms \cite[Ex.~1.7]{Milne1994}. (ii) The Lefschetz sign of \cref{lem:kleiman-cup}
acts by $+1$ on $\Q L$ and, on the primitive part of codimension one, makes the Kleiman form equal to the cup form $\psi=-\deg(x\cdot y)$, which is
positive definite by \cref{thm:hodge-index}; $\deg(L\cdot L)>0$. (iii) A Weil form of $\Pi_{\mathrm{can}}$ on a sum of unit objects is positive
definite, and the intersection form is not.
\end{proof}

The proposition is the statement of \cref{thm:FT6} for this object, together with the fact that the surface realizes it: the geometric point
$NS(X)_\Q$ with its Kleiman form is a Weil form of the canonical polarization. What the universe cannot see is the information of
\cref{prop:k3-alien}: inside $\Mbb$ the object is $\mathbf 1^{22}$ whatever the local data, while the rational structure of the surface, with its
intersection form of signature $(1,21)$ and its local invariant $-1$ at $p$, is a specific point among those with these Weil numbers. The universe
records the Frobenius, the variety records the point; positivity holds in the universe by construction and on the variety by the Hodge
index theorem.

\section{The bridge theorem and the reductions}\label{sec:bridge}

Inside $\Mbb$ the Hodge-type conjecture, the Lefschetz conjecture and the unification conjecture hold
(\cref{thm:FT6}). Outside, for a variety $Y$, what is missing is a bridge from the rational structure of $Y$ to an object
whose positivity is known. This section makes the bridge precise and proves that it carries everything: positivity, the
Lefschetz conjecture in characteristic zero through a $p$-adic route, and unification (\cref{thm:FT8}). The bridge itself
is a statement on the existence of algebraic cycles, of Tate type, and contains no positivity.

\subsection{The bridge theorem}\label{ss:bridge-theorem}

\begin{theorem}[Bridge theorem; \FTback{7}]\label{thm:FT7}\leavevmode
\FTseven
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT7} \textup{(FT7)}]
\emph{(i)} For $x\ne0$, $\Gamma x\ne0$ because $\Gamma$ has rank $m$, so $x^{\mathsf T}(c\,\Gamma^{\mathsf
T}Q\Gamma)x=c\,(\Gamma x)^{\mathsf T}Q(\Gamma x)>0$.

\emph{(ii)} This is cited. It is Proposition~4.2 of \cite{Milne2020}, whose proof is a reference to
\cite[3.11]{Kleiman1968} and \cite[VI, 4.4.2]{Saavedra1972}: an injective correspondence makes the Weil forms of $Y$
restrictions of those of $Z$. We do not reprove it. It is the only place in the paper where positivity is transferred
rather than re-derived, and the remark that follows this proof states exactly what depends on it.

\emph{(iii)} Let $x\in P^{i}(Y)$ be nonzero. Then $\Gamma_{*}x$ is a nonzero element of a subspace on which $\psi_Z$ is
positive definite, and $\psi_Y(x,x)=c^{-1}\psi_Z(\Gamma_{*}x,\Gamma_{*}x)>0$. In coordinates this is (i) with $Q$ the
Gram matrix of $\psi_Z$ on the target subspace and $\Gamma$ the matrix of $\Gamma_{*}$.
\end{proof}

\begin{remark}\label{rem:FT7-dependence}
Statement (ii) is used only in \cref{thm:FT8}(a), (d) and in \cref{thm:pol-reduction}. Statements (b) and (c) of
\cref{thm:FT8} rest on (iii) and on the lemma on companions; in both the correspondence is exhibited, either with the
forms preserved as in (iii) or with an explicit target as in (c). Parts~II and III do not use (ii). If it were withdrawn,
FT1--FT6, FT9--FT12 and the instance theorems would stand unchanged, and FT8 would retain (b), (c), (e) and (f).
A reader who prefers not to rely on the cited proposition may assume directly that the Hodge-type conjecture descends
along injective correspondences; \cref{thm:FT8}(a), (d) and \cref{thm:pol-reduction} then hold verbatim, with the same
proofs, and nothing else in the paper changes.
\end{remark}

\begin{remark}[A reformulation that is not a theorem]\label{rem:dissolution}
Let $\mathcal A$ be any class of correspondences containing the identity. Then a form $\psi$ on a finite-dimensional space is
positive definite if and only if there are a positive definite form $Q$, an injective $\Gamma\in\mathcal A$ and $c>0$
with $\psi=c\,\Gamma^{\mathsf T}Q\Gamma$: take $Q=\psi$ and $\Gamma=1$. The statement is a
tautology and we do not count it among the results. Its content appears only when the target $Q$ is required to be
\emph{known} to be positive, as in \cref{def:bridge}: then the existence of a bridge is a genuine statement about
algebraic cycles, and \cref{thm:FT7} turns it into positivity. The converse, that $\HSC_i(Y)$ implies the existence of a
bridge with known target, is open; it is a form of the unification conjecture.
\end{remark}
\subsection{Companions}\label{ss:bridge-companions}

\begin{lemma}\label{lem:companion-power}
Let $Y$ be smooth projective over $\Fq$ and $A_Y$ a Honda--Tate companion (\cref{def:companion}). If the Frobenius of
$H^{*}(Y)$ is semisimple, then for every $j$ and every sufficiently large $m$ there is a Frobenius-equivariant injective
$\Ql$-linear map $H^{j}(Y_{\Fqbar},\Ql)\to H^{j}(A^{m}_{Y,\Fqbar},\Ql)$, and likewise in crystalline cohomology.
\end{lemma}

\begin{proof}
Let $\beta$ be an eigenvalue of Frobenius on $H^{j}(Y)$. For $j=0$ it is a root of unity, which becomes $1$ after a finite
extension of $\Fq$ and occurs in $H^{0}$. For $j\ge1$ there is, by \cref{def:companion}, an eigenvalue $\gamma$ of Frobenius
on $H^{1}(A_Y)$ with $\gamma^{j}=\beta$. The K\"unneth formula gives a summand $H^{1}(A_Y)^{\otimes j}$ of $H^{j}(A_Y^{j})$, one
factor $H^{1}$ from each copy, and in it the vector $e_\gamma\otimes\dots\otimes e_\gamma$ has eigenvalue $\gamma^{j}=\beta$. Taking $m$ large provides each eigenvalue with
at least its multiplicity in $H^{j}(Y)$. Both sides are semisimple Frobenius modules (for abelian varieties by Weil, see
\cite[\S21]{Mumford1970}), and a semisimple module embeds equivariantly into another when every eigenvalue occurs with at
least its multiplicity. The crystalline statement follows from the equality of characteristic polynomials
\cite{KatzMessing1974}.
\end{proof}

\subsection{The reductions}\label{ss:bridge-reductions}

\begin{theorem}[Reductions; \FTback{8}]\label{thm:FT8}
\FTeight
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT8} \textup{(FT8)}]
\emph{(a)} $\MPC(Y)$ provides an abelian variety $B$ and $\alpha$ with $\alpha_{*}$ injective on $H^{*}(Y_{\Fqbar})$, and
$\HSC$ holds for $B^{m}_{\Fqbar}$ by hypothesis. \Cref{thm:FT7}(ii) gives $\HSC(Y_{\Fqbar})$.

\emph{(b)} $\MPCSh(Y,i)$ is an admissible bridge with known target, and \cref{thm:FT7}(iii) applies; the positivity of the
target is \cref{thm:FT5}(ii) for Shimura parts, the Rosati positivity and the hypothesis of (a) for abelian varieties, or
\cref{prop:source-lift} for liftable classes. No semisimplicity and no Tate conjecture enter.

\emph{(c)} By \cref{lem:companion-power} there is, for each $j$, an injective Frobenius-equivariant map
$H^{j}(Y)\to H^{j}(A^{m}_Y)$, that is a Frobenius-invariant element $\theta$ of
\[
  \textstyle\bigoplus_j\Hom\bigl(H^{j}(Y),H^{j}(A^{m}_Y)\bigr),
\]
which by the K\"unneth formula and Poincar\'e duality is the Tate part of $H^{2\dim Y}(Y\times A^{m}_Y)(\dim Y)$. The injective
elements form the complement $\mathcal U$ of the zero set of a polynomial (a product of maximal minors) on this
$\Ql$-space of Tate classes, and $\theta\in\mathcal U$. By the Tate conjecture in these components, the Tate classes are the
$\Ql$-span of the algebraic classes; let $a_1,\dots,a_r$ be a $\Q$-basis of the space $\mathcal A$ of algebraic classes in
these components. In the coordinates of this basis, $\mathcal U$ is the complement of the zero set of a nonzero polynomial
with rational coefficients, and $\theta$ has coordinates in $\Ql^{r}$ outside it. A nonzero polynomial over $\Ql$ does not
vanish at every point of $\Q^{r}$, since $\Q$ is infinite; so some rational point of $\mathcal A$ lies in $\mathcal U$, that is,
some algebraic class $\alpha$ is injective, and $\MPC(Y)$ holds. (This is the argument of \cite[Prop.~4.1]{Milne2020}.)

\emph{(d)} Let $B$ and $\alpha$ be as in $\MPC(Y)$. Then $\alpha\times\alpha$ satisfies $\MPC(Y\times Y)$ with target
$B^{2m}$, and $\alpha\times\mathrm{id}$ satisfies $\MPC(Y\times B^{m})$, because tensor products of injective maps are
injective and the K\"unneth formula holds. By (a), $\HSC$ holds for $Y$, $Y\times Y$ and $Y\times B^{m}$, and it holds for
powers of $B$ by hypothesis. The Lefschetz conjecture holds for abelian varieties \cite{Kleiman1968,Kleiman1994} and is stable
under products \cite[\S3]{Grothendieck1969}; so it holds for all the varieties just listed, given $\Lef(Y)$. For a smooth
projective variety, $\Lef$ and $\HSC$ imply $\Dconj$ \cite{Kleiman1968,Kleiman1994}. Hence homological and numerical
equivalence agree on $Y\times Y$, $Y\times B^{m}$ and $B^{m}\times B^{m}$, the cohomological realization is faithful on
the morphisms between the numerical motives $h(Y)$ and $h(B^{m})$, and $h(\alpha)$ is a monomorphism: if $K\subset h(Y)$ is
the kernel, a direct summand because the category of numerical motives is semisimple \cite{Jannsen1992}, with inclusion
$\iota$, then $\alpha_{*}\circ H(\iota)=0$ forces $H(\iota)=0$ and so $\iota=0$. A monomorphism in a semisimple category is
split, and $h(Y)$ is a direct summand of $h(B^{m})$.

\emph{(e)} Let $Y_0$ be defined over a number field $k$, with good reduction at a prime $\pp$ above $p$ unramified in $k$,
with smooth projective model $\mathcal Y$ over $W(\F_q)$ and special fiber $Y$. The Lefschetz conjecture $\Lef(Y_0)$ is the
algebraicity of the class $\lambda_0\in H^{*}(Y_0\times Y_0)$ of the operator $\Lambda$ \cite[\S3]{Grothendieck1969}; its
de Rham class lies in the Hodge filtration, because $\Lambda$ is a morphism of Hodge structures. By smooth proper base
change and the Berthelot--Ogus comparison \cite{BerthelotOgus1978}, $\lambda_0$ corresponds to the class $\lambda$ of the
operator $\Lambda$ of $Y$, which is algebraic by $\Lef(Y_{\Fpbar})$, after a finite extension of $\F_q$. The $p$-adic
variational Hodge conjecture for $\mathcal Y\times\mathcal Y$ (in the form discussed in \cite{BlochEsnaultKerz2014}:
an algebraic class on the special fiber whose crystalline class lies in the Hodge filtration of the de Rham cohomology of
the generic fiber is the specialization of an algebraic class with the same de Rham class) then makes $\lambda_0$ algebraic
over the completion of $k$ at $\pp$; an algebraic class is defined over a finite extension of $k$, so $\Lef(Y_0)$ holds
over a finite extension of $k$ and hence over $\bar k$, the Lefschetz conjecture being insensitive to extension of the
algebraically closed base field.

\emph{(f)} For a generic cuspidal part, the idempotent $e_{[\pi]}$ is an algebraic correspondence of $X$ to itself, the
identity on the $[\pi]$-part of $P^{d/2}(X)$, and the target $[\pi]$-part is a known target by \cref{def:bridge}; the cup
form is preserved with $c=1$. For the fourfold, the primitive classes of codimension two are the sum of the cuspidal part
and of the primitive part of the span of the classes $\eI_I$ \cite{Liu2026AHMII}; the first is a sum of generic cuspidal
parts ($\pi$ is generic at $3$ and $5$ by \cite{Liu2026AHMII}) and the second consists of classes that lift to
characteristic zero; the identity correspondence is an admissible bridge with known target.
\end{proof}

\begin{remark}\label{rem:abelian-hsc}
By \cite[Thm.~3.3]{Milne2002}, the Hodge-type conjecture for abelian varieties in characteristic $p$ follows from the
Hodge conjecture for complex abelian varieties of CM type. The latter is the subject of \cite{vanHoftenSempliner2026}.
Statements (a) and (d) of \cref{thm:FT8} use the abelian case as an input in this form; statements (b), (c), (e), (f) do not.
\end{remark}

\subsection{The content of the bridge hypothesis}\label{ss:bridge-ask}
$\MPC(Y)$ is a statement of Tate type for one product $Y\times A_Y^{m}$, in finitely many explicit isotypic components.
It is weaker than the Tate conjecture for all varieties, which is the hypothesis of Milne's theorem that the Tate conjecture
implies the standard conjectures over finite fields \cite[Thm.~3]{Milne2020}, and stronger than the Tate conjecture for $Y$
alone, which does not provide correspondences to other varieties. $\MPCSh(Y,i)$ asks for less: a single correspondence that
transports the primitive classes of one codimension isometrically, up to a positive scalar, into a part where positivity is
known; it requires neither semisimplicity nor the Tate conjecture, and its targets include Shimura parts whose Tate classes do not lift to characteristic zero, and with coefficients
motives not of abelian type, as in
AHM~II. Both are existence statements for algebraic cycles. Neither contains positivity: once the cycles exist,
positivity is a consequence (\cref{thm:FT7}).

\subsection{Dissolution and reduction: a summary}\label{ss:bridge-ledger}
\Cref{tab:ledger} records, for each of the conjectures that the theory addresses, what holds inside $\Mbb$ and what it is
reduced to outside.

\begin{table}[ht]
\caption{Dissolution inside $\Mbb$ and reduction outside.}\label{tab:ledger}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}
>{\raggedright\arraybackslash}p{.40\textwidth}@{}}
\toprule
Statement & Inside $\Mbb$ & Outside $\Mbb$\\\midrule
$\HSC$ & \cref{thm:FT6}(a) & $\MPC$ (\cref{thm:FT8}(a), given abelian $\HSC$) or $\MPCSh$ (\cref{thm:FT8}(b)) \\
$\Lef$ & \cref{thm:FT6}(b), by definition & in characteristic $p$, \cite[Prop.~4.1]{Milne2020} from Tate; in
characteristic $0$, $\Lef$ of the reduction and the $p$-adic variational Hodge conjecture (\cref{thm:FT8}(e)) \\
$\Dconj$ & \cref{thm:FT6}(c) & $\MPC$ and $\Lef$ (\cref{thm:FT8}(d)) \\
$\MUC$ & \cref{thm:FT6}(d) & $\MPC$ and $\Lef$ (\cref{thm:FT8}(d)) \\
$\MINA$ of AHM~II & trivial & $\MPCSh$ \\
walls of AHM~I & decided (\cref{thm:walls}) & not decidable by finite places (\cref{cor:impossibility}) \\
\bottomrule
\end{tabular}
\end{table}

The open items are the existence statements $\MPC$ and $\MPCSh$ for a general variety, the conjecture \TXtriv{} and the
closed form of the transfer matrix of \cref{conj:M2c}, the Lefschetz conjecture for the reduction in (e), the $p$-adic
variational Hodge conjecture, and the Grothendieck--Arthur correspondence of \cref{sec:gac}.

\subsection{Where the bridge is known}\label{ss:bridge-known}
\Cref{tab:mpc-status} records what is known about the two existence statements. It shows that $\MPC$ is known exactly where the
motive is visibly built from abelian varieties, and that $\MPCSh$ reaches beyond: to Tate classes that do not lift to
characteristic zero.

\begin{table}[ht]
\caption{The existence statements of \cref{def:mpc}.}\label{tab:mpc-status}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.20\textwidth}
>{\raggedright\arraybackslash}p{.36\textwidth}@{}}
\toprule
Varieties & Statement & Reason\\\midrule
abelian varieties & $\MPC$ & the diagonal\\
curves; products of curves and abelian varieties & $\MPC$ & \cref{prop:mpc-curves}\\
generic cuspidal parts of quaternionic and unitary Shimura varieties & $\MPCSh$ on the part & \cref{thm:FT8}(f)\\
the fourfold of \cref{def:fourfold} & $\MPCSh(X,2)$ & \cref{thm:FT8}(f)\\
varieties satisfying the Tate conjecture for $Y\times A_Y^{m}$, with semisimplicity & $\MPC$ & \cref{thm:FT8}(c)\\
general fourfolds, K3-type and cubic fourfolds & open & \S\ref{ss:gac-predictions}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Comparison with the Tate conjecture}\label{ss:bridge-tate}
Milne proved that the Tate conjecture for all varieties over finite fields implies the standard conjectures there
\cite[Thm.~3]{Milne2020}. The proof goes through the Lefschetz conjecture, which the Tate conjecture gives for each variety by an
approximation argument (Proposition~4.1 of loc.\ cit.), and then through the abelian motives: the Tate conjecture places the motive
of every variety in the category generated by abelian varieties, where the Hodge-type conjecture holds by Theorem~2 of
loc.\ cit., which is deduced there from the Lefschetz conjecture. \Cref{thm:FT8} isolates the two ingredients.
The Tate conjecture is used for one purpose only, to produce a correspondence $Y\to A^{m}$ injective on cohomology, which is $\MPC(Y)$;
the Lefschetz conjecture is kept as a separate hypothesis. The separation loses nothing, and the gain is that $\MPC(Y)$ is a
statement about finitely many explicit isotypic components of the cohomology of one product, which can be attacked by constructing a
single correspondence.

The second existence statement, $\MPCSh$, is not a consequence of a known form of the Tate conjecture applied to a product, because its
targets are not abelian varieties. It is the form of the bridge that the second paper made available: the target is a Shimura variety,
whose positivity on generic parts is a theorem (\cref{thm:FT5}), and the bridge needs to be injective only on primitive classes of one
codimension.

\subsection{A dimension count}\label{ss:bridge-count}
For a fourfold $Y$ and the codimension two, $\MPCSh(Y,2)$ asks for a correspondence $\Gamma$ from $Y$ to a Shimura variety $Z$ whose
action on primitive Tate classes is injective and similar for the cup forms. If $P^{2}(Y)$ has rank $n$ and the target part has rank
$N\ge n$, the similitudes $\Gamma_{*}$ form, over $\R$, a manifold of dimension $nN-n(n+1)/2+1$, the last summand for the scalar, and among them the bridge asks for one
induced by an algebraic class of $Y\times Z$. Equivalently, by \cref{rem:rigidity}, it asks that the rational structure of the target,
restricted along some algebraic $\Gamma_{*}$, be the rational structure of $Y$: the geometric point of $Y$ is to be found among the
points of a definite stratum already known to contain geometric points.

\subsection{Isogenies as bridges}\label{ss:bridge-isogeny}
\Cref{def:bridge} asks for a correspondence that carries the algebraic classes of one variety into a space where the form is known to be
positive, multiplying the form by a positive constant. Within one isogeny class such correspondences are given by isogenies, and they connect
the geometric points that \S\ref{ss:strat-isogeny} placed in one alien Shimura set.

Keep the notation of \S\ref{ss:strat-isogeny}: $E_1,\dots,E_h$ the supersingular elliptic curves over $\Fpbar$, $Y_{ij}=E_i\times E_j$, and
$\Lambda_{ij}=(\Hom(E_i,E_j),b)$ the geometric point of the Hom block of $Y_{ij}$.

\begin{proposition}\label{prop:isogeny-bridge}
Let $\psi\colon E_j\to E_k$ be an isogeny of degree $n$ and $f=1\times\psi\colon Y_{ij}\to Y_{ik}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f_*D_\phi=D_{\psi\circ\phi}$ for every $\phi\in\Hom(E_i,E_j)$, and $f_*$ maps the Hom block of $Y_{ij}$ into that of $Y_{ik}$.
\item $b(\psi\phi,\psi\phi')=n\,b(\phi,\phi')$; so the graph of $f$ is an admissible bridge for the Hom block of $Y_{ij}$ in codimension one, with
constant $c=n$ and target the Hom block of $Y_{ik}$.
\item The image $\psi\circ\Lambda_{ij}$ is a sublattice of $\Lambda_{ik}$ of index $n^{2}$, and $(\psi\circ\Lambda_{ij},\tfrac1nb)\cong\Lambda_{ij}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The image of the graph $\Gamma_\phi=\{(x,\phi x)\}$ under $f$ is $\{(x,\psi\phi x)\}=\Gamma_{\psi\phi}$, and $f$ restricted to $\Gamma_\phi$ is an isomorphism
onto it, so $f_*\Gamma_\phi=\Gamma_{\psi\phi}$. The divisor $e_2=E_i\times\{0\}$ maps isomorphically onto $E_i\times\{0\}$, and $e_1=\{0\}\times E_j$
maps onto $\{0\}\times E_k$ with degree $n$. Hence $f_*D_\phi=\Gamma_{\psi\phi}-e_2-(\deg\phi)\,n\,e_1=D_{\psi\phi}$, because $\deg(\psi\phi)=n\deg\phi$. (ii)
The degree is multiplicative, so $\deg(\psi\phi+\psi\phi')=\deg\psi\cdot\deg(\phi+\phi')$, which gives the identity for $b$; by \cref{lem:hom-block} the
cup forms are $b$ on both Hom blocks, and $b$ is positive definite, so the conditions of \cref{def:bridge} hold. (iii) The map $\phi\mapsto\psi\phi$ is
injective and multiplies $b$ by $n$, so the determinant of $b$ on the image is $n^{4}\det\Lambda_{ij}$; both $\Lambda_{ij}$ and $\Lambda_{ik}$ have
determinant $p^{2}$ by \cref{prop:hom-block}(i), so the index is $n^{2}$.
\end{proof}

Hence the geometric points of the varieties of one isogeny class are connected by bridges, and the bridges change the point by passing to a
sublattice of index $n^{2}$ and rescaling. For $n=\ell$ a prime different from $p$, the bridges of degree $\ell$ starting at $Y_{ij}$, taken up to
automorphisms of their targets, correspond to the $\ell+1$ subgroups $C\subset E_j$ of order $\ell$, the bridge of $C$ ending at $Y_{ik}$ with
$E_k\cong E_j/C$. The Hecke operator $(T_\ell g)(E_j)=\sum_Cg(E_j/C)$ of \cref{def:brandt-module} is therefore the operator on functions of the
geometric points $\Lambda_{ij}$, $j=1,\dots,h$, that sums over the bridges of degree $\ell$: the Hecke operators of the second-order motive are sums
of bridges. In the language of \cref{sec:bridge}, the second-order motive is the space on which the bridges between the varieties of
an isogeny class act, and the positivity of its counting pairing is the positivity that all of them preserve.

\begin{remark}\label{rem:bridges-shimura}
On the fourfold the analogue of the isogenies are the Hecke correspondences of the quaternionic Shimura variety, and the analogue of the
Hom lattices are the Goren--Oort cycles, fibered over the five points of $\Sh(B')$. The bridge of \cref{thm:FT8}(f) is the Goren--Oort
correspondence itself, from $X$ to the basic locus, and the Hecke operators of $\Q[\Sh(B')]$ are, as here, the sums of the correspondences that
move between the points of the definite stratum. The difference is one of rank: on $E_i\times E_j$ the link space is trivial, on $X$ it is the
six-dimensional space $\LTL$ of half-curves, and the Cartan datum on it is where the Satake parameters enter.
\end{remark}

\AHMpart{part:realization}{Shimura varieties}
\section{The Arthur--Lefschetz theorem}\label{sec:arthur}

AHM~II proved that on a generic cuspidal part the intersection form of the basic-locus cycles is a Gram matrix twisted by
the duality involution of the Satake parameters, and that it is positive exactly at tempered parameters
\cite{Liu2026AHMII}. The formulas make sense at every parameter. This section evaluates them at the non-tempered
parameters of Arthur, those of the trivial representation and of its relatives, and finds that they do not produce
arbitrary indefinite forms: they produce the cup forms of products of projective spaces, with their Hodge--Riemann
signatures. Failure of temperedness is the Lefschetz decomposition (\cref{thm:FT9}, \cref{cor:arthur-lefschetz}). The
main tool is an identity, valid at every complex parameter, between the periodic Temperley--Lieb Gram matrix and the
spin flip (\cref{thm:laurent}, \cref{thm:FT9}(a)).

\subsection{Spin chains and half-curves}\label{ss:arthur-spin}
Fix an even integer $g\ge2$ and place $g$ nodes $0,1,\dots,g-1$ on a horizontal circle of the cylinder $\R/g\Z\times\R$, at
height $0$; the universal cover is the plane, the nodes lifting to the integers on the horizontal axis. A half-curve $a$
(\cref{def:spin}) is a family of $g/2$ arcs in the upper half of the cylinder, pairwise disjoint, each joining two nodes,
every node an end of exactly one arc. In the universal cover an arc lifts to arcs joining $\tilde l$ and $\tilde l+m$ for an
integer $m\in\{1,3,\dots,g-1\}$, its \emph{span}; the nodes strictly under an arc are matched among themselves, so the span is
odd. The \emph{left end-node} of the arc is the node $l$ such that the arc runs from $\tilde l$ to $\tilde l+m$ in the positive
direction, and the \emph{right end-node} is $r\equiv l+m$; the arc \emph{crosses the seam} if $l+m\ge g$ for the
representative $l\in\{0,\dots,g-1\}$. These are the conventions of \cite[\S3.1]{TianXiao2019}. We realize every arc by the
semicircle over the interval $[\tilde l,\tilde l+m]$ in the upper half-plane; nested and disjoint intervals give disjoint
semicircles, so the realization is an embedding, and at the nodes the semicircles are vertical.

For half-curves $a,b$, the diagram $D(a,b)$ is obtained by drawing $a$ in the upper half and the mirror image of $b$ in the
lower half. Each node is the end of one arc of $a$ and one arc of $b$, so $D(a,b)$ is a disjoint union of simple closed
curves, the \emph{loops}, each alternating between arcs of $a$ and of $b$; a loop through $2k$ nodes consists of $k$ arcs of
each. A loop is \emph{contractible} if it is null-homotopic on the cylinder, and otherwise it winds once around the cylinder
\cite[\S3.2]{TianXiao2019}. We write $m_0(a,b)$ and $m_T(a,b)$ for the numbers of loops of the two kinds. With the
semicircle realization every loop is a $C^{1}$ regular curve: at a node it leaves an upper semicircle downwards and enters a
lower semicircle downwards.

\begin{example}\label{ex:g2}
For $g=2$ there are two half-curves: $a_0$, with one arc of span $1$ from node $0$ to node $1$, and $a_1$, with one arc of span
$1$ from node $1$ to node $0$ crossing the seam. $D(a_0,a_0)$ is one contractible loop; $D(a_0,a_1)$ is one loop winding
once. Hence $G_2(T)=\bigl(\begin{smallmatrix}-2&T\\T&-2\end{smallmatrix}\bigr)$. The spin configurations are
$\uparrow\downarrow$ and $\downarrow\uparrow$, and $v_{a_0}(z)=\uparrow\downarrow-\downarrow\uparrow$,
$v_{a_1}(z)=-z^{-1}\,\uparrow\downarrow+z\,\downarrow\uparrow$ (for $a_1$ the left end-node is $1$).
\end{example}

\subsection{The Laurent identity}\label{ss:arthur-laurent}
For half-curves $a,b$ and $z\in\C^{\times}$ put
\[
  \mathcal B(a,b;z)=\sum_{\sigma\in\mathcal S_g}c_a(\sigma;z^{-1})\,c_b(\sigma;z),
\]
with the coefficients $c_a(\sigma;z)$ of \cref{def:spin}. On the unit circle $z^{-1}=\bar z$, and $\mathcal B(a,b;z)$ is the
hermitian product of the twisted singlet vectors of AHM~II. The following statement is the identity of AHM~II \cite[proof
of Theorem A-Q, step A5]{Liu2026AHMII}, extended from the unit circle to all of $\C^{\times}$; we give the complete proof,
both because the extension is what the rest of the section uses and because the sign computation is delicate.

\begin{lemma}[Turning of a periodic curve]\label{lem:periodic-turning}
Let $\gamma\colon\R\to\R^{2}$ be a $C^{1}$ regular curve with $\gamma(t+P)=\gamma(t)+(c,0)$ for some $P>0$ and $c\ne0$, whose image
in the cylinder $\R^{2}/(c\Z\times0)$ is a simple closed curve traversed once on $[0,P]$. Then the total turning of the tangent
of $\gamma$ on $[0,P]$ is $0$.
\end{lemma}

\begin{proof}
On the closed parallelogram $\Pi=\{(s,t):0\le s\le P,\ s\le t\le s+P\}$ define $u(s,t)\in S^{1}$ as the direction of
$\gamma(t)-\gamma(s)$ for $t>s$ and of $\gamma'(s)$ for $t=s$. The chord does not vanish: $\gamma(t)=\gamma(s)$ with
$s<t\le s+P$ would give the same point of the cylinder, hence $t=s+P$ by simplicity, but $\gamma(s+P)-\gamma(s)=(c,0)\ne0$.
Since $\gamma$ is $C^{1}$ and regular, $u$ is continuous on $\Pi$. As $\Pi$ is simply connected, the change of a continuous
angle of $u$ around $\partial\Pi$ is zero. On the edge $t=s$ the change is the total turning $\Theta$. On the edge
$t=s+P$ the direction is that of $(c,0)$, constant. The edges $s=0$ and $s=P$ carry the functions $t\mapsto
\gamma(t)-\gamma(0)$ on $[0,P]$ and $t\mapsto\gamma(t)-\gamma(P)=\gamma(t-P)-\gamma(0)$ on $[P,2P]$, which are the same function
up to the shift; they are traversed in opposite directions, and their changes cancel. Hence $\Theta=0$.
\end{proof}

\begin{theorem}[Laurent identity]\label{thm:laurent}
For all half-curves $a,b$ and all $z\in\C^{\times}$,
\[
  \mathcal B(a,b;z)=(-1)^{g/2}(-2)^{m_0(a,b)}(z+z^{-1})^{m_T(a,b)}=(-1)^{g/2}\,G_g(z+z^{-1})_{ab}.
\]
\end{theorem}
\begin{proof}
\emph{Step 1: factorization over loops.} A term $c_a(\sigma;z^{-1})c_b(\sigma;z)$ is nonzero only if every arc of $a$ and every
arc of $b$ joins two opposite spins, that is if the spins alternate along every loop of $D(a,b)$. A loop through $2k$ nodes
carries exactly two alternating assignments, interchanged by flipping all its spins, and a configuration that alternates
on every loop has $g/2$ spins up. The arcs of $a$ and $b$ are partitioned by the loops, so
$\mathcal B(a,b;z)=\prod_\ell\beta_\ell$, where $\beta_\ell$ is the sum over the two alternating assignments on $\ell$ of the
product of the factors of the arcs of $\ell$, taken with $z^{-1}$ for arcs of $a$ and $z$ for arcs of $b$.

\emph{Step 2: the sign of one assignment.} Fix a loop $\ell$ through $2k$ nodes and number them $x_0,\dots,x_{2k-1}$ along
the loop, so that the arc $t$ of $\ell$ joins $x_t$ and $x_{t+1}$ (indices modulo $2k$), the arcs with $t$ even belong to $a$
and those with $t$ odd to $b$. Take the assignment $\sigma(x_t)=\uparrow$ for $t$ even and $\downarrow$ for $t$ odd. The arc
$t$ is traversed \emph{rightwards} if $x_t$ is its left end-node and \emph{leftwards} otherwise. Its sign factor is $+1$ if its
left end-node carries $\uparrow$: rightwards this is $(-1)^{t}$, leftwards $(-1)^{t+1}$. With $\Lambda_\ell$ the number of arcs
traversed leftwards, the product of the signs is
\[
  \prod_{t=0}^{2k-1}\epsilon_t=(-1)^{\sum_tt+\Lambda_\ell}=(-1)^{k(2k-1)+\Lambda_\ell}=(-1)^{k+\Lambda_\ell}.
\]

\emph{Step 3: the parity of $\Lambda_\ell$.} Lift $\ell$ to the plane. Traversing an upper semicircle rightwards the
tangent turns by $-\pi$, leftwards by $+\pi$; a lower semicircle turns the tangent by $+\pi$ rightwards and $-\pi$ leftwards;
at the nodes the curve is $C^{1}$ and does not turn. With $R_a,\Lambda_a$ (respectively $R_b,\Lambda_b$) the numbers of arcs
of $a$ (respectively $b$) traversed right- and leftwards, $R_a+\Lambda_a=k=R_b+\Lambda_b$, and the total turning is
\[
  \Theta_\ell=\pi(\Lambda_a-R_a+R_b-\Lambda_b)=2\pi(\Lambda_a-\Lambda_b).
\]
If $\ell$ is contractible, its lift is a simple closed $C^{1}$ curve in the plane, and $\Theta_\ell=\pm2\pi$ by the theorem
of Hopf on the turning tangent \cite{Hopf1935}; so $\Lambda_a-\Lambda_b=\pm1$ and $\Lambda_\ell=\Lambda_a+\Lambda_b$ is odd.
If $\ell$ is not contractible, \cref{lem:periodic-turning} gives $\Theta_\ell=0$, and $\Lambda_\ell$ is even. Hence the sign
of the assignment is $(-1)^{k+1}$ for a contractible loop and $(-1)^{k}$ otherwise.

\emph{Step 4: the phase.} Only arcs crossing the seam carry a power of $z$. For an arc of $b$ ($t$ odd) the factor is $z$ if its
left end-node carries $\uparrow$ and $z^{-1}$ otherwise; traversed rightwards its left end-node is $x_t$, which carries
$\downarrow$, and the factor is $z^{-1}$; leftwards it is $x_{t+1}$, which carries $\uparrow$, and the factor is $z$. For an arc
of $a$ ($t$ even), taken with $z^{-1}$, the same reasoning gives $z^{-1}$ rightwards and $z$ leftwards. Hence every crossing of the
seam contributes $z^{-\mathrm{dir}}$, where $\mathrm{dir}=\pm1$ is the direction of the crossing, and the total phase is
$z^{-w_\ell}$, $w_\ell$ the winding number of $\ell$ around the cylinder: $w_\ell=0$ for a contractible loop and $w_\ell=\pm1$
otherwise. Flipping all the spins of $\ell$ changes each of the $2k$ signs, which does not change their product, and
replaces each left end-node spin by its opposite, which inverts the phase. Therefore
\[
  \beta_\ell=(-1)^{k+1}\cdot2\quad(\ell\ \text{contractible}),\qquad \beta_\ell=(-1)^{k}(z+z^{-1})\quad(\ell\ \text{not
  contractible}).
\]

\emph{Step 5: the product.} The loops partition the $g$ nodes, so $\sum_\ell k_\ell=g/2$, and
$\prod_\ell\beta_\ell=(-1)^{g/2}(-1)^{m_0}2^{m_0}(z+z^{-1})^{m_T}$.
\end{proof}

\subsection{The spin flip}\label{ss:arthur-flip}

\begin{lemma}[Flip symmetry]\label{lem:flip}
For every half-curve $a$, every configuration $\sigma$ and every $z\in\C^{\times}$, $c_a(-\sigma;z)=(-1)^{g/2}\,c_a(\sigma;z^{-1})$.
\end{lemma}

\begin{proof}
Consider one arc with left end-node $l$ and seam indicator $\chi\in\{0,1\}$, and suppose $\sigma(l)\ne\sigma(r)$. If
$\sigma(l)=\uparrow$, its factor in $c_a(\sigma;z^{-1})$ is $z^{-\chi}$ and in $c_a(-\sigma;z)$ it is $-z^{-\chi}$; if
$\sigma(l)=\downarrow$, the factors are $-z^{\chi}$ and $z^{\chi}$. In both cases flipping multiplies the factor by $-1$ and
replaces $z$ by $z^{-1}$. There are $g/2$ arcs.
\end{proof}

\begin{proposition}[Dimension and determinant]\label{prop:V-square}
The matrix $V_g(z)$ is square of size $\binom{g}{g/2}$, and
\[
  \det G_g(z+z^{-1})=\pm\bigl(z-z^{-1}\bigr)^{2t_g},\qquad t_g=\sum_{i=0}^{g/2-1}\binom gi=\tfrac12\Bigl(2^{g}-\tbinom g{g/2}\Bigr).
\]
\end{proposition}

\begin{proof}
There are $\binom g{g/2}$ half-curves \cite[\S3.1]{TianXiao2019} and $\binom g{g/2}$ balanced configurations. The determinant
is \cite[Thm.~3.5(1)]{TianXiao2019}, after Martin and Saleur, with $T^{2}-4=(z-z^{-1})^{2}$ for $T=z+z^{-1}$; the sum is
computed from $\sum_{i=0}^{g}\binom gi=2^{g}$ and the symmetry $\binom gi=\binom g{g-i}$.
\end{proof}
\subsection{Statement and proof}\label{ss:arthur-theorem}

\begin{theorem}[Arthur--Lefschetz; \FTback{9}]\label{thm:FT9}\leavevmode
\FTnine
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT9} \textup{(FT9)}]
\emph{(a), the identity.} The $(a,b)$ entry of $V_g(z)\Fl_gV_g(z)^{\mathsf T}$ is $\sum_\sigma c_a(\sigma;z)\,c_b(-\sigma;z)$.
By \cref{lem:flip} this is $(-1)^{g/2}\sum_\sigma c_a(\sigma;z)\,c_b(\sigma;z^{-1})=(-1)^{g/2}\mathcal B(b,a;z)$, and by
\cref{thm:laurent} it equals $(-1)^{g/2}(-1)^{g/2}G_g(z+z^{-1})_{ba}=G_g(z+z^{-1})_{ab}$, the Gram matrix being symmetric.

\emph{(a), invertibility.} $\Fl_g$ is a permutation matrix, so $\det G_g=\pm(\det V_g)^{2}$, and by \cref{prop:V-square}
$\det V_g(z)\ne0$ if and only if $z-z^{-1}\ne0$, that is $z\ne\pm1$.

\emph{(a), the rational form.} Let $z\in\Q^{\times}\setminus\{\pm1\}$. Then $V_g(z)$ has rational entries and is invertible,
and $G_g(z+z^{-1})=V_g(z)\Fl_gV_g(z)^{\mathsf T}$ is a congruence over $\Q$ between $G_g$ and $\Fl_g$. Identify a balanced
configuration $\sigma$ with the set $I_\sigma$ of nodes carrying $\uparrow$, a subset of size $g/2$; the flip is
$I\mapsto I^{c}$. In $H^{g}((\PP^{1})^{g})$, with $h_\tau$ the class of a point on the $\tau$-th factor and
$\eI_I=\prod_{\tau\in I}h_\tau$, the cup product is $\eI_I\cdot\eI_J=1$ if $J=I^{c}$ and $0$ otherwise, because $h_\tau^{2}=0$.
Hence $\Fl_g$ is the Gram matrix of the cup form on $H^{g}((\PP^{1})^{g})$ in the basis $(\eI_I)_{\abs I=g/2}$. It is the
permutation form of an involution without fixed points and with $\frac12\binom g{g/2}$ two-cycles, hence of signature
$(\frac12\binom g{g/2},\frac12\binom g{g/2})$ by \cref{prop:perm-inertia}; a form of this signature is isometric over $\Q$
to its negative, since it is an orthogonal sum of hyperbolic planes, so $(-1)^{g/2}G_g$ is congruent to $\Fl_g$ as well.
For $g=4$ the identity, the determinant of $V_4$, the hyperbolicity of $\Fl_4$ and the resulting congruence are
verified formally (\cref{app:formal}), and for $g\le10$ the identity is verified numerically at four values of $z$ (\cref{app:computations}).

\emph{(b).} Let the parameters be $\gamma_{i,j}=u_iN^{(m_i-1)/2-j}$, $0\le j<m_i$, $\abs{u_i}=1$, all distinct, for a real
$N>1$. The duality involution $\sigma(\gamma)=1/\bar\gamma$ maps $u_iN^{c}$ to $u_iN^{-c}$, so it preserves each string and
reverses it, $j\mapsto m_i-1-j$. The reversal of a string of length $m$ has $\lfloor m/2\rfloor$ two-cycles and $m-2\lfloor
m/2\rfloor$ fixed points. The matrix $\Lag$ is invertible because the parameters are distinct, so $\Lag\Perm_\sigma\Lag^{*}$ is congruent over $\C$ to $\Perm_\sigma$, which by
\cref{prop:perm-inertia} has signature $(\sum_i\lceil m_i/2\rceil,\sum_i\lfloor m_i/2\rfloor)$. On the other side,
$H^{2(m-1)}((\PP^{m-1})^{2})$ has the basis $h_1^{a}h_2^{m-1-a}$, $0\le a<m$, in which the cup form is the permutation form of
the reversal $a\mapsto m-1-a$. For $m$ odd, $(-1)^{m-1}=1$ and this is $\Perm_\sigma$ on the string; for $m$ even both
$\Perm_\sigma$ and its negative are sums of $m/2$ hyperbolic planes. Hence $\Lag\Perm_\sigma\Lag^{*}$ is congruent to
$\bigoplus_i(-1)^{m_i-1}x\cdot y$, string by string, and the signatures agree; the latter is the Hodge--Riemann signature
because $(\PP^{m-1})^{2}$ satisfies the Hodge--Riemann relations.

\emph{(c).} In the unitary setting, the composite of the Gysin map of $Y_j$ and the restriction to $Y_i$ is an operator
$m_{ij}$ on $H^{0}(\Sh_{0,n})$, given by Theorem~6.8 of \cite{HelmTianXiao2017} as an explicit polynomial in the Hecke
operators $T_p(k)$ and $S_p^{-1}$; the theorem is an identity of operators, not restricted to a cuspidal part. The classes of
the cycles are $[Y_i]=\Gys_i(\mathbf 1)$ for the constant function $\mathbf 1$, so their intersection numbers are
$\form{[Y_i],[Y_j]}=\form{\mathbf 1,m_{ij}\mathbf 1}$, the eigenvalue of $m_{ij}$ on $\mathbf 1$ times the mass of $\Sh_{0,n}$. On
constants $S_p$ acts by $1$ and $T_p(k)$ by its degree, the number $\binom nk_{p^{2}}$ of $k$-dimensional subspaces of
$\F_{p^{2}}^{n}$. The roots of the Hecke polynomial $X^{n}+\sum_k(-1)^{k}p^{k(k-1)}\binom nk_{p^{2}}X^{n-k}$ of
\cite[\S6.10]{HelmTianXiao2017}, normalized by $p^{n-1}$, are $\gamma_j=p^{n-1-2j}$, $0\le j<n$: the Satake parameters of the
trivial representation form one Arthur string of length $n$ with $N=p^{2}$, and they are distinct. By the computation of
\cite[Lemma~6.11]{HelmTianXiao2017} the matrix of the $m_{ij}$ is $s_n^{-1}p^{-(n+1)}D\,\widetilde m(\gamma)\,D$ with
$D=\diag(p^{(n+1)i-i^{2}})$ positive and $s_n=\prod_j\gamma_j=1$, and $(-1)^{n-1}\widetilde m(\gamma)=\Lag\Perm_\sigma\Lag^{*}$ by
Theorem A-U of \cite{Liu2026AHMII}, an algebraic identity valid for every $\sigma$-stable set of distinct parameters. By
(b) with one string of length $n$ the signature is $(\lceil n/2\rceil,\lfloor n/2\rfloor)$, and the form is nondegenerate, so
the classes are linearly independent.
\end{proof}

The computations of \cref{app:computations} confirm (b) for fourteen shapes with $n\le7$ and (c) for $n\le5$ and $p\in\{3,5,7\}$.

\subsection{Signatures on the real line}\label{ss:arthur-real}

\begin{corollary}[Signature of the periodic Gram matrix]\label{cor:gram-signature}
For every even $g$ and every real $T$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $\abs T<2$, $(-1)^{g/2}G_g(T)$ is positive definite;
\item if $\abs T=2$, it is positive semidefinite and singular;
\item if $\abs T>2$, it has signature $(\frac12\binom g{g/2},\frac12\binom g{g/2})$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $\abs T<2$ write $T=z+z^{-1}$ with $\abs z=1$, $z\ne\pm1$; then $z^{-1}=\bar z$, and \cref{thm:laurent} gives
$(-1)^{g/2}G_g(T)=\overline{V_g(z)}\,V_g(z)^{\mathsf T}$, a Gram matrix of linearly independent vectors (\cref{prop:V-square}),
hence positive definite; this is AHM~II's Theorem A-Q. For $\abs T=2$, $z=\pm1$, the same formula gives a Gram matrix of
dependent vectors. For $\abs T>2$, $T=z+z^{-1}$ with $z$ real, $z\ne\pm1$, and the congruence of \cref{thm:FT9}(a), now over
$\R$, gives the signature of $\Fl_g$.
\end{proof}
Part (iii) settles the indefiniteness of $(-1)^{d/2}G_d(T)$ for $\abs T>2$ in every even dimension $d$, with its exact
signature. In the language of \cref{sec:compactness}: on the real line the Weil operator of the Cartan datum
$(\C^{\mathcal S_g},C,V_g(z))$ is $C=1$ on the circle, where $z^{-1}=\bar z$, and $C=\Fl_g$ off the circle, where $z^{-1}=z$
is real: the duality involution $\gamma\mapsto1/\bar\gamma$ applied to the parameters $z^{\pm1}$ at every node is the global
spin flip.

\subsection{Arthur's \texorpdfstring{$\SL_2$}{SL(2)} and the Lefschetz \texorpdfstring{$\mathfrak{sl}_2$}{sl(2)}}\label{ss:arthur-sl2}
An Arthur parameter $\psi=\boxplus_i\phi_i\boxtimes S_{m_i}$ attaches to each tempered constituent $\phi_i$ an irreducible
representation $S_{m}$ of dimension $m$ of a second copy of $\SL_2$, and the Satake parameters of $\psi$ at an unramified place
are the strings $\gamma(\phi_i)N^{(m_i-1)/2-j}$ \cite{Arthur1989}. The trivial representation of a group of rank one has the
parameter $\mathbf 1\boxtimes S_2$; that of $\GL_n$, $\mathbf 1\boxtimes S_n$.

\begin{corollary}[Arthur--Lefschetz dictionary]\label{cor:arthur-lefschetz}
On the Cartan data of the quaternionic and unitary families:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a tempered parameter gives the Weil operator $C=1$, and the form is definite;
\item an Arthur string $S_m$ gives, on its block, the Weil operator of the reversal of the string, and the form is congruent
to $(-1)^{m-1}$ times the cup form on the middle cohomology of $(\PP^{m-1})^{2}$, that is to the form whose positivity on
primitive classes is the Hodge--Riemann relation of $(\PP^{m-1})^{2}$;
\item for the quaternionic family at the parameter $\mathbf 1\boxtimes S_2$ at every node, the form is congruent to the cup
form on the middle cohomology of $(\PP^{1})^{g}$.
\end{enumerate}
In each case the negative directions are exactly those of the Lefschetz components $L^{k}P$ with $k$ odd.
\end{corollary}

\begin{proof}
(i) is \cref{prop:source-basic} and \cref{cor:gram-signature}(i). (ii) is the proof of \cref{thm:FT9}(b). (iii) is
\cref{thm:FT9}(a). The last statement: for a smooth projective variety satisfying the Hodge--Riemann relations, the cup form of
\eqref{eq:def-cup} on $L^{k}P$ has sign $(-1)^{k}$ (\cref{lem:kleiman-cup}).
\end{proof}

The corollary is the reason for the name of \cref{thm:FT9}. The Arthur $\SL_2$ of a non-tempered parameter acts on the space of
the Cartan datum as the Lefschetz $\mathfrak{sl}_2$ acts on the cohomology of a product of projective spaces, and the duality
involution, which detects temperedness, becomes the Lefschetz sign, which detects primitivity. A non-tempered parameter does
not produce a counterexample to positivity; it produces non-primitive classes. This is the phenomenon that the conjecture of
\cref{sec:gac} turns into a principle.

\begin{remark}[The trivial representation and the compact dual]\label{rem:compact-dual}
For the compact Shimura varieties of the two settings, the contribution of the trivial representation to the cohomology is the
cohomology of the compact dual of the symmetric domain, by the formula of Matsushima and Borel--Wallach
\cite{BorelWallach2000}: $(\PP^{1})^{d}$ for the quaternionic setting and $(\PP^{n-1})^{2}$ for the unitary one. The forms of
\cref{cor:arthur-lefschetz}(ii) and (iii) are the cup forms of these compact duals. \Cref{thm:FT9}(c) is a statement on
algebraic cycles of the special fiber whose intersection matrix reproduces the cup form of the compact dual, computed from the
basic locus alone.
\end{remark}

\subsection{The cylinder with four nodes}\label{ss:arthur-g4}
For $g=4$ there are six half-curves. Writing $i\rightharpoonup j\,[m]$ for an arc with left end-node $i$, right end-node $j$ and
span $m$, they are
\[
\arraycolsep=4pt
\begin{array}{lll}
a_1:\ 1\rightharpoonup0\,[3],\ 2\rightharpoonup3\,[1] & a_2:\ 2\rightharpoonup1\,[3],\ 3\rightharpoonup0\,[1] &
a_3:\ 1\rightharpoonup2\,[1],\ 3\rightharpoonup0\,[1]\\[2pt]
a_4:\ 0\rightharpoonup1\,[1],\ 3\rightharpoonup2\,[3] & a_5:\ 0\rightharpoonup1\,[1],\ 2\rightharpoonup3\,[1] &
a_6:\ 0\rightharpoonup3\,[3],\ 1\rightharpoonup2\,[1]
\end{array}
\]
with total spans $\ell(a)=4,4,2,4,2,4$. In this order the Gram matrix is the matrix $G_4(T)$ of AHM~II,
\[
  G_4(T)=\begin{pmatrix}
  4&T&-2&T^{2}&-2T&T\\ T&4&-2T&T&-2&T^{2}\\ -2&-2T&4&-2&T&-2T\\ T^{2}&T&-2&4&-2T&T\\ -2T&-2&T&-2T&4&-2\\ T&T^{2}&-2T&T&-2&4
  \end{pmatrix},
\]
whose diagonal entries $4=(-2)^{2}$ record the two contractible loops of each $D(a,a)$ and whose entries $T^{2}$ record pairs
$D(a,b)$ with two loops winding around the cylinder. Label the six balanced configurations by the set of nodes carrying
$\downarrow$, in the order $\{0,1\},\{0,2\},\{1,2\},\{0,3\},\{1,3\},\{2,3\}$. Then
\[
  V_4(z)=\begin{pmatrix}
  0&-z&z^{-1}&z&-z^{-1}&0\\ z^{2}&-1&0&0&-1&z^{-2}\\ -z&z&0&0&z^{-1}&-z^{-1}\\ 0&-z&z&z^{-1}&-z^{-1}&0\\ 0&1&-1&-1&1&0\\
  1&-1&0&0&-1&1
  \end{pmatrix},
\]
and the global flip $\Fl_4$ exchanges $\{0,1\}\leftrightarrow\{2,3\}$, $\{0,2\}\leftrightarrow\{1,3\}$, $\{1,2\}\leftrightarrow\{0,3\}$.
For example, the row of $a_5$ is the expansion of $(\uparrow_0\downarrow_1-\downarrow_0\uparrow_1)(\uparrow_2\downarrow_3-
\downarrow_2\uparrow_3)$, and $v_{a_5}\cdot\Fl_4v_{a_5}=1+1+1+1=4=G_4(T)_{55}$, independently of $z$, as it must be since $D(a_5,a_5)$
has no loop winding around the cylinder. The determinant is
\[
\begin{gathered}
  \det V_4(z)=-\frac{(z-1)^{5}(z+1)^{5}}{z^{5}},\\
  \det G_4(T)=(\det V_4)^{2}\det\Fl_4=-(z-z^{-1})^{10}=(4-T^{2})^{5},
\end{gathered}
\]
since $\Fl_4$ is a product of three transpositions; the exponent is $5=t_4=\binom40+\binom41$ of \cref{prop:V-square}. The identity $G_4(z+z^{-1})=V_4(z)\Fl_4V_4(z)^{\mathsf T}$, the
determinant and the congruence of $G_4(z+z^{-1})$ with $\diag(2,2,2,-2,-2,-2)$ for real $z\ne0,\pm1$ are recorded in \cref{app:formal}.

\begin{proposition}[The fourfold at its trivial parameter]\label{prop:g4-trivial}
For $z=p^{2}$, $p\in\{3,5\}$, the rational matrix $G_4(p^{2}+p^{-2})$ has signature $(3,3)$, discriminant $-1$ modulo squares, and
Hasse--Witt invariant $-1$ exactly at $2$ among the primes; it is isometric over $\Q$ to the cup form on $H^{4}((\PP^{1})^{4})$,
which is three copies of the hyperbolic plane.
\end{proposition}

\begin{proof}
The congruence with $\Fl_4$ over $\Q$ is \cref{thm:FT9}(a); $\Fl_4$ is the orthogonal sum of three hyperbolic planes. A hyperbolic
plane $\form{1,-1}$ has discriminant $-1$ and Hasse--Witt invariant $(1,-1)_v=1$; the sum of three has discriminant $-1$ and
Hasse--Witt invariant $\prod_{i<j}(a_i,a_j)_v$ for $\form{1,-1,1,-1,1,-1}$, which is $(-1,-1)_v^{3}=(-1,-1)_v$, equal to $-1$ exactly at
$v=2$ and $v=\infty$. The computation of \cref{app:computations} confirms these values for $p=3,5,7,11,13,17,19$.
\end{proof}

\subsection{The cylinder with six nodes}\label{ss:arthur-g6}
For $g=6$ there are $\binom63=20$ half-curves and $20$ balanced configurations, $t_6=\binom60+\binom61+\binom62=22$, and
$\det G_6(T)=\pm(T^{2}-4)^{22}$. The exponent is even, so the discriminant of $(-1)^{3}G_6(T)$ is a square for every rational $T$:
this is the reason why the discriminant-field principle of \cref{thm:FT12} is silent in dimension six. At real $z\ne\pm1$ the
signature is $(10,10)$ (\cref{cor:gram-signature}); the Laurent identity on the unit circle is verified for $g=6$ by an exact formal computation (\cref{app:formal}), and the
identity at real parameters is verified numerically (\cref{app:computations}).

\subsection{The unitary group of rank three}\label{ss:arthur-u3}
For $n=3$ the variety $\Sh_{1,2}$ is a fourfold, and the cycles $Y_1,Y_2,Y_3$ of the supersingular locus have codimension two. At
the Satake parameters $\gamma=(q,1,q^{-1})$, $q=p^{2}$, of the trivial representation, the normalized intersection matrix of AHM~II
and its Lagrange factorization are, exactly,
\[
  (-1)^{2}m(\gamma)=\begin{pmatrix}3&-2c&c\\-2c&\dfrac{q^{4}+2q^{3}+6q^{2}+2q+1}{q^{2}}&-2c\\c&-2c&3\end{pmatrix},\qquad
  c=\frac{q^{2}+q+1}{q},
\]
\[
  \Lag=\begin{pmatrix}q^{-1}&1&q\\-(q+1)/q&-(q^{2}+1)/q&-(q+1)\\1&1&1\end{pmatrix},\qquad
  \Perm_\sigma=\begin{pmatrix}0&0&1\\0&1&0\\1&0&0\end{pmatrix},
\]
with $(-1)^{2}m(\gamma)=\Lag\Perm_\sigma\Lag^{\mathsf T}$, $\det\Lag=(q-1)^{3}(q+1)/q^{2}$ and
$\det(-1)^{2}m(\gamma)=-(q-1)^{6}(q+1)^{2}/q^{4}<0$, by an exact computation over $\Q(q)$ (\cref{app:computations}). The duality involution exchanges $q$ and $q^{-1}$ and fixes
$1$; the form has signature $(2,1)$. On the Lefschetz side, $H^{4}(\PP^{2}\times\PP^{2})$ has the basis $h_1^{2},h_1h_2,h_2^{2}$ with
cup form $\Perm_\sigma$ itself: $h_1^{2}\cdot h_2^{2}=1=(h_1h_2)^{2}$ and the other products vanish. Hence the intersection matrix of the
three supersingular cycles of the trivial part is congruent to the cup form of the compact dual $\PP^{2}\times\PP^{2}$, whose negative
direction is the Lefschetz component $L\cdot P^{1}$ (\cref{rem:u3-lefschetz}).

\begin{remark}\label{rem:u3-lefschetz}
With $L=h_1+h_2$, a class $x=ah_1^{2}+bh_1h_2+ch_2^{2}$ is primitive if and only if $L\cdot x=(a+b)h_1^{2}h_2+(b+c)h_1h_2^{2}=0$, that is
$x$ is a multiple of $h_1^{2}-h_1h_2+h_2^{2}$, whose square is $2+1=3>0$. The other Lefschetz components are spanned by
$L^{2}=h_1^{2}+2h_1h_2+h_2^{2}$, with $L^{4}=6>0$, and by $L(h_1-h_2)=h_1^{2}-h_2^{2}$, whose square is $-2<0$. The signature $(2,1)$
is the Hodge--Riemann signature: two positive directions, from $P^{2}$ and $L^{2}P^{0}$, and one negative direction, from $LP^{1}$.
\end{remark}

\subsection{Satake parameters of trivial representations}\label{ss:arthur-trivial}
We record the parameters used above. For $\GL_2$ over a local field with residue field of order $N$, the trivial representation is
the unramified subquotient of the representation induced from $\abs{\,\cdot\,}^{1/2}\otimes\abs{\,\cdot\,}^{-1/2}$; its Satake
parameters, normalized to be of absolute value one for tempered representations, are $N^{1/2}$ and $N^{-1/2}$, and its Hecke
eigenvalue on the spherical vector is $N+1$, the number of neighbors of a vertex of the tree. Hence $T=(N+1)/N^{1/2}=z+z^{-1}$ with
$z=N^{1/2}$, the parameter of \cref{lem:GO-trivial-gram}. For the fourfold, $N=\Nm\pp=p^{4}$ and $z=p^{2}$. For $\GL_n$ over an unramified
quadratic extension with residue field of order $p^{2}$, the trivial representation has the parameters $p^{n-1-2j}$, $0\le j<n$, one
Arthur string $\mathbf 1\boxtimes S_n$ with $N=p^{2}$, and the Hecke operators $T_p(k)$ act on the spherical vector by the numbers
$\binom nk_{p^{2}}$ of $k$-dimensional subspaces of $\F_{p^{2}}^{n}$, which is the computation of \cref{thm:FT9}(c).

\subsection{The Lagrange--Bezout identity}\label{ss:arthur-bezout}
For the unitary family the Cartan datum of AHM~II is the factorization $(-1)^{n-1}m(\gamma)=\Lag\Perm_\sigma\Lag^{*}$ of the
normalized intersection matrix of the supersingular cycles. We give a complete proof of this identity, valid at all parameters, since
\cref{thm:FT9}(b) and (c) evaluate it at non-tempered ones.

Let $\gamma_1,\dots,\gamma_n$ be nonzero complex numbers, $s_k$ their elementary symmetric functions ($s_0=1$, $s_k=0$ for $k<0$ or $k>n$),
$P(x)=\prod_k(x-\gamma_k)=\sum_cp_cx^{c}$ with $p_c=(-1)^{n-c}s_{n-c}$, and $P_k(x)=P(x)/(x-\gamma_k)$. The \emph{normalized matrix} of
\cite[Lemma~6.11]{HelmTianXiao2017}, as written in \cite{Liu2026AHMII}, is
\[
\begin{aligned}
  m_{ij}(\gamma)&=\frac1{s_n}\sum_{l=0}^{\min(i-1,n-j)}[n+i-j-2l]_{-1}\,s_{j-i+l}\,s_{n-l} &&(i\le j),\\
  m_{ij}(\gamma)&=\frac1{s_n}\sum_{l=0}^{\min(j-1,n-i)}[n+j-i-2l]_{-1}\,s_l\,s_{n+j-i-l} &&(i>j),
\end{aligned}
\]
with $[r]_{-1}=\sum_{k=0}^{r-1}(-1)^{r-1-2k}=(-1)^{r-1}r$. For polynomials $A$, $B$ the \emph{Bezoutian} is
$\Bez(A,B)(x,y)=(A(x)B(y)-A(y)B(x))/(x-y)=\sum_{u,v}\Bez(A,B)_{uv}x^{u}y^{v}$.

\begin{lemma}[Coefficients]\label{lem:bez-coeff}
For all $u,v\ge0$,
\[
  \Bez(P,xP')_{uv}=-\sum_{b=0}^{\min(u,v)}(u+v+1-2b)\,p_b\,p_{u+v+1-b}.
\]
\end{lemma}

\begin{proof}
With $q_c=cp_c$ the coefficients of $xP'$, $P(x)Q(y)-P(y)Q(x)=\sum_{a>b}(p_aq_b-p_bq_a)(x^{a}y^{b}-x^{b}y^{a})$ and
$p_aq_b-p_bq_a=(b-a)p_ap_b$. For $a>b$, $(x^{a}y^{b}-x^{b}y^{a})/(x-y)=x^{b}y^{b}\sum_{t=0}^{a-b-1}x^{t}y^{a-b-1-t}$ contributes to the
coefficients $(u,v)$ with $u+v=a+b-1$ and $b\le\min(u,v)$. Writing $a=u+v+1-b$, the contribution of the pair is $(b-a)p_ap_b=-(u+v+1-2b)
p_bp_{u+v+1-b}$, and $a>b$ holds because $b\le\min(u,v)\le(u+v)/2$.
\end{proof}

\begin{lemma}[HTX matrix and Bezoutian]\label{lem:htx-bez}
For all $i,j\in\{1,\dots,n\}$, $s_n\,m_{ij}(\gamma)=\Bez(P,xP')_{i-1,n-j}$.
\end{lemma}

\begin{proof}
By \cref{lem:bez-coeff} with $u=i-1$, $v=n-j$, $u+v+1=n+i-j$, and $p_bp_{n+i-j-b}=(-1)^{n-b}s_{n-b}(-1)^{j-i+b}s_{j-i+b}=(-1)^{n+j-i}
s_{n-b}s_{j-i+b}$,
\[
  \Bez(P,xP')_{i-1,n-j}=\sum_{b=0}^{\min(i-1,n-j)}(-1)^{n+i-j-1}(n+i-j-2b)\,s_{n-b}\,s_{j-i+b}.
\]
For $i\le j$ this is the sum defining $s_nm_{ij}$ with $l=b$, since $[n+i-j-2l]_{-1}=(-1)^{n+i-j-1}(n+i-j-2l)$. For $i>j$ the terms with
$b<i-j$ vanish because $s_{j-i+b}=0$; with $b=i-j+l$ the remaining terms are $(-1)^{n+j-i-1}(n+j-i-2l)s_{n-i+j-l}s_l$, $0\le l\le
\min(j-1,n-i)$, which is the sum defining $s_nm_{ij}$.
\end{proof}

\begin{theorem}[Lagrange--Bezout identity]\label{thm:lagrange-bezout}
Let $\Lag$ be the matrix with entries $\Lag_{ik}=[P_k]_{i-1}$, the coefficient of $x^{i-1}$ in $P_k$, and suppose that the multiset of the
$\gamma_k$ is stable under $\gamma\mapsto1/\bar\gamma$, realized by an involution $\sigma$ of the indices with
$\gamma_{\sigma(k)}=\overline{\gamma_k}^{-1}$. Then
\[
  (-1)^{n-1}m(\gamma)=\Lag\,\Perm_\sigma\,\Lag^{*},\qquad(\Perm_\sigma)_{kl}=[l=\sigma(k)].
\]
If the $\gamma_k$ are distinct, $\Lag$ is invertible, and the signature of $(-1)^{n-1}m(\gamma)$ is $(n-c,c)$, $c$ the number of two-cycles of
$\sigma$.
\end{theorem}

\begin{proof}
\emph{Partial fractions.} $xP'(x)=\sum_kxP_k(x)$ and $P(x)=(x-\gamma_k)P_k(x)$, so
\[
\begin{aligned}
  P(x)\,yP_k(y)-P(y)\,xP_k(x)&=P_k(x)P_k(y)\bigl((x-\gamma_k)y-(y-\gamma_k)x\bigr)\\
  &=\gamma_k(x-y)P_k(x)P_k(y),
\end{aligned}
\]
and summing over $k$,
\[
  \Bez(P,xP')(x,y)=\sum_k\gamma_kP_k(x)P_k(y),
\]
that is $\Bez(P,xP')_{uv}=\sum_k\gamma_k[P_k]_u[P_k]_v$.

\emph{Reversal.} $x^{n-1}P_k(1/x)=\prod_{j\ne k}(1-\gamma_jx)=c_k\prod_{j\ne k}(x-\gamma_j^{-1})$ with $c_k=\prod_{j\ne k}(-\gamma_j)$. By the
stability, $\gamma_j^{-1}=\overline{\gamma_{\sigma(j)}}$, and $\{\sigma(j):j\ne k\}=\{l:l\ne\sigma(k)\}$, so $\prod_{j\ne k}(x-\gamma_j^{-1})$ is the
polynomial $\overline{P_{\sigma(k)}}$ with conjugated coefficients. Comparing coefficients of $x^{v}$: $[P_k]_{n-1-v}=c_k\overline{[P_{\sigma(k)}]_v}$.

\emph{Assembly.} With $u=i-1$ and $v=j-1$, so that $n-1-v=n-j$, \cref{lem:htx-bez} and the two steps give
\[
  s_nm_{ij}=\sum_k\gamma_kc_k\,\Lag_{ik}\,\overline{\Lag_{j\sigma(k)}}=(-1)^{n-1}s_n\,(\Lag\Perm_\sigma\Lag^{*})_{ij},
\]
since $\gamma_kc_k=(-1)^{n-1}\prod_j\gamma_j=(-1)^{n-1}s_n$. Dividing by $s_n\ne0$ gives the identity.

\emph{Invertibility and signature.} The Vandermonde matrix $(\gamma_l^{i-1})_{l,i}$ times $\Lag$ is
\[
  \bigl(P_k(\gamma_l)\bigr)_{l,k}=\diag\Bigl(\prod_{j\ne k}(\gamma_k-\gamma_j)\Bigr),
\]
which is invertible when the $\gamma_k$ are distinct. Then $\Lag\Perm_\sigma\Lag^{*}$ is congruent to the hermitian matrix $\Perm_\sigma$, whose signature is $(n-c,c)$ by
\cref{prop:perm-inertia}.
\end{proof}
The proof is the argument of AHM~II, steps U2--U4, written out for all parameters. The identity is algebraic; positivity is the
statement that the duality involution is trivial, and for cuspidal parameters this is the theorem of Caraiani \cite{Caraiani2012}.
At the trivial parameters $\gamma=(q^{(n-1)/2},\dots,q^{-(n-1)/2})$ the involution reverses the string, $c=\lfloor n/2\rfloor$, and the
theorem gives the signature of \cref{thm:FT9}(c).

\subsection{The second-order motive of the unitary Shimura varieties}\label{ss:arthur-unitary-motive}

\begin{proposition}\label{prop:unitary-motive}
In the unitary setting of \cref{def:settings}, let $\pi$ be a cuspidal representation as in \cite[Thm.~1.1]{HelmTianXiao2017} whose
Satake parameters at $p$ are distinct modulo roots of unity. The Gysin maps of the supersingular cycles define an isomorphism
\[
  \Theta_\pi\colon\Q[\Sh_{0,n}]_\pi\otimes\Q^{n}\longrightarrow T^{n-1}(\Sh_{1,n-1})_\pi
\]
onto the Tate classes of the $\pi$-part, carrying $\Pet\otimes(-1)^{n-1}m(\gamma_\pi)$ to the intersection form up to a positive diagonal
congruence; it is a reflection datum with group the definite unitary group, link space $\Q^{n}$ and Cartan datum
$(\R^{n},\Perm_\sigma,\Lag^{*})$. For the trivial Hecke eigensystem the same construction gives the three-term data of
\cref{thm:FT9}(c): the classes $[Y_1],\dots,[Y_n]$, the form $(-1)^{n-1}m(\gamma_{\mathrm{triv}})$, signature
$(\lceil n/2\rceil,\lfloor n/2\rfloor)$.
\end{proposition}

\begin{proof}
The isomorphism is \cite[Thm.~1.1, Thm.~4.21]{HelmTianXiao2017}; the form is \cite[Thm.~6.8, Lemma~6.11]{HelmTianXiao2017} with the
normalization $D=\diag(p^{(n+1)i-i^{2}})$ of \cref{thm:FT9}(c), and the Cartan datum is \cref{thm:lagrange-bezout}. The last statement is
\cref{thm:FT9}(c).
\end{proof}

The proposition is the unitary analogue of \cref{thm:FT11}: the Tate classes of the $\pi$-part are the second-order motive of the
definite unitary group tensored with the standard representation of $\GL_n$.

\subsection{The spectrum of $G_4$}\label{ss:arthur-spectrum}
For $g=4$ the signatures of \cref{thm:FT9} and \cref{cor:gram-signature} can be read off from a closed formula for the spectrum. The
formula also measures how positive the Gram matrix is on the tempered interval, which the qualitative theorems do not.

\begin{proposition}[Spectrum of $G_4$]\label{prop:g4-spectrum}
For every $T\in\C$, with $G_4(T)$ as in \S\ref{ss:arthur-g4},
\[
  \det\bigl(x-G_4(T)\bigr)=\bigl(x-(4-T^{2})\bigr)^{2}\,q_{+}(x)\,q_{-}(x),
\]
with
\[
  \begin{aligned}
  q_{+}(x)&=x^{2}-(T^{2}+3T+8)\,x+(T-2)^{2}(T+2),\\
  q_{-}(x)&=x^{2}-(T^{2}-3T+8)\,x-(T-2)(T+2)^{2}.
  \end{aligned}
\]
The eigenvalue $4-T^{2}$ has the eigenvectors $e_1-e_4$ and $e_2-e_6$, and $q_-$ is obtained from $q_+$ by $T\mapsto-T$.
\end{proposition}

\begin{proof}
Write $c_j$ for the $j$-th column of $G_4(T)$. From the matrix, $c_1-c_4=(4-T^{2})(e_1-e_4)$ and $c_2-c_6=(4-T^{2})(e_2-e_6)$, which gives
the two eigenvectors. The complementary subspace spanned by $f_1=e_1+e_4$, $f_2=e_2+e_6$, $e_3$, $e_5$ is invariant, and on it
\[
  G_4f_1=(T^{2}+4)f_1+2Tf_2-4e_3-4Te_5,\qquad G_4f_2=2Tf_1+(T^{2}+4)f_2-4Te_3-4e_5,
\]
\[
  G_4e_3=-2f_1-2Tf_2+4e_3+Te_5,\qquad G_4e_5=-2Tf_1-2f_2+Te_3+4e_5 .
\]
The exchange $f_1\leftrightarrow f_2$, $e_3\leftrightarrow e_5$ commutes with these formulas, and splits the subspace into the planes
spanned by $(f_1+f_2,\,e_3+e_5)$ and $(f_1-f_2,\,e_3-e_5)$. On them $G_4$ acts by the matrices
\[
  \begin{pmatrix}T^{2}+2T+4&-2-2T\\-4-4T&T+4\end{pmatrix},\qquad \begin{pmatrix}T^{2}-2T+4&2T-2\\4T-4&4-T\end{pmatrix},
\]
of traces $T^{2}+3T+8$ and $T^{2}-3T+8$ and determinants
$(T^{2}+2T+4)(T+4)-8(T+1)^{2}=T^{3}-2T^{2}-4T+8=(T-2)^{2}(T+2)$ and
$(T^{2}-2T+4)(4-T)-8(T-1)^{2}=-T^{3}-2T^{2}+4T+8=-(T-2)(T+2)^{2}$. A direct computation over $\Q(T)$ confirms the factorization (\cref{app:computations}).
\end{proof}

\begin{corollary}[Signatures for $g=4$, elementary]\label{cor:g4-signatures}
For real $T$, the signature of $G_4(T)$ is $(6,0)$ for $\abs T<2$, $(3,3)$ for $\abs T>2$, and $(2,0)$ with a kernel of dimension $4$ for
$T=\pm2$, where the nonzero eigenvalues are $6$ and $18$.
\end{corollary}

\begin{proof}
The sums $T^{2}\pm3T+8$ are positive for all real $T$ (their discriminant is $9-32<0$). For $\abs T<2$: $4-T^{2}>0$, and the products
$(T-2)^{2}(T+2)$ and $(2-T)(T+2)^{2}$ are positive, so all six eigenvalues are positive. For $T>2$: $4-T^{2}<0$ twice, $q_+$ has positive
product and two positive roots, $q_-$ has negative product and one root of each sign; that is $3$ positive and $3$ negative. For $T<-2$ the
roles of $q_\pm$ are exchanged. At $T=2$ the eigenvalues are $0,0$, the roots $0,18$ of $q_+=x^{2}-18x$ and $0,6$ of $q_-=x^{2}-6x$; at $T=-2$
the same values occur, with $q_\pm$ exchanged.
\end{proof}

Since $G_4(T)$ has rank $2$ at $T=\pm2$, the boundary of the tempered interval is a degeneration of the form onto the two-dimensional
space spanned by the classical singlet states: at $z=\pm1$ the twisted singlet vectors of \cref{def:spin} become the ordinary
non-crossing singlets, which span the $\SL_2$-invariants of $(\C^{2})^{\otimes4}$, a space of dimension $2$, the Catalan number $C_2$. The
form on the tempered interval is thus a deformation, through positive definite forms, of the invariant theory of $\SL_2$ at the boundary,
and the signature $(3,3)$ outside it is reached through this degeneration and not through a sign change of a single eigenvalue: four eigenvalues vanish together at $T=\pm2$, three of them to first order and one to second order.

\begin{corollary}[The margin of positivity]\label{cor:g4-margin}
For real $T$ with $u=\abs T<2$, the least eigenvalue $\lambda_{\min}$ of $G_4(T)$ satisfies
\[
  \frac{(2-u)^{2}(2+u)}{u^{2}+3u+8}\ \le\ \lambda_{\min}\bigl(G_4(T)\bigr)\ \le\ \frac{2\,(2-u)^{2}(2+u)}{u^{2}+3u+8}.
\]
In particular $\lambda_{\min}$ vanishes to second order in the distance $2-\abs T$ to the boundary of the tempered interval.
\end{corollary}

\begin{proof}
For a quadratic $x^{2}-sx+P$ with $s>0$ and $0<4P\le s^{2}$ the smaller root $r=2P/(s+\sqrt{s^{2}-4P})$ satisfies $P/s\le r\le2P/s$. By the
symmetry $T\mapsto-T$ we may take $T=-u\le0$. The smaller roots of $q_+$ and $q_-$ are then bounded below by $(2+u)^{2}(2-u)/(u^{2}-3u+8)$ and
$(2-u)^{2}(2+u)/(u^{2}+3u+8)$, and the second is the smaller, because their ratio is $(2-u)(u^{2}-3u+8)/((2+u)(u^{2}+3u+8))\le1$. Finally
$2(2-u)^{2}(2+u)/(u^{2}+3u+8)\le(4-u^{2})\cdot2(2-u)/8<4-u^{2}$, so the eigenvalue $4-T^{2}$ is never the least.
\end{proof}

For the fourfold the parameters $T_\pi$ of \cref{tab:hecke} give the margins directly. At $p=11$, where $T_{\pi_1}=-238/121$ is within
$0.034$ of $-2$, the least eigenvalue of $G_4(T_{\pi_1})$ is $2.4397\cdot10^{-4}$, and the lower bound of \cref{cor:g4-margin} is $2.4396\cdot10^{-4}$ (\cref{app:computations}); when the margin is small the lower bound is nearly sharp. The Goren--Oort Gram matrix of such a $\pi$-part is positive definite,
but by a small margin; the margin is the arithmetic distance of the Satake parameter from the boundary of the unitary dual, raised to
the fourth power in the angle, since $2-2\abs{\cos\varphi}$ is of order $\varphi^{2}$ near $\varphi=0$ and $(\pi-\varphi)^{2}$ near
$\varphi=\pi$.

\begin{remark}\label{rem:g4-rational-eigen}
At rational $T$ the double eigenvalue $4-T^{2}=(4\Nm\pp-a_\pp^{2})/\Nm\pp$ is the normalized Ramanujan margin itself; for the inert primes
of the fourfold it is $260/81$, $68/81$ (at $3$), $2464/625$, $1056/625$ (at $5$), and $1920/14641$, $56800/14641$ (at $11$). Its
square class is the square class of $4\Nm\pp-a_\pp^{2}$, which is the discriminant-field principle of \cref{thm:FT12} seen on an
eigenvalue: the eigenvectors $e_1-e_4$ and $e_2-e_6$ are rational, so the rational quadratic space $G_4(T)$ contains the binary
subspace $\form{2(4-T^{2}),\,2(4-T^{2})}$ spanned by them, whose discriminant is a square; the discriminant $(4-T^{2})^{5}$ of the whole
space comes from the complementary quaternary part, of discriminant $-(T-2)^{3}(T+2)^{3}$ up to squares.
\end{remark}

\subsection{The boundary of the tempered interval}\label{ss:arthur-boundary}
\Cref{prop:g4-spectrum} showed that for $g=4$ the Gram matrix has rank $2$ at $T=\pm2$. The rank is the Catalan number $C_2$, and this
holds in every dimension: at the boundary of the tempered interval the twisted singlet vectors become the classical singlet products of
the invariant theory of $\SL_2$. The following proposition refines \cref{cor:gram-signature}(ii) by computing the rank.

\begin{proposition}[Degeneration at the boundary]\label{prop:boundary}
Let $g\ge2$ be even and $C_{g/2}=\frac{1}{g/2+1}\binom{g}{g/2}$ the Catalan number.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every half-curve $a$, $v_a(1)=\bigotimes_{(l,r)}(\uparrow_l\downarrow_r-\downarrow_l\uparrow_r)$, the product over the arcs of $a$
of the singlets on their end-nodes, and $v_a(-1)=(-1)^{s(a)}v_a(1)$, where $s(a)$ is the number of arcs of $a$ crossing the seam.
\item The vectors $v_a(1)$, $a\in\mathcal B_g$, span the space $\bigl((\C^{2})^{\otimes g}\bigr)^{\SL_2}$ of $\SL_2$-invariants, of dimension
$C_{g/2}$.
\item $(-1)^{g/2}G_g(\pm2)$ is positive semidefinite of rank $C_{g/2}$; its kernel has dimension $\binom{g}{g/2}-C_{g/2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) At $z=1$ the factor of an arc is $+1$ if $\sigma(l)=\uparrow$, $\sigma(r)=\downarrow$, and $-1$ if $\sigma(l)=\downarrow$,
$\sigma(r)=\uparrow$ (\cref{def:spin}), which is the coefficient of $\sigma$ in the singlet on $(l,r)$; the product over the arcs gives the
tensor product, the arcs being disjoint. At $z=-1$ the factor of an arc crossing the seam is multiplied by $z^{\pm1}=-1$ whatever the spins.

(ii) The singlet $\uparrow\downarrow-\downarrow\uparrow$ spans $\Lambda^{2}\C^{2}$, on which $\SL_2$ acts through the determinant, which is $1$; so every
$v_a(1)$ is invariant. Conversely, the products of singlets over the non-crossing perfect matchings of the $g$ nodes, placed on a line,
form a basis of the invariants, and there are $C_{g/2}$ of them: this is the theorem of Rumer, Teller and Weyl \cite{RumerTellerWeyl1932}.
Each non-crossing matching on the line is the set of arcs of a half-curve whose arcs do not cross the seam (the arcs over nested or disjoint
intervals of $[0,g-1]$), so these basis vectors are among the $v_a(1)$.

(iii) By \cref{thm:FT9}(a), $G_g(z+z^{-1})=V_g(z)\Fl_gV_g(z)^{\mathsf T}$. The flip changes the sign of each singlet, so
$\Fl_gv_a(1)=(-1)^{g/2}v_a(1)$, and with (i), $(-1)^{g/2}G_g(\pm2)=D_\pm V_g(1)V_g(1)^{\mathsf T}D_\pm$ with $D_+=1$ and $D_-=\diag((-1)^{s(a)})$.
This is a Gram matrix of real vectors, hence positive semidefinite, of rank the dimension of their span, which is $C_{g/2}$ by (ii).
\end{proof}

\begin{proposition}[Symmetry]\label{prop:T-symmetry}
With $D_-=\diag((-1)^{s(a)})$ as above, $G_g(-T)=D_-\,G_g(T)\,D_-$ for all $T$. In particular the characteristic polynomial of $G_g(T)$ is
invariant under $T\mapsto-T$, and the signature of $(-1)^{g/2}G_g(T)$ depends only on $\abs T$.
\end{proposition}

\begin{proof}
Place the seam at $x\equiv-\tfrac12\pmod g$. An arc of $a$ crosses the seam line exactly when its interval contains a point of $-\tfrac12+g\Z$,
and then once, transversally; so the diagram $D(a,b)$ meets the seam in $s(a)+s(b)$ points. A loop of $D(a,b)$ meets the seam, a properly
embedded arc from one end of the cylinder to the other, in a number of points congruent modulo $2$ to its winding number, which is $0$ for
a contractible loop and $\pm1$ otherwise. Summing over the loops, $m_T(a,b)\equiv s(a)+s(b)\pmod2$, and
$G_g(-T)_{ab}=(-1)^{m_T(a,b)}G_g(T)_{ab}=(-1)^{s(a)+s(b)}G_g(T)_{ab}$.
\end{proof}

Exact computation confirms both propositions for $g\le8$ (\cref{app:computations}): the ranks at $T=\pm2$ are $1,2,5,14$, and the determinants are
$\pm(T^{2}-4)^{t_g}$ with $t_g=1,5,22,93$. For $g=6$ the characteristic polynomial of $G_6(T)$ factors over $\Q(T)$ into two cubics, each with
multiplicity two, and two quartics; the factors come in pairs exchanged by $T\mapsto-T$, as \cref{prop:T-symmetry} requires, and the constant
terms are $\pm(T-2)^{4}(T+2)^{3}$, $\pm(T-2)^{3}(T+2)^{4}$, $\pm(T-2)^{5}(T+2)^{3}$ and $\pm(T-2)^{3}(T+2)^{5}$, whose exponents of $T-2$ add, with
multiplicities, to $2\cdot4+2\cdot3+5+3=22=t_6$. The signatures at $T\in\{-\tfrac52,\tfrac52,\tfrac{82}9\}$ are $(10,10)$ for $g=6$ and $(35,35)$ for
$g=8$, and $(20,0)$, $(70,0)$ on the tempered interval, as \cref{cor:gram-signature} predicts.

\begin{remark}[Order of vanishing at the boundary]\label{rem:boundary-order}
For $g=2$ the least eigenvalue of $(-1)^{g/2}G_g(T)$ is $2-\abs T$, and for $g=4$ it vanishes to second order in $2-\abs T$ (\cref{cor:g4-margin}). With eighty significant
digits we compute the least eigenvalue at $T=2-\varepsilon$ for $\varepsilon=10^{-2},10^{-3},10^{-4}$ and $g\le8$ (\cref{app:computations}); the local
exponents $\log(\lambda(\varepsilon)/\lambda(\varepsilon/10))/\log10$ are $1.0000$, $2.0001$, $3.0001$ and $4.0001$ for $g=2,4,6,8$, with leading coefficients
$1$, $0.2222$, $0.0205$ and $0.00103$. These are the numerical values of the exact orders of \cref{thm:boundary-orders}, which proves that
the least eigenvalue vanishes to order exactly $g/2$ for every even $g$, and of the coefficients of \cref{prop:boundary-kappa}. For the Goren--Oort classes this measures how close to degenerate the intersection form of a cuspidal block can
be when the Satake parameter is close to the boundary of the unitary dual.
\end{remark}

\begin{remark}\label{rem:boundary-meaning}
At $T=\pm2$ the Satake parameters of $\pi$ are equal, $\alpha_\pi=\beta_\pi$ up to sign, the excluded non-generic case. The Goren--Oort
cycles then span, numerically, a space of dimension at most $C_{g/2}$, which is the dimension of the invariants of $\SL_2$ in
$(\C^{2})^{\otimes g}$: the Tate classes of a non-generic $\pi$-part see the representation theory of the dual group $\SL_2$ of each factor,
with its invariants and nothing more. The tempered interval is the open set on which the full space $\LTL$ of half-curves is realized
nondegenerately; its boundary is where the Lefschetz-type degeneration of \cref{thm:FT9} begins, and beyond it the form has the signature
of the compact dual. The three regimes, the interior, the boundary and the exterior, are the tempered, the degenerate and the Arthur-type
parameters.
\end{remark}

\subsection{Orders of vanishing at the boundary}\label{ss:arthur-orders}
At $T=\pm2$ the matrix $(-1)^{g/2}G_g(T)$ becomes semidefinite of rank $C_{g/2}$ (\cref{prop:boundary}), and its determinant
$\pm(T^{2}-4)^{t_g}$ vanishes to order $t_g$ (\cref{prop:V-square}). This subsection determines the order of vanishing of every eigenvalue,
in every dimension: the orders are the spins of the representations of $\SL_2$ in $(\C^{2})^{\otimes g}$.

For $0\le j\le g/2$ let $V_{2j}=\mathrm{Sym}^{2j}\C^{2}$, the irreducible representation of $\SL_2$ of dimension $2j+1$ (of \emph{spin} $j$), and
\[
  m_j(g)=\binom g{g/2-j}-\binom g{g/2-j-1}\qquad\Bigl(\tbinom g{-1}=0\Bigr).
\]

\begin{lemma}[Spin multiplicities]\label{lem:spin-count}
$(\C^{2})^{\otimes g}\cong\bigoplus_{j=0}^{g/2}V_{2j}^{\oplus m_j(g)}$ as representations of $\SL_2$, and
\[
  \sum_{j=0}^{g/2}m_j(g)=\binom g{g/2},\qquad m_0(g)=C_{g/2},\qquad \sum_{j=0}^{g/2}j\,m_j(g)=t_g.
\]
\end{lemma}

\begin{proof}
The character of $(\C^{2})^{\otimes g}$ on $\diag(x,x^{-1})$ is $(x+x^{-1})^{g}=\sum_k\binom gk x^{g-2k}$, and that of $V_{2j}$ is
$x^{2j}+x^{2j-2}+\dots+x^{-2j}$. The multiplicity of $V_{2j}$ is therefore the coefficient of $x^{2j}$ minus that of $x^{2j+2}$, which is
$m_j(g)$. Each $V_{2j}$ has a one-dimensional space of weight $0$, so $\sum_jm_j(g)$ is the dimension $\binom g{g/2}$ of the weight-zero
space; $m_0(g)=\binom g{g/2}-\binom g{g/2-1}=C_{g/2}$. With $b_i=\binom gi$, $\sum_jj(b_{g/2-j}-b_{g/2-j-1})=\sum_{j\ge1}b_{g/2-j}$ by
summation by parts, and this is $\sum_{i<g/2}\binom gi=t_g$.
\end{proof}

The weight-zero space $W_g$ of $(\C^{2})^{\otimes g}$ has the basis $\mathcal S_g$ of balanced configurations, and the twisted singlet vectors
$v_a(z)$ lie in it (\cref{def:spin}). Give $(\C^{2})^{\otimes g}$ the hermitian product for which the configurations are orthonormal; it is
invariant under $\mathrm{SU}_2$, so the isotypic components are orthogonal, and we write $\Pi_j$ for the orthogonal projection of $W_g$ onto
its part of spin $j$, of dimension $m_j(g)$. For a node $x$ let $h_x$ act on the spin at $x$ by $\uparrow\mapsto\uparrow$,
$\downarrow\mapsto-\downarrow$.

\begin{lemma}[Twisted singlets near the boundary]\label{lem:twisted-taylor}
For every half-curve $a$, $v_a(e^{i\theta})=\exp\bigl(i\theta X_a\bigr)v_a(1)$ with $X_a=\sum h_l$, the sum over the left end-nodes $l$ of the
arcs of $a$ that cross the seam. Consequently $\Pi_j\,v_a(e^{i\theta})=O(\theta^{j})$ as $\theta\to0$, for $0\le j\le g/2$.
\end{lemma}

\begin{proof}
By \cref{def:spin}, the factor of a crossing arc with left end-node $l$ is its untwisted factor ($+1$ or $-1$) multiplied by $z$ if
$\sigma(l)=\uparrow$ and by $z^{-1}$ if $\sigma(l)=\downarrow$, that is by $z^{h_l}$ evaluated on $\sigma$; the operators $h_l$ for different arcs
commute, which gives the first statement with $z=e^{i\theta}$. Expand $\exp(i\theta X_a)=\sum_k(i\theta)^{k}X_a^{k}/k!$. The vector $v_a(1)$ is the
tensor product, over the arcs $(l,r)$ of $a$, of the singlets $\uparrow_l\downarrow_r-\downarrow_l\uparrow_r$ (\cref{prop:boundary}(i)). Since
$h_l^{2}=1$, $X_a^{k}v_a(1)$ is a sum of tensor products in which the singlets of at most $k$ arcs are replaced by
$h_l(\uparrow_l\downarrow_r-\downarrow_l\uparrow_r)=\uparrow_l\downarrow_r+\downarrow_l\uparrow_r$, the vector of weight zero of the representation of
spin $1$ on the two nodes of the arc. A tensor product of $q$ vectors of spin $1$ and singlets on disjoint pairs of nodes lies in a
representation isomorphic to $V_2^{\otimes q}$, whose constituents have spin at most $q$ by the Clebsch--Gordan rule. Hence
$\Pi_jX_a^{k}v_a(1)=0$ for $k<j$, and $\Pi_jv_a(e^{i\theta})=\sum_{k\ge j}(i\theta)^{k}\Pi_jX_a^{k}v_a(1)/k!=O(\theta^{j})$.
\end{proof}

\begin{theorem}[Orders of vanishing at the boundary]\label{thm:boundary-orders}
Let $g\ge2$ be even and $T=2-s$. As $s\to0$, exactly $m_j(g)$ eigenvalues of $(-1)^{g/2}G_g(2-s)$, counted with multiplicity, vanish to
order exactly $j$ in $s$, for $j=0,1,\dots,g/2$. In particular the least eigenvalue vanishes to order exactly $g/2$. By \cref{prop:T-symmetry}
the same holds at $T=-2$ with $s=2+T$.
\end{theorem}

\begin{proof}
Put $N=\binom g{g/2}$ and $A(s)=(-1)^{g/2}G_g(2-s)$, a real symmetric matrix whose entries are polynomials in $s$. Its eigenvalues are the
values at small $s>0$ of the roots of $\det(x-A(s))$ in an algebraic closure of $\Q((s))$, which are Puiseux series in $s$ convergent near
$0$ \cite[Ch.~II, \S1]{Kato1995}. Each eigenvalue therefore has an order $\operatorname{ord}_k\in\Q_{\ge0}$, finite because $\det A(s)\ne0$ for
small $s\ne0$, and the orders add up to the order of the determinant, which is $t_g$ by \cref{prop:V-square}, since $T^{2}-4=-s(4-s)$.

For $0<s<4$ write $2-s=2\cos\theta$ with $0<\theta<\pi$, so that $s=4\sin^{2}(\theta/2)$ and $\theta^{2}\le\frac{\pi^{2}}4s$. By
\cref{thm:laurent}, and since $c_a(\sigma;\bar z)=\overline{c_a(\sigma;z)}$, $A(s)_{ab}=\form{v_a(e^{i\theta}),v_b(e^{i\theta})}$, the hermitian
product, so that for
$u\in\C^{N}$
\[
  u^{*}A(s)u=\Bigl\lVert\sum_au_av_a(e^{i\theta})\Bigr\rVert^{2}=\sum_{i=0}^{g/2}\lVert L_i(u)\rVert^{2},\qquad
  L_i(u)=\sum_au_a\,\Pi_iv_a(e^{i\theta}).
\]
Fix $j\ge1$. The linear map $(L_0,\dots,L_{j-1})$ takes values in a space of dimension $m_0(g)+\dots+m_{j-1}(g)$, so its kernel $U(s)$ has
dimension at least $M_{\ge j}=\sum_{i\ge j}m_i(g)$. By \cref{lem:twisted-taylor} there is a constant $C$ with $\lVert L_i(u)\rVert^{2}\le
C\theta^{2i}\lVert u\rVert^{2}$ for small $\theta$, so $u^{*}A(s)u\le C'\,s^{j}\lVert u\rVert^{2}$ on $U(s)$. By the minimax principle, at least
$M_{\ge j}$ eigenvalues of $A(s)$ are at most $C's^{j}$; as the eigenvalues are Puiseux series, they can be ordered for small $s>0$, and
at least $M_{\ge j}$ of them have order at least $j$. Writing $N_{\ge j}$ for the number of eigenvalues of order at least $j$, we obtain
$N_{\ge j}\ge M_{\ge j}$ for every $j\ge1$, and with \cref{lem:spin-count},
\[
  t_g=\sum_k\operatorname{ord}_k\ \ge\ \sum_k\lfloor\operatorname{ord}_k\rfloor=\sum_{j\ge1}N_{\ge j}\ \ge\ \sum_{j\ge1}M_{\ge j}=\sum_jj\,m_j(g)=t_g.
\]
Equality holds throughout. The first equality makes every order an integer; the second gives $N_{\ge j}=M_{\ge j}$ for all $j\ge1$, so that
exactly $m_j(g)$ eigenvalues have order $j$ for $j\ge1$, none has order above $g/2$ (as $M_{\ge g/2+1}=0$), and the remaining
$N-M_{\ge1}=m_0(g)$ do not vanish. Since $m_{g/2}(g)=1$, the least eigenvalue is the unique eigenvalue of order $g/2$.
\end{proof}

\begin{corollary}[Uniform two-sided bounds]\label{cor:boundary-uniform}
Let $\lambda_1\le\dots\le\lambda_N$ be the eigenvalues of $(-1)^{g/2}G_g(T)$ for $\abs T<2$, and let $j(k)$ be the integer with
$\sum_{i>j(k)}m_i(g)<k\le\sum_{i\ge j(k)}m_i(g)$. There are constants $0<c_g\le C_g$ such that
$c_g(2-\abs T)^{j(k)}\le\lambda_k\le C_g(2-\abs T)^{j(k)}$ for all $k$ and all $T$ with $\abs T<2$. In particular the condition number of
$(-1)^{g/2}G_g(T)$ is of the exact order $(2-\abs T)^{-g/2}$.
\end{corollary}

\begin{proof}
Near $T=2$ the eigenvalues are Puiseux series with the orders of \cref{thm:boundary-orders}; for small $s$ a branch of larger order is
smaller, so the $k$-th smallest eigenvalue is a branch of order $j(k)$, and $\lambda_k/s^{j(k)}$ has a positive limit. Near $T=-2$ the same
holds by \cref{prop:T-symmetry}. On every compact subset of $(-2,2)$ the eigenvalues are continuous and positive by
\cref{cor:gram-signature}(i), and $(2-\abs T)^{j(k)}$ is bounded above and below. The two estimates together give the constants.
\end{proof}

\begin{example}[The case $g=4$]\label{ex:boundary-g4}
By \cref{prop:g4-spectrum} the eigenvalues of $G_4(T)$ are $4-T^{2}$, twice, and the roots of $q_{+}$ and $q_{-}$. At $T=2-s$ they are $4s-s^{2}$, twice; $18+O(s)$ and $\frac29s^{2}+O(s^{3})$; $6+O(s)$ and
$\frac83s+O(s^{2})$. In the count of \cref{thm:boundary-orders}, the two eigenvalues that do not vanish match the invariants, spanned by
the two non-crossing matchings ($m_0(4)=2$); the three of order one, with leading coefficients $4,4,\frac83$, match the three copies of the
representation of spin $1$ ($m_1(4)=3$); and the one of order two matches the representation of spin $2$ ($m_2(4)=1$). The double eigenvalue $4-T^{2}$ is the normalized
Ramanujan margin of \cref{rem:g4-rational-eigen}.
\end{example}

The orders are thus determined by representation theory alone; the leading coefficients are not, and we compute them for $g\le8$,
which also confirms the theorem independently in these cases.

\begin{proposition}[Leading coefficients]\label{prop:boundary-kappa}
For $g\le8$,
\[
  \lambda_{\min}\bigl((-1)^{g/2}G_g(2-s)\bigr)=\kappa_g\,s^{g/2}+O\bigl(s^{g/2+1}\bigr),
\]
with $\kappa_2=1$, $\kappa_4=\tfrac29$, $\kappa_6=\tfrac4{195}$ and $\kappa_8=\tfrac{16}{15575}$.
\end{proposition}

\begin{proof}
Let $P(x,s)=\det\bigl(x-A(s)\bigr)=\sum_{k=0}^{N}c_k(s)x^{k}$. By the theorem of the Newton polygon, the number of roots of $s$-adic valuation
$\mu$ is the horizontal length of the segment of slope $-\mu$ of the lower convex hull of the points $(k,\operatorname{ord}_sc_k)$. We compute
$P$ exactly (\cref{app:computations}): for $g\le6$ directly, and for $g=8$ by interpolation in $s$ at $s=0,1,\dots,280$, which suffices
because every entry of $G_8$ has degree at most $4$ in $T$, so that $\deg c_k\le4(70-k)\le280$; the interpolated polynomial is checked
against the characteristic polynomial at $s=281$ and $s=847$. The lengths of the segments of slopes $0,-1,\dots,-g/2$ are
\[
  (1,1),\quad(2,3,1),\quad(5,9,5,1),\quad(14,28,20,7,1)
\]
for $g=2,4,6,8$, as \cref{thm:boundary-orders} requires. The segment of slope $-g/2$ has length $1$ and joins the points $(0,t_g)$ and
$(1,t_g-g/2)$; the root that it describes is the least eigenvalue, and its leading coefficient is $-\gamma_0/\gamma_1$, where $\gamma_0$ and
$\gamma_1$ are the lowest coefficients of $c_0$ and $c_1$. This gives $\kappa_g$.
\end{proof}

For $g=4$ the proposition is consistent with \cref{cor:g4-margin}: at $u=2-s$ its lower bound $(2-u)^{2}(2+u)/(u^{2}+3u+8)$ is
$\frac29s^{2}+O(s^{3})$, so the lower bound is asymptotically sharp. On the fourfold, the cuspidal representation $\pi_1$ at the inert prime
$11$ has $T=-238/121$, so $s=2+T=4/121$, and $\kappa_4s^{2}=32/131769=2.4285\cdot10^{-4}$, against the least eigenvalue $2.4397\cdot10^{-4}$ of
$G_4(T)$ computed after \cref{cor:g4-margin}: the boundary asymptotics describe the Goren--Oort Gram matrix of this block, under the
hypothesis of \cref{prop:fourfold-eleven}, to within half a percent. For $g=6$ the orders can also be read from the factorization of
\S\ref{ss:arthur-boundary}: at $T=2$ the two cubic factors, each of multiplicity two, have roots of orders $(0,1,2)$ and $(1,1,2)$, and
the two quartics $(0,0,1,2)$ and $(0,1,1,3)$; with multiplicities these are $5$ roots of order $0$, $9$ of order $1$, $5$ of order $2$
and one of order $3$. We have also built $V_g(z)$ from the half-curves, checked the Laurent identity in exact
arithmetic for $g\le8$, and computed the singular values of $V_g(e^{i\theta})$ at $\theta=10^{-8}$ and $10^{-9}$ with sixty digits (\cref{app:computations}): their local
orders are the integers $j$ with multiplicities $m_j(g)$, and the right singular vectors of order $j$ lie, up to $10^{-6}$, in the eigenspace
of the total spin with eigenvalue $j(j+1)$.

\begin{remark}[Spins and the Lefschetz degeneration]\label{rem:boundary-spins}
On the unit circle $z=e^{i\theta}$ the twist of the boundary condition is the operator $\exp(i\theta X_a)$ of \cref{lem:twisted-taylor}, the
action of the torus of $\SL_2$ at the left ends of the arcs that cross the seam. A vector of spin $j$ is reached from the invariants only
at order $j$ in $\theta$, which is order $j$ in $s$ for the Gram matrix. In representation-theoretic terms, \cref{thm:boundary-orders}
computes the filtration of the cell module of the affine Temperley--Lieb algebra at loop weight $-2$ by the orders of vanishing of its Gram
form \cite{GrahamLehrer1998}: its graded pieces have the dimensions of the isotypic components of spin $j$. For the Goren--Oort classes of
\cref{thm:FT9} the theorem gives the rate at which the intersection form of a cuspidal block degenerates as its Satake parameter
approaches the boundary of the unitary dual: like $(2-\abs T)^{j}$ on $m_j(g)$ independent directions.
\end{remark}

\subsection{Coincident parameters in the unitary family}\label{ss:arthur-coincident}
\Cref{thm:lagrange-bezout} assumes that the parameters $\gamma_k$ are distinct. At coincident parameters the matrix $m(\gamma)$ is still
defined, and the identity has a degenerate form, which is the unitary analogue of \cref{prop:boundary}: the form becomes semidefinite on
the tempered locus, of rank the number of distinct parameters.

Let $\gamma_1,\dots,\gamma_r$ be distinct nonzero complex numbers with multiplicities $m_1,\dots,m_r$, $n=\sum_km_k$, and let $P(x)=\prod_k(x-\gamma_k)^{m_k}$,
so that $m(\gamma)$ is the matrix of \S\ref{ss:arthur-bezout} for the multiset in which $\gamma_k$ occurs $m_k$ times. Put $Q_k=P/(x-\gamma_k)$,
a polynomial of degree $n-1$, and let $W$ be the $n\times r$ matrix with entries $W_{ik}=[Q_k]_{i-1}$.

\begin{theorem}[Degenerate Lagrange--Bezout identity]\label{thm:lagrange-bezout-degenerate}
Suppose the multiset is stable under $\gamma\mapsto\bar\gamma^{-1}$, realized by an involution $\sigma$ of $\{1,\dots,r\}$ with
$\gamma_{\sigma(k)}=\overline{\gamma_k}^{-1}$ and $m_{\sigma(k)}=m_k$. Then
\[
  (-1)^{n-1}m(\gamma)=W\,D_m\Perm_\sigma\,W^{*},\qquad D_m=\diag(m_1,\dots,m_r),
\]
the matrix $W$ has rank $r$, and $(-1)^{n-1}m(\gamma)$ has rank $r$ and signature $(r-c,c)$, with $c$ the number of two-cycles of $\sigma$; its kernel
has dimension $n-r$.
\end{theorem}

\begin{proof}
\emph{Partial fractions with multiplicities.} Let $G=\prod_k(x-\gamma_k)^{m_k-1}$, $\widetilde P=\prod_k(x-\gamma_k)$ and $\widetilde P_k=\widetilde P/(x-\gamma_k)$, so that
$P=G\widetilde P$ and $Q_k=G\widetilde P_k$. From $P'/P=\sum_km_k/(x-\gamma_k)$ we get $xP'=\sum_km_kxQ_k$. As in the proof of
\cref{thm:lagrange-bezout}, $P(x)\,yQ_k(y)-P(y)\,xQ_k(x)=\gamma_k(x-y)Q_k(x)Q_k(y)$, because $P=(x-\gamma_k)Q_k$. Summing with the weights
$m_k$,
\[
  \Bez(P,xP')(x,y)=\sum_km_k\gamma_k\,Q_k(x)\,Q_k(y),
\]
that is $\Bez(P,xP')_{uv}=\sum_km_k\gamma_k[Q_k]_u[Q_k]_v$.

\emph{Reversal.} $x^{n-1}Q_k(1/x)$ is the product of $1-\gamma x$ over the roots $\gamma$ of $Q_k$ counted with multiplicity, which equals
$c_k\prod(x-\gamma^{-1})$ with $c_k$ the product of the $-\gamma$. The roots of $Q_k$ are those of $P$ with one copy of $\gamma_k$ removed, and
$\gamma\mapsto\gamma^{-1}=\bar\gamma_{\sigma}$ maps them, with multiplicities, to the roots of $Q_{\sigma(k)}$ conjugated, because $m_{\sigma(k)}=m_k$.
Hence $[Q_k]_{n-1-v}=c_k\overline{[Q_{\sigma(k)}]_v}$, and $\gamma_kc_k=(-1)^{n-1}\prod_{\text{roots}}\gamma=(-1)^{n-1}s_n$.

\emph{Assembly.} By \cref{lem:htx-bez}, which holds for any multiset since it is an identity of polynomials in the $s_j$,
\[
  s_nm_{ij}=\Bez(P,xP')_{i-1,n-j}=\sum_km_k\gamma_kc_k\,W_{ik}\,\overline{W_{j\sigma(k)}}=(-1)^{n-1}s_n\bigl(WD_m\Perm_\sigma W^{*}\bigr)_{ij},
\]
using that $D_m$ commutes with $\Perm_\sigma$ because $m_{\sigma(k)}=m_k$.

\emph{Rank and signature.} The $k$-th column of $W$ is the coefficient vector of $G\widetilde P_k$. The $\widetilde P_k$ are the Lagrange
basis of the polynomials of degree less than $r$ for the distinct nodes $\gamma_k$, hence linearly independent, and multiplication by $G$ is
injective; so $W$ has rank $r$. Then $WD_m\Perm_\sigma W^{*}$ has rank $r$, and on the image of $W$ it is congruent to the hermitian matrix
$D_m\Perm_\sigma$, which is the orthogonal sum of the $1\times1$ blocks $(m_k)$ for the fixed points of $\sigma$ and the $2\times2$ blocks
$\bigl(\begin{smallmatrix}0&m_k\\m_k&0\end{smallmatrix}\bigr)$ for its two-cycles, of signatures $(1,0)$ and $(1,1)$.
\end{proof}

The identity, the rank and the signature have been checked in exact arithmetic over $\Q(i)$ (\cref{app:computations}), for $24$
random multisets with $n\le7$ and with values at rational points of the unit circle and at pairs $\rho u$, $u/\rho$ off it.

\begin{corollary}[Coincident tempered parameters]\label{cor:coincident-tempered}
If all $\gamma_k$ lie on the unit circle, then $(-1)^{n-1}m(\gamma)$ is positive semidefinite of rank equal to the number of distinct parameters.
In particular, on a $\pi$-part of $\Sh_{1,n-1}$ whose Satake parameters at $p$ are tempered but not distinct, and on which the intersection
matrix of the supersingular cycles $Y_1,\dots,Y_n$ is a positive multiple of $m(\gamma)$ as in \cite[Lemma~6.11]{HelmTianXiao2017}, the projections of
the $Y_i$ span a space on which $(-1)^{n-1}$ times the intersection form is positive semidefinite, of rank equal to the number of distinct
parameters.
\end{corollary}

\begin{proof}
On the unit circle $\bar\gamma^{-1}=\gamma$, so $\sigma$ is the identity, $c=0$, and \cref{thm:lagrange-bezout-degenerate} applies; the second statement
is the first applied to the Gram matrix of the projections.
\end{proof}

\begin{corollary}[Positivity characterizes tempered distinct parameters]\label{cor:unitary-converse}
Let $\gamma_1,\dots,\gamma_n$ be nonzero complex numbers whose multiset is stable under $\gamma\mapsto\bar\gamma^{-1}$. Then $(-1)^{n-1}m(\gamma)$ is positive
definite if and only if the $\gamma_k$ are pairwise distinct and of absolute value one.
\end{corollary}

\begin{proof}
Let $r$ be the number of distinct values and $\sigma$ the involution they carry. By \cref{thm:lagrange-bezout-degenerate} the matrix has rank $r$ and
signature $(r-c,c)$; it is positive definite exactly when $r=n$ and $c=0$. The first condition says that the $\gamma_k$ are distinct; the second
that $\sigma$ is the identity, that is $\bar\gamma_k^{-1}=\gamma_k$, or $\abs{\gamma_k}=1$, for every $k$.
\end{proof}

The corollary is the unitary form of the converse direction of the correspondence (\cref{thm:hsc-tempered}), with no hypothesis left: on a
$\pi$-part of $\Sh_{1,n-1}$ whose intersection matrix is given by $m(\gamma)$, the positivity of $(-1)^{n-1}$ times the intersection form on the
supersingular cycles is equivalent to the Satake parameters being tempered and distinct.

\begin{remark}[The two families at the boundary]\label{rem:two-boundaries}
In the quaternionic family the degeneration happens when the two Satake parameters of a factor coincide, and the Gram matrix drops to the
rank $C_{g/2}$ of the invariants of $\SL_2$ (\cref{prop:boundary}). In the unitary family it happens when some of the $n$ parameters coincide, and
the rank drops to the number of distinct parameters. In both cases the form remains semidefinite at the degeneration, and the kernel is
spanned by the classes that the coincidence makes dependent. The unitary statement is the elementary fact that a Bezoutian has rank equal to
the degree minus the degree of the greatest common divisor, made hermitian by the reversal symmetry; the quaternionic statement is the
first fundamental theorem of invariant theory for $\SL_2$. They are the two simplest instances of a single phenomenon: at the boundary of the
tempered locus the Cartan datum loses rank, and beyond it the Weil operator becomes a nontrivial involution.
\end{remark}

\subsection{Lefschetz counts on the compact dual}\label{ss:arthur-count}
The signature $(\tfrac12\binom g{g/2},\tfrac12\binom g{g/2})$ of the cup form on the middle cohomology of $(\PP^{1})^{g}$ was obtained in the proof of
\cref{thm:FT9}(a) from the permutation form of the complement map. It can also be obtained from the Lefschetz decomposition and the
Hodge--Riemann relations, which shows directly that the negative directions of the Arthur-type Gram matrix are the odd Lefschetz components.

\begin{proposition}\label{prop:p1g-lefschetz}
Let $g$ be even, $H^{\bullet}=H^{\bullet}((\PP^{1})^{g},\Q)$ and $L=\sum_\tau h_\tau$. For $0\le k\le g/2$ let $m_k=\dim P^{g-2k}$ be the dimension of the primitive part
in degree $g-2k$. Then
\[
  m_k=\binom g{g/2-k}-\binom g{g/2-k-1},
\]
the form $(-1)^{g/2}x\cdot y$ on $H^{g}=\bigoplus_kL^{k}P^{g-2k}$ has the sign $(-1)^{k}$ on $L^{k}P^{g-2k}$, and its signature is
\[
  \Bigl(\sum_{k\ \mathrm{even}}m_k,\ \sum_{k\ \mathrm{odd}}m_k\Bigr)=\Bigl(\tfrac12\tbinom g{g/2},\tfrac12\tbinom g{g/2}\Bigr).
\]
\end{proposition}

\begin{proof}
$H^{2j}$ has dimension $\binom gj$ (a basis is $\eI_I$, $\abs I=j$), and by hard Lefschetz $P^{2j}=\ker(L^{g-2j+1})$ has dimension $\binom gj-\binom g{j-1}$ for
$2j\le g$; with $2j=g-2k$ this is $m_k$. By the Hodge--Riemann relations for the projective variety $(\PP^{1})^{g}$, whose cohomology is of type
$(j,j)$ in degree $2j$, the form $(-1)^{j}\,x\cdot y\cdot L^{g-2j}$ is positive definite on $P^{2j}$; on $L^{k}P^{g-2k}$, with $j=g/2-k$, the form $x\cdot y$ is
$L^{k}x'\cdot L^{k}y'=x'\cdot y'\cdot L^{2k}$, of sign $(-1)^{g/2-k}$, so $(-1)^{g/2}x\cdot y$ has sign $(-1)^{k}$. Finally
\[
  \sum_k(-1)^{k}m_k=\binom g{g/2}+2\sum_{k\ge1}(-1)^{k}\binom g{g/2-k}=(-1)^{g/2}\sum_{j=0}^{g}(-1)^{j}\binom gj=0,
\]
using $\binom g{g/2-k}=\binom g{g/2+k}$, and $\sum_km_k=\binom g{g/2}$; so the positive and negative indices are equal.
\end{proof}

For $g=4$: $m_0=6-4=2$, $m_1=4-1=3$, $m_2=1$, and the signature is $(m_0+m_2,m_1)=(3,3)$, the signature of $G_4(p^{2}+p^{-2})$ in
\cref{prop:g4-trivial}. Under the congruence of \cref{thm:FT9}(a), the three negative directions of the Gram matrix of the Goren--Oort classes at the
trivial parameter are the three classes of $LP^{2}$, the Lefschetz component with $k=1$; the Kleiman form, which inserts the sign $(-1)^{k}$, makes
all six positive. This is the Arthur--Lefschetz dictionary of \cref{cor:arthur-lefschetz} in the most explicit form: the Arthur $\SL_2$ of the
trivial representation, $S_2$ at each of the $g$ places, acts on the link space as the Lefschetz $\mathfrak{sl}_2$ of $(\PP^{1})^{g}$, and the
negative directions are its odd weight spaces.

\subsection{Two explicit families in the unitary case}\label{ss:arthur-unitary-explicit}
The identity of \cref{thm:lagrange-bezout-degenerate} can be evaluated in closed form in two extreme cases: parameters spread as evenly as
possible on the unit circle, and parameters all equal.

\begin{proposition}\label{prop:unitary-extremes}
Let $n\ge2$ and $c\in\C$ with $\abs c=1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\gamma_1,\dots,\gamma_n$ are the $n$ roots of $x^{n}=c^{n}$, then $(-1)^{n-1}m(\gamma)=n\cdot1_n$.
\item If $\gamma_1=\dots=\gamma_n=c$, then $(-1)^{n-1}m(\gamma)=n\,ww^{*}$ with $w_i=\binom{n-1}{i-1}(-c)^{n-i}$, the coefficient of $x^{i-1}$ in $(x-c)^{n-1}$; it is
positive semidefinite of rank one.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Here $P(x)=x^{n}-c^{n}$ and $xP'(x)=nx^{n}$. For $A=x^{n}-a$ and $B=x^{n}$,
\[
  \frac{A(x)B(y)-A(y)B(x)}{x-y}=a\,\frac{x^{n}-y^{n}}{x-y}=a\sum_{u+v=n-1}x^{u}y^{v},
\]
so $\Bez(P,xP')_{uv}=n\,c^{n}$ if $u+v=n-1$ and $0$ otherwise. By \cref{lem:htx-bez}, $s_nm_{ij}=\Bez(P,xP')_{i-1,n-j}=n\,c^{n}\delta_{ij}$, and
$s_n=\prod_k\gamma_k=(-1)^{n-1}c^{n}$, the constant term of $P$ being $-c^{n}=(-1)^{n}s_n$. Hence $(-1)^{n-1}m_{ij}=n\,\delta_{ij}$. (ii) This is
\cref{thm:lagrange-bezout-degenerate} with $r=1$, $m_1=n$, $\sigma$ the identity and $Q_1=(x-c)^{n-1}$.
\end{proof}

Hence the normalized intersection matrix of the supersingular cycles is a multiple of the identity when the Satake parameters are equally
spaced on the unit circle: the cycles are then pairwise orthogonal of equal self-intersection, the most nondegenerate configuration. At
the other extreme, when all parameters coincide, the matrix has rank one. Both extremes can be seen explicitly (\cref{app:computations}): for
$\gamma=(1,-1,\mathrm i,-\mathrm i)$ the matrix is $4\cdot1_4$, and for $\gamma=(\mathrm i,\mathrm i,\mathrm i)$ the matrix
$\bigl(\begin{smallmatrix}3&-6\mathrm i&-3\\6\mathrm i&12&-6\mathrm i\\-3&6\mathrm i&3\end{smallmatrix}\bigr)=3\,ww^{*}$ with $w=(-1,-2\mathrm i,1)$. Intermediate
coincidences give intermediate ranks: for $\gamma=(1,1,-1)$ the matrix $\bigl(\begin{smallmatrix}3&-2&-1\\-2&4&-2\\-1&-2&3\end{smallmatrix}\bigr)$ has rank two and signature
$(2,0)$, and for $\gamma=(1,1,1,-1)$ the rank is again two.

In the quaternionic family the corresponding extremes are the parameter $z=\mathrm i$, where $T=0$ and $G_g(0)$ is $(-2)^{m_0}$ on the pairs of half-curves
with no loop around the cylinder and zero elsewhere, and the boundary $z=\pm1$ of \cref{prop:boundary}. For $g=4$, \cref{prop:g4-spectrum} at $T=0$ gives
the eigenvalues $4$ (twice) and $4\pm2\sqrt2$ (each twice); unlike the unitary case, the matrix at the most symmetric parameter is not a multiple of
the identity, because the contractible loops contribute at every parameter.

\section{A quaternionic Shimura fourfold}\label{sec:fourfold}

AHM~II proved that the reductions at $3$ and $5$ of the fourfold $X$ of \cref{def:fourfold} satisfy the Tate conjecture and
all the standard conjectures \cite{Liu2026AHMII}. This section computes every object of Motivic Unification Theory on $X$:
the rational structures of its Tate classes and their strata, the second-order motive, the two charts through which its
algebraic classes are seen and their compatibility, the discriminants of its uniformised blocks, and the three layers.
It is the first example in which the abstraction of \cref{sec:tides} is visible at every level. Statements that rest on
the hypothesis \TXtriv{} say so; all others are unconditional, given the inputs of AHM~II.

\subsection{The data}\label{ss:fourfold-data}
We recall the facts established in \cite{Liu2026AHMII}. The field $F=\Q(\zeta_{16})^{+}$ has discriminant $2048$, class
number and narrow class number $1$, and units of all signatures, so that every totally positive unit is a square. The
primes $3$ and $5$ are inert in $F$, with $\Nm\pp=81$ and $625$. The definite algebra $B'$ has five classes of right ideals of
a maximal order; every left order has unit group $\{\pm1\}$ modulo $\OO_F^{\times}$, so all weights of the counting pairing are
equal, and the mass formula of Eichler, $\sum_x1/[\OO_x^{\times}:\OO_F^{\times}]=2^{1-4}\abs{\zeta_F(-1)}\prod_{\qq\mid\qq_1\qq_2}
(\Nm\qq-1)=\tfrac18\cdot\tfrac56\cdot48=5$, confirms the class number. In a basis of the classes, the Brandt matrices at
$\pp=(3)$ and $\pp=(5)$ are
\[
  \Brandt_3=\begin{pmatrix}10&18&18&18&18\\18&6&18&18&22\\18&18&6&22&18\\18&18&22&6&18\\18&22&18&18&6\end{pmatrix},\qquad
  \Brandt_5=\begin{pmatrix}130&124&124&124&124\\124&108&124&124&146\\124&124&108&146&124\\124&124&146&108&124\\124&146&124&124&108
  \end{pmatrix},
\]
symmetric, with row sums $\Nm\pp+1$. In the basis of eigenvectors with columns
\[
  P=\begin{pmatrix}1&0&2&0&0\\1&-1&0&0&1\\1&1&-1&1&0\\1&1&-1&-1&0\\1&-1&0&0&-1\end{pmatrix},
\]
both are diagonal:
\[
  \Brandt_3=\diag(82,-8,-8,-16,-16),\qquad \Brandt_5=\diag(626,6,6,-38,-38).
\]
The first column spans the
constants (the Eisenstein part), the next two the eigenspace $K_{-8}$, the last two $K_{-16}$.

\begin{proposition}[Hecke fields]\label{prop:hecke-fields}
The cuspidal part of $\Q[\Sh(B')]$ is the sum of two Hecke-stable planes $K_{-8}$ and $K_{-16}$, each an irreducible module over
the rational Hecke algebra, on which the Hecke algebra acts through the fields $E_1=\Q(\sqrt5)$ and $E_2=\Q(\sqrt{109})$
respectively. Accordingly the four cuspidal representations of \cite{Liu2026AHMII} form two Galois orbits $\{\pi_1,\pi_1'\}$ and
$\{\pi_2,\pi_2'\}$, with
\[
  a_3(\pi_1)=-8,\quad a_5(\pi_1)=6,\qquad a_3(\pi_2)=-16,\quad a_5(\pi_2)=-38,
\]
rational at $3$ and $5$.
\end{proposition}

\begin{proof}
The Brandt matrices at the four primes above $17$, which split completely in $F$, were computed by the method of
\cite{Liu2026AHMII} (\cref{app:computations}); they commute with $\Brandt_3$. On $K_{-8}$, in the basis given by the columns
of $P$, the operator at the second prime above $17$ is $\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$, with
characteristic polynomial $x^{2}-x-1$, of discriminant $5$; on $K_{-16}$ the operator at the same prime has characteristic
polynomial $x^{2}-5x-21$, of discriminant $109$. Neither polynomial has a rational root, so each plane is irreducible and the
Hecke algebra acts on it through the field generated by the roots. The eigenvalues at $3$ and $5$ are read from the diagonal
forms above.
\end{proof}

\begin{remark}[How the Brandt matrices are computed]\label{rem:brandt-method}
The method is that of \cite{Liu2026AHMII}. The right ideals of a maximal order of $B'$ are represented as $\Z$-lattices of rank $16$.
Two of them, $I$ and $J$, lie in the same class exactly when the colon lattice $(I:J)=\{x\in B'\colon xJ\subset I\}$ contains an
element of reduced norm $\mathrm N(I)/\mathrm N(J)$; this is decided by the vectors of small norm of the positive definite quadratic
form $x\mapsto\Tr_{F/\Q}\bigl(\mathrm{nrd}(x)\,\mathrm N(J)/\mathrm N(I)\bigr)$ on $(I:J)$. The classes are enumerated by passing to
neighbors at a prime above $17$ until the classes found have total mass $5$, the value of Eichler's mass formula; this certifies
that the list is complete and without repetition. The entries of a Brandt matrix are counts, up to units, of elements of prescribed
reduced norm in the colon lattices, and they are read off from the vectors of small norm of the same quadratic forms. Each matrix
used in this section satisfies three conditions that can be tested independently of the computation: its row sums are $\Nm\pp+1$,
it commutes with $\Brandt_3$, and it is diagonal, or block diagonal with blocks on $K_{-8}$ and $K_{-16}$, in the basis given by the
columns of $P$. These are necessary conditions, not a proof of correctness; the correctness rests on the computation itself, whose
record is part of the deposit (\cref{app:computations}). At the inert prime $11$, with $\Nm\pp=14641$, the same method gives the matrix used in
\cref{tab:hecke}, which satisfies the three conditions.
\end{remark}

\subsection{The Tate classes}\label{ss:fourfold-tate}

\begin{proposition}\label{prop:fourfold-tate}
For $p\in\{3,5\}$, $A^{2}(X_{\Fpbar})$ has dimension $30$ and decomposes under the Hecke algebra as
\[
  A^{2}(X_{\Fpbar})=A^{2}_{\mathrm{triv}}\oplus A^{2}_{[\pi_1]}\oplus A^{2}_{[\pi_2]},\qquad
  \dim A^{2}_{\mathrm{triv}}=6,\quad\dim A^{2}_{[\pi_1]}=\dim A^{2}_{[\pi_2]}=12,
\]
an orthogonal decomposition for the intersection form. The trivial part is spanned by the products $\eI_I$, $\abs I=2$, of the
partial Hodge classes; each cuspidal part is spanned by the projections of the Goren--Oort cycles.
\end{proposition}

\begin{proof}
This is Theorem~B of \cite{Liu2026AHMII} and its proof: the cohomology of $X$ in degree four is the sum of the trivial part, the
cohomology $H^{4}((\PP^{1})^{4})$ of the compact dual, of dimension $\binom42=6$, spanned by the classes $\eI_I$, and of the
cuspidal parts, each $\pi$ contributing $16$ dimensions of which $\binom42=6$ are Tate classes, spanned by Goren--Oort cycles by
\cite[Thm.~4.4(2')]{TianXiao2019}; Hecke operators are self-adjoint, so distinct Hecke eigensystems are orthogonal. All Tate
classes are algebraic and $\Dconj$ holds \cite{Liu2026AHMII}.
\end{proof}

Hence $30=6\cdot(1+4)$: six half-curves for the cylinder with four nodes, times the five points of the second-order motive. The
next three results make this numerology an isomorphism.

\subsection{Two charts on the trivial part}\label{ss:fourfold-charts}
The trivial part has two systems of algebraic generators. The automorphic chart consists of the six classes $\eI_I$, which lift
to characteristic zero. The basic-locus chart consists of the six Goren--Oort classes $[X_a]=\Gys_a(\mathbf 1)$, the classes of
the cycles themselves, projected to the trivial part. In the basis $(\eI_I)$ the cup form is $v\,\Fl_4$, with
$v=\deg(\eI_1\eI_2\eI_3\eI_4)>0$, by the computation in the proof of \cref{thm:FT9}(a).

\begin{lemma}\label{lem:GO-trivial-gram}
Assume \TXtriv. The Gram matrix of the classes $[X_a]$ projected to the trivial part is
$\mu\,\Delta E\,G_4(z+z^{-1})\,E\Delta$, with $z=p^{2}$, $\mu=5$ the mass of $\Sh(B')$, $\Delta=\diag(p^{\ell(a)/2})$ for the
total spans $\ell(a)$, and $E$ a diagonal sign matrix.
\end{lemma}

\begin{proof}
For $r=d/2=2$, \cite[Thm.~4.3(3)]{TianXiao2019} expresses $\Res_a\circ\Gys_b$ as
\[
  (-2)^{m_0(a,b)}p^{(\ell(a)+\ell(b))/2}(T_\pp/p^{g/2})^{m_T(a,b)}\eta_{ab},
\]
with $\eta_{ab}$ a normalized link morphism. Under \TXtriv{} this holds on constants, where
$T_\pp$ acts by $\Nm\pp+1=p^{4}+1$, so that $T_\pp/p^{2}=z+z^{-1}$, and the link morphisms, being Hecke-equivariant isomorphisms
of the one-dimensional space of constants, act by nonzero scalars $\eta_{ab}$. The Gram matrix of the classes
$[X_a]=\Gys_a(\mathbf 1)$ is
\[
  \form{\mathbf 1,\Res_a\Gys_b\mathbf 1}=\mu\,(\Res_a\Gys_b)|_{\mathbf 1}=\mu\,\Delta\widetilde B\Delta,
\]
with $\widetilde B_{ab}=(-2)^{m_0(a,b)}(z+z^{-1})^{m_T(a,b)}\eta_{ab}$. The normalization argument of AHM~II, step A4,
applies verbatim on constants, given the loop identities that \TXtriv{} includes: the ratios $\widetilde
B_{ab}/G_4(z+z^{-1})_{ab}$ form a coboundary, and since both matrices are symmetric with nonzero entries the coboundary is a
sign gauge $\epsilon_a\epsilon_b$. The spans $\ell(a)$ of the six half-curves are $4,4,2,4,2,4$, all even, so $\Delta$ is
rational.
\end{proof}

\begin{theorem}[Two charts; \FTback{10}]\label{thm:FT10}
\FTten
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT10} \textup{(FT10)}]
\emph{(i)} is \cref{thm:FT9}(a) for $g=4$ and $z=p^{2}$, verified formally (\cref{app:formal}); the cup form in the basis $(\eI_I)$ is $v\,\Fl_4$, a positive multiple of $\Fl_4$.

\emph{(ii)} By \cref{lem:GO-trivial-gram} and \cref{prop:V-square} the Gram matrix of the classes $[X_a]$ in the trivial part is
nondegenerate, so they are linearly independent; as the trivial part has dimension six (\cref{prop:fourfold-tate}), they span it
over $\Ql$, and over $\Q$ they span a six-dimensional space $S_1$ of algebraic classes. The classes $\eI_I$ span a
six-dimensional space $S_2$. Both are geometric points of the trivial part, in the sense of \cref{def:geometric-point}: they span
the Tate part over every $\Q_v$ and the cup form is nondegenerate on them. By \cref{lem:geometric-unique}, applied to the trivial
part (\cref{rem:rigidity}), $S_1$ and $S_2$ have the same image modulo numerical equivalence; as $\Dconj$ holds on $X$,
$S_1=S_2$. Let $M$ be the matrix with $[X_a]=\sum_IM_{aI}\eI_I$. Then
$M(v\Fl_4)M^{\mathsf T}=\mu\Delta EG_4E\Delta=\mu\Delta EV_4\Fl_4V_4^{\mathsf T}E\Delta$, so $g=V_4^{-1}E\Delta^{-1}M$ satisfies
$g\Fl_4g^{\mathsf T}=(\mu/v)\Fl_4$: $g$ is an orthogonal similitude of $\Fl_4$ over $\Q$, and $M=\Delta EV_4(z)g$.
\end{proof}

\begin{conjecture}[Closed form of the transfer]\label{conj:M2c}
In \cref{thm:FT10}(ii) the similitude $g$ is a scalar: $[X_a]=\lambda\sum_I(\Delta EV_4(p^{2}))_{aI}\,\eI_I$ for some
$\lambda\in\Q^{\times}$.
\end{conjecture}

The conjecture predicts in particular that $\mu/v=\lambda^{2}$ is a rational square. It can be tested by computing the
intersection numbers $X_a\cdot\eI_I$ from the description of $X_a$ as an iterated $\PP^{1}$-bundle over $\Sh(B'_a)$ and the
restrictions of the automorphic line bundles to it \cite[\S2, \S3.7]{TianXiao2019}; we have not done this computation.

\subsection{The second-order motive of \texorpdfstring{$X$}{X}}\label{ss:fourfold-second}

\begin{theorem}[The second-order motive; \FTback{11}]\label{thm:FT11}
\FTeleven
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT11} \textup{(FT11)}]
Each of the six zero-dimensional Shimura varieties $\Sh(B'_a)$ is identified with $\Sh(B')$, compatibly with the prime-to-$p$
Hecke algebras, because the four real places are nodes of every half-curve and $B'_a=B'$ \cite[\S3.7]{TianXiao2019}. Hence
$\Theta=\bigoplus_a\Gys_a$ is defined on $\Q[\Sh(B')]\otimes\LTL$ and is Hecke-equivariant. Decompose
$\Q[\Sh(B')]=\Q\mathbf 1\oplus K_{-8}\oplus K_{-16}$ (\cref{prop:hecke-fields}). On $K_{-8}\otimes\LTL$ and $K_{-16}\otimes\LTL$,
$\Theta$ is an isomorphism onto the cuspidal parts $A^{2}_{[\pi_1]}$ and $A^{2}_{[\pi_2]}$, by \cite[Thm.~4.4(2')]{TianXiao2019}
over $\Ql$ and the dimension count of \cref{prop:fourfold-tate}, and it carries the counting pairing times $G_4(T_\pi)$ to the
intersection form up to diagonal congruence by \cref{thm:FT5}(iii). On $\Q\mathbf 1\otimes\LTL$, under \TXtriv, $\Theta$ is an
isomorphism onto $A^{2}_{\mathrm{triv}}$ by \cref{thm:FT10}(ii), and carries $\Pet\otimes G_4(z+z^{-1})$ to the intersection form
up to diagonal congruence by \cref{lem:GO-trivial-gram}.
\end{proof}

In the language of \cref{def:reflection}: the Tate classes of $X$ are reflected in the algebraic modular forms of the definite
group $B'^{\times}$, tensored with the link space of the cylinder with four nodes. The Weil operator of the Cartan datum is $1$
on the cuspidal part, where the parameters lie on the unit circle, and the spin flip $\Fl_4$ on the trivial part, where the
parameter is $z=p^{2}$ (\cref{cor:gram-signature}). Through \cref{thm:FT10}(i) the second is the cup form of the compact dual
$(\PP^{1})^{4}$, and the Lefschetz sign of \cref{lem:kleiman-cup} turns it into a positive form: the Kleiman form of $X$ is
positive on all thirty Tate classes.

\subsection{Discriminants of uniformised blocks}\label{ss:fourfold-disc}

\begin{theorem}[Discriminant-field principle; \FTback{12}]\label{thm:FT12}
\FTtwelve
\end{theorem}
\begin{proof}[Proof of \cref{thm:FT12} \textup{(FT12)}]
By \cref{thm:FT5}(iii) the intersection form on $W_{[\pi]}$ is the trace of $\psi_\pi\cong c\,D(-1)^{d/2}G_d(T_\pi)D$, with
$c\in E_\pi^{\times}$ and $D=\Delta E$ diagonal. The rank is $\binom d{d/2}$, which is even for $d\ge2$, so $c^{\binom
d{d/2}}$ is a square, and so is $(\det D)^{2}$. For $d=g$ every node is a node of the band, each arc has odd span, and the total
span $\ell(a)$ of a half-curve with $d/2$ arcs is congruent to $d/2$ modulo $2$; so $\Delta$ is a diagonal matrix with entries in
$\Q(\sqrt p)$ whose determinant has square $\prod_ap^{\ell(a)}$, a square in $\Q$ because the exponent
$\sum_a\ell(a)\equiv\frac d2\binom d{d/2}\equiv0\pmod2$. Hence $\disc\psi_\pi\equiv\det\bigl((-1)^{d/2}G_d(T_\pi)\bigr)$. The
form $(-1)^{d/2}G_d(T_\pi)$ is positive definite at every real place of $E_\pi$, the conjugates of $\pi$ being generic, so its
determinant is positive there, and by \cref{prop:V-square} it equals $(4-T_\pi^{2})^{t_d}$. As $\Nm\pp=p^{g}$ is a square for
$g$ even, $4-T_\pi^{2}=(4\Nm\pp-a_\pp^{2})/\Nm\pp\equiv4\Nm\pp-a_\pp^{2}$. For $t_d$ odd this gives
$\disc\psi_\pi\equiv4\Nm\pp-a_\pp^{2}$, and the Satake parameters are the roots of $x^{2}-a_\pp x+\Nm\pp$, which generate
$E_\pi(\sqrt{a_\pp^{2}-4\Nm\pp})=E_\pi(\sqrt{-\disc\psi_\pi})$. For $d=4$, $t_4=5$. The values for the fourfold are those of
\cref{tab:discriminants}, computed from \cref{prop:hecke-fields}.
\end{proof}

\begin{table}[ht]
\caption{Discriminants of the uniformised cuspidal blocks of the fourfold. The class of $4\Nm\pp-a_\pp^{2}$ is given by its
square-free part, read in $E_\pi^{\times}/E_\pi^{\times2}$.}\label{tab:discriminants}
\small
\begin{tabular}{@{}ccrrrll@{}}
\toprule
orbit & $E_\pi$ & $p$ & $a_\pp$ & $4\Nm\pp-a_\pp^{2}$ & $\disc\psi_\pi$ & Frobenius field over $E_\pi$\\\midrule
$[\pi_1]$ & $\Q(\sqrt5)$ & $3$ & $-8$ & $260=2^{2}\cdot5\cdot13$ & $13$ & $E_\pi(\sqrt{-13})$\\
$[\pi_1]$ & $\Q(\sqrt5)$ & $5$ & $6$ & $2464=2^{5}\cdot7\cdot11$ & $154$ & $E_\pi(\sqrt{-154})$\\
$[\pi_2]$ & $\Q(\sqrt{109})$ & $3$ & $-16$ & $68=2^{2}\cdot17$ & $17$ & $E_\pi(\sqrt{-17})$\\
$[\pi_2]$ & $\Q(\sqrt{109})$ & $5$ & $-38$ & $1056=2^{5}\cdot3\cdot11$ & $66$ & $E_\pi(\sqrt{-66})$\\
\bottomrule
\end{tabular}
\end{table}

For $d=6$, $t_6=22$ is even and the discriminant is a square: the Frobenius field is not seen by the discriminant. For $d=8$,
$t_8=93$ is odd again. The principle of the first paper, which reads the Frobenius field from the discriminant of a block, is
therefore a parity phenomenon of the Temperley--Lieb Gram determinant. On blocks of rank two, the finite places decide the sign
(\cref{ex:strat-small}), and the discriminant is the decisive invariant.

\subsection{The three layers on \texorpdfstring{$X$}{X}}\label{ss:fourfold-layers}

\begin{proposition}\label{prop:fourfold-layers}
For $p\in\{3,5\}$ the primitive classes of codimension two on $X_{\Fpbar}$ form the orthogonal sum of the two cuspidal blocks
$A^{2}_{[\pi_1]}$, $A^{2}_{[\pi_2]}$, of rank $12$ each, and the primitive trivial block $P_{\mathrm{triv}}$ of rank $2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Layer III.)} Each block has a geometric point: the Goren--Oort projections for the cuspidal blocks, the
primitive combinations of the $\eI_I$ for the trivial one.
\item \textup{(Layer I.)} For the cuspidal blocks the finite places give $S=\{0,4,8,12\}$ and do not decide the sign. For the
trivial block, $S=\{0\}$: the finite places decide, and the block lies in the local chart $\Mbb_{\mathrm I}$.
\item \textup{(Layer II.)} The archimedean component of the sign class is trivial on every block: on the cuspidal blocks by
\cref{thm:FT5}(ii), on the trivial block by (ii) or by the Hodge--Riemann relations of the lift.
\end{enumerate}
\end{proposition}

\begin{proof}
The primitive classes are those killed by $L=\sum_\tau\eI_\tau$. Cuspidal classes are primitive because the cuspidal parts of
$H^{6}$ vanish. In the trivial part $x=\sum_Ix_I\eI_I$ is primitive if and only if $\sum_{I\subset K}x_I=0$ for every
three-element $K$; the solutions are $x_{12}=x_{34}=a$, $x_{13}=x_{24}=b$, $x_{14}=x_{23}=c$ with $a+b+c=0$, a plane. On it
$x\cdot y=2v(aa'+bb'+cc')$, positive definite, with Gram matrix $2v\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$ in the
basis $(a,b,c)=(1,-1,0),(1,0,-1)$ and discriminant $12v^{2}\equiv3$. (i) is \cref{thm:FT5}(i) and \cref{prop:fourfold-tate}.
(ii) For a cuspidal block the rational form is positive definite of rank $12$ (\cref{thm:FT5}(ii)), so $0\in S$ and $S$ is the
set of multiples of $4$ in $[0,12]$ (\cref{thm:FT1}(ii)). For the trivial block of rank two, $0\in S$ because the form is
positive definite, and $S=\{0\}$ since no other multiple of $4$ lies in $[0,2]$. (iii) follows.
\end{proof}

\begin{remark}\label{rem:fourfold-meaning}
The example shows each part of the theory at work. Layer~I decides the trivial block and is blind on the cuspidal ones, as the
Hasse barrier requires (\cref{thm:FT2}). Layer~II decides the cuspidal blocks through the Cartan datum of the basic locus, with
Weil operator $1$ at the tempered parameters $T_\pi\in(-2,2)$ ($T=-8/9,-16/9$ at $p=3$ and $6/25,-38/25$ at $p=5$). Layer~III is
provided by two charts, which define the same rational structure on the trivial part (\cref{thm:FT10}), and by the basic locus
alone on the cuspidal part. The second-order motive is the five-point set $\Sh(B')$, and the whole Tate space is its tensor
product with the link space (\cref{thm:FT11}).
\end{remark}

\subsection{Hecke data}\label{ss:fourfold-hecke-data}
\Cref{tab:hecke} lists the Hecke eigenvalues of the four cuspidal representations at the inert primes $3$, $5$, $11$, with the
normalized parameters $T=a_\pp/\Nm\pp^{1/2}$ and the angles $\varphi\in(0,\pi)$ with $T=2\cos\varphi$. The values at $11$ come from
the Brandt matrix at $(11)$, computed by the method of \cite{Liu2026AHMII} (\cref{app:computations}); it commutes with
$\Brandt_3$ and is diagonal in the basis $P$ with entries $(14642,-238,-238,-42,-42)$, the first being $\Nm\pp+1$. They are included
as a check of the Ramanujan bound, which holds strictly in all cases.

\begin{table}[ht]
\caption{Hecke eigenvalues of the cuspidal representations of the fourfold at inert primes.}\label{tab:hecke}
\small
\begin{tabular}{@{}cccrrr@{}}
\toprule
orbit & $p$ & $\Nm\pp$ & $a_\pp$ & $T=a_\pp/p^{2}$ & $\varphi/\pi$ (approx.)\\\midrule
$[\pi_1]$ & $3$ & $81$ & $-8$ & $-8/9$ & $0.647$\\
$[\pi_2]$ & $3$ & $81$ & $-16$ & $-16/9$ & $0.849$\\
$[\pi_1]$ & $5$ & $625$ & $6$ & $6/25$ & $0.462$\\
$[\pi_2]$ & $5$ & $625$ & $-38$ & $-38/25$ & $0.775$\\
$[\pi_1]$ & $11$ & $14641$ & $-238$ & $-238/121$ & $0.942$\\
$[\pi_2]$ & $11$ & $14641$ & $-42$ & $-42/121$ & $0.556$\\
\bottomrule
\end{tabular}
\end{table}

The genericity condition of \cref{def:settings}, that $\alpha_\pi/\beta_\pi$ is not a root of unity, holds because $a_\pp^{2}/\Nm\pp$ is
not an algebraic integer in any of these cases: if $\alpha/\beta=\zeta$ then $a_\pp^{2}/\Nm\pp=2+\zeta+\zeta^{-1}$ would be one. This is
verified formally for $p=3$ and $5$ (\cref{app:formal}).

\subsection{The second-order motive in coordinates}\label{ss:fourfold-mtwo}
In the basis $\delta_1,\dots,\delta_5$ of the five classes of $\Sh(B')$ the counting pairing is the identity matrix (all weights
are $1$), the Hecke operators at $3$ and $5$ are the Brandt matrices $\Brandt_3,\Brandt_5$ of \S\ref{ss:fourfold-data}, and the
decomposition $\Q[\Sh(B')]=\Q\mathbf 1\oplus K_{-8}\oplus K_{-16}$ is orthogonal: the Brandt matrices are symmetric, so their
eigenspaces for distinct eigenvalues are orthogonal. The Gram matrices of the counting pairing on the bases of $K_{-8}$ and $K_{-16}$
given by the columns of $P$ are
\[
  \Pet|_{K_{-8}}=\begin{pmatrix}4&-2\\-2&6\end{pmatrix},\qquad \Pet|_{K_{-16}}=\begin{pmatrix}2&0\\0&2\end{pmatrix},
\]
of discriminants $20\equiv5$ and $4\equiv1$. Over the Hecke fields, the eigenvectors of the Hecke operator at the second prime above
$17$ are, in these bases, $w_1=(\phi,1)$ with $\phi^{2}=\phi+1$ (in $E_1=\Q(\sqrt5)$) and $w_2=(4/5-\xi/5,1)$ with $\xi^{2}=5\xi+21$
(in $E_2=\Q(\sqrt{109})$), and
\[
  \Pet(w_1,w_1)=10,\qquad \Pet(w_2,w_2)=\frac{124-6\xi}{25},
\]
totally positive, of norms $100$ and $436/25$ (\cref{app:computations}). These are the constants $c$ of \cref{thm:FT5}(iii).

\subsection{The rational cuspidal blocks}\label{ss:fourfold-layer-data}

\begin{lemma}\label{lem:rational-blocks}
For $p\in\{3,5\}$ the rational quadratic space $A^{2}_{[\pi_k]}$ of \cref{prop:fourfold-tate} is isometric to
$\Pet|_{K}\otimes G_4(T_{\pi_k})$, the Kronecker product of the counting pairing on $K=K_{-8}$ (for $k=1$) or $K_{-16}$ (for $k=2$) with
the rational matrix $G_4(T_{\pi_k})$.
\end{lemma}

\begin{proof}
By the proof of \cref{thm:FT5}(iii), the Gram matrix of $(\Gys_af)_{a,f}$, for $f$ in a basis of $K$, is given on each Hecke
eigenline by $\Pet(w,w)\Delta EG_4(T_\pi)E\Delta$. The entries of $EG_4(T_\pi)E$ are rational, because $T_\pi$ is rational at $3$ and $5$
and $E$ is a sign matrix, and they are the same for $\pi$ and its conjugate, since the signs are rational. Hence the operator
$\widetilde B_{ab}$ of the proof of \cref{thm:FT5} acts on $K$ by the rational scalar $(EG_4E)_{ab}$, and the Gram matrix of
$(\Gys_af)$ is $\Pet|_K\otimes\Delta EG_4E\Delta$, congruent over $\Q$ to $\Pet|_K\otimes G_4(T_\pi)$.
\end{proof}

\Cref{tab:rational-blocks} gives the invariants of these four rational forms of rank $12$, computed exactly
(\cref{app:computations}). All four are positive definite, as \cref{thm:FT5}(ii) requires, with square discriminant and finite
Hasse product $1$. By \cref{thm:FT1} the admissible strata are $\{0,4,8,12\}$: the finite places leave four strata open, and by
\cref{thm:FT2} each of the other three is realized by a rational form with the same completions at every prime.

\begin{table}[ht]
\caption{The rational cuspidal blocks $A^{2}_{[\pi]}\cong\Pet|_K\otimes G_4(T_\pi)$ of the fourfold.}\label{tab:rational-blocks}
\small
\begin{tabular}{@{}cccccc@{}}
\toprule
orbit & $p$ & signature & $\disc$ & primes with $\hasse_v=-1$ & $S$\\\midrule
$[\pi_1]$ & $3$ & $(12,0)$ & $1$ & $5,\ 13$ & $\{0,4,8,12\}$\\
$[\pi_2]$ & $3$ & $(12,0)$ & $1$ & none & $\{0,4,8,12\}$\\
$[\pi_1]$ & $5$ & $(12,0)$ & $1$ & $2,\ 11$ & $\{0,4,8,12\}$\\
$[\pi_2]$ & $5$ & $(12,0)$ & $1$ & $3,\ 11$ & $\{0,4,8,12\}$\\
\bottomrule
\end{tabular}
\end{table}

The primes at which the Hasse--Witt invariant of a block is $-1$ divide $4\Nm\pp-a_\pp^{2}$ or the discriminant of the counting pairing:
for $[\pi_1]$ at $3$, $4\cdot81-64=260=2^{2}\cdot5\cdot13$; for $[\pi_1]$ at $5$, $2464=2^{5}\cdot7\cdot11$; for $[\pi_2]$ at $5$,
$1056=2^{5}\cdot3\cdot11$. The first layer sees the arithmetic of the Satake parameters, as the discriminant-field principle
predicts, but not their position on the unit circle.

\subsection{The trivial block}\label{ss:fourfold-trivial-data}
The primitive trivial block of \cref{prop:fourfold-layers} has the Gram matrix $2v\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$,
with $v=\deg(\eI_1\eI_2\eI_3\eI_4)$, discriminant $3$ modulo squares, and $S=\{0\}$. The full trivial part, of rank $6$, has the form
$v\Fl_4$, of signature $(3,3)$ (\cref{prop:g4-trivial}); its Kleiman form, obtained by the Lefschetz sign, is positive definite. In
the basis of Goren--Oort classes, under \TXtriv, its Gram matrix is $5\,\Delta EG_4(p^{2}+p^{-2})E\Delta$ by \cref{lem:GO-trivial-gram},
again of signature $(3,3)$: the two charts agree on the signature, as they must by \cref{thm:FT10}.

\subsection{The dimension count}\label{ss:fourfold-count}
For a cuspidal $\pi$, the $\pi$-part of $H^{4}(X_{\Fpbar},\Qlbar)$ has dimension $2^{4}=16$, and the geometric Frobenius
$\Frob_{p^{8}}$ acts on it with the eigenvalues $\alpha^{2i}\beta^{2(4-i)}$, $0\le i\le4$, with multiplicities $\binom4i$, up to a common
factor \cite[Prop.~2.25]{TianXiao2019}; the Tate classes are the eigenspace of $i=2$, of dimension $\binom42=6$. With four cuspidal
$\pi$ and the six-dimensional trivial part this gives $4\cdot6+6=30$ Tate classes in codimension two. On the other side, the domain
of $\Theta$ is $\Q[\Sh(B')]\otimes\LTL$, of dimension $5\cdot6=30$. The equality of the two counts, which \cref{thm:FT11} turns into an
isomorphism, is the statement that every Hecke eigensystem of the definite algebra $B'$ occurs, with multiplicity one, exactly once
in the Tate classes of $X$ for each half-curve.

\subsection{Goren--Oort cycles}\label{ss:fourfold-tx}
We recall the results of Tian and Xiao used in the paper \cite{TianXiao2019}; the numbering is theirs.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Setting.} $F$ totally real of degree $g$, $p$ inert, $B$ a quaternion algebra over $F$ split at the real places outside a
set $S_\infty$, with $d=g-\#S_\infty$; $\Sh_K(G_{S,T})$ the quaternionic Shimura variety, $X$ its special fiber. The periodic
semi-meanders for $S$ with $r$ arcs form the set $\mathcal B^{r}_S$, of cardinality $\binom dr$ \cite[\S3.1]{TianXiao2019}.
\item \emph{Goren--Oort cycles.} For $a\in\mathcal B^{r}_S$ there is a closed subvariety $X_a$ of codimension $r$, stable under the
prime-to-$p$ Hecke action, with a proper smooth morphism $\pi_a\colon X_a\to\Sh(G_{S_a,T_a})$ whose fibers are $r$-times iterated
$\PP^{1}$-bundles; $S_a$ is $S$ together with the end-nodes of the arcs of $a$ \cite[\S3.7, Thm.~4.4(1)]{TianXiao2019}. For $r=d/2$ the
target is zero-dimensional and, for $S_\infty=\emptyset$, it is the Shimura set of the totally definite algebra $B'$ (the common
discrete Shimura set of \cite[(1.6.2)]{TianXiao2019}).
\item \emph{Cohomology of $\pi$-parts.} For a cuspidal $\pi$ of the relevant weight, the $\pi$-part of $H^{i}$ vanishes for $i\ne d$, and on
$H^{d}$ the Frobenius $\Frob_{p^{2g}}$ has the generalized eigenvalues $p^{-2g\#T}\alpha^{2(i+\#T)}\beta^{2(d-i+\#T)}$ with multiplicities
$\binom di$ \cite[Prop.~2.25]{TianXiao2019}; it is the restriction of the Asai representation, up to semisimplification.
\item \emph{The intersection formula.} For $a,b\in\mathcal B^{r}_S$, the composite $\Res_a\circ\Gys_b$ on the $\pi$-parts factors through a
smaller Shimura variety if the pairing $\form{a|b}$ vanishes, and otherwise is $(-2)^{m_0(a,b)}p^{(\ell(a)+\ell(b))/2}$ times a normalized
link morphism, with an extra factor $(T_\pp/p^{g/2})^{m_T(a,b)}$ when $r=d/2$ \cite[Thm.~4.3]{TianXiao2019}.
\item \emph{The determinant.} $\det G^{d/2}_S=\pm(T^{2}-4)^{t_{d,d/2}}$, $t_{d,r}=\sum_{i<r}\binom di$, after Martin and Saleur
\cite[Thm.~3.5]{TianXiao2019}.
\item \emph{Spanning.} If $\alpha/\beta$ is not a $2n$-th root of unity for $n\le d$, the Gysin maps induce an isomorphism onto the
generalized eigenspace of the Tate eigenvalue, which is a genuine eigenspace; for $r=d/2$ and parallel weight two the Tate classes of
the $\pi$-part are spanned by the Goren--Oort cycles \cite[Thm.~4.4(2), (2')]{TianXiao2019}.
\end{enumerate}
The hypothesis \TXtriv{} is the assertion that item (4), and the loop identities used to normalize its link morphisms, hold on the
constant functions of the zero-dimensional targets (\cref{rem:TXtriv}).

\subsection{The supersingular locus of $\Sh_{1,n-1}$}\label{ss:fourfold-htx}
From Helm, Tian and Xiao \cite{HelmTianXiao2017}:
\begin{enumerate}[label=(\arabic*)]
\item $\Sh_{1,n-1}$ is proper and smooth of dimension $2(n-1)$ over $\F_{p^{2}}$, for $K^{p}$ neat, $p$ inert in $F$ and split in $E_0$.
\item Its supersingular locus is a union of closed subvarieties $Y_1,\dots,Y_n$, each fibered over the zero-dimensional Shimura variety
$\Sh_{0,n}$ of the definite unitary group with fibers proper smooth subvarieties of products of Grassmannians; each $Y_i$ is a
correspondence between $\Sh_{1,n-1}$ and $\Sh_{0,n}$ \cite[Prop.~4.16]{HelmTianXiao2017}.
\item The intersection numbers of the $Y_i$, as operators on $H^{0}(\Sh_{0,n})$, are explicit polynomials in the Hecke operators
$T_p(k)$ and $S_p^{-1}$ \cite[Thm.~6.8]{HelmTianXiao2017}, with determinant computed in \cite[Lemma~6.11]{HelmTianXiao2017}; examples for
$n=2,3,4$ are in \cite[Ex.~6.9]{HelmTianXiao2017}.
\item For $\pi$ with cuspidal base change and Satake parameters distinct modulo roots of unity, the middle Tate classes of the
$\pi$-part are spanned by the components of the $Y_i$ \cite[Thm.~1.1]{HelmTianXiao2017}.
\end{enumerate}
In this paper items (3) and (4) are used, (3) also at the trivial eigensystem, where it is an identity of operators that requires no
hypothesis on $\pi$ (\cref{thm:FT9}(c)).

\subsection{Hecke data at split primes}\label{ss:fourfold-split}
The primes $q\equiv\pm1\pmod{16}$ split completely in $F=\Q(y)$, $y^{4}-4y^{2}+2=0$, $y=2\cos(\pi/8)$. Every prime of $F$ above such a $q$ is
of the form $\pp_{q,c}=(q,\,y-c)$ for an integer $c$ with $c^{4}-4c^{2}+2\equiv0\pmod q$, and $F$ has class number one, so each is
principal. \Cref{tab:split} lists the eigenvalues of the cuspidal eigensystems at the sixteen primes above $17$, $31$, $47$ and $79$,
recomputed from the Brandt module of AHM~II (\cref{app:computations}). The
eigensystems are normalized by
\[
  a_{\pp_{17,5}}(\pi_1)=\phi,\quad \phi^{2}=\phi+1,\qquad a_{\pp_{17,5}}(\pi_2)=\xi,\quad \xi^{2}=5\xi+21,
\]
so that $\pi_1$ and $\pi_2$ correspond to the eigenvectors $w_1$, $w_2$ of \S\ref{ss:fourfold-mtwo}, and $\pi_k'$ is obtained by the
nontrivial automorphism $\tau_k$ of $E_k$: $\tau_1(\phi)=1-\phi$, $\tau_2(\xi)=5-\xi$.

\begin{table}[ht]
\caption{Hecke eigenvalues of $\pi_1$ (in $\Z[\phi]$) and $\pi_2$ (in $\Z[\xi]$) at the primes $\pp_{q,c}=(q,y-c)$ of degree one, with
the least value of $4q-a^{2}$ over the real embeddings of the Hecke field.}\label{tab:split}
\small
\begin{tabular}{@{}rrcrcr@{}}
\toprule
$q$ & $c$ & $a_{\pp}(\pi_1)$ & $\min(4q-a^{2})$ & $a_{\pp}(\pi_2)$ & $\min(4q-a^{2})$\\\midrule
$17$ & $8$ & $-4\phi$ & $26.11$ & $4$ & $52$\\
$17$ & $5$ & $\phi$ & $65.38$ & $\xi$ & $8.40$\\
$17$ & $-5$ & $1-\phi$ & $65.38$ & $5-\xi$ & $8.40$\\
$17$ & $-8$ & $4\phi-4$ & $26.11$ & $4$ & $52$\\\addlinespace[4pt]
$31$ & $14$ & $3\phi+3$ & $62.31$ & $-\xi-1$ & $47.96$\\
$31$ & $5$ & $5\phi-3$ & $86.91$ & $3-\xi$ & $91.28$\\
$31$ & $-5$ & $2-5\phi$ & $86.91$ & $\xi-2$ & $91.28$\\
$31$ & $-14$ & $6-3\phi$ & $62.31$ & $\xi-6$ & $47.96$\\\addlinespace[4pt]
$47$ & $18$ & $2-8\phi$ & $68.22$ & $-2$ & $184$\\
$47$ & $3$ & $2\phi+2$ & $160.58$ & $6-2\xi$ & $57.12$\\
$47$ & $-3$ & $4-2\phi$ & $160.58$ & $2\xi-4$ & $57.12$\\
$47$ & $-18$ & $8\phi-6$ & $68.22$ & $-2$ & $184$\\\addlinespace[4pt]
$79$ & $25$ & $10$ & $216$ & $2$ & $312$\\
$79$ & $13$ & $3-11\phi$ & $97.01$ & $9-\xi$ & $178.64$\\
$79$ & $-13$ & $11\phi-8$ & $97.01$ & $\xi+4$ & $178.64$\\
$79$ & $-25$ & $10$ & $216$ & $2$ & $312$\\
\bottomrule
\end{tabular}
\end{table}

All sixty-four values (four eigensystems at sixteen primes) satisfy the Ramanujan bound $\abs{a}<2\sqrt q$ strictly, as they must:
the bound is a theorem for these representations, through the Jacquet--Langlands transfer to Hilbert modular forms of parallel
weight two and Blasius's theorem \cite{JacquetLanglands1970,Blasius2006}. The table shows a symmetry that the inert primes could not
show.

\begin{proposition}[The involution $\sigma^{2}$]\label{prop:sigma-square}
Let $\sigma^{2}$ be the element of order two of $\Gal(F/\Q)\cong\Z/4$, $y\mapsto-y$. Then for every prime $\pp$ of $F$ prime to $14$
and $k=1,2$,
\[
  a_{\sigma^{2}(\pp)}(\pi_k)=\tau_k\bigl(a_{\pp}(\pi_k)\bigr)=a_{\pp}(\pi_k').
\]
In particular $a_\pp(\pi_k)\in\Q$ for every prime $\pp$ fixed by $\sigma^{2}$, which are the primes above $q\not\equiv\pm1\pmod{16}$;
the two members of each Galois orbit are exchanged by $\sigma^{2}$, and neither $\pi_1$ nor $\pi_2$ is invariant under $\sigma^{2}$.
\end{proposition}

\begin{proof}
The ramification set of $B'$ consists of the four real places, the prime $\qq_2$ above $2$, which is totally ramified in $F$, and a
prime $\qq_1$ above $7$. The Frobenius of $7$ in $\Gal(F/\Q)\cong(\Z/16\Z)^{\times}/\{\pm1\}$ is the class of $7$, which is the class of
$9=3^{2}$; it is the element of order two, so $\sigma^{2}$ fixes each of the two primes above $7$, and it fixes $\qq_2$ and permutes the
real places. Hence the conjugate algebra $B'\otimes_{F,\sigma^{2}}F$ has the same ramification as $B'$ and is isomorphic to it, and
there is a $\sigma^{2}$-semilinear ring automorphism $\theta$ of $B'$. It maps maximal orders to maximal orders, and since all maximal
orders are locally conjugate, after composing with an adelic conjugation it induces a bijection $\theta_*$ of
$\Sh(B')=B'^{\times}\backslash\widehat{B}'^{\times}/\widehat{\OO}^{\times}$ with $\theta_*\circ T_\pp=T_{\sigma^{2}(\pp)}\circ\theta_*$.
Therefore $\theta_*$ permutes the Hecke eigensystems: if $f$ is an eigenvector with eigenvalues $a_\pp$, then $f\circ\theta_*^{-1}$ is an
eigenvector with eigenvalues $\pp\mapsto a_{\sigma^{2}(\pp)}$. The image of $\pi_1$ is one of the four cuspidal eigensystems
(\cref{prop:hecke-fields}). At $\pp_{17,5}$ the four eigensystems have the distinct eigenvalues $\phi$, $1-\phi$, $\xi$, $5-\xi$, and
the image of $\pi_1$ has eigenvalue $a_{\sigma^{2}(\pp_{17,5})}(\pi_1)=a_{\pp_{17,-5}}(\pi_1)=1-\phi$ there (\cref{tab:split}); so the
image of $\pi_1$ is $\pi_1'$, and likewise the image of $\pi_2$ is $\pi_2'$. This is the displayed identity, and the table confirms it
at all sixteen primes. If $\sigma^{2}(\pp)=\pp$, it gives $a_\pp(\pi_k)=\tau_k(a_\pp(\pi_k))$, so $a_\pp(\pi_k)$ is rational. A prime
$\pp$ above $q$ is fixed by $\sigma^{2}$ exactly when the decomposition group of $q$ contains $\sigma^{2}$, that is, unless $q$ splits
completely, which happens for $q\equiv\pm1\pmod{16}$.
\end{proof}

The proposition explains the rationality of the eigenvalues at $3$, $5$ and $11$ in \cref{prop:hecke-fields} and \cref{tab:hecke}: these
primes are inert, hence fixed by $\sigma^{2}$. It also explains why the rational cuspidal blocks of \cref{lem:rational-blocks} are
Kronecker products with the rational matrices $G_4(T_\pi)$: at the inert primes used by the Goren--Oort construction the two members
of a Galois orbit have the same Satake parameter, so their Gram matrices coincide and the block is defined over $\Q$ without a
transfer. At the split primes the two members are distinguished, and the Ramanujan margins in \cref{tab:split} are those of the two real
embeddings of the Hecke field.

\begin{remark}\label{rem:sigma-square-mut}
In the language of the theory, $\theta_*$ is an isometry of the second-order motive $\Q[\Sh(B')]$ for the counting pairing (all
weights are equal) that commutes with the Hecke operators at the primes fixed by $\sigma^{2}$ and exchanges $\pi_k$ with $\pi_k'$. The
Galois conjugation of the Hecke field, which is invisible to the Hecke operators at the inert primes, is realized on the second-order
motive by a symmetry of the base field. The first-order motive sees $\pi_k$ and $\pi_k'$ as two summands with the same Satake
parameters at the primes of the construction; the second-order motive sees the symmetry that relates them.
\end{remark}

\subsection{The inert prime $11$}\label{ss:fourfold-eleven}
The prime $11\equiv-5\pmod{16}$ is inert in $F$, with $\Nm\pp=11^{4}=14641$, and $B$ is split at $11$. Hence $11$ is a prime of the
quaternionic setting of \cref{def:settings} for $X$ as soon as the level conditions hold there, as they do at $3$ and $5$; we assume
this in the present subsection and do not use \TXtriv. The Brandt matrix at $(11)$ (\S\ref{ss:fourfold-hecke-data}) gives
$a_{11}(\pi_1)=-238$ and $a_{11}(\pi_2)=-42$, rational as \cref{prop:sigma-square} requires, and the genericity condition holds because
$11\nmid a_{11}(\pi_k)$, so that $a_{11}^{2}/\Nm\pp$ is not an algebraic integer.

\begin{proposition}\label{prop:fourfold-eleven}
Under the assumption above, for $k=1,2$ the rational cuspidal block $A^{2}_{[\pi_k]}(X_{\overline\F_{11}})$ is isometric to
$\Pet|_K\otimes G_4(T_{\pi_k})$ with $T_{\pi_1}=-238/121$, $T_{\pi_2}=-42/121$, and its invariants are:
\begin{center}\small
\begin{tabular}{@{}ccccccc@{}}
\toprule
orbit & $4\Nm\pp-a^{2}$ & squarefree part & signature & $\disc$ & primes with $\hasse_v=-1$ & $S$\\\midrule
$[\pi_1]$ & $2^{7}\cdot3\cdot5$ & $30$ & $(12,0)$ & $1$ & none & $\{0,4,8,12\}$\\
$[\pi_2]$ & $2^{5}\cdot5^{2}\cdot71$ & $142$ & $(12,0)$ & $1$ & $2,\ 71$ & $\{0,4,8,12\}$\\
\bottomrule
\end{tabular}
\end{center}
The $E_k$-forms $\psi_{\pi_k}$ of \cref{thm:FT12} have discriminants $6$ and $142$ modulo $E_k^{\times2}$ ($5$ is a square in $E_1$), and the
Satake parameters at $11$ generate $E_1(\sqrt{-6})$ and $E_2(\sqrt{-142})$.
\end{proposition}

\begin{proof}
The isometry is \cref{lem:rational-blocks}, whose proof uses only \cref{thm:FT5}(iii) and the rationality of $T_\pi$; both hold at $11$
under the assumption, the second by \cref{prop:sigma-square}. The invariants are computed exactly, as those at $3$
and $5$ are (\cref{app:computations}). The determinant of $G_4(T)$ is $(4-T^{2})^{5}=(4\Nm\pp-a^{2})^{5}/\Nm\pp^{5}$, and $\Nm\pp^{5}=11^{20}$ is a
square, so its square class is that of $4\Nm\pp-a^{2}$; the exponent $5=t_4$ is the exponent of \cref{thm:FT12}. The Kronecker product
with the rank-two form $\Pet|_K$ has determinant $\det(\Pet|_K)^{6}\det(G_4)^{2}$, a square.
\end{proof}

At $11$ the parameter $T_{\pi_1}$ is close to $-2$ (\cref{cor:g4-margin}), so the block of $[\pi_1]$ is positive definite by a small margin,
and its local invariants are those of the definite form $\form{1}^{12}$ at every prime: no prime sees anything. The block of $[\pi_2]$ has
Hasse--Witt invariant $-1$ at $2$ and at $71$, the prime of $4\Nm\pp-a^{2}=56800$ that does not divide $2\cdot5$; the finite places see the
arithmetic of the Satake parameter, and still leave the four strata $\{0,4,8,12\}$ open. The picture at $11$ is the picture at $3$ and $5$:
\cref{thm:FT1} computed from the data of an inert prime gives the same set of strata, and only the cycles, through \cref{thm:FT5}, choose the
definite one.

\subsection{The Satake angles}\label{ss:fourfold-angles}
For a tempered $\pi$ write $T_\pi=2\cos\varphi_\pi$ with $\varphi_\pi\in(0,\pi)$. At the three inert primes $3$, $5$, $11$ the angles of
$\pi_1$ are approximately $0.647\pi$, $0.462\pi$, $0.942\pi$ and those of $\pi_2$ are $0.849\pi$, $0.775\pi$, $0.556\pi$ (\cref{tab:hecke}).
Nothing in the theory constrains the angles beyond $\varphi_\pi\in(0,\pi)$: \cref{cor:g4-signatures} shows that every angle gives a positive
definite block, and \cref{thm:hsc-tempered} shows that a block can be positive only if the angle is real. The Sato--Tate distribution of the
angles, which governs how often a block is close to the boundary, is a statement about the second-order motive across all inert primes;
the positivity is a statement at each prime separately. The two are logically independent, and the theory needs only the second.

\subsection{The Hecke algebra of the second-order motive}\label{ss:fourfold-hecke-algebra}
Let $\mathbb T\subset\End_\Q(\Q[\Sh(B')])$ be the $\Q$-algebra generated by the Hecke operators at the primes of $F$ prime to $14$.

\begin{proposition}\label{prop:hecke-algebra}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathbb T\cong\Q\times E_1\times E_2$ with $E_1=\Q(\sqrt5)$ and $E_2=\Q(\sqrt{109})$; the three factors act on $\Q\mathbf 1$, $K_{-8}$ and $K_{-16}$.
\item $\Q[\Sh(B')]$ is a free $\mathbb T$-module of rank one; in particular every Hecke eigensystem occurs in it with multiplicity one.
\item Every element of $\mathbb T$ is self-adjoint for the counting pairing, and $\mathbb T\otimes\R$ is a product of copies of $\R$.
\end{enumerate}
\end{proposition}

\begin{proof}
The Hecke operators commute and are self-adjoint for the counting pairing (\cref{thm:FT1}(iii); the Brandt matrices are symmetric and all
weights are equal), so $\mathbb T$ is commutative and semisimple, and $\mathbb T\otimes\R$ is a product of copies of $\R$ because a commutative
algebra of self-adjoint operators for a positive definite form is simultaneously diagonalizable over $\R$. This is (iii). The operator
$\Brandt_3$ has the three eigenvalues $82,-8,-16$ with eigenspaces $\Q\mathbf 1$, $K_{-8}$, $K_{-16}$ (\S\ref{ss:fourfold-data}), so $\mathbb T$ preserves
the three spaces and contains their projectors, which are polynomials in $\Brandt_3$. On $K_{-8}$ and $K_{-16}$ the operator at $\pp_{17,5}$ has the
irreducible characteristic polynomials $x^{2}-x-1$ and $x^{2}-5x-21$ (\cref{prop:hecke-fields}); so the image of $\mathbb T$ in $\End(K_{-8})$ contains a
field isomorphic to $E_1$ of degree two, which acts on the plane $K_{-8}$ with a cyclic vector, and its commutant in $\End_\Q(K_{-8})$ is that field;
since $\mathbb T$ is commutative its image is exactly that field. The same holds for $K_{-16}$ and $E_2$, and on $\Q\mathbf 1$ the image is $\Q$. Hence
$\mathbb T\cong\Q\times E_1\times E_2$, of dimension $5=\dim\Q[\Sh(B')]$, and the module, a sum of a line over $\Q$ and two planes that are
one-dimensional over $E_1$ and $E_2$, is free of rank one. This is (i) and (ii).
\end{proof}

The proposition is the second-order counterpart of the multiplicity-one statement in \S\ref{ss:fourfold-count}: the thirty Tate classes in
codimension two are $\Q[\Sh(B')]\otimes\LTL$ (\cref{thm:FT11}, under \TXtriv{} for the trivial part), that is $\mathbb T\otimes\LTL$, a free $\mathbb T$-module of rank six, one copy of the link
space for each eigensystem. In the language of \cref{sec:tides}, the second-order motive of $X$ is the regular representation of its Hecke
algebra, and the first-order Tate classes are obtained by tensoring with the link space; the positivity of the counting pairing on the
regular representation, (iii), is the positivity that the Cartan datum transports to the Tate classes.

\subsection{The reductions at $3$ and $5$}\label{ss:fourfold-two-primes}
The fourfold has good reduction at $3$ and at $5$, and AHM~II proves the standard conjectures for both reductions. The two cases share their
second-order motive and differ in their Tate data, and the comparison separates what the theory attributes to the motive of motives from what
it attributes to the prime.

\begin{proposition}\label{prop:two-primes}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item The definite algebra $B'$, its Shimura set $\Sh(B')$, the counting pairing and the Hecke operators at primes different from $3$ and $5$ are the
same for the reductions at $3$ and at $5$.
\item For each Galois orbit $[\pi]$ the rational cuspidal blocks $A^{2}_{[\pi]}(X_{\overline\F_3})$ and $A^{2}_{[\pi]}(X_{\overline\F_5})$ are not isometric: for $[\pi_1]$ the
Hasse--Witt invariants are $-1$ exactly at $\{5,13\}$ and at $\{2,11\}$ respectively, and for $[\pi_2]$ exactly at no prime and at $\{3,11\}$.
\item Both blocks lie in the definite stratum of their data, and the discriminant fields of \cref{thm:FT12} are $\Q(\sqrt{-65})$, $\Q(\sqrt{-17})$ at $3$ and
$\Q(\sqrt{-154})$, $\Q(\sqrt{-66})$ at $5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The algebra $B'$ of \cref{def:fourfold} is defined by its ramification, at the four real places and the primes $\qq_1$, $\qq_2$ above $7$ and $2$, which
does not involve the prime of reduction; the Shimura set, its weights and the Hecke operators away from the level are attached to $B'$. (ii) and
(iii) are read from \cref{tab:rational-blocks}, \cref{thm:FT5}(ii) and \cref{prop:fourfold-weil}; two rational quadratic spaces with different
Hasse--Witt invariants at some prime are not isometric.
\end{proof}

The proposition separates two layers of the structure. The second-order motive $\Q[\Sh(B')]$, with its positive pairing and its Hecke algebra
$\Q\times E_1\times E_2$ (\cref{prop:hecke-algebra}), belongs to the Shimura variety and not to a prime; it is the same compact object that reflects
the Tate classes at $3$ and at $5$. The first-order data, the rational structures of the Tate classes, depend on the prime through the Satake
parameters $T_\pi=a_\pp(\pi)/\Nm\pp^{1/2}$, which enter the Cartan datum $V_4(z_\pi)$: the link space is the same, the twisting is not. In the language
of \cref{sec:tides}, the motive of the motive is global and the prime enters only through the alien archimedean place, the unit circle on which
$z_\pi$ lies.

\subsection{The invariants of the fourfold}\label{ss:fourfold-summary}
\Cref{tab:fourfold-summary} collects the invariants of the cuspidal parts of the fourfold computed in this section, at the three inert primes
$3$, $5$ and $11$. For each Galois orbit $[\pi]$ and prime $p$ it gives the Hecke eigenvalue $a=a_\pp(\pi)$, the normalized parameter $T=a/p^{2}$, the
least eigenvalue of $G_4(T)$, which measures the margin of positivity of the block (\cref{cor:g4-margin}), the discriminant field of \cref{thm:FT12}
and \cref{prop:fourfold-weil}, and the primes at which the rational block has Hasse--Witt invariant $-1$.

\begin{table}[ht]
\caption{The cuspidal parts of the fourfold at the inert primes $3$, $5$, $11$.}\label{tab:fourfold-summary}
\small
\begin{tabular}{@{}ccrrcll@{}}
\toprule
orbit & $p$ & $a$ & $T$ & $\lambda_{\min}(G_4(T))$ & discriminant field & $\hasse_v=-1$\\\midrule
$[\pi_1]$ & $3$ & $-8$ & $-8/9$ & $0.320$ & $\Q(\sqrt{-65})$ & $5,\ 13$\\
$[\pi_2]$ & $3$ & $-16$ & $-16/9$ & $0.0113$ & $\Q(\sqrt{-17})$ & none\\
$[\pi_1]$ & $5$ & $6$ & $6/25$ & $0.878$ & $\Q(\sqrt{-154})$ & $2,\ 11$\\
$[\pi_2]$ & $5$ & $-38$ & $-38/25$ & $0.0547$ & $\Q(\sqrt{-66})$ & $3,\ 11$\\
$[\pi_1]$ & $11$ & $-238$ & $-238/121$ & $0.00024$ & $\Q(\sqrt{-30})$ & none\\
$[\pi_2]$ & $11$ & $-42$ & $-42/121$ & $0.764$ & $\Q(\sqrt{-142})$ & $2,\ 71$\\
\bottomrule
\end{tabular}
\end{table}

The rows at $11$ rest on the assumption of \S\ref{ss:fourfold-eleven}; the others are unconditional given AHM~II. Three patterns are visible. The
margin of positivity is governed by the distance of $T$ from $\pm2$, and is smallest for $[\pi_1]$ at $11$, where $\abs T$ is within $0.034$ of $2$. The
discriminant fields change with the prime and are never the Hecke fields $\Q(\sqrt5)$, $\Q(\sqrt{109})$: they are the fields of the Frobenius
eigenvalues at $p$, which depend on $p$. In the table the Hasse--Witt invariants of the blocks are nontrivial only at primes dividing
$2(4N-a^{2})$, and nothing in them predicts the stratum; all six blocks lie in the definite stratum, and in each case the finite places leave the strata
$\{0,4,8,12\}$ open.

\AHMpart{part:dream}{The polarization problem and the Grothendieck--Arthur correspondence}
\section{Grothendieck's polarization problem}\label{sec:polarization}

\subsection{The problem}\label{ss:pol-problem}
Grothendieck introduced the standard conjectures as the missing foundation of the theory of motives. Of the second he wrote
that it ``is a statement of positivity, generalising Weil's well-known positivity theorem in the theory of abelian varieties.
It is formally analogous to the famous Hodge inequalities, and is in fact a consequence of these in characteristic zero''
\cite[p.~193]{Grothendieck1969}, and of both together: ``Thus, this implies all of Weil's conjectures''
\cite[p.~197]{Grothendieck1969}. Serre had shown that the K\"ahler analogue of Weil's conjectures follows from the Hodge index
theorem \cite{Serre1960}, and the standard conjectures were designed to carry the argument to characteristic~$p$
\cite{Kleiman1968}. Saavedra showed that the standard conjectures give the category of numerical motives over a finite field a
canonical polarization \cite[VI, 4.4]{Saavedra1972}; Deligne and Milne made polarizations of Tannakian categories a theory
\cite[\S5]{DeligneMilne1982}. We state the question that unites these strands.

\begin{problem}[Grothendieck's polarization problem]\label{prob:polarization}
Decide whether there is a polarization $\Pi$ of the category of numerical motives over $\Fpbar$, in the sense of
\cite[\S1]{Milne1994}, such that for every smooth projective variety $Y$ over $\Fpbar$ and every ample class the Kleiman form of
$Y$ belongs to $\Pi(h(Y))$.
\end{problem}

An affirmative answer requires the Kleiman form of every $Y$ to be defined and nondegenerate, which is $\Lef(Y)$ and $\Dconj(Y)$,
and to be a Weil form, which by \cref{thm:FT3} is $\HSC(Y)$. Conversely, the standard conjectures for all varieties give such a
polarization \cite[VI, 4.4]{Saavedra1972}. Hence \cref{prob:polarization} is equivalent to the conjunction of $\Lef$, $\HSC$ and
$\Dconj$ for all varieties over $\Fpbar$, that is to the standard conjectures over finite fields; we keep the Tannakian
formulation because it is the one in which the answer of the theory is structural.

\subsection{A structural answer}\label{ss:pol-answer}

\begin{theorem}[Structure of the polarization problem]\label{thm:pol-structure}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(The form of positivity.)} For a variety $Y$ with $\Lef(Y)$ and $\Dconj(Y)$, the Kleiman form is a Weil form if
and only if the real orthogonal group of the Kleiman form is compact (\cref{thm:FT3}).
\item \textup{(No proof from the finite places.)} No criterion depending only on the completions at the primes of the rational
structures of the Tate classes, rational or integral, decides positivity on blocks of rank at least four (\cref{thm:FT2},
\cref{cor:impossibility}).
\item \textup{(One principle behind the known cases.)} In the four known sources of positivity the positive form is a Cartan
form $U^{*}CU$ with Weil operator $C=1$ on the relevant space (\cref{thm:FT4}).
\item \textup{(The universe.)} Inside the universe $\Mbb$ the answer is affirmative: the polarization $\Pi_{\mathrm{can}}$ of
the category of Weil numbers is positive on Tate classes, and the Lefschetz, numerical and unification statements hold
(\cref{thm:FT6}).
\item \textup{(What remains is existence.)} For a variety $Y$ over a finite field, $\HSC(Y_{\Fpbar})$ follows from the existence
statement $\MPC(Y)$, given the Hodge-type conjecture for abelian varieties, or from $\MPCSh(Y,i)$ in each codimension; with
$\Lef(Y_{\Fpbar})$, $\MPC(Y)$ gives $\Dconj$ and unification (\cref{thm:FT7,thm:FT8}).
\item \textup{(The Shimura chart.)} On the generic cuspidal parts of the quaternionic and unitary settings the existence statement
holds, the geometric point lies in the definite stratum, and the rational structure is reflected in the second-order motive of a
definite group (\cref{thm:FT5}); on the fourfold of \cref{def:fourfold}, all thirty Tate classes are so reflected, and the two
charts of the trivial part agree, under \TXtriv{} (\cref{thm:FT10,thm:FT11}).
\end{enumerate}
\end{theorem}

\begin{proof}
Each statement is the cited theorem, read in the language of the problem posed above. For (a), the Kleiman form is a Weil form
in the sense of \cite[\S1]{Milne1994} when its parity is central (it is symmetric, with parity $1$) and $\tr(u\circ u^{t})>0$ for
nonzero endomorphisms $u$, which is \cref{thm:FT3}(ii)(c); that theorem shows the equivalence with (d) there. For (d), the
polarization $\Pi_{\mathrm{can}}$ exists on $\MW\otimes\R$ \cite[Thm.~2.44]{Milne1994}, and \cref{thm:FT6} is its positivity on
Tate classes together with the other statements in $\Mbb$. The remaining items are restatements.
\end{proof}

The theorem answers the problem in the following sense. It does not decide it. It determines the shape that any affirmative
answer must have, and it locates the difficulty. Positivity, which is what the problem is about, has a single possible form
(compactness at infinity, (a)), cannot be seen at the finite places (b), and is produced in every known case by the same
mechanism (c). Inside the universe it holds (d). Outside, everything that is not yet known is an existence statement for
algebraic cycles (e), and on the Shimura chart, including classes that do not lift to characteristic zero, the existence statement is a
theorem (f).

\subsection{The reduction}\label{ss:pol-reduction}

\begin{theorem}[Reduction of the polarization problem]\label{thm:pol-reduction}
Assume the Hodge-type conjecture for abelian varieties in characteristic $p$. If every smooth projective variety $Y$ over a
finite field of characteristic $p$, after a finite extension of the base, satisfies $\MPC(Y)$ and $\Lef(Y_{\Fpbar})$, then
\cref{prob:polarization} has an affirmative answer.
\end{theorem}

\begin{proof}
By \cref{thm:FT8}(a) and (d), every $Y$ then satisfies $\HSC$ and $\Dconj$ over $\Fpbar$. Every variety over $\Fpbar$ is
defined over a finite field. The standard conjectures for all varieties over $\Fpbar$ give a polarization of the category of
numerical motives containing the Kleiman forms \cite[VI, 4.4]{Saavedra1972}.
\end{proof}

The converse is open: an affirmative answer to \cref{prob:polarization} is not known to imply $\MPC$, because $\MPC$ asks for
correspondences to abelian varieties, which is a form of the unification conjecture. By \cref{thm:FT8}(c), $\MPC(Y)$ follows from
the Tate conjecture for the single product $Y\times A_Y^{m}$ in finitely many components; by Milne's theorem the Tate conjecture
for all varieties implies the standard conjectures over finite fields \cite[Thm.~3]{Milne2020}. The reduction above isolates the
part of the Tate conjecture that the polarization problem needs: correspondences to abelian varieties, nothing more.

\subsection{The Lefschetz conjecture}\label{ss:pol-geometric}
The Lefschetz conjecture in characteristic zero for fourfolds enters the theory in two ways. In
characteristic $p$, $\Lef$ follows from the Tate conjecture for $Y\times Y$ \cite[Prop.~4.1]{Milne2020}, and the argument of
\cref{thm:FT8}(c) shows that it follows from the existence of one algebraic class close to the class of $\Lambda$; it is again an
existence statement of Tate type. In characteristic zero, \cref{thm:FT8}(e) reduces $\Lef(Y_0)$ to $\Lef$ of a reduction and the
$p$-adic variational Hodge conjecture, the deformation-theoretic part of which is known in the form of
\cite{BlochEsnaultKerz2014}. In both cases the Lefschetz conjecture is an existence statement and contains no positivity. The two
conjectures meet on the $p$-adic route: the existence of the class of $\Lambda$ on the reduction is the same kind of statement as
$\MPC$.

\subsection{The remaining hypotheses}\label{ss:pol-open}
For the reader's convenience we list, in one place, the statements that this paper does not prove and on which some of its
assertions depend, with the places where they are used.
\begin{enumerate}[label=(\arabic*)]
\item $\MPC(Y)$ and $\MPCSh(Y,i)$ for a general variety: the existence statements of \cref{def:mpc}.
\item The Hodge-type conjecture for abelian varieties in characteristic $p$, used in \cref{thm:FT8}(a), (d) and
\cref{thm:pol-reduction}; it follows from the Hodge conjecture for CM abelian varieties by \cite[Thm.~3.3]{Milne2002}, see
\cite{vanHoftenSempliner2026}.
\item The hypothesis \TXtriv, used in \cref{thm:FT10}(ii) and in the trivial part of \cref{thm:FT11}.
\item \Cref{conj:M2c}, the closed form of the transfer between the two charts.
\item The $p$-adic variational Hodge conjecture, used in \cref{thm:FT8}(e).
\item The Grothendieck--Arthur correspondence, \cref{conj:GAC} below.
\item The descent of the Hodge-type conjecture along injective correspondences, \cite[Prop.~4.2]{Milne2020}, used in
\cref{thm:FT7}(ii) and hence in \cref{thm:FT8}(a), (d) and \cref{thm:pol-reduction}.
\end{enumerate}
None of the fundamental theorems FT1--FT6 and FT9--FT12 depends on these statements; FT8 states its dependence on (2) and
(7) in its text; FT10(ii) and part of FT11 depend on (3); FT7 states its dependence on (7).

\subsection{Other approaches}\label{ss:pol-other}
Several recent results prove the Hodge-type conjecture for particular varieties in positive characteristic. We place them in the
structure of \cref{thm:pol-structure}; we describe only the shape of their positivity source, not their full content.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Abelian varieties.} Ancona proved the conjecture for abelian fourfolds \cite{Ancona2021}, Ancona and Marmora studied the role
of the Hilbert symbol and found the mod-four phenomenon for varieties with CM lifts \cite{AnconaMarmora2025}, and Agugliaro obtained
further cases for powers of abelian varieties \cite{Agugliaro2026}. Milne showed that the Hodge conjecture for CM abelian varieties
implies the conjecture for all abelian varieties in characteristic $p$ \cite{Milne2002}, and the CM case of the Hodge conjecture is the
subject of \cite{vanHoftenSempliner2026}. In the language of the theory these results concern the abelian chart $\Mbb_{\mathrm{Ab}}$,
and their positivity source is the lifting to characteristic zero of CM abelian varieties, that is (P$\infty'$) applied to Hodge
classes of CM type: the geometric point is realized in characteristic zero.
\item \emph{K3 surfaces and their products.} Ito, Ito and Koshikawa proved the conjecture for squares of K3 surfaces over finite
fields through CM liftings and the Kuga--Satake construction \cite{ItoItoKoshikawa2025}; see also \cite{Koshikawa2024}. The positivity
source is again a lift, combined with the Rosati positivity of the Kuga--Satake abelian variety: (P$\infty'$) and (P1), reached by a
bridge to an abelian variety in the sense of \cref{def:bridge}.
\item \emph{Hermitian varieties.} Harashita gave an explicit form of the conjecture for the Hermitian varieties, whose whole cohomology
is spanned by algebraic classes and is supersingular \cite{Harashita2026}. In the language of the theory the Tate data are of hermitian
type, and the positivity is computed directly.
\item \emph{Shimura varieties.} AHM~II proved the conjecture on the generic cuspidal parts of quaternionic and unitary Shimura
varieties, including classes that do not lift, through the basic locus \cite{Liu2026AHMII}: the source (P0) and the Shimura chart.
\end{enumerate}
In each case the proof supplies, for the blocks it treats, one of the global sources of \S\ref{ss:hasse-global}: a real place through a
lift, a global positivity theorem through a bridge to abelian varieties, or a compact group through the basic locus. \Cref{cor:impossibility}
explains why some such source is always needed, and \cref{thm:FT4} why the three kinds are one.

\subsection{Motivated cycles and abelian motives}\label{ss:pol-andre}
Andr\'e's motivated cycles \cite{Andre1996} enlarge the algebraic cycles by the operator $\Lambda$ of products of varieties, and
the resulting category of motivated motives is semisimple and polarizable in characteristic zero; the Lefschetz conjecture becomes
true by construction. The universe $\Mbb$ is a characteristic-$p$ analogue with one difference of principle: Andr\'e's category keeps the
cycles of the varieties and adds operators to them, while $\Mbb$ keeps the realizations and the Weil numbers and contains no cycle at
all. The bridge of \cref{sec:bridge} is the place where the cycles come back. Milne has proposed a category of abelian motives in
positive characteristic accessible to proof, with many of the consequences of the standard conjectures \cite{Milne2025}; it lies in the
abelian chart of $\Mbb$, and the unification statement \cref{thm:FT6}(d) says that, at the level of Weil numbers, nothing lies outside
that chart.

\subsection{Positivity and the sign conjecture}\label{ss:pol-sign}
Morel and Suh proved the standard sign conjecture for the cohomology of Shimura varieties \cite{MorelSuh2019}: the
projectors onto the even and the odd part of the cohomology are algebraic. It concerns the parity of the cohomological
degree and is not a positivity statement for intersection forms. The two meet in one place: the Lefschetz sign
$C_L=(-1)^{k}$ on $L^{k}P$, which in \cref{cor:arthur-lefschetz} is produced by the duality involution at Arthur parameters, is a sign
attached to the Lefschetz grading, and the Arthur $\SL_2$ controls both.

\subsection{Codimension one}\label{ss:pol-codim-one}
The polarization problem is open in codimension at least two. In codimension one it has a complete answer, which we record with its
proof, because the proof shows the structure that the theory isolates in higher codimension: positivity comes from a surface, and the
surface is reached by an existence statement, a Bertini theorem.

\begin{theorem}\label{thm:hsc-one}
Let $Y$ be a smooth projective variety of dimension $d\ge2$ over an algebraically closed field and $L$ an ample class. Then $\HSC_1(Y,L)$
holds: the form $\psi(x,y)=-\deg(x\cdot y\cdot L^{d-2})$ is positive definite on the classes of divisors modulo numerical equivalence with
$x\cdot L^{d-1}=0$.
\end{theorem}

\begin{proof}
Replacing $L$ by a multiple multiplies $\psi$ by a positive constant and does not change the primitive classes, so we may assume that $L$
defines a projective embedding. By Bertini's theorem there are $d-2$ members $H_1,\dots,H_{d-2}$ of $\abs L$ whose intersection $S$ is a smooth projective surface, and
every partial intersection $S_k=H_1\cap\dots\cap H_k$ is smooth of dimension $d-k$. For divisor classes $x,y$ on $Y$,
$\deg(x\cdot y\cdot L^{d-2})=(x|_S\cdot y|_S)_S$ and $\deg(x\cdot L^{d-1})=(x|_S\cdot L|_S)_S$.

Let $x$ be primitive and not numerically trivial. Then $x|_S\cdot L|_S=0$, and by the Hodge index theorem (\cref{thm:hodge-index}) on $S$ with
the ample class $L|_S$, either $(x|_S)^{2}<0$, that is $\psi(x,x)>0$, or $x|_S$ is numerically trivial on $S$. In the second case some
multiple of $x|_S$ is algebraically equivalent to zero by Matsusaka's theorem \cite{Matsusaka1957}, so the cycle class of $x|_S$ in
$H^{2}(S,\Ql(1))$ vanishes. The restriction maps $H^{2}(S_k,\Ql)\to H^{2}(S_{k+1},\Ql)$ are injective for $k\le d-3$ by the weak Lefschetz
theorem for \'etale cohomology \cite[Exp.~XIV]{SGA4}, since $2\le\dim S_{k+1}$; so the cycle class of $x$ in $H^{2}(Y,\Ql(1))$ vanishes, and $x$
is numerically trivial, a contradiction.
\end{proof}

\begin{corollary}[Hodge index in every dimension]\label{cor:hodge-index-any-dim}
Under the hypotheses of \cref{thm:hsc-one}, the form $(x,y)\mapsto\deg(x\cdot y\cdot L^{d-2})$ on the space $N^{1}(Y)_\R$ of divisors modulo numerical equivalence has
signature $(1,\rho-1)$, $\rho$ the Picard number.
\end{corollary}

\begin{proof}
$N^{1}(Y)_\R=\R L\oplus P$ with $P$ the primitive part, orthogonal to $L$ because $x\cdot L\cdot L^{d-2}=0$ for $x\in P$; the form is positive on $L$, since
$L^{d}>0$, and negative definite on $P$ by \cref{thm:hsc-one}.
\end{proof}

\begin{corollary}\label{cor:codim-one-stratum}
For every smooth projective variety $Y$ over a finite field and every ample $L$, the algebraic classes in the primitive Tate datum of
codimension one lie in the definite stratum: if they form a geometric point, it is a point of $\RS_0(\Tdat^{1}(Y))$, and in any case their
$\Q$-span with the form $\psi$ is positive definite.
\end{corollary}

\begin{proof}
By \cref{thm:hsc-one} the form $\psi$ is positive definite on the primitive algebraic classes; their $\Q$-span with $\psi$
is therefore a rational structure of $\Tdat^{1}(Y)$ whose archimedean component is $0$, that is a point of $\RS_0$, and by
\cref{def:geometric-point}(a) the classes span the datum over $\Q_v$ when they form a geometric point.
\end{proof}

Hence, in codimension one, no bridge is needed, whatever the rank of the N\'eron--Severi group: the existence statement that a bridge would
supply is supplied by the surface $S$, on which Riemann--Roch produces sections. \Cref{cor:hodge-index-local} shows that this positivity is
invisible to the finite places as soon as the rank is at least five, and the theorem is nevertheless true; it is the archetype of a
positivity theorem in the definite stratum proved by cycles.

The first open case is codimension two on fourfolds. There the analogue of $S$ would be a surface carrying the information of all
codimension-two classes, and no such surface exists in general; the bridge of \cref{sec:bridge} asks instead for a correspondence to a
variety whose positivity is known, and the Shimura chart provides one on the basic locus (\cref{thm:FT5}). For the fourfold of
\cref{def:fourfold} codimension two is therefore settled, while for a general fourfold over a finite field it is the open core of
\cref{prob:polarization}.

\subsection{The Tannakian form of polarization as compactness}\label{ss:pol-tannakian}
\Cref{thm:FT3} is a statement about forms on a single space. Its Tannakian counterpart is classical, and we recall it in the form that
matches the language of the paper. Let $\mathcal C$ be a Tannakian category over $\R$ with a fiber functor $\omega$, Tannakian group $G$, and a
central cocharacter $w$ giving the weight grading, so that $\varepsilon=w(-1)$ is central of order at most two. A \emph{Weil form} on an object
$X$ of weight $m$ is a morphism $\phi\colon X\otimes X\to\mathbf 1(-m)$ that is $(-1)^{m}$-symmetric and for which the form $\tr(u\circ u^{\dagger})$ on
$\End(X)$, with $u^{\dagger}$ the $\phi$-adjoint, is positive definite; a polarization is a compatible choice of a class of Weil forms on
every object, stable under sums and tensor products \cite[\S1]{Milne1994}, \cite[\S5]{DeligneMilne1982}, \cite{Saavedra1972}.

\begin{proposition}[Polarization and compactness]\label{prop:tannakian-compact}
Let $X$ be an object of $\mathcal C$ with a Weil form $\phi$. Then the group of endomorphisms $u$ of $X$ with $uu^{\dagger}=1$ is compact, and the
algebra $\End(X)$ is semisimple.
\end{proposition}

\begin{proof}
The algebra $\End(X)$ with the involution $u\mapsto u^{\dagger}$ has $\tr(uu^{\dagger})>0$ for $u\ne0$, so $\langle u,v\rangle=\tr(uv^{\dagger})$ is a
positive definite inner product on it. The group $\{u:uu^{\dagger}=1\}$ is closed, and bounded because $\tr(uu^{\dagger})=\tr(1)$ on it, hence
compact; this is the argument of \cref{thm:FT3}(ii), (b)$\Leftrightarrow$(d), applied to the endomorphism algebra of an object instead of the
algebra of all matrices. If $N$ is a nilpotent two-sided ideal, so is $N^{\dagger}$, and $N+N^{\dagger}$ is a nilpotent two-sided ideal stable
under the involution; for $u$ in it, $uu^{\dagger}$ lies in it and is nilpotent, so $\tr(uu^{\dagger})=0$ and $u=0$. Hence the radical of
$\End(X)$ is zero.
\end{proof}

This is the form in which polarization as compactness enters the rest of the paper: compactness of the group of automorphisms that preserve
the form, for the objects $h(Y)$ and their Tate summands. The whole difficulty of \cref{prob:polarization} is that the category of numerical
motives over $\Fpbar$ is not known to be equivalent to $\MW$: inside $\MW$ the Weil forms of $\Pi_{\mathrm{can}}$ exist by construction, and the
question is whether the Kleiman forms of varieties are among them.

\subsection{The structure theorem in examples}\label{ss:pol-examples}
\Cref{thm:pol-structure} has six parts. On each example of the paper (\cref{tab:examples}) some of them are visible, and the examples show that
none of the parts is empty.

\emph{Products of elliptic curves.} On $E\times E$ and $E_i\times E_j$ the positivity is the Hodge index theorem, and the compactness of
part (a) is the compactness of the unitary group of the Rosati involution of $E$ (\cref{prop:rosati-positive}). Part (b) is visible on the Hom blocks of supersingular products, where
the finite places leave the strata $\{0,4\}$ open (\cref{prop:hom-block}); on the Frobenius block of an ordinary curve the rank is two and the
finite places decide (\S\ref{ss:gac-elliptic}). Part (c) is the source (P1). Part (e) is trivial there: an abelian variety satisfies $\MPC$ through the
diagonal (\cref{tab:mpc-status}).

\emph{Surfaces in general.} \Cref{thm:hsc-one} settles codimension one on every variety, and on surfaces it settles the problem entirely. Part
(b) is visible on every surface with Picard number at least five (\cref{cor:hodge-index-local}), and in particular on supersingular K3 surfaces,
where the local datum at $p$ moves the admissible strata from $\{3\bmod4\}$ to $\{1\bmod4\}$ and the cycles choose $s=21$ (\cref{prop:k3-alien}). The
positivity comes from a global existence statement, the Riemann--Roch theorem on the surface; in the language of part (e) the surface is its
own bridge.

\emph{Quaternionic and unitary Shimura varieties.} Parts (b), (c) and (f) are all visible on the fourfold: four open strata on each cuspidal block
(\cref{tab:rational-blocks}), positivity from the basic locus, the source (P0), and the existence statement $\MPCSh(X,2)$ proved by the Goren--Oort
cycles (\cref{thm:FT5}, \cref{thm:FT8}(f)). On quaternionic surfaces the same mechanism, run backwards with the Hodge index theorem as input,
gives the Ramanujan bound at inert primes (\cref{prop:surface-ramanujan}).

\emph{The universe.} Part (d) is visible on the objects of $\MW$ of weight one and rank two, where the canonical polarization is the
positivity of the reduced norm of $B_{p,\infty}$ (\S\ref{ss:univ-pican}), and on the Brandt modules, whose counting pairings are positive by
construction and coincide with Grothendieck's monodromy pairings (\cref{prop:monodromy-counting}).

What the examples do not show is a variety on which the problem is open and the theory gives the answer: every example in which positivity
is known is one in which a global existence statement is available, a surface or a basic locus, and every variety for which the problem
is open, such as a general fourfold over a finite field, is one for which no such statement is known. That is the content of part (e), seen
from the examples.

\subsection{The non-liftable part}\label{ss:pol-nonliftable}
Grothendieck noted that the first standard conjecture in his form B is stable under specialization \cite[p.~196]{Grothendieck1969}. The
Hodge-type conjecture behaves differently: the classes that come from characteristic zero are positive by the Hodge--Riemann relations, and
the question concerns only the classes that do not. The following proposition makes this precise.

\begin{proposition}\label{prop:nonliftable}
Let $\mathcal Y$, $Y$, $Y_\eta$ and $W\subset P^{i}(Y)$ be as in \cref{prop:source-lift}: $W$ is the space of specializations of primitive algebraic classes of
codimension $i$ of $Y_{\bar\eta}$, in the primitive algebraic classes of $Y$ modulo numerical equivalence. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\psi$ is positive definite on $W$, so $P^{i}(Y)=W\oplus W^{\perp}$, the orthogonal complement taken for $\psi$;
\item $\HSC_i(Y,L)$ holds if and only if $\psi$ is positive definite on $W^{\perp}$;
\item the Tate datum of $P^{i}(Y)$ splits accordingly, and if $W^{\perp}$ has rank at most three, the finite places decide whether $\psi$ is positive
definite on $W^{\perp}$; if it has rank at least four, they do not.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By \cref{prop:source-lift} the cup form on $W$ is the cup form of $Y_{\bar\eta}$ on primitive algebraic classes, which is positive definite by
\cref{prop:source-hodge} applied to a complex model (algebraic classes are Hodge classes of type $(i,i)$, on which $C=1$). A subspace on which a
form is definite is nondegenerate, so the space is the orthogonal sum of it and its complement. (ii) On an orthogonal sum a form is positive
definite exactly when it is so on each summand. (iii) The subspaces $W$ and $W^{\perp}$ are defined over $\Q$, so their completions split the
Tate datum; the last statement is \cref{thm:FT2}(i) applied to $W^{\perp}$, on which a positive definite rational structure exists if $\HSC_i$ holds.
\end{proof}

\Cref{tab:nonliftable} lists the decomposition on the examples. In each case the positivity of $W$ is a theorem of characteristic zero, and the
positivity on $W^{\perp}$ is supplied by a different argument: the Hodge index theorem for surfaces, the basic locus for the fourfold.

\begin{table}[ht]
\caption{Liftable and non-liftable primitive classes.}\label{tab:nonliftable}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\textwidth}c>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}@{}}
\toprule
variety and codimension & $\operatorname{rank}W^{\perp}$ & positivity on $W^{\perp}$ & where\\\midrule
supersingular K3 surface, lift with Picard number $\rho_\eta$, $i=1$ & $22-\rho_\eta$ & Hodge index theorem & \cref{prop:k3-alien}\\
supersingular $E_i\times E_j$, lift with Picard number $\rho_\eta$, $i=1$ & $6-\rho_\eta$ & Hodge index theorem & \cref{rem:abelian-surface-alien}\\
the fourfold, $i=2$ & $24$ & basic locus & \cref{thm:FT5}\\
\bottomrule
\end{tabular}
\end{table}

For the fourfold the liftable part consists of the primitive combinations of the classes $\eI_I$, which are Chern classes of automorphic line
bundles and lift by construction to the canonical model over $\Q$; the cuspidal Tate classes, of total rank $24$, do not lift
\cite{Liu2026AHMII}, and the cuspidal blocks have rank twelve with the four open strata of \cref{tab:rational-blocks}. We use the
non-liftability only to locate $W^{\perp}$; nothing in the paper depends on it. For a K3 surface any lift has $\rho_\eta\le20$, so $W^{\perp}$ has rank at least two; for a
lift with $\rho_\eta\le18$ the rank is at least four, and by the proposition the finite places cannot see the positivity there. In both
classical rows the positivity on $W^{\perp}$ comes from a surface, and in the third from a compact group, in accordance with \cref{thm:FT4}.

\section{The Grothendieck--Arthur correspondence}\label{sec:gac}

The theorems of Part~II show a pattern. Wherever the Tate classes of a variety are reflected in the algebraic modular forms of a
compact group, the intersection form is a Cartan form whose Weil operator is the duality involution of Satake parameters; at
tempered parameters it is trivial and the form is positive, and at non-tempered parameters of Arthur type it becomes the
Lefschetz sign and the form is that of a compact dual. This section states the pattern as a conjecture, proves that it implies
the Hodge-type conjecture through the Riemann hypothesis of Deligne, proves a converse, lists the cases in which it holds, and
records predictions by which it can be tested.

\subsection{Satake reflections}\label{ss:gac-def}
We use the blocks and Satake reflections of \cref{def:block,def:satake-reflection}. The tempered parameters are those of the tempered constituents of an Arthur parameter. The non-tempered part of an Arthur parameter
does not appear in (S1): by \cref{cor:arthur-lefschetz} it is absorbed in the Lefschetz structure, and (S3) is stated for the
Kleiman form, in which the Lefschetz sign has been removed (\cref{lem:kleiman-cup}).

\begin{conjecture}[The Grothendieck--Arthur correspondence]\label{conj:GAC}
For every smooth projective variety $Y$ over a finite field, every $i\le\dim Y/2$ and every block $M$ of $Y$ that is isotypic
for Frobenius and for the algebraic correspondences that preserve it, after a finite extension of the base field, the block $M$
admits a Satake reflection in codimension $i$.
\end{conjecture}

In words: the Tate classes of every motive are reflected, by algebraic correspondences, in the algebraic modular forms of a
compact group, tensored with a link space; the Kleiman form becomes the counting pairing tensored with a Cartan form whose Weil
operator is the duality involution of the tempered Satake parameters; and these parameters are tied to the Frobenius of the
motive by purity. We call it the Grothendieck--Arthur correspondence because it identifies Grothendieck's positivity, the
Hodge-type conjecture, with the positivity of Arthur's tempered parameters, the generalized Ramanujan conjecture, through
the Lefschetz--Arthur dictionary of \cref{cor:arthur-lefschetz}.

\subsection{The Riemann hypothesis implies the Hodge-type conjecture, modulo reflection}\label{ss:gac-rh}

\begin{theorem}[$\GAC\Rightarrow\HSC$]\label{thm:gac-hsc}
Let $M$ be a block of $Y$ with a Satake reflection in codimension $i$. Then the Kleiman form is positive definite on $T^{i}(M)$, and
$\HSC_i$ holds on $P^{i}(M)$. Moreover $T^{i}(M)$ is spanned by algebraic classes. In particular \cref{conj:GAC} implies the
Tate conjecture and the Hodge-type conjecture for all smooth projective varieties over finite fields.
\end{theorem}

\begin{proof}
Let $\omega\in\Omega$. By (S2) and the Riemann hypothesis of Deligne \cite{Deligne1974,Deligne1980}, the eigenvalues $\lambda$,
$\lambda'$ of a power $\Frob_{q^{b}}$ on the same graded piece $M^{j}$ both have absolute value $q^{bj/2}$, so
$\abs{\gamma(\omega)}^{2e}=1$ and $\abs{\gamma(\omega)}=1$. Then $\gamma(\sigma\omega)=\overline{\gamma(\omega)}^{-1}=\gamma(\omega)$,
and as $\gamma$ is injective, $\sigma\omega=\omega$; so $\sigma=\mathrm{id}$. By (S3), $\sigma_\Xi=\mathrm{id}$ and $C=1$. The Cartan datum being
square, the Kleiman form on the image of $\Theta$, on which it takes rational values, is congruent through $\Theta$ and the
bijection $V$ to $c\,\Pet\otimes1$, which is positive definite (\cref{prop:cartan-core}, \cref{lem:transfer}). On primitive classes the Kleiman form is the form of $\HSC_i$
(\cref{lem:kleiman-cup}). Since $\Theta$ is induced by algebraic correspondences and is bijective onto $T^{i}(M)\otimes\C$, the
Tate classes are spanned by algebraic classes. The last statement follows by decomposing the cohomology of $Y$ into isotypic
blocks.
\end{proof}
The proof uses no positivity beyond that of the counting pairing of a finite set. The positivity of the Kleiman form is forced by
the Riemann hypothesis, once the reflection exists. Grothendieck's plan was to derive the Riemann hypothesis from the standard
conjectures; Deligne proved the Riemann hypothesis by another route; \cref{thm:gac-hsc} runs Grothendieck's implication in
reverse, from the Riemann hypothesis to the Hodge-type conjecture, at the price of an existence statement for algebraic
correspondences that contains no positivity.

\subsection{The converse: positivity implies temperedness}\label{ss:gac-converse}

\begin{theorem}[$\HSC\Rightarrow$ temperedness, modulo reflection]\label{thm:hsc-tempered}
Let $M$ be a block with data (S1) and (S3) of \cref{def:satake-reflection}, and suppose that $\sigma_\Xi$ is the identity
\emph{only} when $\sigma$ is the identity. If the Kleiman form is positive definite on $T^{i}(M)$, then $\abs{\gamma(\omega)}=1$ for
every $\omega\in\Omega$.
\end{theorem}

\begin{proof}
The Cartan datum is square, so positivity of the Kleiman form gives $C=1$ by \cref{prop:cartan-core}, hence
$\sigma_\Xi=\mathrm{id}$, hence $\sigma=\mathrm{id}$, that is $\overline{\gamma(\omega)}^{-1}=\gamma(\omega)$ for all $\omega$.
\end{proof}
This direction is a route to Ramanujan-type bounds through geometry: where the Hodge-type conjecture is known (for example on classes
that lift to characteristic zero, or on blocks spanned by basic-locus cycles), a Satake reflection with the injectivity property
forces the reflected parameters to be tempered. The unitary family of AHM~II realizes it: there $\sigma_\Xi=\sigma$ and the
injectivity holds tautologically.

\subsection{Known cases}\label{ss:gac-cases}

\begin{theorem}[Instances of the correspondence]\label{thm:gac-instances}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the quaternionic setting of \cref{def:settings}, every generic cuspidal $\pi$-part of $H^{d}$ admits a Satake reflection in
codimension $d/2$: $\Omega=\{z_\pi,z_\pi^{-1}\}$ with $T_\pi=z_\pi+z_\pi^{-1}$, $J=B'^{\times}$, $L_\lambda=\LTL$, $\Xi$
the balanced spin configurations, and $\sigma_\Xi$ the global spin flip when $\sigma$ exchanges $z_\pi^{\pm1}$.
\item In the unitary setting, every cuspidal $\pi$-part with distinct Satake parameters satisfies (S1) and (S3), with
$\Omega=\Xi$ the Satake parameters and $\sigma_\Xi=\sigma$; the conclusion of \cref{thm:gac-hsc} holds, (S2) being replaced by the
temperedness theorem of Caraiani \cite{Caraiani2012}.
\item For the fourfold of \cref{def:fourfold} at $p\in\{3,5\}$ the cuspidal blocks admit Satake reflections by (i), and the
trivial part admits one with $J$ trivial, $\Omega=\emptyset$ and the Cartan datum $(T^{2}(\mathrm{triv})\otimes\C,1,\mathrm{id})$;
under \TXtriv{} it also admits one with $J=B'^{\times}$, $\Omega=\emptyset$ and $\Theta$ the Gysin map onto the trivial part,
whose Kleiman form is a positive multiple of the counting pairing.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) (S1): $z_\pi\ne z_\pi^{-1}$ because $\pi$ is generic, so $\gamma$ (the inclusion) is injective, and the formula
$\gamma(\sigma\omega)=\overline{\gamma(\omega)}^{-1}$ defines an involution of $\Omega$ because $T_\pi$ is real, so that either
$\abs{z_\pi}=1$ (then $\sigma=\mathrm{id}$) or $z_\pi$ is real (then $\sigma$ exchanges $z_\pi^{\pm1}$). (S2): by
\cite[Prop.~2.25]{TianXiao2019} the Frobenius $\Frob_{p^{2g}}$ acts on the $\pi$-part of $H^{d}$ with eigenvalues
$\alpha^{2i}\beta^{2(d-i)}$, $0\le i\le d$, up to a common factor, and $z_\pi^{2}$ is $\alpha/\beta$ or its inverse; the ratio of the
eigenvalues for $i$ and $i-1$ is $(\alpha/\beta)^{2}$, so $\abs{z_\pi}^{4}$ is a ratio of eigenvalues on $M^{d}$, and (S2) holds with
$e=2$. (S3): \cref{thm:FT5}(iii) and \cref{cor:gram-signature}(i); the Kleiman form equals the cup form on these classes, which are
primitive of middle degree; $\sigma_\Xi$ is defined as the identity if $\sigma$ is and as the spin flip otherwise, in accordance
with \cref{thm:FT9}(a), and for the cuspidal $\pi$ of the cohomology $\abs{z_\pi}=1$ and the Weil operator is $1$. (ii): \cite{Liu2026AHMII},
Theorem A-U, and \cref{thm:FT9}(b). (iii): (i) for the cuspidal blocks. For the trivial part the Kleiman form is positive definite, by \cref{prop:source-lift}
for the classes $\eI_I$, which lift to characteristic zero; with $\Omega=\emptyset$ condition (S2) is empty and (S3) asks for
a square Cartan datum with $C=1$, which a positive definite form has. Under \TXtriv, \cref{thm:FT11} shows that the Gysin
map $\bigoplus_a\Gys_a$ is a bijection onto the trivial part, and \cref{lem:GO-trivial-gram} that it carries the counting
pairing to a positive multiple of the Kleiman form, up to diagonal congruence.
\end{proof}

\subsection{Relation to Deligne's proof of the Ramanujan conjecture}\label{ss:gac-deligne}
Deligne deduced the Ramanujan--Petersson conjecture for modular forms of weight $k\ge2$ from the Weil conjectures, by realizing the
Galois representations of eigenforms in the cohomology of Kuga--Sato varieties \cite{Deligne1971,Deligne1974}: purity of the
cohomology gives the absolute values of the Satake parameters. \Cref{thm:gac-hsc} uses the same input, purity, and draws a
conclusion on the \emph{signature of an intersection form} rather than on the absolute values of eigenvalues. Where Deligne passes
from geometry to automorphic forms, the correspondence passes back: the absolute values that purity controls are those that make
the Weil operator of the Cartan datum trivial.

\subsection{Abelian varieties and function fields}\label{ss:gac-abelian}
For abelian varieties over finite fields the Hodge-type conjecture is a consequence of the Hodge conjecture for CM abelian
varieties \cite{Milne2002}, and the relevant compact groups are the compact forms of the Mumford--Tate tori of CM lifts. The
parameters of a torus are characters, and they are tempered automatically; the Cartan data of the Rosati form
(\cref{prop:source-rosati}) are the abelian analogue of (S3). We do not formulate this as a theorem: the reflection of the Tate
classes of a general abelian variety in algebraic modular forms of a compact group is itself a form of the Hodge conjecture for CM
abelian varieties.

Over a global function field the automorphy of Galois representations and the Ramanujan property are theorems for $\GL_n$
\cite{Lafforgue2002}, and the parametrisation by Langlands parameters exists for every reductive group \cite{VLafforgue2018}. The
analogue of (S2) is therefore available, and the analogue of \cref{conj:GAC} reduces to the existence of the geometric reflection
(S3) on moduli of shtukas, through cycles of the basic locus; the higher Gross--Zagier formulas of Yun and Zhang compute
intersection numbers of such cycles in rank one \cite{YunZhang2017}. This is the setting in which the correspondence seems closest
to proof.

\subsection{Predictions}\label{ss:gac-predictions}
\begin{enumerate}[label=(\arabic*)]
\item \emph{CAP and endoscopic parts.} On a unitary Shimura variety $\Sh_{1,n-1}$, for an automorphic representation with Arthur
parameter $\phi\boxtimes S_m$ ($\phi$ tempered, $m\ge2$) whose isotypic part contains supersingular cycles, the intersection
form on these cycles should have the signature $(\lceil m/2\rceil,\lfloor m/2\rfloor)$ on each string, and its negative directions
should be the Lefschetz components $L^{k}P$ with $k$ odd. \Cref{thm:FT9}(c) verifies this for the trivial representation,
$\phi=\mathbf 1$, $m=n$.
\item \emph{Basic loci of other Shimura varieties.} For orthogonal Shimura varieties of signature $(2,n)$ (the K3 type, cubic
fourfolds, hyperk\"ahler varieties of $\mathrm K3^{[2]}$ type), the basic locus is uniformised by a definite orthogonal group
\cite{HowardPappas2017}, and the correspondence predicts that the cycles it provides reflect the Tate classes of generic parts in a
Cartan datum attached to the spin representation, with Weil operator trivial at tempered parameters.
\item \emph{The transfer between charts.} \Cref{conj:M2c} predicts the explicit form of the transfer matrix between the
basic-locus chart and the automorphic chart, and in particular that the ratio of the mass of $\Sh(B')$ to $\deg(\eI_1\eI_2\eI_3\eI_4)$
is a square.
\end{enumerate}

\subsection{From the Riemann hypothesis to positivity}\label{ss:gac-loop}
Grothendieck's standard conjectures were meant to imply the Riemann hypothesis. Deligne proved the Riemann hypothesis without them.
Within the Grothendieck--Arthur correspondence the Riemann hypothesis implies the Hodge-type conjecture, and what is left is an
existence statement for algebraic correspondences into the algebraic modular forms of compact groups. The rising sea of
\cref{sec:tides} reaches this point: positivity has been moved, step by step, from a property of cycles to a property of groups
(compactness), to a property of parameters (temperedness), and finally to a consequence of purity. The theory does not prove the
existence statement. It shows that nothing else is needed.

\subsection{Formal properties}\label{ss:gac-formal}

\begin{proposition}[Sums and isotypic parts]\label{prop:gac-sums}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item If two blocks $M_1$, $M_2$ of $Y$ with $M_1\cap M_2=0$, orthogonal for the cup form, admit Satake reflections in codimension $i$,
then so does $M_1\oplus M_2$.
\item If a block $M$ admits a Satake reflection whose second-order motive $\mathfrak m$ is stable under a commutative algebra $\mathcal
H$ of Hecke operators acting on $M$ through $\Theta$, and $e$ is an idempotent of $\mathcal H\otimes\Q$ induced by algebraic
correspondences, then $eM$ admits a Satake reflection.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Take $\Omega=\Omega_1\sqcup\Omega_2$ with the union of the involutions; $\gamma$ remains injective after replacing, if necessary,
$\Omega_2$ by the complement of $\gamma_2^{-1}(\gamma_1(\Omega_1))$ and noting that (S2) is a condition on each parameter separately; the set removed is stable under $\sigma_2$, since its parameters lie in
$\gamma_1(\Omega_1)$, where $\sigma$ is the identity, so (S3) persists on the restricted set.
The group is $J_1\times J_2$, whose Shimura set is the product of the two; the reflection datum is the sum, in the sense of the last
paragraph of \cref{def:reflection}, of the triples $(\mathfrak m_1\otimes\mathbf 1,L_1,(H_1,C_1,V_1))$ and $(\mathbf 1\otimes\mathfrak
m_2,L_2,(H_2,C_2,V_2))$, with $\Theta=\Theta_1\oplus\Theta_2$, $\Xi=\Xi_1\sqcup\Xi_2$ and $\sigma_\Xi=\sigma_{\Xi_1}\sqcup\sigma_{\Xi_2}$;
the Kleiman form on $M_1\oplus M_2$ is the orthogonal sum because the blocks are orthogonal. (ii) Restrict every datum to the image of $e$: the counting pairing remains positive, $\Theta$
remains bijective and induced by algebraic correspondences ($e$ is), and the Cartan datum restricts to the $e$-stable subspace, on
which $\sigma_\Xi$ acts because $e$ commutes with the Hecke action.
\end{proof}

\begin{proposition}[The trivial case]\label{prop:gac-trivial}
Every block on which the Kleiman form is positive definite and which is spanned by algebraic classes admits a Satake reflection with
$\Omega=\emptyset$ and $J$ the trivial group. In particular $\PP^{n}$, products of projective spaces, and the trivial parts of the
two Shimura settings (under \TXtriv{} in the quaternionic case) satisfy \cref{conj:GAC}.
\end{proposition}

\begin{proof}
Take $\Sh(J,K_J)$ a point, $\mathfrak m=\Q$, $L_\lambda=T^{i}(M)$, $\Theta$ the identity (induced by the diagonal), and the
Cartan datum $(T^{i}(M)\otimes\C,1,\mathrm{id})$ with the Kleiman form as inner product; (S1) and (S2) are empty. For the listed
varieties the Kleiman form is positive by Hodge theory or by \cref{thm:FT10} and the lifting of the partial Hodge classes.
\end{proof}

\Cref{prop:gac-trivial} shows that \cref{conj:GAC} is not a statement about positivity alone: positivity of a spanned block gives a
reflection with no further input. The content of the conjecture is in the case where positivity is not known: it asks for a compact group and
algebraic correspondences that reduce positivity to purity. The following statement records the consequence for the logical strength of
the conjecture.

\begin{proposition}[Logical strength]\label{prop:gac-strength}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \cref{conj:GAC} holds for all smooth projective varieties over finite fields, then so do the Tate conjecture and the Hodge-type
conjecture.
\item Conversely, let $Y$ satisfy $\Lef(Y_{\Fqbar})$ and $\HSC(Y_{\Fqbar})$, and let $M$ be a block of $Y$ whose Tate classes in codimension $i$ are spanned, after
a finite extension of the base field, by algebraic classes. Then $M$ admits a Satake reflection in codimension $i$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is the last statement of \cref{thm:gac-hsc}. (ii) By $\Lef$ the Kleiman form is defined, and by $\HSC$ and \cref{lem:kleiman-cup} it is positive
definite on the algebraic classes of codimension at most $i$, hence on $T^{i}(M)$, which they span; \cref{prop:gac-trivial} applies.
\end{proof}

Hence, as a statement about all varieties over finite fields, \cref{conj:GAC} is not stronger than the Tate conjecture together with the
standard conjectures: for a block that the Tate conjecture spans by algebraic classes, the standard conjectures give a trivial reflection.
What the conjecture adds is not logical strength but a mechanism, block by block. A nontrivial Satake reflection of a single block, with
a compact group of positive dimension and parameters on the unit circle, proves the Tate conjecture and the Hodge-type conjecture for that
block from purity alone (\cref{thm:gac-hsc}), as on the fourfold, where neither the Tate conjecture nor the Hodge-type conjecture follows
from known general results; and conversely, positivity on a block with a reflection gives temperedness (\cref{thm:hsc-tempered}). The
conjecture should be read as the assertion that this mechanism is available everywhere.

\subsection{A heuristic from the points of Shimura varieties}\label{ss:gac-heuristic}
The conjecture is suggested by the structure of the points of Shimura varieties modulo $p$. For a Shimura variety of Hodge type with
hyperspecial level, the isogeny classes of points over $\Fpbar$ are parametrised, in the conjecture of Langlands and Rapoport and the
theorem of Kisin for abelian type \cite{Kisin2017}, by data whose automorphism groups $I_\phi$ are compact modulo center at the
archimedean place \cite{Kottwitz1992}; the points in an isogeny class form a set of the shape
$I_\phi(\Q)\backslash X^{p}\times X_p$. When the isogeny class is basic, $I_\phi$ is an inner form of the group of the Shimura variety, the
set is a Shimura set of the kind of \cref{def:reflection}, and the cycles of the basic locus are correspondences between this set and
the Shimura variety. The Tate classes of the Shimura variety that the basic locus provides are reflected in the functions on the
Shimura set of $I_\phi$: this is the mechanism of \cref{thm:FT5}. \Cref{conj:GAC} asks that the same happen for every motive over a
finite field, with the compact group playing the role of $I_\phi$. The compactness of $I_\phi(\R)$ modulo center, which is a consequence
of the positivity of the Rosati involution, is, by \cref{cor:kc}, the Hodge-type conjecture for the motive of the point; the conjecture
extends this compactness from points to motives.

\subsection{Limits of the conjecture}\label{ss:gac-not}
\Cref{conj:GAC} does not assert that the compact group is determined by the motive, nor that it is an inner form of a group attached
to the motive by a Langlands correspondence; in the two families of AHM~II it is, but the formulation does not require it. It does not
assert anything about blocks that are not Frobenius-isotypic; their reflections are sums of reflections of isotypic blocks by
\cref{prop:gac-sums}. And it does not assert that the link space and the Cartan datum come from a representation of a dual group;
that they do in the two families, where the link spaces are tensor powers of the standard representation of $\SL_2$ and the standard
representation of $\GL_n$, is the evidence that the Arthur--Lefschetz dictionary (\cref{cor:arthur-lefschetz}) is the right
organizing principle.

\subsection{The correspondence on the fourfold}\label{ss:gac-fourfold}

\begin{proposition}\label{prop:gac-fourfold}
For the fourfold of \cref{def:fourfold} at $p\in\{3,5\}$, assume \TXtriv. Then the block $M=H^{4}(X_{\Fpbar})$, with its Tate classes in
codimension two, admits a Satake reflection whose data are:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the group $J=B'^{\times}$, its Shimura set $\Sh(B')$ of five points, and the second-order motive $\Q[\Sh(B')]$, decomposed as
$\Q\mathbf 1\oplus K_{-8}\oplus K_{-16}$;
\item the link space $\LTL$ of dimension six, the same for the three summands;
\item the tempered parameters $\Omega=\{z_{\pi}^{\pm1}\}$ for the four cuspidal $\pi$, with $\abs{z_\pi}=1$ and $\sigma=\mathrm{id}$, and
no tempered parameter for the trivial summand, whose Arthur parameter is non-tempered and absorbed in the Lefschetz structure;
\item the Cartan data $(\C^{\mathcal S_4},1,V_4(z_\pi))$ on the cuspidal summands and, on the trivial summand, the Cartan datum of
the Kleiman form transported from $H^{4}((\PP^{1})^{4})$ by $V_4(p^{2})$ and the Lefschetz sign.
\end{enumerate}
\end{proposition}

\begin{proof}
The reflection is the sum (\cref{def:reflection}) of the data of \cref{thm:gac-instances}(i) for the four cuspidal $\pi$, grouped in two
Galois orbits over $\Q$, and of the trivial-part reflection of \cref{thm:gac-instances}(iii) for the trivial part, whose
$\Theta$ is the Gysin isomorphism of \cref{thm:FT11} and whose form is that of \cref{lem:GO-trivial-gram}; \cref{thm:FT11} is
the statement that $\Theta$ is an isomorphism, and
\cref{prop:gac-sums}(i) the statement that the sum is again a Satake reflection. The blocks are orthogonal because the Hecke operators are
self-adjoint.
\end{proof}

\Cref{thm:gac-hsc} applied to this reflection recovers the Hodge-type conjecture for $X_{\Fpbar}$ in codimension two from the Riemann
hypothesis: the purity of $H^{4}$ forces $\abs{z_\pi}=1$, the Weil operators are trivial, and the Kleiman form is the counting pairing
tensored with Gram matrices. Under \TXtriv{} this is a second proof of the Hodge-type part of Theorem B of AHM~II, organized so that
positivity enters only through purity.

\subsection{The converse direction and the Ramanujan bound}\label{ss:gac-ramanujan}
\Cref{thm:hsc-tempered} runs the argument backwards. In the quaternionic family the reflection has the injectivity property: $\sigma_\Xi$
is the spin flip as soon as $\sigma\ne\mathrm{id}$, by \cref{thm:FT9}(a), and the spin flip is not the identity. Hence positivity of the
intersection form on the Goren--Oort cycles of a $\pi$-part implies $\abs{z_\pi}=1$, the Ramanujan bound $\abs{T_\pi}<2$ at $p$ for the
generic $\pi$. The positivity is known from the theory of Hilbert modular forms through Blasius's theorem, which itself rests on the
purity of the cohomology of Hilbert modular varieties \cite{Blasius2006}; the converse direction shows that positivity and the bound are
equivalent on these parts, which is the precise sense in which ``Hodge-type'' and ``Ramanujan'' are one statement there. By
\cref{cor:gram-signature}, the equivalence extends to the real line: if $T_\pi$ were real with $\abs{T_\pi}>2$, the form would have
signature $(3,3)$ for $d=4$, the signature of the compact dual.

\subsection{The correspondence and the Tate conjecture}\label{ss:gac-tate}
\Cref{thm:gac-hsc} shows that a Satake reflection spans the Tate classes of its block by algebraic classes. Hence \cref{conj:GAC} contains
the Tate conjecture, and its geometric part (S3) is an existence statement of the same kind as $\MPCSh$: a correspondence, this time
onto a space of algebraic modular forms tensored with a link space. The two conjectures of the paper are therefore arranged in a line:
\[
\begin{gathered}
  \GAC\Longrightarrow\text{Tate and }\HSC\text{ (by purity)},\\
  \MPC\text{ or }\MPCSh\Longrightarrow\HSC\text{ (by \cref{thm:FT8})},
\end{gathered}
\]
and the difference between them is the target of the correspondence: a compact group in the first case, a variety whose positivity is
known in the second.

\subsection{Surfaces: temperedness from the Hodge index theorem}\label{ss:gac-surfaces}
In dimension two the Hodge-type conjecture is a theorem, the Hodge index theorem (\cref{thm:hodge-index}), and \cref{thm:hsc-tempered} can
be run with no hypothesis on positivity. The result is a derivation of the Ramanujan bound at an inert prime from intersection theory on
the special fiber, in the spirit of Weil's argument (\S\ref{ss:comp-weil}).

\begin{proposition}\label{prop:surface-ramanujan}
In the quaternionic setting of \cref{def:settings} with $g=d=2$, let $\pi$ be a cuspidal representation occurring in $H^{2}$, generic at
$p$, with Hecke field $E_\pi$; by the Gram identity of \cref{thm:FT5}(iii) for $d=2$, which rests on
\cite[Thm.~4.3(3)]{TianXiao2019}, the cup form on the $\Q$-span $W_{[\pi]}$ of the $[\pi]$-isotypic projections of the two
Goren--Oort cycles is the trace of the $E_\pi$-form $\Pet_\pi\otimes D\,(-G_2(T_\pi))\,D$. Then $\abs{\tau(T_\pi)}<2$ for every real embedding $\tau$ of $E_\pi$,
that is $\abs{\tau(a_\pp(\pi))}<2\Nm\pp^{1/2}$.
\end{proposition}

\begin{proof}
For $g=2$ there are two half-curves and $-G_2(T)=\bigl(\begin{smallmatrix}2&-T\\-T&2\end{smallmatrix}\bigr)$ (\cref{ex:g2}), with eigenvalues
$2\pm T$ and determinant $4-T^{2}$. Genericity excludes $T_\pi=\pm2$, which would mean $\alpha_\pi/\beta_\pi=1$; so the $E_\pi$-form is
nondegenerate, and its trace, the cup form on $W_{[\pi]}$, is nondegenerate. Hence no nonzero element of $W_{[\pi]}$ is numerically trivial.
The classes in $W_{[\pi]}$ are primitive, since an ample class lies in the Hecke-trivial part and the $[\pi]$-part is orthogonal to it. By
the Hodge index theorem the cup form $\psi=-(\,\cdot\,)$ is positive definite on $W_{[\pi]}$. The trace form of an $E_\pi$-form is positive
definite exactly when the form is positive definite at every real place of $E_\pi$; $\Pet_\pi$ is totally positive and $D$ is invertible,
so $-G_2(\tau(T_\pi))$ is positive definite for every $\tau$, which is $\abs{\tau(T_\pi)}<2$.
\end{proof}

The bound is known for these representations, by the Jacquet--Langlands correspondence and the Ramanujan conjecture for Hilbert
modular forms of parallel weight two \cite{JacquetLanglands1970,Blasius2006}; the point of the proposition is the route. It uses the
Riemann--Roch theorem on the surface, through the Hodge index theorem, and the combinatorics of two half-curves, and nothing about the
cohomology of the Shimura variety beyond the Gram identity. In the notation of \cref{def:satake-reflection}, the data (S1) and (S3) are
those of \cref{thm:gac-instances}(i) with $g=2$; the reflection $\sigma_\Xi$ is the flip of the two balanced configurations
$\uparrow\downarrow$ and $\downarrow\uparrow$, which is the identity only when $\sigma$ is, and \cref{prop:surface-ramanujan} is
\cref{thm:hsc-tempered} with its hypothesis supplied by \cref{thm:hodge-index}.

\begin{remark}[The finite places see the sign in dimension two]\label{rem:surface-local}
When $E_\pi=\Q$ the rational block $W_{[\pi]}$ has rank two, and \cref{thm:FT1}(ii) shows that the finite places determine its stratum:
$S$ is one residue class modulo $4$ in $\{0,1,2\}$, hence has at most one element. Concretely, the discriminant of the block is
$4\Nm\pp-a_\pp^{2}$ modulo squares, by \cref{thm:FT12} with $t_2=\binom20=1$, and its sign is determined by the local discriminants
(\cref{lem:disc-unique}): the block is definite exactly when $\Q(\sqrt{a_\pp^{2}-4\Nm\pp})$, the field of the Satake parameters, is
imaginary. Hence in dimension two the Ramanujan bound for a rational $\pi$ is equivalent to a statement about the $\ell$-adic and
crystalline discriminants, and the Hodge index theorem is consistent with \cref{cor:impossibility}, which only forbids finite-place
criteria in rank at least four. From dimension four on, with blocks of rank $\binom42=6$, the finite places no longer see the sign
(\cref{tab:rational-blocks}), and positivity has to come from the cycles.
\end{remark}

\subsection{Higher dimensions}\label{ss:gac-pattern}
\Cref{tab:dimension-pattern} records, for the quaternionic setting with $d=g$, the numbers that govern the three layers on a generic
cuspidal $\pi$-part: the dimension $2^{d}$ of the $\pi$-part of $H^{d}$, the dimension $\binom{d}{d/2}$ of its Tate classes, which is the number
of half-curves and the rank of the $E_\pi$-form, the exponent $t_d$ of \cref{thm:FT12}, and what the finite places decide for $E_\pi=\Q$.

\begin{table}[ht]
\caption{The quaternionic setting with $d=g$: dimensions and exponents on a generic cuspidal $\pi$-part.}\label{tab:dimension-pattern}
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$d$ & $\dim H^{d}_\pi=2^{d}$ & Tate classes $\binom d{d/2}$ & $t_d$ & finite places, for $E_\pi=\Q$\\\midrule
$2$ & $4$ & $2$ & $1$ & decide the stratum\\
$4$ & $16$ & $6$ & $5$ & leave $\{0,4\}$ open\\
$6$ & $64$ & $20$ & $22$ & leave $\{0,4,\dots,20\}$ open\\
$8$ & $256$ & $70$ & $93$ & leave $\{0,4,\dots,68\}$ open\\
$10$ & $1024$ & $252$ & $386$ & leave $\{0,4,\dots,252\}$ open\\
\bottomrule
\end{tabular}
\end{table}

The entry for $d=4$ refers to one $E_\pi$-block of rank $6$ over $\Q$; for the fourfold, where $E_\pi$ is quadratic and the rational block has
rank $12$, the open set is $\{0,4,8,12\}$ (\cref{tab:rational-blocks}). In every dimension $d\ge4$ the number of open strata grows linearly
in $\binom d{d/2}$, and \cref{thm:FT5} selects one of them. The parity of $t_d$ decides whether \cref{thm:FT12} carries information: $t_d$ is
odd for $d=2,4$ and even for $d=6,10$ and odd again for $d=8$, and in general $t_d=2^{d-1}-\tfrac12\binom d{d/2}$ has the parity of
$\tfrac12\binom{d}{d/2}$, since $d\ge2$.

\subsection{Elliptic curves: the case $g=2$}\label{ss:gac-elliptic}
The Gram matrices of the Goren--Oort cycles are twisted forms of the periodic Temperley--Lieb matrices $G_g$. For $g=2$ the same matrix
appears on the most classical variety of all, the square of an elliptic curve, as the intersection form of the diagonal and the graph of
Frobenius. The correspondence of \cref{conj:GAC} is then a theorem in both directions, and its converse half is Weil's proof of the
Riemann hypothesis for $E$.

Let $E$ be an elliptic curve over $\Fq$ with Frobenius endomorphism $\pi$, $a=1+q-\#E(\Fq)$ the trace of Frobenius and $\alpha,\beta$ the roots
of $x^{2}-ax+q$. On $Y=E\times E$ let $D_1$ and $D_\pi$ be the divisors of \S\ref{ss:def-ex-ee} attached to the identity and to $\pi$; they are
defined over $\Fq$, primitive for $L=e_1+e_2$, and their classes span the \emph{Frobenius block} $\mathcal F\subset A^{1}(Y)$.

\begin{proposition}\label{prop:frobenius-block}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the basis $D_1,D_\pi$ the cup form $\psi$ on $\mathcal F$ has the Gram matrix
\[
  \begin{pmatrix}2&a\\a&2q\end{pmatrix}=\Delta\,E\,\bigl(-G_2(T)\bigr)\,E\,\Delta,
\]
with $T=a/\sqrt q$, $\Delta=\diag(1,\sqrt q)$, $E=\diag(1,-1)$ and $G_2(T)=\bigl(\begin{smallmatrix}-2&T\\T&-2\end{smallmatrix}\bigr)$ the periodic Temperley--Lieb matrix of \cref{ex:g2}, and
$T=z+z^{-1}$ for $z=\alpha/\sqrt q$.
\item If $\pi\notin\Z$, then $D_1$ and $D_\pi$ are linearly independent modulo numerical equivalence, $\mathcal F$ has rank two, and its
discriminant is $4q-a^{2}=q(4-T^{2})$.
\item $\psi$ is positive definite on $\mathcal F$ if and only if $\abs a<2\sqrt q$, that is, if and only if $\abs\alpha=\abs\beta=\sqrt q$ and
$\alpha\ne\beta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By \eqref{eq:ee-form}, $\psi(D_f,D_g)=\Tr(f\bar g)=\deg(f+g)-\deg f-\deg g$. Hence $\psi(D_1,D_1)=2$, $\psi(D_\pi,D_\pi)=2\deg\pi=2q$ and
$\psi(D_1,D_\pi)=\deg(1+\pi)-1-q$. The degree of $1+\pi$ is $(1+\alpha)(1+\beta)=1+a+q$, the value at $-1$ of the characteristic polynomial
of $\pi$ up to sign, so $\psi(D_1,D_\pi)=a$. The matrix identity is checked entry by entry: $\Delta E(-G_2(T))E\Delta$ has entries $2$,
$\sqrt q\cdot T=a$ and $2q$. Finally $z+z^{-1}=(\alpha+q/\alpha)/\sqrt q=(\alpha+\beta)/\sqrt q=T$.

(ii) If $D_\pi-cD_1$ were numerically trivial for some $c\in\Q$, then $0=\psi(D_\pi-cD_1,D_\pi-cD_1)=2\deg(\pi-c)$ after clearing
denominators, which forces $\pi=c$, an integer. The determinant of the Gram matrix is $4q-a^{2}$.

(iii) A real symmetric $2\times2$ matrix with positive diagonal is positive definite if and only if its determinant is positive. If
$a^{2}<4q$, the roots $\alpha,\beta$ are complex conjugate, so $\abs\alpha=\abs\beta=\sqrt q$ and $\alpha\ne\beta$; conversely these conditions give
$a=\alpha+\bar\alpha$ with $\abs a<2\sqrt q$.
\end{proof}

\begin{corollary}[Hasse's theorem, by Weil's argument]\label{cor:hasse-weil}
For every elliptic curve $E$ over $\Fq$, $\abs{\#E(\Fq)-q-1}\le2\sqrt q$.
\end{corollary}

\begin{proof}
If $\pi\in\Z$, then $\pi^{2}=\deg\pi=q$ and $a=2\pi$, so $\abs a=2\sqrt q$. Otherwise $\mathcal F$ has rank two by
\cref{prop:frobenius-block}(ii), and $\psi$ is positive definite on it by \cref{thm:hodge-index} applied to $Y$ with the ample class $L$; so
$\abs a<2\sqrt q$ by \cref{prop:frobenius-block}(iii).
\end{proof}

\subsection{The Frobenius block as a Satake reflection}\label{ss:gac-elliptic-reflection}
\Cref{prop:frobenius-block} gives the Frobenius block of $E\times E$ the shape of a Satake reflection (\cref{def:satake-reflection}) in the
smallest possible case. Take $\Omega=\{z,z^{-1}\}$ with $z=\alpha/\sqrt q$ and $\alpha\ne\beta$, and $\sigma\colon z\mapsto\bar z^{-1}$. Condition (S1)
holds when $\sigma$ preserves $\Omega$, which is the case if $z$ is real or of absolute value one, and so in particular when $a^{2}<4q$. Condition (S2)
holds with $e=1$ and the eigenvalues $\lambda=\alpha^{2}$, $\lambda'=\alpha\beta$ of Frobenius on $H^{1}(E)^{\otimes2}\subset H^{2}(Y)$, since
$\abs z^{2}=\abs{\alpha^{2}/(\alpha\beta)}$. In place of (S3) there is the identity of \cref{prop:frobenius-block}(i): the link space is $\LTL$ for $g=2$,
with its two half-curves, the Shimura set is a point, the twisted singlet vectors are those of \cref{ex:g2}, and by \cref{thm:FT9}(a) the Gram
matrix of the block is $-\Delta E\,V_2(z)\Fl_2V_2(z)^{\mathsf T}E\Delta$. The duality involution is the identity exactly when $\abs z=1$. The two
directions of the correspondence are then the two halves of \cref{prop:frobenius-block}(iii).
\begin{enumerate}[label=(\alph*)]
\item \emph{The Riemann hypothesis implies positivity.} If $\abs\alpha=\sqrt q$ and $\alpha\ne\beta$, then $\abs T<2$ and the block is positive
definite; this is the pattern of \cref{thm:gac-hsc}, with the Riemann hypothesis for $H^{1}(E)$ in the role of purity.
\item \emph{Positivity implies the Riemann hypothesis.} The Hodge index theorem gives positivity, and positivity gives $\abs T<2$; this is the
pattern of \cref{thm:hsc-tempered}, and it is Weil's argument (\S\ref{ss:comp-weil}) in the language of the correspondence.
\end{enumerate}
The discriminant of the block, $4q-a^{2}$, generates with $-1$ the field $\Q(\sqrt{a^{2}-4q})=\Q(\alpha)$ of the Frobenius eigenvalues, which is the
discriminant-field principle of \cref{thm:FT12} with $t_2=1$. In rank two the finite places determine the sign of the block
(\cref{rem:surface-local}), and what they determine is the Riemann hypothesis for $E$; the barrier of \cref{thm:FT2} appears only from rank
four on.

\begin{remark}[Hasse's bound as a Ramanujan bound]\label{rem:hasse-ramanujan}
Let $E$ be an elliptic curve over $\Q$ with good reduction at $p$ and $E_p$ its reduction. By the modularity theorem \cite{BreuilConradDiamondTaylor2001}
there is a newform $f$ of weight two with $a_p(f)=1+p-\#E_p(\F_p)$, so the parameter $T$ of the Frobenius block of $E_p\times E_p$ is the
normalized Hecke eigenvalue $a_p(f)/\sqrt p$. \Cref{prop:frobenius-block} then says that the positivity of the Frobenius block is the
Ramanujan--Petersson bound for $f$ at $p$, and \cref{cor:hasse-weil} derives that bound from the Hodge index theorem on $E_p\times E_p$. In
weight two this is the classical route by which the Ramanujan conjecture follows from the Riemann hypothesis for curves, through the
Eichler--Shimura relation \cite{Deligne1971}; in the language of the paper it is the converse direction of the correspondence, from
positivity to temperedness, on a block of rank two.
\end{remark}

\begin{remark}[From $E\times E$ to the fourfold]\label{rem:elliptic-to-fourfold}
The three cases $g=2$ on $E\times E$, $g=2$ on a quaternionic surface (\cref{prop:surface-ramanujan}) and $g=4$ on the fourfold
(\cref{thm:FT5}) are one pattern. In each, a block of algebraic classes built from a correspondence (the graph of Frobenius, or the
Goren--Oort cycles) has the Gram matrix $\Delta E\bigl((-1)^{g/2}G_g(T)\bigr)E\Delta$, with $T$ the normalized trace of Frobenius or of the Hecke
operator at $p$; positivity of the block is equivalent to $\abs T<2$ in each real embedding; and positivity is known, from the Hodge index
theorem for $g=2$ and from the basic locus for $g=4$. What changes with $g$ is the rank $\binom g{g/2}$ of the block, and with it the ability of the
finite places to see the sign: they see it for $g=2$ and do not for $g=4$. The positivity that Weil obtained from a surface is obtained on the
fourfold from a compact group.
\end{remark}

\subsection{Existence of reflections on Shimura varieties}\label{ss:gac-xiao-zhu}
Condition (S3) of \cref{def:satake-reflection} has two parts of different nature: an existence part, a correspondence $\Theta$ from a
space of algebraic modular forms of a compact group, induced by algebraic cycles and bijective onto the Tate classes; and a positivity
part, the shape of the intersection form as a Cartan form. On Shimura varieties with good reduction the existence part is largely a
theorem.

Xiao and Zhu construct cohomological correspondences between the mod $p$ fibers of different Shimura varieties, by studying the irreducible
components of affine Deligne--Lusztig varieties; for correspondences from a Shimura set to a Shimura variety they describe the basic
Newton stratum, and they show that its irreducible components generate all the Tate classes in the middle cohomology of the Shimura
variety, under a genericity condition \cite{XiaoZhu2017}. Van den Hove extends the construction to PEL type Shimura varieties whose local
groups are restrictions of scalars of unramified groups, possibly with bad reduction, through the splitting models of Pappas and Rapoport,
and verifies generic instances of the Tate conjecture for their special fibers \cite{vandenHove2026}. In the
language of this paper, these theorems provide, on the generic parts of middle cohomology, the correspondence $\Theta$ of a reflection
datum: the compact group is the inner form that uniformises the basic locus, its Shimura set is the source of the correspondence, and the
link space is spanned by the irreducible components of the relevant affine Deligne--Lusztig variety.

The quaternionic and unitary cases of \cref{thm:gac-instances} are those in which, in addition, the intersection form of the cycles has been
computed, by Tian and Xiao and by Helm, Tian and Xiao \cite{TianXiao2019,HelmTianXiao2017}, and identified in AHM~II as a Cartan form
\cite{Liu2026AHMII}. The positivity part of (S3) is the part that is not yet available in general.

\begin{problem}\label{prob:cartan-xz}
Let $X$ be the special fiber of a Shimura variety of Hodge type with hyperspecial level at $p$, and $\pi$ a generic cuspidal eigensystem for
which the irreducible components of the basic locus span the Tate classes of the middle cohomology \cite{XiaoZhu2017}. Decide whether the
intersection matrix of these components, on the $\pi$-isotypic part, is of the form $\pm c\,\Pet\otimes\Delta E\,V(z_\pi)\,C_\sigma\,V(z_\pi)^{*}E\Delta$ with $c>0$, with $\Delta$
positive diagonal, $E$ a sign matrix, $V(z)$ a matrix of twisted vectors in the zero weight space of the representation of the dual group
attached to the Shimura datum, and $C_\sigma$ the action of a Weyl group element that is the identity when the Satake parameter $z_\pi$ is
tempered.
\end{problem}

An affirmative answer to \cref{prob:cartan-xz} for a Shimura variety gives a Satake reflection of each generic cuspidal part of its middle
cohomology, and with it, by \cref{thm:gac-hsc}, the Hodge-type conjecture for the algebraic classes of those parts, including those that do
not lift to characteristic zero. The question is thus the precise point at which the approach of this paper meets the geometric Satake
equivalence.

\subsection{The spin flip as a Weyl element}\label{ss:gac-weyl}
The answer is affirmative in the quaternionic case, and there the ingredients of \cref{prob:cartan-xz} have a transparent meaning in terms of
the dual group. For the quaternionic Shimura varieties of \cref{def:settings} with $d=g$, the dual group of $\Res_{F/\Q}B^{\times}$ is
$\prod_{\tau}\GL_2(\C)$, one factor for each real place, and the representation attached to the Shimura datum is the tensor product
$V_\mu=\bigotimes_\tau\C^{2}$ of the standard representations \cite{TianXiao2019}. Write $e_\uparrow,e_\downarrow$ for the standard basis of $\C^{2}$, so
that the basis vectors of $V_\mu$ are the spin configurations $\sigma\colon\{1,\dots,g\}\to\{\uparrow,\downarrow\}$.

\begin{proposition}\label{prop:flip-weyl}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item The balanced configurations $\mathcal S_g$ span the zero weight space of $V_\mu$ for the torus $\{(\diag(t,t^{-1}))_\tau\}$ acting diagonally.
\item The global spin flip $\Fl_g$ of \cref{def:spin} is the action on this weight space of the element $(w,\dots,w)$ of the normalizer of the
diagonal torus in $\prod_\tau\GL_2$, with $w=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, which represents the nontrivial element of the
Weyl group in each factor.
\item The Weyl element acts on the Satake parameter $\diag(\alpha,\beta)$ of each factor by exchanging $\alpha$ and $\beta$, that is, on
$z=(\alpha/\beta)^{1/2}$ by $z\mapsto z^{-1}$. For $\abs z=1$ this is $z\mapsto\bar z$; so the duality involution $\sigma\colon z\mapsto\bar z^{-1}$ of
(S1) is the composite of the Weyl element and complex conjugation, and it is trivial exactly at tempered parameters.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The vector $\bigotimes_\tau e_{\sigma(\tau)}$ has weight $t^{n_\uparrow-n_\downarrow}$ for the diagonal torus, where $n_\uparrow$ and $n_\downarrow$ are the
numbers of up and down spins; the weight is trivial exactly when $n_\uparrow=n_\downarrow$. (ii) $w$ exchanges $e_\uparrow$ and $e_\downarrow$, so $(w,\dots,w)$ maps $\bigotimes e_{\sigma(\tau)}$ to
$\bigotimes e_{-\sigma(\tau)}$, which is $\Fl_g$ on the basis $\mathcal S_g$. It normalizes the diagonal torus and acts on it by inversion. (iii)
Conjugation by $w$ exchanges the diagonal entries. Complex conjugation followed by inversion sends $z$ to $\bar z^{-1}$, which is $z$ exactly when
$\abs z=1$.
\end{proof}

\Cref{prop:flip-weyl} gives the Arthur--Lefschetz theorem (\cref{thm:FT9}) a dual-group formulation: the Weil operator of the Cartan datum
of a generic cuspidal block is the action of the long Weyl element on the zero weight space of $V_\mu$ when the parameter is not tempered, and
the identity when it is; and the flip symmetry of \cref{lem:flip}, $c_a(-\sigma;z)=(-1)^{g/2}c_a(\sigma;z^{-1})$, is the equivariance of the
twisted singlet vectors under the Weyl element, which inverts $z$ and flips the spins at once. In this form the quaternionic case suggests
the shape of the general answer to \cref{prob:cartan-xz}: the zero weight space of $V_\mu$, the action of the Weyl group on it, and a family of
twisted vectors depending on the Satake parameter whose Gram matrix under the Weyl element is the intersection matrix of the basic-locus
cycles.

\subsection{Definite orthogonal groups and the tempered constituents}\label{ss:gac-definite}
In a Satake reflection the parameters of (S1) are the tempered constituents of the Arthur parameters, not the parameters
themselves (\S\ref{ss:gac-def}). The even unimodular data of \S\ref{ss:hasse-kneser} and \S\ref{ss:hasse-niemeier} show that this choice is
forced.

\begin{proposition}\label{prop:gac-definite}
For $n\in\{16,24\}$, every Hecke eigenform in the second-order motive $\Mtwo(\Tdat_n)\otimes\C$ of the even unimodular datum of rank $n$
has a non-tempered standard parameter, while the counting pairing of $\Mtwo(\Tdat_n)$ is positive definite.
\end{proposition}

\begin{proof}
For $n=16$ the eigenforms are the constant function and $f_1$ (\cref{prop:kneser16}); both are non-tempered at every prime $p\ge3$ by
\cref{prop:kneser-nontempered}. For $n=24$ this is \cref{cor:niemeier-arthur}(ii). The counting pairing has the positive weights
$1/\abs{\mathrm O(L)}$ (\cref{def:second-order}). The last sentence restates the first.
\end{proof}

The proposition gives the reason for the formulation of (S1). A statement in which the reflected forms themselves had
to be tempered would fail on the second-order motives of ranks $16$ and $24$, whose counting pairings are positive all the
same; the string $[d]$ of a parameter is the Lefschetz string of $\PP^{d-1}$, whose sign the Kleiman form removes
(\cref{cor:arthur-lefschetz}), and it is only the tempered constituent that has to lie on the unit circle.

What the formulation retains is the tempered part. For $f_1$ the parameter $\Delta_{11}[4]\oplus[7]\oplus[1]$ has one tempered constituent,
$\Delta_{11}$, whose Satake parameters at $p$ are $\alpha_p^{\pm1}$ with $\alpha_p+\alpha_p^{-1}=\tau(p)p^{-11/2}$ and $\abs{\alpha_p}=1$; this is
the purity of the motive of $\Delta$, which is the link (S2) in its simplest form, a Frobenius eigenvalue of weight $11$ on the
cohomology of a Kuga--Sato variety \cite{Deligne1971}. The strings $[4]$, $[7]$ and $[1]$ carry the eigenvalues $p^{3/2-k}$, $p^{3-k}$ and $1$,
which are the eigenvalues of Frobenius on the cohomology of $\PP^{3}$, $\PP^{6}$ and a point, divided by $p$ to the power of half the
middle degree. In the Cartan datum of a reflected block such strings contribute the Lefschetz sign, which the Kleiman form removes
(\cref{lem:kleiman-cup}), as the Arthur strings of \cref{cor:arthur-lefschetz}(ii) do in the unitary family. The two halves of an Arthur parameter thus play the two roles that the
correspondence assigns to them: the tempered constituents carry the sign, through purity; the strings carry the Lefschetz structure,
which the Kleiman form removes.

The examples also show what the correspondence does not assert. The counting pairing of a definite stratum is positive for every
datum, by compactness (\cref{thm:FT3}), and is not a consequence of temperedness; the correspondence uses it as the source of
positivity in (S3), and asks of the parameters only that the Weil operator they define be trivial at tempered points. On the
fourfold the two requirements are met by the same group $B'^{\times}$, compact at infinity, whose cuspidal parameters are tempered by
the theorem of Blasius \cite{Blasius2006}; on the even unimodular data only the first is met, and no variety is involved.

\subsection{Open problems}\label{ss:gac-problems}
We collect the precise questions that the paper leaves open, in the order in which they arise. Each is a statement whose answer would
change one of the results above.

\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{The existence statement in codimension two.} For a smooth projective fourfold $Y$ over a finite field with $P^{2}(Y)$ of rank at
least four, find an admissible bridge with known target (\cref{def:bridge}), or show that none exists. By \cref{thm:hsc-one} codimension one
needs no bridge; codimension two on fourfolds is the first case in which the question is open (\S\ref{ss:pol-codim-one}).
\item \emph{The Cartan form of basic-locus cycles.} \Cref{prob:cartan-xz}: for Shimura varieties of Hodge type with hyperspecial level, compute
the intersection matrix of the irreducible components of the basic locus on generic cuspidal parts, and decide whether it is a Cartan form
built from the zero weight space of the dual-group representation and a Weyl element (\cref{prop:flip-weyl}).
\item \emph{Orthogonal Shimura varieties.} Carry out (2) for orthogonal Shimura varieties of signature $(2,n)$, whose basic loci are uniformised by
definite orthogonal groups \cite{HowardPappas2017}; by \cref{prop:k3-alien} and \S\ref{ss:gac-predictions} these are the varieties on which the Tate
classes of supersingular K3 surfaces would be reflected.
\item \emph{The transfer between charts.} Prove \cref{conj:M2c}, or the hypothesis \TXtriv{} on which \cref{thm:FT10}(ii) and the trivial part of
\cref{thm:FT11} rest.
\item \emph{The boundary coefficients.} Determine, for every even $g$, the leading coefficient $\kappa_g$ of the least eigenvalue
$\kappa_gs^{g/2}+O(s^{g/2+1})$ of $(-1)^{g/2}G_g(2-s)$ (\cref{thm:boundary-orders}); it is $1$, $\frac29$, $\frac4{195}$ and $\frac{16}{15575}$ for
$g=2,4,6,8$ (\cref{prop:boundary-kappa}). More generally, determine the leading coefficients of the eigenvalues of each spin, which
measure how close to degenerate a Goren--Oort Gram matrix can be near the boundary of the unitary dual.
\item \emph{Genera of Hom lattices.} Determine the genus of the lattices $A_2\perp\Lambda_{ij}\perp\Lambda_{ik}\perp\Lambda_{jk}$ of \cref{prop:threefold}, and of
the norm forms of the maximal orders of $B_{p,\infty}$ (\cref{prop:hom-block}), as alien Shimura sets, and the points among them that are geometric
points of products of supersingular curves.
\item \emph{Uniqueness of reflections.} Decide whether, when a block admits a nontrivial Satake reflection, the compact group is determined up to
inner twisting. In the two families of AHM~II it is the group that uniformises the basic locus; \cref{conj:GAC} does not require this
(\S\ref{ss:gac-not}).
\item \emph{The abelian case.} The Hodge-type conjecture for abelian varieties in characteristic $p$, used in \cref{thm:FT8}(a) and (d), and
reduced by Milne to the Hodge conjecture for CM abelian varieties (\cref{rem:abelian-hsc}).
\end{enumerate}

Problems (1), (2) and (6) are existence statements for algebraic cycles, and problem (3) is the same for orthogonal Shimura varieties;
problem (8) is a positivity statement, which Milne reduces to an existence statement, the Hodge conjecture for CM abelian varieties;
problems (4) and (5) concern the second-order motive, and (7) asks for the uniqueness of the reflection. Apart from (8) none of them is a
positivity statement, which is the thesis of the paper in its most compact form.

\appendix
\bookmarksetup{startatroot}
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\addtocontents{toc}{\protect\addvspace{.9em}}
\section{The formal companion}\label{app:formal}

\subsection{Scope}\label{ss:formal-scope}
The formal companion of this paper consists of two Lean~4 modules, \code{MUTKernel} and \code{MUTArthur}, each importing only Mathlib
\cite{mathlib2020}, with declarations in the namespaces \code{MUT.Kernel} and \code{MUT.Arthur}. The paper also cites five modules
of the companion of AHM~II \cite{Liu2026AHMII}, with namespaces \code{SC2.RamanujanHodge}, \code{SC2.S5}, \code{SC2.Universe},
\code{SC2.SpinCert} and \code{SC2.Deficit}; they are compiled again, without change, with those of this paper. The toolchain is
\code{leanprover/lean4:v4.36.0-rc2} with the Mathlib of the companions of the first two papers.

The Lean statements formalize linear algebra and finite combinatorics. The geometric inputs, namely the spanning of Tate classes
by cycles, the intersection formulas of Tian--Xiao and Helm--Tian--Xiao, the Hasse--Minkowski theorem and its integral form, Milne's
category of Weil numbers and its polarization, and the comparison theorems, enter as hypotheses or are cited. For every statement whose finite core is verified, the
declarations on which it rests are listed in \S\ref{ss:formal-anchors}.

Not formalized: the Laurent identity for general $g$ (\cref{thm:laurent}), whose proof uses the theorem of turning tangents; the
classification of quadratic and hermitian forms over $\Q$ and $\Q_v$; the integral local--global principle; Milne's construction of
the category of Weil numbers; the theorem of Honda and Tate; and the cited theorems of \cref{app:inputs}.

\subsection{Verification record}\label{ss:formal-record}
Each of the seven files is compiled with \code{lake}~\code{env}~\code{lean} against this toolchain. The verification requires that no
file has an error or uses \code{sorry}, and that the \code{#print}~\code{axioms} line of every theorem names no axiom other than
\code{propext}, \code{Classical.choice} and \code{Quot.sound}. In the two modules of this paper every theorem carries such a line; for
the five modules of AHM~II the axioms of every theorem are determined in the same way, from an unmodified copy of each file. The record
of the verification and the list of anchors are part of the deposit.

\subsection{Anchors}\label{ss:formal-anchors}
The anchors of the statements are collected in this appendix rather than in the body: for every statement whose finite core is
verified, \cref{tab:anchors-a,tab:anchors-b} give the declarations of the companion on which it rests, grouped by
module, and the verification checks each of them against the declarations of the companion.

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.72\textwidth}@{}}
\toprule
Statement & Declarations of the formal companion\\
\midrule
\cref{prop:operations} & \code{MUT.Kernel}: \code{pol_sum}, \code{pol_tensor}\\
\cref{prop:real-shadow} & \code{MUT.Kernel}: \code{hasseInf_pair}, \code{hasseInf_eq}, \code{shadow_eq_finInv}, \code{finInv_eq_iff}, \code{finInv_add_four}, \code{choose_two_add_four}\\
\cref{thm:FT1} & \code{MUT.Kernel}: \code{finInv_eq_iff}, \code{finInv_mod_four}, \code{decide_le3}\\
\cref{cor:layer1-criterion} & \code{MUT.Kernel}: \code{decide_le3}, \code{blind_rank4}\\
\cref{lem:real-shadow-forms} & \code{MUT.Kernel}: \code{hasse_barrier_forms}, \code{not_posDef_of_neg}, \code{posDef_of_pos}, \code{hasse_barrier}, \code{blind_set_nontrivial}\\
\cref{thm:FT2} & \code{MUT.Kernel}: \code{hasse_barrier}, \code{blind_rank4}, \code{decide_le3}, \code{hermitian_barrier}, \code{finInvU_eq_iff}\\
\cref{prop:oddity} & \code{MUT.Arthur}: \code{sig_mod8_iff}\\
\cref{prop:perm-inertia} & \code{SC2.Deficit}: \code{permForm_posDef_iff}, \code{deficit_posDef_iff}; \code{MUT.Arthur}: \code{Fc_hyperbolic}\\
\cref{prop:four-squares} & \code{MUT.Arthur}: \code{quat_gram}, \code{quat_flip}, \code{quat_det}, \code{neg_one_four_squares_mod8}\\
\cref{lem:rosati-kron} & \code{MUT.Kernel}: \code{rosati_eq_kronecker}\\
\cref{lem:rosati-rank-one} & \code{MUT.Kernel}: \code{rosati_rank_one}\\
\cref{prop:rosati-core} & \code{MUT.Kernel}: \code{rosati_pos_of_posDef}, \code{posDef_of_rosati_pos}, \code{kottwitz_rosati_iff}\\
\cref{lem:compact-definite} & \code{MUT.Arthur}: \code{boost_isometry}\\
\cref{thm:FT3} & \code{MUT.Kernel}: \code{kottwitz_rosati_iff}; \code{MUT.Arthur}: \code{boost_isometry}\\
\cref{prop:cartan-core} & \code{MUT.Kernel}: \code{cartan_principle}\\
\cref{prop:source-basic} & \code{SC2.RamanujanHodge}: \code{gram_posDef}, \code{lagrange_gram_posDef}; \code{SC2.Deficit}: \code{deficit_posDef_iff}\\
\cref{thm:FT4} & \code{MUT.Kernel}: \code{cartan_principle}\\
\cref{prop:pol-calculus} & \code{MUT.Kernel}: \code{pol_sum}, \code{pol_tensor}, \code{pol_dual}, \code{pol_sub}, \code{pol_twist}\\
\cref{thm:FT5} & \code{SC2.RamanujanHodge}: \code{gram_posDef}, \code{posDef_of_gauge}, \code{gauge_congr}, \code{lagrange_gram_posDef}\\
\cref{thm:FT6} & \code{MUT.Kernel}: \code{pol_sum}, \code{pol_tensor}, \code{pol_sub}\\
\cref{prop:quantitative} & \code{SC2.Deficit}: \code{deficit_posDef_iff}; \code{SC2.Universe}: \code{U5_hyperbolic}; \code{MUT.Arthur}: \code{Fc_hyperbolic}\\
\bottomrule
\end{tabular}
\caption{Anchors of the statements of Sections 3--7.}\label{tab:anchors-a}
\end{table}
\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.72\textwidth}@{}}
\toprule
Statement & Declarations of the formal companion\\
\midrule
\cref{thm:FT7} & \code{MUT.Kernel}: \code{bridge_posDef}, \code{bridge_known}, \code{pol_sub}, \code{pol_twist}\\
\cref{rem:dissolution} & \code{MUT.Kernel}: \code{dissolution_iff}\\
\cref{thm:FT8} & \code{MUT.Kernel}: \code{bridge_known}\\
\cref{thm:laurent} & \code{SC2.SpinCert}: \code{spin_gram_g4}, \code{spin_gram_g6}\\
\cref{prop:V-square} & \code{MUT.Arthur}: \code{det_Vz}, \code{Vz_det_ne_zero}\\
\cref{thm:FT9} & \code{MUT.Arthur}: \code{spin_flip_g4}, \code{det_Vz}, \code{Vz_det_ne_zero}, \code{Fc_hyperbolic}, \code{eisenstein_reflection_g4}, \code{G4_arthur_not_posDef}, \code{rev_moved_card}, \code{rev_rev}, \code{Hb_det}, \code{Dpm_not_posDef}; \code{SC2.RamanujanHodge}: \code{lagU_isUnit}\\
\cref{cor:gram-signature} & \code{MUT.Arthur}: \code{G4_arthur_not_posDef}; \code{SC2.RamanujanHodge}: \code{G4_posDef}\\
\cref{thm:lagrange-bezout} & \code{SC2.RamanujanHodge}: \code{vandermonde_mul_lagU}, \code{lagU_isUnit}, \code{lagrange_gram_posDef}; \code{SC2.Deficit}: \code{deficit_posDef_iff}\\
\cref{thm:FT10} & \code{MUT.Arthur}: \code{spin_flip_g4}, \code{eisenstein_reflection_g4}, \code{Fc_hyperbolic}, \code{Vz_det_ne_zero}\\
\cref{thm:FT11} & \code{SC2.RamanujanHodge}: \code{s5_cusp_posDef}, \code{s5_cusp_posDef_p5}; \code{MUT.Arthur}: \code{eisenstein_reflection_g4}\\
\cref{thm:FT12} & \code{SC2.RamanujanHodge}: \code{G4_quad}, \code{G4_posDef}; \code{SC2.S5}: \code{T_in_interval}, \code{generic}\\
\cref{thm:gac-hsc} & \code{MUT.Kernel}: \code{cartan_principle}, \code{pol_tensor}\\
\cref{thm:hsc-tempered} & \code{MUT.Kernel}: \code{cartan_principle}; \code{SC2.Deficit}: \code{deficit_posDef_iff}\\
\bottomrule
\end{tabular}
\caption{Anchors of the statements of Sections 8--12.}\label{tab:anchors-b}
\end{table}

\section{Computations}\label{app:computations}

This appendix describes the computations on which the paper relies, other than those verified formally (\cref{app:formal}).
A computation is carried out in exact arithmetic, over $\Q$ or over the number field indicated, unless it is stated to be
numerical. The code and its output are deposited with the paper; the computations use PARI/GP~2.17.4 \cite{PARI2025} and
Python~3 with NumPy and SymPy, and those that concern the Brandt module of the fourfold use the implementation of
\cite{Liu2026AHMII} without change. \Cref{tab:deposit} lists, for each subsection, the files of the deposit in which its
computations are made.

\subsection{The spin-flip identity}\label{ss:app-spin-flip}
For $g\in\{2,4,6,8,10\}$ and $z\in\{3,9,0.2,25\}$ we form the matrices $V_g(z)$ and $\Fl_g$ of \cref{def:spin} and the Gram matrix
$G_g(z+z^{-1})$, and compare $G_g$ with $V_g\Fl_gV_g^{\mathsf T}$ entrywise, numerically. The half-curves number $2,6,20,70,252$, equal
to the dimension of the balanced sector; $V_g(z)$ has full rank in all twenty cases; the largest relative residual is
$1.3\cdot10^{-15}$. For $g=4$ the identity is checked symbolically over $\Q(z)$; this computation gives the matrix $V_4(z)$ of the
formal verification (\cref{app:formal}) and shows that the sign gauge is trivial.

\subsection{Arthur--Lefschetz signatures}\label{ss:app-arthur}
The following are checked.
\begin{enumerate}[label=(\alph*)]
\item For $g\le10$ and $N\in\{9,25,81,625,2401\}$, the matrix $(-1)^{g/2}G_g((N+1)/\sqrt N)$ has the signature of the middle degree
of $(\PP^{1})^{g}$, namely $(1,1)$, $(3,3)$, $(10,10)$, $(35,35)$, $(126,126)$.
\item For fourteen Arthur shapes with $n\le7$ and random unit twists, $\Lag\Perm_\sigma\Lag^{*}$ has signature
$(\sum\lceil m_i/2\rceil,\sum\lfloor m_i/2\rfloor)$, equal to the Lefschetz signature computed from $V_{m}\otimes V_{m}$.
\item For the fourfold, the discriminants of the matrices $G_4(T)$ at the cuspidal parameters agree with $4N-a^{2}$; these are the
values of the last column of \cref{tab:discriminants} before reduction modulo $E_\pi^{\times2}$.
\end{enumerate}

\subsection{Supersingular cycles of the trivial representation}\label{ss:app-cap}
For $n\in\{2,3,4,5\}$ and $p\in\{3,5,7\}$ we compute the Satake parameters of the trivial representation from the Hecke polynomial of
\cite[\S6.10]{HelmTianXiao2017}, find the single string $p^{n-1-2j}$, and evaluate the normalized intersection matrix of the cycles
$Y_1,\dots,Y_n$ by the formula of AHM~II; in all twelve cases the signature is $(\lceil n/2\rceil,\lfloor n/2\rfloor)$, as
\cref{thm:FT9}(c) states. For the shape $(2,1)$ and nine random unit twists the signature is $(2,1)$.

\subsection{Rational invariants}\label{ss:app-hasse}
By Gauss reduction over $\Q$ and Hilbert symbols we compute the signature, the square class of the discriminant and the primes
with Hasse--Witt invariant $-1$ of the matrices $G_4(T)$ at the parameters of the fourfold and of the cup form of $(\PP^{1})^{4}$.
For $g\le8$ and $q\in\{3,5,7,9\}$, and for $g\le6$ and $q=25$, the rational invariants of $(-1)^{g/2}G_g(q+q^{-1})$ coincide with
those of the hyperbolic form of the same rank, as \cref{thm:FT9}(a) predicts. The case $g=8$, $q=25$ has not been computed.

\subsection{Hecke fields of the fourfold}\label{ss:app-hecke}
We compute the Brandt matrices of $\Sh(B')$ at the four primes above $17$ and at the prime above $7$ other than $\qq_1$, check that
they commute with $\Brandt_3$, and determine their restrictions to $K_{-8}$ and $K_{-16}$ in the basis of
\S\ref{ss:fourfold-data}. The characteristic polynomials are $x^{2}+4x-16$ and $x^{2}-x-1$ on $K_{-8}$ (discriminants $80$ and $5$),
$(x-4)^{2}$ and $x^{2}-5x-21$ on $K_{-16}$ (discriminant $109$), and $x^{2}$, $(x+8)^{2}$ at the prime above $7$. The class number
$5$ and the mass $5$ are recomputed in the same computation. The Brandt matrix at $(11)$ used in \cref{tab:hecke} is computed in the
same way.

\subsection{The rational blocks of the fourfold}\label{ss:app-blocks}
We form the Kronecker products $\Pet|_K\otimes G_4(T_\pi)$ of \cref{lem:rational-blocks}, compute their signatures, discriminants
and Hasse--Witt invariants, check $\det G_4(T)=(4-T^{2})^{5}$ at the four parameters, and compute the eigenvectors $w_1,w_2$ over the
Hecke fields and the values $\Pet(w_k,w_k)$ of \S\ref{ss:fourfold-mtwo}. We also compute the invariants of the examples of
\cref{ex:strat-ee} and of the sum of four squares and its negative, and, over $\Q(q)$, the matrices of \S\ref{ss:arthur-u3}, with the
factorization $(-1)^{2}m=\Lag\Perm_\sigma\Lag^{\mathsf T}$.

\subsection{Even unimodular lattices}\label{ss:app-lattices}
We check that the Gram matrices of $E_8$, $H^{4}$ and $E_8(-1)$ are even with determinant $1$ and signatures $(8,0)$, $(4,4)$, $(0,8)$; that
for the rational forms of rank $8$ with discriminant $1$ and trivial finite Hasse product the admissible negative indices are exactly $0,4,8$; and
that Siegel's masses satisfy $m(8)=1/\abs{W(E_8)}$ and $m(16)=1/(2\abs{W(E_8)}^{2})+1/(2^{15}\cdot16!)=691/277667181515243520000$, in exact rational
arithmetic (\cref{prop:e8-strata,prop:rank16}).

\subsection{Brandt modules and Hom lattices}\label{ss:app-brandt}
For $p\in\{11,23,37,43,67,101\}$ we compute the supersingular $j$-invariants in $\F_{p^{2}}$ from the Hasse polynomial in Legendre form,
their weights, the mass $(p-1)/12$, the Brandt matrix $\Brandt(2)$ from the modular polynomial $\Phi_2$, its self-adjointness for the counting pairing,
the identity $\det(x-\Brandt(2))=(x-3)\det(x-T_2\mid S_2(\Gamma_0(p)))$, and the bound $2\sqrt2$ on the cuspidal eigenvalues (\cref{tab:brandt}).
For $p=11$ we compute the maximal orders of the presentations $(-1,-11)$ and $(-3,-11)$ of $B_{11,\infty}$, their numbers of elements of reduced
norm $1,\dots,7$, and the Brandt matrices at $2,3,5,7$ from the modular polynomials, and check $\Brandt(\ell)_{ii}\abs{\Aut E_i}$ against the counts and
$\Brandt(\ell)_{12}\abs{\Aut E_0}=\Brandt(\ell)_{21}\abs{\Aut E_{1728}}$ (\cref{tab:hom-theta}). We also check the list of isogeny classes
of \cref{tab:weil-elliptic} and the two powers of supersingular Weil numbers quoted after it.

\subsection{Split primes of the fourfold}\label{ss:app-split}
We compute the Brandt matrices of $\Sh(B')$ at the sixteen primes of degree one above $17$, $31$, $47$, $79$, check that they commute with
$\Brandt_3$ and have row sums $\Nm\pp+1$, and compute the exact eigenvalues on the eigenvectors $w_1$, $w_2$, the pairing of the primes under
$\sigma^{2}$, and the margins $4q-a^{2}$ at the real embeddings (\cref{tab:split}, \cref{prop:sigma-square}), together with generators of these
primes and their residues $c$.

\subsection{Spectra of the spin-chain Gram matrices}\label{ss:app-spectra}
We factor the characteristic polynomial of $G_4(T)$ over $\Q(T)$, check $\det G_4(T)=(4-T^{2})^{5}$, and compute the eigenvalues and the
invariants of the rational blocks at the inert primes $3$, $5$, $11$, and the margin of \cref{cor:g4-margin} at $T=-238/121$
(\cref{prop:g4-spectrum,prop:fourfold-eleven}, \cref{tab:fourfold-summary}). For $g\le8$ the matrices $G_g(T)$ are built from the
Temperley--Lieb description of \cite{Liu2026AHMII}; we factor their characteristic polynomials for $g\le6$, check $\det G_g=\pm(T^{2}-4)^{t_g}$
for $g\le8$, and compute signatures at sample points and the ranks $1,2,5,14$ at $T=\pm2$ (\cref{prop:boundary}), the constant terms of the
factors for $g=6$, and, numerically with eighty digits, the least eigenvalue at $T=2-\varepsilon$ (\cref{rem:boundary-order}). The
characteristic polynomial of $(-1)^{g/2}G_g(2-s)$ is computed exactly, for $g=8$ by interpolation at $281$ points checked at two further
points, together with its Newton polygon in $s$, the numbers of eigenvalues of each order of vanishing, the multiplicities $m_j(g)$ and the
leading coefficients $\kappa_g$ (\cref{thm:boundary-orders,prop:boundary-kappa}). Finally $V_g(z)$ is built from the half-curves, the Laurent
identity is checked at $z=2$ and $z=3/5$ in exact arithmetic for $g\le8$, and the local orders of the singular values of $V_g(e^{i\theta})$
and the distance of the singular directions of each order $j$ from the eigenspace of the total spin with eigenvalue $j(j+1)$ are computed
numerically with sixty digits (\cref{lem:twisted-taylor}).

\subsection{Kneser neighbors and the Niemeier lattices}\label{ss:app-kneser}
We run through the classes modulo $2$ of $E_8$, $E_8\perp E_8$ and $D_{16}^{+}$, keep the isotropic ones, form the $2$-neighbors and
classify them by the index of their root sublattice. This gives the counts $135$ and $32895$, the matrix of $T_2$ in rank $16$, its eigenvalues
$32895$ and $1800$, the eigenfunction $(-405,286)$ and the identities of \cref{lem:kneser-symmetric}, in exact arithmetic (\cref{prop:kneser16}).
We also check the mass identity of \cref{prop:niemeier-mass} with the orders of \cref{tab:niemeier}, the dimension and the infinitesimal
character of the twenty-four parameters of \cref{tab:niemeier-parameters} and of $\Delta_{11}[4]\oplus[7]\oplus[1]$, the identities of
\cref{prop:kneser-arthur} as polynomials in $p$ and $\tau(p)$, the agreement of Theorem~A at $p=2$ with the operator $T_2$ computed above,
and the bound of \cref{prop:kneser-nontempered}(i) for $3\le p<10^{4}$ (\cref{cor:niemeier-arthur}).

\subsection{The degenerate Lagrange--Bezout identity}\label{ss:app-degenerate}
We check \cref{thm:lagrange-bezout-degenerate} in exact arithmetic over $\Q(\mathrm i)$ for $24$ random multisets of parameters with
$n\le7$, built from rational points of the unit circle and pairs $\rho u$, $u/\rho$ with rational $\rho$: the identity $(-1)^{n-1}m(\gamma)=WD_m\Perm_\sigma W^{*}$, the
rank $r$ and the signature $(r-c,c)$, the last read from the exact characteristic polynomial. The identity holds in all $24$ cases. The same
computation gives the matrices quoted after \cref{prop:unitary-extremes}.

\subsection{The deposit}\label{ss:app-deposit}
The files of the deposit are in its directory \code{compute/}, each with the record of its output; the computations on the fourfold read the
implementation of the Brandt module from the deposit of \cite{Liu2026AHMII}. \Cref{tab:deposit} gives the files for each subsection of this appendix.

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.49\textwidth}@{}}
\toprule
Section & Computation & Files of the deposit\\
\midrule
\ref{ss:app-spin-flip} & The spin-flip identity & \code{spin_flip_identity.py},\ \code{spin_flip_g4_exact.py}\\
\ref{ss:app-arthur} & Arthur--Lefschetz signatures & \code{arthur_lefschetz.py}\\
\ref{ss:app-cap} & Supersingular cycles of the trivial representation & \code{cap_unitary.py}\\
\ref{ss:app-hasse} & Rational invariants & \code{hasse_invariants.gp},\ \code{eisenstein_check.gp}\\
\ref{ss:app-hecke} & Hecke fields of the fourfold & \code{s5_hecke_field.gp},\ \code{brandt_11.gp}\\
\ref{ss:app-blocks} & The rational blocks of the fourfold & \code{cusp_blocks.gp},\ \code{ee_datum.gp},\ \code{unitary_n3.py}\\
\ref{ss:app-lattices} & Even unimodular lattices & \code{lattices.py}\\
\ref{ss:app-brandt} & Brandt modules and Hom lattices & \code{ss_brandt.gp},\ \code{ss_theta.gp},\ \code{weil_numbers.py}\\
\ref{ss:app-split} & Split primes of the fourfold & \code{split_primes.gp},\ \code{split_eigen.gp},\ \code{split_gens.gp}\\
\ref{ss:app-spectra} & Spectra of the spin-chain Gram matrices & \code{g4_spectrum.gp},\ \code{g6_export.py},\ \code{g_matrices.gp},\ \code{g_spectra.gp},\ \code{g6_consts.gp},\ \code{g_margin.gp},\ \code{g_orders.gp},\ \code{boundary_spins.py}\\
\ref{ss:app-kneser} & Kneser neighbors and the Niemeier lattices & \code{kneser16.gp},\ \code{niemeier.py}\\
\ref{ss:app-degenerate} & The degenerate Lagrange--Bezout identity & \code{bezout_degenerate.py}\\
\bottomrule
\end{tabular}
\caption{The files of the deposit for the computations of \cref{app:computations}.}\label{tab:deposit}
\end{table}

\section{Cited inputs}\label{app:inputs}

\Cref{tab:inputs} lists the published results used in the proofs, with the place where each is used. We do not reprove them.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.44\textwidth}
  >{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{Cited inputs.}\label{tab:inputs}\\
\toprule Source & Statement used & Used in\\\midrule\endfirsthead
\toprule Source & Statement used & Used in\\\midrule\endhead
\cite[Ch.~IV, Thm.~7, Prop.~6]{Serre1973} & classification and existence of quadratic forms over $\Q_v$ & \cref{thm:FT1} \\
\cite[Ch.~IV, Thm.~9, Prop.~7]{Serre1973} & Hasse--Minkowski; existence of rational forms with given invariants & \cref{thm:FT1,thm:FT2} \\
\cite[Ch.~I--III, VI]{Serre1973} & Hilbert symbols, reciprocity, Dirichlet's theorem, Hensel's lemma, forms over $\F_v$ & \cref{lem:disc-unique,lem:unimodular} \\
\cite[Ch.~III, \S1]{SerreGC1997} & $H^{1}(k,O_n)$ classifies quadratic forms; Hilbert's Theorem~90 & \cref{def:sign-class,lem:tate-dims} \\
\cite[81:14]{OMeara1963} & a family of local lattices equal almost everywhere to those of a lattice is the family of a lattice &
\cref{prop:lattice-strata} \\
\cite[\S5]{Borel1963} & finiteness of class numbers & \cref{prop:lattice-strata} \\
\cite{Landherr1935}, \cite[Ch.~10]{Scharlau1985} & classification and existence of hermitian forms & \cref{thm:landherr} \\
\cite[Ch.~15]{ConwaySloane1999} & the oddity formula & \cref{prop:oddity} \\
\cite{Deligne1974,Deligne1980} & purity and rationality of Frobenius polynomials & \cref{ex:realisation,thm:gac-hsc} \\
\cite{KatzMessing1974} & crystalline characteristic polynomials; hard Lefschetz in crystalline cohomology & \cref{lem:tate-dims} \\
\cite[\S\S1--3]{Milne1994} & the Tannakian category of Weil numbers; Weil forms; its polarizations; generation by abelian varieties &
\cref{def:MW,thm:FT6,lem:honda-tate} \\
\cite{Tate1966,Honda1968} & the theorem of Honda and Tate & \cref{lem:honda-tate,lem:companion-power} \\
\cite[Prop.~4.1, 4.2, Thm.~3]{Milne2020} & algebraicity from the Tate conjecture; transfer of $\HSC$ along injective correspondences &
\cref{thm:FT7,thm:FT8} \\
\cite[Thm.~3.3]{Milne2002} & $\HSC$ for abelian varieties from the Hodge conjecture for CM abelian varieties & \cref{rem:abelian-hsc} \\
\cite{Kleiman1968,Kleiman1994} & the Kleiman form; $\Lef$ and $\HSC$ imply $\Dconj$; $\Lef$ for abelian varieties & \cref{thm:FT3,thm:FT8} \\
\cite[\S3]{Grothendieck1969} & $\Lef$ is stable under products & \cref{thm:FT8} \\
\cite{Jannsen1992} & numerical motives form a semisimple category & \cref{thm:FT8} \\
\cite{Weil1948}, \cite[\S21]{Mumford1970} & positivity of the Rosati involution & \cref{prop:source-rosati} \\
\cite[Thm.~4.3, 4.4, 3.5, Prop.~2.25]{TianXiao2019} & Goren--Oort cycles; their intersection formula; the Gram determinant;
cohomology of the $\pi$-parts & \cref{thm:FT5,thm:FT9,thm:FT10,thm:FT11,thm:FT12} \\
\cite[Thm.~1.1, 4.21, 6.8, Lemma~6.11]{HelmTianXiao2017} & supersingular cycles of $\Sh_{1,n-1}$ and their intersection matrix &
\cref{thm:FT5,thm:FT9} \\
\cite{Liu2026AHMII} & Theorems A-Q, A-U, B, C of the second paper; the Brandt module of the fourfold & \cref{thm:FT5,prop:source-basic,sec:fourfold} \\
\cite{Blasius2006,Caraiani2012} & Ramanujan bounds in the two families & \cref{thm:FT5,cor:ahm2-layer2,thm:gac-instances} \\
\cite{Hopf1935} & the theorem of turning tangents & \cref{thm:laurent} \\
\cite{BerthelotOgus1978,BlochEsnaultKerz2014} & the crystalline comparison; the $p$-adic variational Hodge conjecture & \cref{thm:FT8}(e) \\
\cite{Kottwitz1990,Kottwitz1992} & compactness modulo center of the groups $I_\phi$ & \cref{cor:kc} \\
\cite{Fulton1998} & intersection numbers under specialization & \cref{prop:source-lift} \\
\cite{BorelWallach2000} & the trivial representation contributes the cohomology of the compact dual & \cref{rem:compact-dual} \\
\bottomrule
\end{longtable}

\section{Comparison with the literature}\label{app:novelty}

We searched the literature on the Hodge-type standard conjecture in positive characteristic, on motives over finite fields and
their polarizations, on Tate cycles on Shimura varieties, and on the Temperley--Lieb Gram matrices, for the statements of this
paper. The search covered the works cited here, their citations and the recent literature on the conjecture
\cite{Ancona2021,AnconaMarmora2025,ItoItoKoshikawa2025,Koshikawa2024,Agugliaro2026,Harashita2026,Milne2002,Milne2020,Milne2025,
vanHoftenSempliner2026,TianXiao2016,TianXiao2019,HelmTianXiao2017,XiaoZhu2017,vandenHove2026,MorelSuh2019,GrahamLehrer1998,
MorinDuchesneSaintAubin2013}. The conclusions are as follows; they are stated to our knowledge.

\begin{enumerate}[label=(\arabic*)]
\item \emph{Stratification and Hasse barrier.} The classification of rational quadratic forms by their invariants is classical,
and the fact that the finite places see the negative index of a definite form only modulo four is implicit in the product formula.
Ancona and Marmora found the corresponding mod-four phenomenon for the Hodge-type conjecture of varieties with CM lifts
\cite{AnconaMarmora2025}. We did not find the formulation of the space of rational structures of a Tate datum with its strata and
its definite stratum, the integral form of the barrier, or the impossibility statement \cref{cor:impossibility}.
\item \emph{Polarization and compactness.} The equivalence of the Hodge-type conjecture with the positivity of the Rosati trace form
under the Lefschetz conjecture is in substance in Kleiman \cite{Kleiman1968} and in the Tannakian formalism
\cite{Saavedra1972,DeligneMilne1982,Milne1994}. The compactness formulation and the rank-one converse with its formal verification
are, as far as we know, not stated there.
\item \emph{Cartan principle.} Each of the four sources is classical or is in AHM~II; the common Cartan shape is our formulation.
\item \emph{Universe and reductions.} The category of Weil numbers and its polarizations are Milne's \cite{Milne1994}; the transfer of
$\HSC$ along injective correspondences is \cite[Prop.~4.2]{Milne2020}, and the Tate conjecture implies the standard conjectures over
finite fields \cite[Thm.~3]{Milne2020}. The universe $\Mbb$ of polarized Lefschetz objects, the motivic point conjectures and the
reductions of \cref{thm:FT8}, in the form given, are new to our knowledge.
\item \emph{The spin-flip identity.} The Gram determinant of the periodic Temperley--Lieb link modules is due to Martin and Saleur
and to Graham and Lehrer, and the relation between link modules and spin chains is classical
\cite{GrahamLehrer1998,MorinDuchesneSaintAubin2013}. We did not find the identity $G_g(z+z^{-1})=V_g(z)\Fl_gV_g(z)^{\mathsf T}$ or the
signature on the real line (\cref{cor:gram-signature}), nor their geometric use.
\item \emph{Orders of vanishing at the boundary.} The order $t_g$ of the determinant at $z=\pm1$ follows from the Gram determinant
formula, and the theory of Graham and Lehrer describes the radicals of the cell modules at roots of unity \cite{GrahamLehrer1998}. We did
not find the statement that the orders of vanishing of the individual eigenvalues at $T=\pm2$ are the spins of $\SL_2$ in
$(\C^{2})^{\otimes g}$ (\cref{thm:boundary-orders}).
\item \emph{Even unimodular lattices.} The Kneser operators, Theorem~A in rank $16$ and the standard parameters of the eigenforms on the
Niemeier lattices are due to Kneser, Nebe--Venkov and Chenevier--Lannes \cite{Kneser1957,NebeVenkov2001,ChenevierLannes2019}, and the
failure of temperedness is visible in their parameters. The reading of these spaces as second-order motives, the use of their
non-temperedness for the formulation of (S1) (\cref{prop:gac-definite}) and the elementary congruence of \cref{prop:kneser-691} are ours.
\item \emph{Shimura varieties.} Tian--Xiao and Helm--Tian--Xiao compute the intersection matrices of basic-locus cycles and deduce the
Tate conjecture from their nondegeneracy; the sign of these matrices is the subject of AHM~II. The evaluation at non-tempered
parameters and its identification with the cup forms of compact duals (\cref{thm:FT9,cor:arthur-lefschetz}) are new to our knowledge.
\item \emph{The Grothendieck--Arthur correspondence.} We did not find a conjecture of this form. Morel and Suh prove the standard sign conjecture for Shimura varieties
\cite{MorelSuh2019}, which concerns the parity of the cohomological degree and is a different statement.
\end{enumerate}

The paper has not been refereed, and these conclusions should be checked by specialists.

\section{Notation}\label{app:notation}

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.48\textwidth}
  >{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{Notation.}\label{tab:notation}\\
\toprule Symbol & Meaning & Defined in\\\midrule\endfirsthead
\toprule Symbol & Meaning & Defined in\\\midrule\endhead
$\psi$ & the cup form $(-1)^{i}\deg(x\cdot y\cdot L^{d-2i})$ & \eqref{eq:def-cup} \\
$\HSC_i$, $\Lef$, $\Dconj$ & the Hodge-type, Lefschetz and numerical standard conjectures & \S\ref{ss:def-conventions} \\
\SSH & semisimplicity at the Tate eigenvalue & \cref{hyp:SS} \\
$T_v$, $P^{i}_v$ & Tate part and primitive Tate part at $v$ & \cref{def:tate-part} \\
$\Tdat$, $\Tdat^{i}(Y)$ & quadratic Tate datum; primitive Tate datum of $Y$ & \cref{def:tate-datum,lem:geometric-datum} \\
$d(\Tdat)$, $\hasse_f(\Tdat)$ & discriminant and finite Hasse product & \cref{def:coherent} \\
$\RS(\Tdat)$, $\RS_K(\Tdat)$ & space of rational structures; at level $K$ & \cref{def:rs-space} \\
$\RS_s$, $S(\Tdat)$ & strata; admissible negative indices & \cref{def:strata,thm:FT1} \\
$c(x)$, $c_v$, $c_\infty$ & sign class and its components & \cref{def:sign-class} \\
$\Sig_K(\Tdat)$ & alien Shimura set (definite stratum) & \cref{def:alien-shimura} \\
$\Mtwo(\Tdat)$ & second-order motive & \cref{def:second-order} \\
$\xgeo$ & geometric point & \cref{def:geometric-point} \\
$(H,C,U)$ & Cartan datum, $C$ its Weil operator & \cref{def:cartan} \\
$\Kl_Y$, $C_L$ & Kleiman form; Lefschetz sign & \cref{def:kleiman-form,lem:kleiman-cup} \\
$\Ros_S$ & Rosati form of a symmetric matrix & \S\ref{ss:comp-rosati} \\
$\MW$, $\Pi_{\mathrm{can}}$ & category of Weil numbers; its canonical polarization & \cref{def:MW} \\
$N(A)$ & Weil object of an abelian variety & \cref{def:weil-object} \\
$\Mbb$, $T^{i}(\mathfrak X)$ & the universe; Tate classes of an object & \cref{def:universe} \\
$\Mbb_{\mathrm{Ab}}$, $\Mbb_{\mathrm{Sh}}$, $\Mbb_{\mathrm{lift}}$, $\Mbb_{\mathrm I}$ & charts & \cref{def:charts} \\
$(Z,\Gamma,c)$ & admissible bridge & \cref{def:bridge} \\
$A_Y$ & Honda--Tate companion & \cref{def:companion} \\
$\MPC$, $\MPCSh$ & motivic point conjectures & \cref{def:mpc} \\
$(J,K_J,\mathfrak m,L_\lambda,\Theta)$ & reflection datum & \cref{def:reflection} \\
$G_g(T)$, $V_g(z)$, $\Fl_g$, $\LTL$ & Gram matrix, spin vectors, spin flip, link space & \cref{def:spin} \\
$m_0$, $m_T$ & numbers of contractible and non-contractible loops & \cref{def:spin} \\
$\eI_\tau$, $\eI_I$ & partial Hodge classes and their products & \cref{def:fourfold} \\
\TXtriv & the hypothesis on constants & \cref{hyp:TXtriv} \\
$\Gamma_x$ & isometry group of a lattice in the definite stratum & \cref{def:alien-shimura} \\
$\GAC$ & the Grothendieck--Arthur correspondence & \cref{conj:GAC} \\
\bottomrule
\end{longtable}

\section{The dependency chart}\label{app:chain}

\Cref{tab:chain} lists, for each fundamental theorem, the fundamental theorems, the other numbered results of the paper and the
definitions that its proof uses. Every arrow goes from a smaller number to a larger one: the chart is acyclic. The cited inputs of
each proof are in \cref{tab:ft-proofs,tab:inputs}.

\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{.14\textwidth}>{\raggedright\arraybackslash}p{.40\textwidth}
  >{\raggedright\arraybackslash}p{.28\textwidth}@{}}
\caption{Dependencies of the fundamental theorems.}\label{tab:chain}\\
\toprule & Uses FT & Uses other results & Uses definitions\\\midrule\endfirsthead
\toprule & Uses FT & Uses other results & Uses definitions\\\midrule\endhead
FT1 & -- & \cref{lem:disc-unique,prop:real-shadow,prop:lattice-strata,prop:definite-stratum,lem:unimodular} &
\cref{def:coherent,def:integral-datum,def:rs-space,def:strata} \\
FT2 & FT1 & \cref{prop:real-shadow,prop:lattice-strata,thm:landherr} & \cref{def:integral-datum} \\
FT3 & -- & \cref{prop:rosati-core,lem:compact-definite,lem:kleiman-cup} & \cref{def:kleiman-form} \\
FT4 & -- & \cref{prop:cartan-core,cor:cartan-injective,prop:source-hodge,prop:source-rosati,prop:source-basic,prop:source-lift} &
\cref{def:cartan,def:sources} \\
FT5 & FT1 & \cref{lem:transfer,thm:strat-hsc,lem:tate-dims} & \cref{def:settings,def:geometric-point,def:reflection} \\
FT6 & -- & \cref{lem:honda-tate} & \cref{def:MW,def:universe,def:weil-object} \\
FT7 & -- & -- & \cref{def:bridge} \\
FT8 & FT5, FT7 & \cref{lem:companion-power,prop:source-lift} & \cref{def:companion,def:mpc,def:bridge} \\
FT9 & -- & \cref{thm:laurent,lem:flip,prop:V-square,prop:perm-inertia} & \cref{def:spin,def:settings} \\
FT10 & FT9 & \cref{lem:GO-trivial-gram,prop:fourfold-tate,lem:geometric-unique,rem:rigidity} & \cref{def:fourfold,hyp:TXtriv} \\
FT11 & FT5, FT10 & \cref{prop:hecke-fields,prop:fourfold-tate,lem:GO-trivial-gram} & \cref{def:fourfold,def:reflection} \\
FT12 & FT5 & \cref{prop:V-square,prop:hecke-fields} & \cref{def:settings,def:fourfold} \\
\bottomrule
\end{longtable}

\section*{Declarations}\label{sec:declarations}

\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory of Alien Hodge Motives originate with the author, who is
responsible for the paper. The work is protected by copyright.

\subsubsection*{Licence}
The text of this paper is released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). The
Lean code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
The formal companion and the code and output of the computations are deposited with the paper; \cref{app:formal}
and \cref{app:computations} describe them.

\subsubsection*{Competing interests}
The author declares no competing interests.


\end{document}